\documentclass[11pt,letterpaper]{article}
\usepackage[margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{charter}

\usepackage{amsmath,amsthm,amssymb,mathtools,bm}
\usepackage{xcolor,tikz,booktabs,enumitem}
\usetikzlibrary{arrows.meta,calc,decorations.pathreplacing,positioning,patterns}
\definecolor{ink}{RGB}{20,52,83}
\definecolor{accent}{RGB}{0,92,94}
\definecolor{warm}{RGB}{176,92,20}
\usepackage{microtype}
\usepackage[colorlinks,linkcolor=accent,citecolor=accent,urlcolor=accent,bookmarksnumbered,bookmarksdepth=2]{hyperref}
\hypersetup{
 pdftitle={Rectangles Have It Covered: Near-Optimal Hardness of Approximation for Covering, Hitting, and Domination},
 pdfauthor={Arindam Khan},
 pdfsubject={Hardness of approximation for geometric covering problems},
 pdfkeywords={geometric set cover, hitting set, maximum coverage, dominating set, rectangle intersection graphs, hardness of approximation, sum of squares}
}
\setlist{itemsep=2pt,topsep=4pt}
\setlist[itemize,1]{label=\(\bullet\)}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{claim}[theorem]{Claim}
\newtheorem{observation}[theorem]{Observation}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\NP}{\mathrm{NP}}
\newcommand{\PP}{\mathrm{P}}
\newcommand{\QP}{\mathrm{QP}}
\newcommand{\SAT}{\textnormal{3-SAT}}
\newcommand{\eps}{\varepsilon}
\newcommand{\E}{\mathop{\mathbb{E}}}
\newcommand{\F}{\mathbb{F}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\cR}{\mathcal{R}}
\newcommand{\cG}{\mathcal{G}}
\newcommand{\cT}{\mathcal{T}}
\newcommand{\opt}{\mathrm{opt}}
\newcommand{\fopt}{\mathrm{opt}^{*}}
\newcommand{\cov}{\mathrm{cov}}
\newcommand{\val}{\mathrm{val}}
\newcommand{\cor}{\mathrm{cor}}
\newcommand{\supp}{\mathrm{supp}}
\newcommand{\surv}{\mathrm{surv}}
\newcommand{\Inf}{\mathrm{Inf}}
\newcommand{\cl}{\mathrm{cl}}
\newcommand{\exc}{\mathrm{exc}}
\newcommand{\blank}{\bot}
\newcommand{\rev}[1]{\overleftarrow{#1}}
\newcommand{\bx}{\mathbf{x}}
\newcommand{\by}{\mathbf{y}}
\newcommand{\hx}{\hat{x}}
\newcommand{\hy}{\hat{y}}
\newcommand{\lft}{\mathrm{left}}
\newcommand{\rgt}{\mathrm{right}}
\newcommand{\hor}{\mathrm{hor}}
\newcommand{\ver}{\mathrm{ver}}
\newcommand{\pE}{\widetilde{\mathbb{E}}}
\newcommand{\ind}{\mathbf{1}}
\newcommand{\Var}{\mathrm{Var}}
\newcommand{\tagof}{\mathrm{tag}}
\newcommand{\pos}{\mathrm{pos}}
\newcommand{\role}{\mathrm{role}}
\newcommand{\nvar}{n_{\mathrm{var}}}
\newcommand{\nstate}{n_{\mathrm{state}}}
\newcommand{\nmove}{n_{\mathrm{move}}}
\newcommand{\ntest}{n_{\mathrm{test}}}
\newcommand{\nround}{n_{\mathrm{round}}}
\newcommand{\nall}{n_{\mathrm{all}}}
\newcommand{\nused}{n_{\mathrm{used}}}
\newcommand{\nwin}{n_{\mathrm{win}}}
\newcommand{\nlist}{n_{\mathrm{list}}}
\newcommand{\nexc}{n_{\mathrm{exc}}}
\newcommand{\nrep}{n_{\mathrm{rep}}}
\newcommand{\nleaf}{n_{\mathrm{leaf}}}
\newcommand{\nrole}{n_{\mathrm{role}}}
\newcommand{\nseq}{n_{\mathrm{seq}}}
\newcommand{\npool}{n_{\mathrm{pool}}}
\newcommand{\ntrial}{n_{\mathrm{trial}}}
\newcommand{\nprobe}{n_{\mathrm{probe}}}
\newcommand{\pseq}{p_{\mathrm{seq}}}
\newcommand{\rsa}{r_{\mathrm{SA}}}
\newcommand{\rsos}{r_{\mathrm{SoS}}}
\newcommand{\cx}{\mathrm{cx}}
\newcommand{\uni}{\mathrm{uni}}
\newcommand{\one}{\mathrm{one}}

\title{\LARGE\bfseries Rectangles Have It Covered: Near-Optimal Hardness of Approximation for Covering, Hitting, and Domination}
\author{Arindam Khan\thanks{Indian Institute of Science, Bengaluru, India.
\href{mailto:arindamkhan@iisc.ac.in}{\texttt{arindamkhan@iisc.ac.in}}}}
\date{}

\begin{document}
\maketitle

\begin{abstract}
We establish near-optimal hardness of approximation for several
covering problems involving axis-parallel rectangles in the plane.
Given a set of points and a family of rectangles, in \emph{rectangle
set cover} our goal is to find the minimum number of rectangles covering all the points,
and in \emph{(discrete) rectangle hitting set} we seek the fewest
of the given points hitting all the rectangles.
In their budgeted counterparts, \emph{maximum coverage} and
\emph{maximum hitting}, we choose $b$ rectangles to cover as many
points as possible and $b$ points to hit as many rectangles as
possible, respectively. Our hardness results for all four problems
hold even for dyadic rectangles of equal area, for which both the
primal and dual VC-dimensions are at most two.

For rectangle set cover, we show that approximation within
$c\log n/\log\log n$ is NP-hard, where $n$ is the input length
and $c>0$ is an absolute constant. The same hardness holds for
\emph{minimum dominating set} on rectangle intersection
graphs, even when a geometric representation is given. For both problems, this nearly
matches the $O(\log n)$ guarantee of the greedy algorithm and the
$O(\log\opt)$ guarantee of Br\"onnimann and Goodrich (1995).
Furthermore, for every fixed $0<\eta<1/2$, we establish an
$\Omega_\eta(\log n)$ integrality gap for rectangle set cover
after $n^{1-\eta}$ rounds of the Sherali--Adams hierarchy and at
degree $n^{1/2-\eta}$ of the sum-of-squares hierarchy, even with
an exact cardinality constraint.

For discrete rectangle hitting set, we show that a polynomial-time
$c'\log\log n$-approximation for a sufficiently small absolute
constant $c'>0$ would imply $\NP\subseteq\QP$. This matches,
up to a constant factor, the $O(\log\log\opt)$ approximation
guarantee of Aronov, Ezra, and Sharir (2010), which we also achieve
deterministically. When every rectangle contains exactly $k$ of
the given points, we establish hardness of approximation within
$k-\eps$ under the Unique Games Conjecture for every fixed $k\ge2$
and $\eps>0$. 

For both maximum coverage and maximum hitting, we show that the
classical $1-1/e$ approximation guarantee of the greedy algorithm
due to Nemhauser, Wolsey, and Fisher (1978) is optimal unless
$\PP=\NP$. More generally, even when $b$ objects suffice to cover
or hit everything, the greedy bound of $1-e^{-\theta}$ for a
budget of $\theta b$ is tight up to an arbitrarily small additive
error.
\end{abstract}

\vfill
\begin{quote}

\medskip
\noindent\textit{AI Disclosure.} The results were obtained using GPT Astra 6.3 in an extended chat session.
The author's contribution was limited, consisting primarily
of posing the research questions, suggesting directions and guiding
subsequent iterations. Almost all mathematical ideas and proofs were
generated by AI. The author drafted parts of the manuscript. GPT Astra and Claude Fable were used for exposition and
for checking the arguments. 
\end{quote}

\newpage
\setcounter{tocdepth}{1}
\begingroup
\makeatletter
\renewcommand*\@pnumwidth{2em}
\renewcommand*\l@section{\vspace{.32em}\@dottedtocline{1}{1.4em}{2.1em}}
\makeatother
\tableofcontents
\endgroup
\clearpage

\section{Introduction}\label{sec:intro}

Consider a finite set \(P\) of points and a finite family \(\cR\) of axis-parallel
rectangles in the plane. In \emph{rectangle set cover} we want a smallest subfamily of
\(\cR\) whose union contains \(P\). In \emph{discrete rectangle hitting
set} we want a smallest subset of \(P\) meeting every rectangle of \(\cR\).
The two problems amount to covering the rows of the same incidence matrix by columns
and covering its columns by rows.

For intervals on a line a greedy sweep solves both problems exactly. For rectangles
the best known bounds are logarithmic for one problem and doubly logarithmic for
the other. The \(\eps\)-net theorem of Haussler and Welzl~\cite{HW} and the algorithm of
Br\"onnimann and Goodrich~\cite{BG} give an \(O(\log\opt)\)-approximation for
set cover. For hitting set, Aronov, Ezra and Sharir~\cite{AES} constructed smaller
nets, giving an $O(\log\log\opt)$-approximation. Here $\opt$ is the minimum
size of a solution to the problem at hand.

Pach and Tardos~\cite{PT} showed that both net bounds are tight. Their examples
also give matching integrality gaps for the natural linear programs. This left
open a basic algorithmic question. Could one obtain a constant-factor approximation
for either problem by some other method? The APX-hardness results of Chan and
Grant~\cite{CG} still allowed this possibility. Both questions appear in the
Frontiers of Geometric Algorithms problem list~\cite[Problem~1.1.5]{FGA}.

We answer both questions in the negative, assuming \(\PP\ne\NP\). For set cover,
our hardness bound comes within a factor \(O(\log\log n)\) of the greedy guarantee.
For hitting set, under the stronger assumption \(\NP\nsubseteq\QP\), the lower
bound matches the known approximation ratio up to a constant factor. The distinction
between the two problems disappears when we fix a budget \(b\) and maximize the
number of points covered or rectangles hit. In either direction, no polynomial-time
algorithm can improve on the greedy ratio \(1-1/e\) by any positive constant unless
\(\PP=\NP\). Table~\ref{tab:summary} summarizes the bounds.

\begin{table}[ht]
\centering\small
\renewcommand{\arraystretch}{1.15}
\begin{tabular}{@{}llll@{}}
\toprule
Problem & Upper bound & Prior hardness & Our hardness\\
\midrule
Rectangle set cover & \(O(\log\opt)\)~\cite{BG} & APX-hard~\cite{CG} & \(c\log n/\log\log n\)\\
Dominating set & \(O(\log\opt)\)~\cite{BG} & APX-hard~\cite{EVL} & \(c\log n/\log\log n\)\\
Maximum coverage & \(1-1/e\)~\cite{NWF} & APX-hard~\cite{BKL} & \(1-1/e+\eps\)\\
Maximum hitting & \(1-1/e\)~\cite{NWF} & no PTAS~\cite{CG} & \(1-1/e+\eps\)\\
Discrete hitting set & \(O(\log\log\opt)\)~\cite{AES} & \(2-\eps\)~\cite{EGR} & \(c\log\log n\) \({}^{*}\)\\
\quad \(k\) points per rectangle & \(k\) & APX-hard for \(k=2\)~\cite{CG} & \(k-\eps\) \({}^{\dagger}\)\\
\bottomrule
\end{tabular}
\caption{Approximation bounds for unweighted problems on rectangles. The last column
gives NP-hardness bounds except for the starred entry, which assumes \(\NP\nsubseteq\QP\).
The dagger marks the result is under the Unique Games conjecture. The same \(k-\eps\)
bound holds for set cover with exactly \(k\) rectangles through each point.}\label{tab:summary}
\end{table}

\subsection{Set cover and domination}\label{sec:results}

We measure the input length \(n\) in bits, with rational coordinates written in binary. For the
four basic rectangle problems our reductions use \(O(\log(|P|+|\cR|))\) bits per coordinate. Thus the
lower bounds also hold, up to constant factors, with \(n\) replaced by the number of objects. All
logarithms are binary unless indicated otherwise. We state asymptotic approximation
bounds for sufficiently large inputs. Throughout the paper, a maximization guarantee
in \((0,1]\) denotes the fraction of the optimum attained.

A dyadic rectangle is a product of two intervals of the form \([i/2^j,(i+1)/2^j)\), where
\(j\ge0\) and \(0\le i<2^j\) are integers. In our hard instances all rectangles are dyadic and
have equal area, and no point lies on a rectangle boundary. The primal and dual VC-dimensions of
such a system are at most two (Proposition~\ref{prop:vc}).

\begin{theorem}[Rectangle set cover]\label{thm:setcover}
There is an absolute constant \(c>0\) such that approximating the minimum size of a cover within a
factor \(c\log n/\log\log n\) is NP-hard. This holds even for dyadic rectangles of equal area in
which every point lies in \(O(\log n)\) rectangles.
\end{theorem}

Replacing each point by a small square gives a reduction to minimum dominating set.
Here we seek a subfamily \(F\subseteq\cR\) such that every rectangle outside \(F\)
intersects a member of \(F\). For rectangle
intersection graphs, the known bounds were APX-hardness~\cite{EVL} and an
\(O(\log\opt)\)-approximation by bounded VC-dimension~\cite{BG}. For rectangles anchored on a
diagonal, Bandyapadhyay et al.~\cite{BMMS} give a \((2+\eps)\)-approximation.

\begin{corollary}[Rectangle domination]\label{cor:domination}
There is an absolute constant \(c>0\) such that approximating Minimum Dominating Set within
\(c\log n/\log\log n\) is NP-hard on intersection graphs of \(n\) axis-parallel rectangles. This
holds even for perfect graphs with clique number \(O(\log n)\) that are given by their rectangles.
\end{corollary}

Can stronger relaxations improve on the \(O(\log n)\) guarantee of greedy~\cite{Chvatal}?
For two standard hierarchies, the integrality gap remains logarithmic even if we
specify the number of selected rectangles by an equality.

\begin{theorem}[Integrality gaps for set cover]\label{thm:hierarchy}
For every fixed \(0<\eta<1/2\) there is a constant \(c_\eta>0\) such that for arbitrarily large
instances \((P,\cR)\) of rectangle set cover with dyadic rectangles of equal area and suitable
integers \(b\),
\[
   \opt\ \ge\ c_\eta\, b\log n ,
\]
yet the system
\[
 z_R^2=z_R,\quad 0\le z_R\le1 \quad (R\in\cR),\qquad
 \sum_{R\ni p}z_R\ge1 \quad (p\in P),\qquad \sum_{R\in\cR}z_R=b
\]
is feasible for \(\lfloor n^{1-\eta}\rfloor\) rounds of the Sherali--Adams hierarchy and for
degree \(\lfloor n^{1/2-\eta}\rfloor\) of the sum-of-squares hierarchy.
\end{theorem}

\subsection{Budgeted problems and bounded incidences}

For an input \((P,\cR,b)\) with integer budget \(b\), consider the following promise. In the yes
case, \(b\) objects suffice to cover or hit everything. In the no case, for every real
\(\theta\ge0\), any selection of at most \(\theta b\) objects covers or hits at most a fraction
\[
                 1-e^{-\theta}+\eps
\]
of the objects on the other side. The bound holds simultaneously for all \(\theta\).

\begin{theorem}[Maximum coverage]\label{thm:maxcov}
For every fixed \(0<\eps<1/e\), distinguishing the two cases is NP-hard when we select rectangles
to cover points. The rectangles are dyadic and have equal area. The number of distinct widths, the
number of points per rectangle and the number of rectangles per point are bounded in terms of
\(\eps\) alone.
\end{theorem}

\begin{theorem}[Maximum hitting]\label{thm:maxhit}
For every fixed \(0<\eps<1/e\), distinguishing the two cases is NP-hard when we select points of
\(P\) to hit rectangles. The same restrictions hold as in Theorem~\ref{thm:maxcov}. In addition,
every rectangle contains exactly \(k\) points of \(P\) for some \(k\) depending only on \(\eps\).
\end{theorem}

To see why this is the greedy curve, suppose \(b\) choices suffice. At least one
of them serves a \(1/b\) fraction of what remains after any number of steps. Thus
after \(t\) greedy choices the fraction served is at least
\(1-(1-1/b)^t\ge 1-e^{-t/b}\). In particular, at \(t=b\) we recover the
\(1-1/e\) guarantee~\cite{NWF}. For maximum coverage with bounded aspect ratios a constant
improvement is possible~\cite{BCM}. Our instances have unbounded aspect ratios.

Suppose each point lies in at most \(k\) rectangles. Repeatedly pick an uncovered point
and take every rectangle through it. No rectangle contains two of the points picked,
so the number of iterations is a lower bound on \(\opt\). This gives a
\(k\)-approximation for set cover. Interchanging points and rectangles gives the same
guarantee for hitting set when every rectangle contains at most \(k\) points.

\begin{theorem}[Bounded incidences]\label{thm:uniform}
Fix an integer \(k\ge2\) and \(0<\eps<1\). The announced Unique Games theorem~\cite{UG}
implies that it is NP-hard to approximate the optimum within \(k-\eps\) for
\begin{itemize}
\item rectangle set cover on instances in which every point lies in exactly \(k\) rectangles, and
\item discrete rectangle hitting set on instances in which every rectangle contains exactly \(k\)
points of \(P\).
\end{itemize}
In both cases the rectangles are dyadic of equal area, and the number of points in a rectangle,
respectively the number of rectangles containing a point, is bounded by a constant that depends
only on \(k\) and \(\eps\).
\end{theorem}

Appendix~\ref{app:sources} specifies the form of the announced Unique Games
theorem~\cite{UG,UGexp} that we use. Starting instead from the multilayered PCP of
Dinur, Guruswami, Khot and Regev~\cite{DGKR} gives \(k-1-\eps\) for each \(k\ge3\)
(Remark~\ref{rem:multilayer}). This weaker bound alone rules out every constant
approximation factor for hitting set unless \(\PP=\NP\). In these reductions the
polynomial running time depends on \(k\). To obtain an explicit lower bound that grows
with \(n\), we use a different construction.

\subsection{Discrete hitting set}

Let \(\QP=\bigcup_{j\ge1}\mathrm{DTIME}\bigl(2^{(\log n)^{j}}\bigr)\) denote deterministic
quasi-polynomial time.

\begin{theorem}[Discrete hitting set]\label{thm:hitting}
There is an absolute constant \(c>0\) with the following property. If a deterministic
polynomial-time algorithm approximates discrete rectangle hitting set within a factor \(c\log\log
n\), then \SAT{} on formulas \(\varphi\) of bit length \(|\varphi|\) can be decided
deterministically in time \(|\varphi|^{(\log\log|\varphi|)^{O(1)}}\), and consequently
\(\NP\subseteq\QP\). If a randomized polynomial-time algorithm achieves this factor with
probability at least \(2/3\), then \SAT{} has a randomized algorithm with one-sided error and the
same running time. Both statements hold for dyadic rectangles of equal area.
\end{theorem}

We give a deterministic rounding algorithm for arbitrary axis-parallel rectangles. Let \(\fopt\)
denote the minimum total weight of a nonnegative weighting of \(P\) that assigns weight at least
one to each rectangle. Write \(\mathrm{ll}(t)=1+\log\log(t+2)\).

\begin{theorem}[Deterministic rounding]\label{thm:rounding}
There is a deterministic polynomial-time algorithm that, for arbitrary axis-parallel rectangles,
finds a hitting set of size \(O\bigl(\fopt\cdot\mathrm{ll}(\fopt)\bigr)\).
\end{theorem}

This matches the guarantee of Aronov, Ezra and Sharir~\cite{AES} relative to the linear program.
The same argument gives a better bound when the point set has few large gaps.
Replace the distinct
coordinates on each axis by their ranks. The void number \(v\) of \(P\) is one plus the side
length of a largest empty square of consecutive rows and columns in this grid. In particular, a
full grid has \(v=1\).

\begin{theorem}[Void number]\label{thm:void}
Let \(v\) be the void number of \(P\). A hitting set of the following size can be found in
deterministic polynomial time.
\begin{itemize}
\item For dyadic rectangles of equal area and points off their boundaries, the bound is
\(O\bigl(\fopt\cdot\mathrm{ll}(\min\{\fopt,v\})\bigr)\).
\item For arbitrary rectangles, given a deterministic polynomial-time algorithm that approximates the minimum
number of arbitrary points of the plane meeting all rectangles within a factor
\(c_{\mathrm{pierce}}\), the bound is
\(O\bigl(c_{\mathrm{pierce}}\cdot\opt+\fopt\cdot\mathrm{ll}(v)\bigr)\).
\end{itemize}
\end{theorem}

In particular, bounded void number gives a constant factor for the dyadic
instances of Theorem~\ref{thm:hitting}. The remark following the proof explains
how two recent piercing results~\cite{Zerbib,GS} extend the first bound to
arbitrary rectangles. We can also trade running time for approximation quality.

\begin{theorem}[Time versus approximation]\label{thm:tradeoff}
For every integer \(g\) with \(1\le g\le n\), discrete hitting set for arbitrary axis-parallel
rectangles has a deterministic \(17g^2\)-approximation with running time \(n^{O(1+n^{2/g})}\).
\end{theorem}

Theorem~\ref{thm:tradeoff} limits the gaps obtainable by polynomial-size reductions. If \SAT{}
could be reduced in polynomial time to hitting set instances with a gap that tends to infinity,
then for every fixed \(\delta>0\) formulas of length \(N\) could be decided in time
\(2^{N^{\delta}}\) (Section~\ref{sec:limits}). Our reduction for Theorem~\ref{thm:hitting} has
quasi-polynomial size. In Theorem~\ref{thm:uniform} the degree of the polynomial grows with \(k\).

\subsection{Further consequences}\label{sec:consequences}

Two of the consequences in Table~\ref{tab:consequences} illustrate how a single
extra dimension changes the approximability of a problem. For incidence
matrices of sign rank at most four, we give polynomial-time approximation schemes for set cover
and maximum coverage, even without a factorization. At sign rank five, Theorems~\ref{thm:setcover}
and~\ref{thm:maxcov} already apply. Similarly, for a fixed accuracy factor, finding a minimum
approximate Pareto set admits a PTAS for three objectives~\cite{BKPV} and is NP-hard to
approximate within \(c\log n/\log\log n\) for four.

In Boxes Class Cover we must cover all blue points and avoid all red points. We place
a red point inside the bounding box of each pair of blue points that no prescribed
rectangle covers. For our instances, these pairwise constraints suffice to recover
the optimum over the prescribed family. This resolves the question of
a constant-factor approximation raised in~\cite{CDI,HP}, assuming \(\PP\ne\NP\).

\begin{table}[ht]
\centering\small
\renewcommand{\arraystretch}{1.12}
\begin{tabular}{@{}lll@{}}
\toprule
Problem or family & Lower bound & Section\\
\midrule
Min-sum ordering and \(\ell_p\) norms of covering times & \((p+1)^{1+1/p}-\eps\) & \ref{sec:ordering}\\
Covering or hitting a fixed fraction & as for full coverage & \ref{sec:quota}\\
Welfare with coverage valuations & \(1-1/e+\eps\) & \ref{sec:quota}\\
Planar right triangles and ellipses, unit balls in \(\R^3\) & set cover & \ref{sec:twoscale}\\
Orthants, anchored boxes, unit cubes, halfspaces in \(\R^4\) & set cover & \ref{sec:dominance}\\
Matrices of sign rank five & set cover & \ref{sec:signrank}\\
Domination by rectangles, cubes, balls, right triangles & set cover & \ref{sec:domobjects}\\
Domination in bipartite box graphs in \(\R^3\) and \(\R^4\) & hitting set, set cover & \ref{sec:boxes}\\
Approximate Pareto sets with four objectives & set cover & \ref{sec:pareto}\\
Discriminating codes, identifying codes, metric dimension & set cover & \ref{sec:codes}\\
Minimum membership and minimum ply & \(c\log n/\log\log n\) & \ref{sec:membership}\\
Boxes Class Cover and red-blue set cover & \(c\log n/\log\log n\) & \ref{sec:classcover}\\
Shortest path cover at one scale and multicut & \(c\log n/\log\log n\) & \ref{sec:spc}\\
Packing rectangles subject to listed points & \((\log n)^{1-\eps}\) \({}^{*}\) & \ref{sec:packregions}\\
Packing points subject to listed rectangles & \((\log n)^{c}\) \({}^{*}\) & \ref{sec:packpoints}\\
Unique coverage with demand size at most \(k\) & \(c/\log k\) & \ref{sec:unique}\\
\bottomrule
\end{tabular}
\caption{Consequences proved in the appendices. ``Set cover'' and ``hitting set'' stand for the
hardness bounds of Theorems~\ref{thm:setcover} and~\ref{thm:hitting}. For the geometric families listed here from Sections~\ref{sec:twoscale}
and~\ref{sec:dominance}, the reductions work in both directions. Starred bounds assume \(\NP\nsubseteq\QP\). The constants \(c>0\)
may differ from row to row.}\label{tab:consequences}
\end{table}

\subsection{The reductions}\label{sec:techniques}

The reductions all use the same geometric observation. Think of a point as a path
and of the rectangles containing it as the steps of that path. This description
comes from the dyadic construction of Pach and Tardos~\cite{PT}.

Take binary words \(x,y\) of length \(d\). Starting at \(x\), overwrite the bits
from left to right with those of \(y\). At step \(j\) we know the current word and
the bit we are about to write. Together they specify
\[
                 x_j,\ldots,x_d \qquad\text{and}\qquad y_1,\ldots,y_j .
\]
Read \(x\) backwards as a horizontal address and \(y\) forwards as a vertical
address. The two strings above fix prefixes of these addresses, so a step specifies
a dyadic rectangle. The prefix lengths add up to \(d+1\), independent of \(j\).
Figure~\ref{fig:intro-path} shows the three steps for \(x=001\) and \(y=110\).
Here \(I(w)\) denotes the interval in \([0,1)\) with binary prefix \(w\).

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small]
\foreach \i/\xl/\xr/\yb/\yt in {1/2/2.5/2/4,2/2/3/3/4,3/2/4/3/3.5}{
\begin{scope}[shift={({4.9*(\i-1)},0)},scale=.84]
\fill[accent!16] (\xl,\yb) rectangle (\xr,\yt);
\draw[step=.5,black!20,very thin] (0,0) grid (4,4);
\draw[black!60] (0,0) rectangle (4,4);
\draw[accent,very thick] (\xl,\yb) rectangle (\xr,\yt);
\fill[ink] (2.25,3.25) circle (.078);
\end{scope}}
\node at (1.68,-.36) {\(I(100)\times I(1)\)};
\node at (6.58,-.36) {\(I(10)\times I(11)\)};
\node at (11.48,-.36) {\(I(1)\times I(110)\)};
\end{tikzpicture}
\caption{The path \(001\to101\to111\to110\) has horizontal address \(x_3x_2x_1=100\) and vertical
address \(y_1y_2y_3=110\). The shaded rectangles have area \(2^{-4}\). From left to right the
horizontal prefix loses one bit and the vertical prefix gains one.}\label{fig:intro-path}
\end{figure}

Why is the order of the bits useful? Fix all bits except \(x_j,y_j\).
An earlier step sees \(x_j\) alone, and a later step sees \(y_j\) alone. Thus for
any family of selected steps the indicator that a path avoids them all factors as
\[
  \varphi(x_j)\bigl(1-f(x_j,y_j)\bigr)\psi(y_j).
\]
Here \(f\) indicates selection at \(j\), while \(\varphi\) and \(\psi\) indicate
avoidance before and after \(j\), respectively. This factorization continues to
hold over larger alphabets. It allows us to change the distribution of a pair
of symbols while controlling the probability of missing the path.

\paragraph{Set cover.}
In the reduction from a seven-prover game, a path has one block for each prover.
A block specifies a question and a sequence of tests on its possible answers.
Each answer fails a \(1/h\) fraction of all possible tests. An accepting strategy
gives a small cover by selecting the active steps at which the proposed answer fails.

Conversely, fix a small cover and a constraint of the game. Starting from a
random horizontal address, we construct the vertical address block by block,
avoiding every selected step. The resulting point must lie outside \(P\).
By our definition of \(P\), some tuple of answers accepted by the constraint
therefore survives all the tests.
There are two difficulties. The surviving lists must be short, and the answer of
each prover must depend only on its own question. A walk on an expander helps
bound the list sizes. To handle the second difficulty, we compare independent
continuations of a partly written path and remove the dependence between blocks
one at a time.

The hierarchy gaps use a different collection of paths. We sample a sparse
subfamily and show that even this subfamily is hard to cover. Its sparsity lets
us construct consistent local distributions and prove positivity by a local
orthogonalization argument following Kothari, Mori, O'Donnell and Witmer~\cite{KMOW}.

\paragraph{Maximum coverage.}
Here we must estimate the fraction of paths missed by a family of steps. Each
vertex of a source hypergraph has many copies, and a solution can choose an
arbitrary subset of them. We encode a vertex by a sparse set of symbol pairs.
A uniform pair from this set passes any product test with nearly the same
probability as a uniform pair from the whole alphabet. We use this property to
extend the decision on the copies of a vertex to a randomized decision on all
pairs. The factorization above then lets us replace the pairs one block at a time.
A single random path gives a set of vertices for which we can bound both the
expected size and the expected coverage. The concavity of \(1-e^{-\theta}\)
relates these two bounds.

\paragraph{Selecting points.}
The selected objects are now entire paths. A point chosen to hit one rectangle
also appears at every other step of its path. We prescribe the paths representing
a vertex using a table of words. For hitting set, the requirement that every
rectangle be hit forces the solution to select whole groups of copies in most
windows. With bounded incidences this gives a vertex cover of the source
hypergraph. For the doubly logarithmic gap we recover short lists of labels for
a projection game. To find the requisite table deterministically we use the
hypothetical approximation algorithm on smaller inputs.

For maximum hitting, a solution can leave a constant fraction of the rectangles
unhit. The argument forcing whole groups of copies then breaks down. Instead,
we repeat the construction along a path. We show that in a typical repetition
we can estimate the fraction selected at each step from the symbols common to
all the steps of the repetition. This gives the same coverage curve as for
selecting rectangles.

\subsection{Related work}\label{sec:related}

An \(\eps\)-net meets every set of measure at least \(\eps\). Normalizing a fractional solution of
value \(\fopt\) gives each constraint measure at least \(1/\fopt\), so nets of size \(s(\eps)\)
yield solutions of size \(s(1/\fopt)\)~\cite{BG}. The relevant net sizes are
\(O(\eps^{-1}\log\eps^{-1})\) for bounded VC-dimension~\cite{HW} and
\(O(\eps^{-1}\log\log\eps^{-1})\) for points with respect to rectangles~\cite{AES,MDG}. The lower
bounds of Pach and Tardos~\cite[Theorems~1 and~4]{PT} hold already in VC-dimension two.

For general set systems the greedy algorithm is optimal up to lower-order
terms~\cite{Feige,Mos,DS}. Anil Kumar, Arya and Ramesh~\cite{KAR} proved logarithmic hardness for
set systems with pairwise intersections of size at most one. Such systems have small VC-dimension
but need not be realizable by rectangles. Chan and Grant~\cite[Theorem~1.1]{CG} proved
APX-hardness of set cover for slightly perturbed unit squares and of discrete hitting set for
rectangles. In their hitting set instances every rectangle contains two points, and every point
meets at most three rectangles, which also excludes a PTAS for maximum hitting. Madireddy and
Mudgal~\cite{MM} proved APX-hardness of hitting set when all rectangles share a point.

Elbassioni, Gajjala and Ray~\cite{EGR} proved that stabbing squares by given horizontal and
vertical lines is hard to approximate within \(2-\eps\), which transfers to hitting set for
rectangles that share a point. After scaling the coordinates into \((0,1)\), send the line \(x=s\)
to the point \((s,-s)\), the line \(y=t\) to \((2+t,2-t)\), and the square
\([x_{\lft},x_{\rgt}]\times[y_{\mathrm{bot}},y_{\mathrm{top}}]\) to the rectangle
\([x_{\lft},2+y_{\mathrm{top}}]\times[-x_{\rgt},2-y_{\mathrm{bot}}]\). Their results use the
Unique Games theorem, and they also exclude every constant factor for stabbing boxes in \(\R^3\)
by given lines and for hitting boxes in \(\R^3\) and halfspaces in \(\R^6\) by given points. Our
bounds are quantitative, hold already in the plane, and Theorems~\ref{thm:setcover},
\ref{thm:maxcov}, \ref{thm:maxhit} and~\ref{thm:hitting} use only classical PCPs.

Allowing arbitrary points of the plane changes the problem. Zerbib~\cite{Zerbib} bounds the
piercing number of a family of rectangles by a constant times the maximum number of pairwise
disjoint rectangles. Building on this bound, Govindarajan and Sreesankar~\cite{GS} give
constant-factor algorithms for piercing. The restriction to points of \(P\) is therefore essential
in Theorem~\ref{thm:hitting}.

Feige~\cite{Feige} established the \(1-1/e\) threshold for general set systems. Badanidiyuru,
Kleinberg and Lee~\cite{BKL} proved APX-hardness for rectangles in the plane and for halfspaces in
\(\R^4\). Chaplick, De, Ravsky and Spoerhase~\cite{CDRS} gave local-search PTASs for several
geometric families, including halfspaces in \(\R^3\). Bhore, Chan and Manurangsi~\cite{BCM}
excluded a PTAS for rectangles, proved the \(1-1/e\) threshold for boxes in a dimension that
depends on the error, and improved on greedy for fat rectangles and for unit cubes in \(\R^3\).
For unit balls in \(\R^3\) and halfspaces in \(\R^4\), the previously known guarantees were
\(O(\log\opt)\) and \(1-1/e\) with APX-hardness for both objectives~\cite{BCM}. We use the
realizations of dyadic incidence tables by Cao, Xiao and Zhao~\cite{CXZ} and by
Maley~\cite{Maley}.

The reduction for set cover needs a game with a constant number of provers, soundness error
inversely polynomial in \(\log n\), and labels of \(O(\log\log n)\) bits. We obtain it from the
composition theorem of Dinur, Harsha and Kindler~\cite{DHK}, which builds on~\cite{DFKRS}. The
budgeted problems and the hitting set bound start from the projection games of~\cite{DGKR}, with
the parallel repetition bound of Dinur and Steurer~\cite{DS} for the growing gap.
Theorem~\ref{thm:uniform} starts from the Unique Games theorem~\cite{UG,UGexp} and adapts the
argument of Khot and Regev~\cite{KR}.
\clearpage
\subsection{Organization}\label{sec:organization}

Figure~\ref{fig:dependencies} shows how the reductions fit together. They all
start with the path representation of Section~\ref{sec:prelim}.

For set cover, one can go directly from the tagged permutations in
Section~\ref{sec:tagged} to the reduction in Section~\ref{sec:setcover}.
Section~\ref{sec:separated} then derives the bound for domination. The hierarchy
gaps in Section~\ref{sec:hierarchy} use the path representation directly.

For the budgeted problems, read Section~\ref{sec:tools} in full and then Part~III.
The construction for maximum hitting uses the tables introduced for bounded
incidences in Section~\ref{sec:uniform}. These tables are also the main
prerequisite from Part~III for the hitting set lower bound in Part~IV
(Sections~\ref{sec:uniinstance}--\ref{sec:unicommon}). The approximation
algorithms in Section~\ref{sec:algorithms} are independent of the reductions.

\begin{figure}[!htbp]
\centering
\begin{tikzpicture}[font=\small,>=Stealth,
 block/.style={draw=ink,rounded corners=2pt,align=center,minimum height=9mm,
               text width=4.12cm,fill=ink!3,inner sep=3pt},
 result/.style={block,draw=accent,fill=accent!5}]
\node[block] (p) at (0,0) {\ref{sec:prelim} Paths and steps};
\node[block] (t) at (0,-1.4) {\ref{sec:tools} Pairs of symbols};
\node[result] (s) at (-4.85,-2.8) {\ref{sec:setcover} Set cover};
\node[result] (d) at (-4.85,-4.2) {\ref{sec:separated} Domination};
\node[result] (g) at (-4.85,0) {\ref{sec:hierarchy} Hierarchy gaps};
\node[result] (c) at (0,-2.8) {\ref{sec:maxcov} Maximum coverage};
\node[result] (u) at (0,-4.2) {\ref{sec:uniform} Bounded incidences};
\node[result] (m) at (0,-5.6) {\ref{sec:maxhit} Maximum hitting};
\node[result] (h) at (4.85,-4.2) {\ref{sec:hitting} Hitting set};
\node[block] (a) at (4.85,-5.6) {\ref{sec:algorithms} Algorithms};
\draw[->] (p) -- (t);
\draw[->] (p) -- (g);
\draw[->] (t) -| (s);
\draw[->] (s) -- (d);
\draw[->] (t) -- (c);
\draw[->] (c) -- (u);
\draw[->] (u) -- (m);
\draw[->] (u) -- (h);
\draw[->] (t) -| (h);
\draw[->] (c.west) -- ++(-.28,0) |- (m.west);
\draw[dashed] (h) -- (a);
\end{tikzpicture}
\caption{Principal proof dependencies by section. Section~\ref{sec:setcover} uses the mixing lemma
of Section~\ref{sec:tools}. Section~\ref{sec:hierarchy} develops its own routing argument. The
dashed line pairs the hitting set lower bound with independently proved
algorithms.}\label{fig:dependencies}
\end{figure}

Appendix~\ref{app:sources} gives the two starting points for the hardness of
bounded incidences. Appendices~\ref{app:ordering}--\ref{app:packing} prove
the results in Table~\ref{tab:consequences}. Appendix~\ref{app:pnp} returns
to the dependence of the hitting set lower bound on the complexity of \SAT{}.

\clearpage
\part{The geometric framework}

Each of the main reductions specifies a family of paths and a family of steps.
Section~\ref{sec:prelim} gives the incidence rule. Section~\ref{sec:tools} shows how to encode a
tag in a pair of symbols. Either symbol alone has the same uniform distribution for every tag.

\section{Preliminaries}\label{sec:prelim}

Write \([j]=\{1,\dots,j\}\) for nonnegative integers \(j\), with \([0]=\emptyset\), and use
\(\log\) and \(\ln\) for binary and natural logarithms, respectively. Unless specified otherwise,
\(\E\varphi\) is the uniform mean of a real function \(\varphi\) on a finite set, and
\(\|\varphi\|=(\E\varphi^2)^{1/2}\). Table~\ref{tab:notation} summarizes the recurring notation.
Parameters are local to each construction.

\begin{table}[ht]
\centering\small
\renewcommand{\arraystretch}{1.1}
\begin{tabular}{@{}ll@{}}
\toprule
Symbol & Meaning\\
\midrule
\(n\), \(|\varphi|\) or \(N\) & bit lengths of an instance and a \SAT{} formula, respectively\\
\(P\), \(\cR\), \(\opt\), \(\fopt\) & points, rectangles, integral optimum, fractional optimum\\
\(H=(V,E)\), \(\tau(H)\), \(\cov_H(S)\) & hypergraph, vertex cover number, fraction of edges met by \(S\)\\
\(k\), \(\Delta\) & size of an edge (or a bound on it), bound on the degree of a vertex\\
\(b\), \(\theta\) & budget and ratio of the number selected to the budget\\
\(L\), \(\ell\), \(\lambda\), \(\pi_e\) & label set, label, labeling, projection of a constraint \(e\)\\
\(d\), \(s\) & blocks of a path, fine positions per block\\
\(Q\), \(q\), \(B\) & coarse alphabet and its size, fine alphabet\\
\((x,y,\bx,\by)\), \(\hx_i\), \(\hy_i\) & path and its horizontal and vertical symbols in block \(i\)\\
\(\mu_c\), \(\nu\), \(\cor(\mu)\) & pair distribution of a tag \(c\), uniform distribution on \(Q\times Q\), correlation\\
\(r\) & degree of a tagged permutation family\\
\(m\) & number of copies of a vertex\\
\(h\) & gap parameter in Sections~\ref{sec:setcover} and~\ref{sec:hitting}\\
\(c_1,\dots,c_{12}\) & absolute constants\\
\bottomrule
\end{tabular}
\caption{Recurring notation.}\label{tab:notation}
\end{table}

\subsection{Instances and hypergraphs}\label{sec:instances}

Let \(P\) be a finite point set and \(\cR\) a finite family of axis-parallel rectangles in the
plane. A \emph{cover} is a subfamily of \(\cR\) whose union contains \(P\). A \emph{hitting set}
is a subset of \(P\) meeting every rectangle in \(\cR\). In either minimization problem we assume
a feasible solution exists and denote its minimum size by \(\opt\). With a budget \(b\), maximum
coverage chooses \(b\) rectangles to cover as many points as possible, and maximum hitting chooses
\(b\) points to meet as many rectangles as possible.

A \emph{hypergraph} \(H=(V,E)\) has a finite vertex set \(V\) and a finite multiset \(E\) of
nonempty subsets of \(V\), called \emph{edges}. We count edges with multiplicity, including in the
\emph{degree} of a vertex, the number of edges containing it. If all edges have size \(k\), then
\(H\) is \emph{\(k\)-uniform}. A set \(S\subseteq V\) \emph{meets} an edge if it intersects it and
is a \emph{vertex cover} if it meets every edge. Write \(\tau(H)\) for the minimum size of a
vertex cover and
\[
  \cov_H(S)=\frac{|\{e\in E: e\cap S\ne\emptyset\}|}{|E|}
\]
for the fraction of edges met by \(S\) when \(E\ne\emptyset\).

The \emph{incidence hypergraph} for set cover has vertices \(\cR\) and one edge \(\{R\in\cR:p\in
R\}\) per point \(p\). For hitting set it has vertices \(P\) and one edge \(R\cap P\) per
rectangle \(R\). Thus \(\opt=\tau(H)\) in either orientation, and the corresponding budgeted
objective is to maximize \(\cov_H(S)\) over sets of size \(b\).

\subsection{Words and dyadic rectangles}\label{sec:words}

Every alphabet used in a path has size \(2^i\) for some positive integer \(i\).
We fix a bijection between its symbols and the binary words of length \(i\). For \(w=w_1\cdots w_j\), write \(|w|=j\) and
\(\rev{w}=w_j\cdots w_1\). Reversal acts on symbols before binary encoding.

For a binary word \(w\), let \(I(w)\subseteq[0,1)\) consist of the numbers whose binary expansion
begins with \(w\), choosing the expansion with trailing zeros in case of ambiguity. These are
precisely the half-open dyadic intervals in \([0,1)\), with \(|I(w)|=2^{-|w|}\). Two such
intervals are disjoint or nested, and \(I(w)\subseteq I(w')\) exactly when \(w'\) is a prefix of
\(w\). A dyadic rectangle \(I(u)\times I(v)\) has \emph{horizontal prefix} \(u\), \emph{vertical
prefix} \(v\) and area \(2^{-|u|-|v|}\).

The \emph{cell} of a pair of binary words \((w_{\hor},w_{\ver})\) is \(I(w_{\hor})\times
I(w_{\ver})\), and its \emph{point} is the center of this cell. Consider a rectangle \(I(u)\times
I(v)\) with \(|u|\le |w_{\hor}|\) and \(|v|\le |w_{\ver}|\). It contains the point exactly when
\(u\) and \(v\) are prefixes of \(w_{\hor}\) and \(w_{\ver}\), respectively. In that case it
contains the entire cell.

To \emph{place} several points in a cell, give each a distinct binary index of the same length.
Append its index to both words and use the center of the resulting subcell. These points are
interior to the original cell and have the same incidences as its center with all rectangles
satisfying the prefix length bounds. The constructions avoid points on rectangle boundaries, so
closing the rectangles preserves incidences.

\subsection{Paths and steps}\label{sec:paths}

The coarse symbols of a path encode the objects of the source instance. Some reductions also use
fine symbols to distinguish copies of these objects.

\begin{definition}[Path]\label{def:path}
Fix integers \(d\ge1\) and \(s\ge0\), a \emph{coarse alphabet} \(Q\) and a \emph{fine alphabet}
\(B\). A \emph{path} with \(d\) \emph{blocks} and \(s\) \emph{fine positions per block} is a
quadruple \((x,y,\bx,\by)\) of coarse words \(x,y\in Q^d\) and fine words \(\bx,\by\in B^{ds}\).
Block \(i\) contains fine positions \((i-1)s+1,\dots,is\), with corresponding subwords
\(\bx_i,\by_i\in B^s\). The \emph{horizontal} and \emph{vertical addresses} are
\[
  x_d\,\rev{\bx_d}\;x_{d-1}\,\rev{\bx_{d-1}}\;\cdots\;x_1\,\rev{\bx_1}
  \qquad\text{and}\qquad
  y_1\,\by_1\;y_2\,\by_2\;\cdots\;y_d\,\by_d ,
\]
and the \emph{point of the path} is the point of this pair of words.
\end{definition}

Both addresses put the coarse symbol first in each block. The horizontal address reverses both the
order of blocks and the fine word within each block. For \(s=0\) we write simply \((x,y)\).

\begin{definition}[Steps]\label{def:steps}
The \emph{coarse step} at block \(i\in[d]\) is the dyadic rectangle whose prefixes end at \(x_i\)
and \(y_i\) in the horizontal and vertical addresses, respectively. The \emph{fine step} at
position \(j\in[ds]\) uses the prefixes ending at \(\bx[j]\) and \(\by[j]\), respectively. Both
prefixes include their final symbols.
\end{definition}

Every step contains the point of its path. The prefixes of a coarse step contain
\(d-1\) complete blocks and two coarse symbols between them. A fine step includes
\(s+1\) more fine symbols. Thus the respective areas are
\[
  |Q|^{-(d+1)}|B|^{-(d-1)s}
  \qquad\text{and}\qquad
  |Q|^{-(d+1)}|B|^{-ds-1}.
\]
In particular, restricting a construction to one type of step gives rectangles of equal area.

We say that a step \emph{reads} the symbols in its two prefixes (Figure~\ref{fig:block}). The
\emph{view} at block \(i\) is
\[
  (y_1,\dots,y_{i-1},\;x_i,\;y_i,\;x_{i+1},\dots,x_d)\in Q^{d+1}.
\]
For a fine position \(j\), the \emph{window} of the path before position \(j\) is
\[
  \bigl(\by[1],\dots,\by[j-1],\;\bx[j],\dots,\bx[ds]\bigr)\in B^{ds}.
\]
The coarse step at block \(i\) reads its view and the fine words \(\by_1,\dots,\by_{i-1}\) and
\(\bx_{i+1},\dots,\bx_d\). The fine step at position \(j\) of block \(i\) reads the view at \(i\),
the window before \(j\) and \(\by[j]\). These data determine the respective rectangles. By the
prefix criterion, a step contains the point of another path exactly when the two paths have the
same step at that block or position. Here the paths have the same parameters \(d,s,Q,B\).

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small]
\foreach \a/\b/\c in {0/3.0/ink,3.0/4.1/accent,4.1/8.3/accent}{
 \fill[\c!10] (\a,0) rectangle (\b,.62);
 \draw[\c] (\a,0) rectangle (\b,.62);
 \fill[\c!10] (\a,-.86) rectangle (\b,-.24);
 \draw[\c] (\a,-.86) rectangle (\b,-.24);
}
\foreach \y in {0,-.86}{
 \draw[dashed,black!45] (8.3,\y) rectangle (11.6,\y+.62);
}
\node[anchor=east] at (-.15,.31) {horizontal};
\node[anchor=east] at (-.15,-.55) {vertical};
\node[ink] at (1.5,.31) {blocks \(d,\dots,i+1\)};
\node[ink] at (1.5,-.55) {blocks \(1,\dots,i-1\)};
\node[accent] at (3.55,.31) {\(x_i\)};
\node[accent] at (3.55,-.55) {\(y_i\)};
\node[accent] at (6.2,.31) {\(\bx[is],\dots,\bx[j]\)};
\node[accent] at (6.2,-.55) {\(\by[(i-1)s+1],\dots,\by[j]\)};
\node[black!60] at (9.95,.31) {not read};
\node[black!60] at (9.95,-.55) {not read};
\draw[decorate,decoration={brace,amplitude=4pt}] (0,.78) -- (8.3,.78) node[midway,above=4pt] {horizontal prefix of the fine step at position \(j\) of block \(i\)};
\draw[decorate,decoration={brace,amplitude=4pt,mirror}] (0,-1.02) -- (8.3,-1.02) node[midway,below=4pt] {vertical prefix};
\end{tikzpicture}
\caption{The fine step at position \(j\) in block \(i\) reads the shaded prefixes. The coarse step
ends its prefixes at \(x_i\) and \(y_i\).}\label{fig:block}
\end{figure}

\begin{observation}[One-sided reading]\label{obs:reading}
Let \(i<i'\). Of the symbols in block \(i'\), each step in block \(i\) reads only the horizontal
ones \(x_{i'},\bx_{i'}\). Of the symbols in block \(i\), each step in block \(i'\) reads only the
vertical ones \(y_i,\by_i\).
\end{observation}

Write \(\hx_i=(x_i,\bx_i)\) and \(\hy_i=(y_i,\by_i)\) for the \emph{horizontal} and \emph{vertical
block symbols}. The \emph{exterior} of block \(i\) is
\[
   (\hy_1,\dots,\hy_{i-1},\;\hx_{i+1},\dots,\hx_d),
\]
which by Observation~\ref{obs:reading} consists of exactly the symbols outside block \(i\) read by its steps.

\subsection{VC-dimension}\label{sec:vc}

A family of sets \(\mathcal S\) \emph{shatters} \(Y\) if the traces \(S\cap Y\), for
\(S\in\mathcal S\), realize every subset of \(Y\). Its VC-dimension is the largest size of a
shattered set. The \emph{primal} VC-dimension of \((P,\cR)\) is that of \(\{R\cap P:R\in\cR\}\),
and the \emph{dual} VC-dimension is that of \(\{\{R\in\cR:p\in R\}:p\in P\}\).

\begin{proposition}\label{prop:vc}
Let \(\cR\) be a family of dyadic rectangles of equal area and let \(P\) be a finite set of
points, none of which lies on the boundary of a rectangle of \(\cR\). Then the primal and dual
VC-dimensions of \((P,\cR)\) are at most two.
\end{proposition}
\begin{proof}
Shattering three points would give three rectangles realizing the three pairs. Likewise,
shattering three rectangles would give three points realizing their three pairs. Either way, each
of three distinct rectangles contains exactly two of the three points, with a different point
omitted by each rectangle.

The rectangles intersect pairwise, so their horizontal projections are nested, as are their
vertical projections. Order the rectangles \(R_i=I_i\times J_i\) by increasing width. Equal areas
imply \(I_1\subseteq I_2\subseteq I_3\) and \(J_1\supseteq J_2\supseteq J_3\). Hence \(R_1\cap
R_3=I_1\times J_3\subseteq R_2\), contradicting the existence of a point in exactly \(R_1\) and
\(R_3\).
\end{proof}

\subsection{Games}\label{sec:games}

\begin{definition}[Game]\label{def:game}
A \emph{\(k\)-part game} \(\cG\) has pairwise disjoint finite variable sets \(V_1,\dots,V_k\),
finite label sets \(L_1,\dots,L_k\) and a probability distribution on constraints. A constraint
\(e\) specifies a variable \(v_i(e)\in V_i\) in each part and a set \(A_e\subseteq
L_1\times\dots\times L_k\) of \emph{accepted tuples}. A \emph{labeling} assigns each variable in
\(V_i\) a label in \(L_i\). It \emph{satisfies} \(e\) if the labels on \(v_1(e),\dots,v_k(e)\)
form an accepted tuple. The \emph{value} \(\val(\cG)\) is the maximum probability of satisfying a
random constraint over all labelings.
\end{definition}

A \emph{projection game} has two parts with variable sets \(V_{\lft},V_{\rgt}\) and label sets
\(L_{\lft},L_{\rgt}\). Constraints are uniform over a finite multiset. Each constraint \(e=(u,v)\)
specifies a projection \(\pi_e\colon L_{\lft}\to L_{\rgt}\) and accepts exactly the pairs
\((\ell,\pi_e(\ell))\). The game is \emph{biregular} if the number of occurrences of each variable
is constant within each part.

\subsection{Probabilistic inequalities}\label{sec:prob}

We record the probability bounds used below.

\begin{itemize}
\item For independent \(Z_1,\dots,Z_j\in[0,1]\) with sum \(Z\), Hoeffding's inequality gives
\(\Pr[|Z-\E Z|\ge\zeta]\le2\exp(-2\zeta^2/j)\) for every \(\zeta>0\).
\item For the same sum, the Chernoff bound gives \(\Pr[Z\le\E Z/2]\le\exp(-\E Z/8)\).
\item Let \(Z_0,\dots,Z_j\) be a martingale. If, given the past, each increment \(Z_i-Z_{i-1}\)
lies in an interval of length at most \(\zeta_i\), then the Azuma--Hoeffding inequality gives
\(\Pr[|Z_j-Z_0|\ge\zeta]\le2\exp\bigl(-2\zeta^2/\sum_i\zeta_i^2\bigr)\) for every \(\zeta>0\).
\item For a square-integrable martingale, Doob's maximal inequality gives
\(\bigl\|\max_i|Z_i|\bigr\|\le2\,\|Z_j\|\) in the \(L^2\) norm.
\end{itemize}

\section{Pairs of symbols}\label{sec:tools}

Suppose we want to record an object \(c\) of the source instance in block \(i\).
We can encode \(c\) by a pair \((x_i,y_i)\) so that either symbol alone is uniform.
For example, over an additive group we could take \(x_i\) uniform and \(y_i=x_i+c\).
This would hide \(c\) from each of the other blocks separately. But a step before
\(i\) can read \(x_i\), and one after \(i\) can read \(y_i\)
(Observation~\ref{obs:reading}). Even the product of two indicator functions, one
on each side of \(i\), could then distinguish this encoding from a uniform pair.

We call \(c\) a \emph{tag}. We first construct encodings for which all such product
tests have small discrepancy. In Sections~\ref{sec:comparison} and~\ref{sec:replacement}
we allow block \(i\) itself to make a decision based on the pair. For set cover we
need only the mixing bound and a variant of the construction in Section~\ref{sec:tagged}.

Throughout this section \(Q\) denotes an alphabet of size \(q\ge2\) and \(\nu\) the
uniform distribution on \(Q\times Q\).

\subsection{Tagged permutation families}\label{sec:tagged}

\begin{definition}\label{def:tagged}
For a finite set \(C\) of tags, a \emph{tagged permutation family of degree \(r\)}
on \(Q\) consists of permutations \(\pi_{c,i}\) of \(Q\), indexed by
\((c,i)\in C\times[r]\), with pairwise disjoint graphs. We say that
\((x,\pi_{c,i}(x))\) has \emph{tag} \(c\) and \emph{index} \(i\). Write \(\mu_c\)
for the uniform distribution on the \(qr\) pairs of tag \(c\).
\end{definition}

A pair in one of the graphs identifies both \(c\) and \(i\). Under \(\mu_c\), each
coordinate is uniform even if we fix the index \(i\). To measure how far the two
coordinates are from independence we use their maximal correlation.

\begin{definition}\label{def:cor}
Let \(\mu\) be a distribution on \(Q\times Q\) with uniform marginals. Its \emph{correlation}
\(\cor(\mu)\) is the maximum of \(|\E_{(x,y)\sim\mu}[\varphi(x)\psi(y)]|\) over all functions
\(\varphi,\psi\colon Q\to\R\) with \(\E\varphi=\E\psi=0\) and \(\|\varphi\|=\|\psi\|=1\).
\end{definition}

\begin{lemma}[Mixing]\label{lem:mixing}
Let \(\mu\) be a distribution on \(Q\times Q\) with uniform marginals. For all functions
\(\varphi,\psi\colon Q\to[0,1]\),
\[
  \Bigl|\E_{(x,y)\sim\mu}[\varphi(x)\psi(y)]-\E_{(x,y)\sim\nu}[\varphi(x)\psi(y)]\Bigr|\ \le\ \cor(\mu)/4 .
\]
\end{lemma}
\begin{proof}
Let \(\varphi_0=\varphi-\E\varphi\) and \(\psi_0=\psi-\E\psi\). Since the marginals of \(\mu\) are
uniform, the left-hand side equals \(|\E_\mu[\varphi_0(x)\psi_0(y)]|\), which is at most
\(\cor(\mu)\,\|\varphi_0\|\,\|\psi_0\|\) by the definition of the correlation. A function with
values in \([0,1]\) has variance at most \(1/4\), so \(\|\varphi_0\|\,\|\psi_0\|\le1/4\).
\end{proof}

\begin{lemma}[Construction of tagged permutations]\label{lem:tagged}
For every finite nonempty set \(C\) and rational \(0<\xi\le1/4\), there is a tagged
permutation family of degree \(r\) on an alphabet of size \(q\) with
\[
   \cor(\mu_c)\le\xi\quad(c\in C),\qquad
   r\le(4/\xi)^{161},\qquad q\le8|C|r^2+8 .
\]
Both \(r\) and \(q\) are powers of two, and \(r\) depends only on \(\xi\).
The construction takes polynomial time in \(q\) and the bit length of \(\xi\).
\end{lemma}

\begin{proof}
The point of the construction is that the degree stays fixed as the number of tags
grows. We first obtain a small correlation by an expander walk. The difficulty is
that many walks may connect the same two symbols.

\smallskip\noindent
\emph{Stage~1. The walk.}
For an integer \(j\ge1\), to be fixed later, put \(Q_0=\Z_{2^j}\times\Z_{2^j}\).
Consider the eight permutations of \(Q_0\) given by
\[
 (z_1,z_2)\mapsto(z_1+2z_2+t,\;z_2),\qquad (z_1,z_2)\mapsto(z_1,\;z_2+2z_1+t),\qquad t\in\{0,1\},
\]
and their inverses. By the Gabber--Galil bound~\cite[Theorem~8.2]{HLW}, the average of these
operators has eigenvalues on mean-zero functions bounded above by \(5\sqrt2/8\). Averaging this
symmetric operator with the identity gives an operator whose eigenvalues on functions of mean zero
lie between \(0\) and \((1+5\sqrt2/8)/2<0.942\). Let \(j_0=20\lceil\log(2/\xi)\rceil\). Since
\(0.942^{20}<1/2\), the \(j_0\)-th power of the latter operator has norm at most \(\xi/2\) on
functions of mean zero. This power is the average of the permutation operators of \(r_0=16^{j_0}\)
permutations \(\sigma_1,\dots,\sigma_{r_0}\) of \(Q_0\), namely of all compositions of \(j_0\)
maps, each chosen among the eight maps above and eight copies of the identity. Thus, for all
\(\varphi,\psi\colon Q_0\to\R\) of mean zero,
\begin{equation}\label{eq:basewalk}
  \Bigl|\E_{x,i}\bigl[\varphi(x)\,\psi(\sigma_i(x))\bigr]\Bigr|\ \le\ \tfrac{\xi}{2}\,\|\varphi\|\,\|\psi\| ,
\end{equation}
where \(x\in Q_0\) and \(i\in[r_0]\) are uniform. The permutations \(\sigma_i\) need not be distinct.

\smallskip\noindent
\emph{Stage~2. Recovering the walk from its endpoints.}
Adjoin two coordinates over the field \(\F\) of order \(f=r_0\). In particular
\(f\ge4/\xi^2\). List the elements of \(\F\) as \(e_1,\dots,e_{r_0}\), and put
\(Q=Q_0\times\F\times\F\). For \(i\in[r_0]\) and \(z\in\F\), define
\[
  \pi_{i,z}(x_0,x_1,x_2)=(y_0,y_1,y_2),\qquad y_0=\sigma_i(x_0),\quad y_1=x_1+z,\quad y_2=x_1y_1+x_2+e_i .
\]
For fixed \(i,z\), we recover \(x_0,x_1,x_2\) in this order from the image. Thus
each map is a permutation. Conversely, knowing both endpoints gives \(z=y_1-x_1\)
and \(e_i=y_2-x_1y_1-x_2\). This makes the \(r=r_0f\) graphs disjoint.

Let \(\mu_0\) be uniform on the union of these graphs. To check that
\(\cor(\mu_0)\le\xi\), take mean-zero functions \(\varphi,\psi\colon Q\to\R\).
Fix \(x_0,i\) and draw \(x_1,x_2,z\) independently and uniformly from \(\F\).
Since \((x_1,x_2,z)\mapsto(x_1,y_1,y_2)\) is a bijection, the conditional mean of
\(\varphi\) given \(y_1,y_2\) is
\[
   \Phi(y_1,y_2)=\E_{x_1}\varphi(x_0,x_1,y_2-x_1y_1-e_i).
\]
Consequently
\[
   \E_{x_1,x_2,z}[\varphi(x)\psi(y)]
    =\E_{y_1,y_2}\bigl[\Phi(y_1,y_2)\,\psi(\sigma_i(x_0),y_1,y_2)\bigr].
\]
For two different values of \(x_1\) the map from \((y_1,y_2)\) to the corresponding two values of
\(y_2-x_1y_1\) is a bijection of \(\F^2\). Hence the \(f\) terms that are averaged in \(\Phi\) are
pairwise independent functions of the uniform pair \((y_1,y_2)\), and \(\Phi\) has mean
\(\bar\varphi(x_0)=\E_{x_1,x_2}\varphi(x_0,x_1,x_2)\) and variance at most
\(f^{-1}\E_{x_1,x_2}\varphi(x_0,x_1,x_2)^2\). By the Cauchy--Schwarz inequality the right-hand
side above differs from \(\bar\varphi(x_0)\,\bar\psi(\sigma_i(x_0))\), where \(\bar\psi\) is
defined like \(\bar\varphi\), by at most
\[
  f^{-1/2}\,\bigl(\E_{x_1,x_2}\varphi(x_0,x_1,x_2)^2\bigr)^{1/2}\bigl(\E_{y_1,y_2}\psi(\sigma_i(x_0),y_1,y_2)^2\bigr)^{1/2}.
\]
We now average over uniform \(x_0\) and \(i\). The functions \(\bar\varphi\) and \(\bar\psi\) have
mean zero and norms at most \(\|\varphi\|\) and \(\|\psi\|\), so the main term contributes at most
\((\xi/2)\|\varphi\|\|\psi\|\) by~\eqref{eq:basewalk}. Since \(\sigma_i(x_0)\) is uniform, another
application of the Cauchy--Schwarz inequality bounds the average of the error term by
\(f^{-1/2}\|\varphi\|\|\psi\|\le(\xi/2)\|\varphi\|\|\psi\|\). This proves the claim.

\smallskip\noindent
\emph{Stage~3. Separating the tags.}
For tag \(c\) we use the \(r\) permutations \(\omega_c\circ\pi_{i,z}\), where
\(\omega_c\) permutes \(Q\). This preserves disjointness within a tag and the
correlation bound, since \(\psi\circ\omega_c\) has the same mean and norm as \(\psi\).

Suppose we have already chosen the permutations for some tags. Regard their
union \(G_{\mathrm{old}}\) as a bipartite graph on two copies of \(Q\), of maximum
degree less than \(|C|r\). For the next tag start with \(\omega_c\) equal to the
identity. Its graph \(G_{\mathrm{new}}\), the union over all \(i,z\), is \(r\)-regular.

If the graphs share an edge at a right vertex \(y\), interchange \(y\) and another
right vertex \(y'\) in \(G_{\mathrm{new}}\). This removes all common edges at
both vertices provided
\[
 N_{\mathrm{new}}(y)\cap N_{\mathrm{old}}(y')=\emptyset
 \quad\text{and}\quad
 N_{\mathrm{old}}(y)\cap N_{\mathrm{new}}(y')=\emptyset ,
\]
where \(N\) denotes a neighborhood. By the degree bounds each condition excludes
fewer than \(|C|r^2\) choices of \(y'\), so we can find such a \(y'\ne y\) whenever
\begin{equation}\label{eq:qsize}
   q\ \ge\ 2|C|r^2+2 .
\end{equation}
The number of right vertices incident with a common edge decreases at each exchange.
At most \(q\) exchanges therefore suffice.

Choose the smallest \(j\ge1\) for which \(q=4^jf^2\) satisfies~\eqref{eq:qsize}.
If \(j=1\) then \(q=4f^2\le4r^2\), and otherwise \(q<4(2|C|r^2+2)\). Also
\(r_0=2^{80\lceil\log(2/\xi)\rceil}\le(4/\xi)^{80}\), giving the asserted
bound on \(r=r_0^2\). We can construct \(\F\) by exhaustive search for an
irreducible polynomial and find each exchange by inspecting all symbols. Both
operations take polynomial time in \(q\).
\end{proof}

\subsection{Extending a decision to all pairs}\label{sec:comparison}

Fix a tag \(c\). A decision rule \(f\) on its pairs need only be defined on a
fraction \(r/q\) of \(Q\times Q\). How should we make a decision when we draw a
uniform pair instead? We ask that the probabilities of certain events concerning
the outcome change little, even when tested against \(\varphi(x)\psi(y)\).
In our applications many events may be of interest, but few occur at once. The
bound below depends on the latter number.

\begin{lemma}[Comparison]\label{lem:comparison}
Let \(O\) be a finite nonempty set and let \(\chi_1,\dots,\chi_j\colon O\to\{0,1\}\) be functions
such that every \(o\in O\) satisfies \(\sum_i\chi_i(o)\le t_0\). Let \(0<\rho<1\) and \(j_0=\lceil
t_0/\rho^2\rceil\). Let \(\mu\) be a distribution on \(Q\times Q\) with uniform marginals and
\(\cor(\mu)\le\rho\,4^{-j_0}\). For every \(f\colon\supp(\mu)\to O\) there are
probability distributions \(\kappa_{x,y}\) on \(O\), indexed by \((x,y)\in Q\times Q\),
such that for every \(i\in[j]\) and all \(\varphi,\psi\colon Q\to[0,1]\),
\begin{equation}\label{eq:comparison}
 \Bigl|\E_{(x,y)\sim\mu}\bigl[\bigl(1-\chi_i(f(x,y))\bigr)\varphi(x)\psi(y)\bigr]
       -\E_{(x,y)\sim\nu}\bigl[\bigl(1-\kappa_{x,y}(\chi_i)\bigr)\varphi(x)\psi(y)\bigr]\Bigr|\ \le\ 2\rho ,
\end{equation}
where \(\kappa_{x,y}(\chi_i)\) denotes the probability that \(\chi_i(o)=1\) for an outcome \(o\)
drawn from \(\kappa_{x,y}\).
\end{lemma}

\begin{proof}
We use a common partition for all the events \(\chi_i\). Given a partition \(\Pi\)
into product sets, let
\[
       f_i^\Pi=\E_\mu[\chi_i\circ f\mid\Pi].
\]
On a cell of measure zero set \(f_i^\Pi=\chi_i(o_0)\) for a fixed \(o_0\in O\).
The energy of the partition satisfies
\[
   \mathcal E(\Pi):=\sum_i\E_\mu[(f_i^\Pi)^2]
   \ \le\ \sum_i\E_\mu[(\chi_i\circ f)^2]
   \ =\ \E_\mu\Bigl[\sum_i\chi_i\circ f\Bigr]\ \le\ t_0 .
\]

Start with the single cell \(Q\times Q\). Refine the current partition whenever some
\(i\) and \(A_1,A_2\subseteq Q\) satisfy
\begin{equation}\label{eq:refine}
   \Bigl|\E_{\mu}\bigl[(\chi_i\circ f-f_i^\Pi)\,\ind_{A_1\times A_2}\bigr]\Bigr|>\rho .
\end{equation}
Split each cell according to membership of the first coordinate in \(A_1\) and
of the second in \(A_2\). This gives a new partition \(\Pi'\) into at most four
times as many product sets. Since the indicator in~\eqref{eq:refine} is constant
on each new cell, Cauchy--Schwarz gives
\[
 \rho^2 < \Bigl|\E_\mu[(f_i^{\Pi'}-f_i^\Pi)\ind_{A_1\times A_2}]\Bigr|^2
 \le \E_\mu[(f_i^{\Pi'}-f_i^\Pi)^2]
 \le \mathcal E(\Pi')-\mathcal E(\Pi).
\]
The last difference is the sum of these squared norms over all \(i\), by
orthogonality of conditional expectation. Hence we stop after at most \(j_0\)
refinements, with at most \(4^{j_0}\) cells.

For \((x,y)\) in a final cell \(A\), take \(\kappa_{x,y}\) to be the conditional
law of \(f\) on \(A\) under \(\mu\), or the point mass at \(o_0\) if \(\mu(A)=0\).
This gives \(\kappa_{x,y}(\chi_i)=f_i^\Pi(x,y)\) simultaneously for all \(i\).

Fix a product set \(B=A_1\times A_2\). In the first expectation of~\eqref{eq:comparison}
with \(\varphi\psi=\ind_B\), substituting \(f_i^\Pi\) for \(\chi_i\circ f\)
costs at most \(\rho\) by the stopping rule. Changing the distribution from
\(\mu\) to \(\nu\) now costs at most
\[
  \sum_{A\in\Pi}|\mu(A\cap B)-\nu(A\cap B)|
     \le 4^{j_0}\cor(\mu)/4\le\rho ,
\]
since \(1-f_i^\Pi\) is constant in \([0,1]\) on each \(A\) and \(A\cap B\)
is a product set (Lemma~\ref{lem:mixing}). Finally, integrating the indicator
bound over \(A_1=\{x:\varphi(x)>u\}\), \(A_2=\{y:\psi(y)>v\}\) with
\((u,v)\in[0,1]^2\) proves~\eqref{eq:comparison}.
\end{proof}

\subsection{Replacing the pairs block by block}\label{sec:replacement}

On a path without fine words, call \(y_1,\dots,y_{j-1},x_{j+1},\dots,x_d\) the
\emph{outer symbols} of the view at block \(j\). Although different views
overlap, a bound for product tests with the outer symbols fixed suffices to
compare the probabilities that all blocks fail.

\begin{lemma}[Replacement]\label{lem:replacement}
Let \(\mu_1,\dots,\mu_d\) be distributions on \(Q\times Q\) with uniform marginals. For every
block \(j\in[d]\) let \(\alpha_j\) and \(\beta_j\) be functions from \(Q^d\times Q^d\) to
\([0,1]\) whose values at a path depend only on the view at block \(j\). Let
\(\eps_1,\dots,\eps_d\ge0\) and suppose that for every block \(j\), every choice of the outer
symbols of the view at block \(j\), and all \(\varphi,\psi\colon Q\to[0,1]\),
\begin{equation}\label{eq:blockwise}
  \Bigl|\E_{(x_j,y_j)\sim\mu_j}\bigl[\alpha_j\,\varphi(x_j)\psi(y_j)\bigr]-\E_{(x_j,y_j)\sim\nu}\bigl[\beta_j\,\varphi(x_j)\psi(y_j)\bigr]\Bigr|\ \le\ \eps_j .
\end{equation}
Then, when the \(d\) pairs \((x_j,y_j)\) are independent,
\[
  \Bigl|\E_{\mu_1\otimes\dots\otimes\mu_d}\Bigl[\prod_{j=1}^d\alpha_j\Bigr]-\E_{\nu\otimes\dots\otimes\nu}\Bigl[\prod_{j=1}^d\beta_j\Bigr]\Bigr|\ \le\ \sum_{j=1}^d\eps_j .
\]
\end{lemma}

\begin{proof}
For \(0\le i\le d\), let \(\zeta_i\) be the expectation of
\(\prod_{j\le i}\beta_j\prod_{j>i}\alpha_j\) under independent draws from
\(\nu\) in blocks \(1,\dots,i\) and from \(\mu_j\) in each block \(j>i\).

To compare \(\zeta_{i-1}\) and \(\zeta_i\), fix all pairs except the \(i\)-th.
The factors on either side of block \(i\) give the two functions
\[
   \varphi(x_i)=\prod_{j<i}\beta_j,\qquad
   \psi(y_i)=\prod_{j>i}\alpha_j .
\]
Indeed, by Observation~\ref{obs:reading}, the first product cannot read \(y_i\)
and the second cannot read \(x_i\). Now~\eqref{eq:blockwise} bounds the change
in conditional expectation by \(\eps_i\). Averaging over the fixed pairs gives
\(|\zeta_i-\zeta_{i-1}|\le\eps_i\). Sum over \(i\) to conclude.
\end{proof}

If the fine words are independent of the coarse words, we may condition on the former and apply
Lemma~\ref{lem:replacement} to the latter. At a block \(j\) with no decision we take
\(\alpha_j=\beta_j=1\). Lemma~\ref{lem:mixing} then gives~\eqref{eq:blockwise} with
\(\eps_j=\cor(\mu_j)/4\).

\clearpage
\part{Set cover and domination}

Both lower bounds in this part rely on the following observation. A small
family of rectangles leaves enough freedom to choose the bits of a path one
at a time while avoiding every rectangle in the family. In the hardness
reduction we do this for each constraint of a game. For the integrality
gap we count the paths that can be obtained this way.

\section{Rectangle set cover}\label{sec:setcover}

We associate seven blocks of a path with the seven parts of a game. In block
\(i\), the path specifies a variable and a sequence of tests on its label. Each
label is rejected by a \(1/h\) fraction of all possible tests. A satisfying
labeling will therefore give a cover using a \(1/h\) fraction of the rectangles.

Conversely, suppose we have a cover of size at most \(|\cR|/1024\). For each
constraint, we construct a path avoiding the cover. In each block only a few
labels typically survive, and some choice of surviving labels satisfies the
constraint. Why should choices made on different paths agree on a shared variable?
The route through one block may depend on the other variables of the constraint.
In Sections~\ref{sec:scmessages} and~\ref{sec:scindependent} we remove this
dependence one block at a time, keeping a lower bound on the success probability.

\subsection{The source game}\label{sec:scgame}

Let \(\varphi\) be a \SAT{} formula of bit length \(|\varphi|\), and let \(h=h(\varphi)\) be the
largest power of two with
\[
   h\log h\ \le\ \log(|\varphi|+2).
\]
Thus \(h\log h=\Theta(\log|\varphi|)\). We take \(h\) sufficiently large throughout and decide
smaller formulas by exhaustive search.

The error needed below is \(h^{-3000}\). Starting from a game of constant
soundness and polynomial size, the usual application of parallel
repetition~\cite{Raz} would give size \(|\varphi|^{O(\log h)}\). We need a
polynomial bound even as \(h\) grows. Two applications of the composition
theorem of Dinur, Harsha and Kindler~\cite{DHK} suffice.

\begin{lemma}[Low-error game]\label{lem:pcp}
For some absolute integer \(c_1\), one can construct in polynomial time a
six-part game from \(\varphi\) with at most \(h^{c_1}\) labels per part and
uniform distribution on a multiset of \(|\varphi|^{O(1)}\) constraints.
Every constraint accepts at least one tuple. The value is \(1\) if \(\varphi\)
is satisfiable and at most \(h^{-3000}\) otherwise.
\end{lemma}

\begin{proof}
We give the parameters, using the theorem numbers of the full version
of~\cite{DHK}. Take \(\F\) of order \(h^c\) for a sufficiently large integer
constant \(c>30000\). Over \(\F\) we can express \(\varphi\) as an arithmetic
circuit of size \(|\varphi|^{O(1)}\). For example, multiply the arithmetized
Boolean predicate by
\(\prod_a(1-(a(a-1))^{|\F|-1})\), over all input variables \(a\), to
enforce Boolean inputs. The resulting circuit takes the value one exactly
on satisfying assignments.

A decodable PCP in~\cite{DHK} outputs one symbol of an encoded witness and
the values of a prescribed list of functions of the witness. We start with
one auxiliary function, the constant zero. When the outer decoder has
\(k'\) provers and \(\ell'\) outputs, the inner decoder must have
\(k'+\ell'\) outputs. The composition has the sum of the prover counts,
the outer number of outputs and the inner answer size
\cite[Theorem~4.1]{DHK}. Thus we use three two-prover decoders with
\(2,4,6\) outputs, respectively.

\begin{enumerate}
\item In the Reed--Muller decoder of~\cite[Theorem~5.2]{DHK}, take the
interpolation set to have size \(h\). This is less than \(|\F|^{0.01}\).
The number of interpolation variables is
\(O(\log|\varphi|/\log h)=O(h)\). The decoder uses
\(O(\log|\varphi|+h\log|\F|)=O(\log|\varphi|)\) random bits. We only need
the bound \(h^{O(1)}\) on the size of its local arithmetic circuits.
\item Apply the same theorem to these circuits with interpolation set of
size two. Now the number of interpolation variables is \(O(\log h)\).
The randomness cost is \(O(\log^2 h)\), and the local circuits have size
\((\log h)^{O(1)}\).
\item On inputs of this last size, the Hadamard decoder
of~\cite[Theorem~5.3]{DHK} uses \((\log h)^{O(1)}\) random bits. Each
prover answers with \(O(1)\) field elements.
\end{enumerate}
Here the inner input consists of the outer local predicate and its projection
and output functions. We can pad the input to a common size at each stage.

Each composition also samples a coordinate of the inner code. The logarithms
of the two inner block lengths are \(O(\log^2 h)\) and \((\log h)^{O(1)}\),
respectively. Thus the total randomness is \(O(\log|\varphi|)\). All three
decoders have perfect completeness and distributional soundness error at
most \(|\F|^{-0.1}\). The two inner codes have relative distance at least
\(1-O(\log h)/|\F|\), so each has agreement parameter \(O(|\F|^{-1/6})\)
by~\cite[Remark~2.4]{DHK}. Adding the three errors and the two agreement
parameters gives \(O(|\F|^{-0.1})\le h^{-3000}\) for large \(h\).

By~\cite[Propositions~3.8 and~3.4]{DHK}, the resulting six-prover verifier
has ordinary soundness error at most this bound. Introduce a variable for
each query to each prover and a constraint for each random string.
The label is the prover's answer, with \(|\F|^{O(1)}=h^{O(1)}\) possibilities.
We can enumerate all the constraints and test all answer tuples in polynomial
time.

If a constraint accepts no tuple, perfect completeness certifies that
\(\varphi\) is unsatisfiable. In this case use one variable per part and
\(h^{3000}\) equiprobable constraints, the \(t\)-th accepting only
\((t,\dots,t)\). This game has value \(h^{-3000}\). Taking \(c_1\ge3000\)
large enough covers both constructions.
\end{proof}

The first label in our reduction will specify an entire accepted tuple. We
obtain this property by adding one part to the game. Copies of the original
variables make the marginal in each part uniform.

\begin{definition}[The game \(\cG_\varphi\)]\label{def:scgame}
Let \(\cG_0\) be the six-part game of Lemma~\ref{lem:pcp}, let \(E_0\) be its multiset of
constraints, and let \(c_2=6c_1\). The seven-part game \(\cG_\varphi\) is defined as follows.
\begin{enumerate}
\item For \(i\in[7]\), let \(V_i=\{(i,e):e\in E_0\}\), distinguishing occurrences in \(E_0\). The
variable \((1,e)\) represents \(e\) itself. For \(i\ge2\), the variable \((i,e)\) is a private
copy of the variable of \(e\) in part \(i-1\) of \(\cG_0\).
\item All parts use the label set \(L=\F_h^{c_2}\), where \(\F_h\) is the field of order \(h\).
Fix injections into \(L\) from each original label set and from their Cartesian product.
\item Draw \(e\) uniformly from \(E_0\). Independently for each \(i\ge2\), draw \(e_i\) uniformly
among the constraints of \(E_0\) sharing the variable of \(e\) in part \(i-1\). The new constraint
on \((1,e),(2,e_2),\dots,(7,e_7)\) accepts \((\ell_1,\dots,\ell_7)\) if \(\ell_1\) encodes a
six-tuple accepted by \(e\) and \(\ell_2,\dots,\ell_7\) encode its respective entries.
\end{enumerate}
\end{definition}

\begin{lemma}[Properties of \(\cG_\varphi\)]\label{lem:scgame}
The game \(\cG_\varphi\) can be computed in time polynomial in \(|\varphi|\) and has the following properties.
\begin{enumerate}
\item[(G1)] All sets \(V_i\) have the same size \(\nvar=|E_0|\), and for every part \(i\) the
variable of a random constraint in part \(i\) is uniformly distributed in \(V_i\).
\item[(G2)] If two tuples accepted by the same constraint have the same first label, they are equal.
\item[(G3)] The value of \(\cG_\varphi\) is \(1\) if \(\varphi\) is satisfiable and at most
\(h^{-3000}\) otherwise.
\end{enumerate}
\end{lemma}
\begin{proof}
There are at most \(|E_0|^7\) choices of \(e,e_2,\ldots,e_7\), and we can
compute their probabilities and accepted tuples in polynomial time. In
part \(i\ge2\), the constraints in \(E_0\) split into classes according
to their variable in part \(i-1\). Choosing a uniform constraint and
resampling within its class preserves uniformity, proving (G1).
The encoding of the tuple in \(\ell_1\) gives (G2).

In fact the two games have the same value. Given a labeling of \(\cG_0\),
copy each label to all occurrences and give \((1,e)\) the tuple of labels
on \(e\). This preserves the probability of acceptance. For the reverse
direction, fix a labeling of \(\cG_\varphi\). Independently for each
original variable, choose one of its copies uniformly and decode its label,
using an arbitrary default for an invalid encoding. For any fixed \(e\),
the six chosen copies have exactly the joint law of
\((2,e_2),\dots,(7,e_7)\) given \(e\). If the new constraint accepts, the
decoded labels satisfy \(e\). Averaging over the copies gives the reverse
inequality, proving (G3) by Lemma~\ref{lem:pcp}. Every new constraint also
inherits an accepted tuple from \(e\).
\end{proof}

\subsection{Tests and layouts}\label{sec:sctests}

A block must fit in \(O(\log|\varphi|)=O(h\log h)\) bits, since the
reduction enumerates all paths. We want to run \(\Theta(h\log h)\) tests
in this space. Choosing a fresh test at each position would cost
\(\Theta(\log h)\) bits per test. Instead we use a short sequence of
independent walks on an expander. Once a walk starts, each step costs
only a constant number of bits.

Let \(T=\F_h\times\F_h^{c_2}\). A \emph{test} is an element \(t=(t_0,t_1)\in T\), and it
\emph{rejects} the label \(\ell\in L\) if \(t_0+\langle t_1,\ell\rangle=0\). Every label is
rejected by exactly \(|T|/h\) tests. For two distinct labels the coefficient
vectors \((1,\ell)\) are linearly independent, so a uniform test rejects
the two labels independently. The test \((0,0)\) rejects every label.

Take \(|Z|\) to be the smallest power of four at least \(|T|\), and let
\(Z=\Z_{\sqrt{|Z|}}\times\Z_{\sqrt{|Z|}}\). Since \(|T|\) is a power of two, we can assign a test
to each \emph{state} \(z\in Z\) so that every test occurs equally often. As in the proof of
Lemma~\ref{lem:tagged}, a power of the lazy walk of Gabber and Galil gives \(2^{\nmove}\)
permutations of \(Z\), called \emph{moves}, for an absolute constant \(\nmove\). Their averaging
operator \(W\) satisfies
\begin{equation}\label{eq:walkgap}
   \|W\varphi\|\ \le\ 2^{-20}\,\|\varphi\|\qquad\text{for all }\varphi\colon Z\to\R\text{ with }\E\varphi=0 .
\end{equation}
Indeed, the norm of the lazy walk on mean-zero functions is at most \((1+5\sqrt{2}/8)/2<0.94195\),
and \(0.94195^{232}<2^{-20}\), so \(\nmove=4\cdot232\) suffices. A state takes
\(\nstate=\log|Z|=O(\log h)\) bits to specify and a move takes \(\nmove\) bits.

Each \emph{round} of a block starts a new walk and applies a test after each of its \(\ntest\) moves. Put
\[
   \ntest=h/2^{20},\qquad \nround=\bigl\lceil2^{26}\log(4|L|)\bigr\rceil,\qquad \nall=\nround\cdot\ntest ,
\]
so that \(\nall\) is the number of tests per block. Including a bit at each test position, the rounds use
\[
   \nused=\nround\cdot\bigl(\nstate+\ntest(\nmove+1)\bigr)=O(h\log h)
\]
fine positions. We spread these among padding positions to limit how much a short message can
reveal about the test positions (Section~\ref{sec:scmessages}). Let \(c_3=7c_2+5001\), let
\(c_4=4c_3^2\,2^{c_3}+1\), and let
\[
   s=c_4\cdot\nused
\]
be the number of fine positions per block.

\begin{definition}[Layout]\label{def:layout}
A \emph{layout} is a set \(S\subseteq[s]\) of size \(\nused\). Its elements, in increasing order,
are divided into \(\nround\) consecutive rounds of \(\nstate+\ntest(\nmove+1)\) positions. The
first \(\nstate\) positions of a round are its \emph{state positions}. They are followed by
\(\ntest\) groups, each consisting of \(\nmove\) \emph{move positions} and one \emph{test
position}.

For \(\by\in\{0,1\}^s\), the state bits in each round specify an initial state \(z_0\). For
\(i=1,\dots,\ntest\), the move bits in group \(i\) specify the permutation taking \(z_{i-1}\) to
\(z_i\). The test of \(z_i\) is the \emph{test at the \(i\)-th test position} of the round.

Given also \(\bx\in\{0,1\}^s\), a test position \(j\) is \emph{active} if \(\bx[j]\ne\by[j]\) and
\emph{idle} otherwise. The \emph{survivor set} \(\surv(S,\bx,\by)\) consists of the labels in
\(L\) rejected by none of the active tests.
\end{definition}

We number positions locally within a block whenever the block is specified.
At a test position \(j\), the layout and the earlier bits of \(\by\) in the
round determine the test. The bit \(\by[j]\) itself enters only in deciding
whether the test is active (Figure~\ref{fig:layout}).

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=.88cm,y=1cm,font=\small]
\draw[black!55] (0,0) rectangle (14,.45);
\foreach \x/\w in {0.5/.5,1.6/.9,3.3/.4,4.4/1.1,6.4/.6,7.9/.8,9.6/.5,10.9/1.0,12.9/.6}{
  \fill[accent!35] (\x,0) rectangle (\x+\w,.45);}
\draw[black!55] (0,0) rectangle (14,.45);
\node[anchor=east] at (-.1,.22) {block};
\node[anchor=west] at (14.1,.22) {\(s\) positions};
\node[black!70] at (7,.85) {Shaded positions form the layout \(S\). The remaining positions are padding.};
\draw[black!40] (4.4,0) -- (1,-1.0);
\draw[black!40] (5.5,0) -- (13,-1.0);
\begin{scope}[shift={(1,-1.6)}]
\fill[ink!14] (0,0) rectangle (2.0,.6);
\draw[ink] (0,0) rectangle (2.0,.6);
\node at (1.0,.3) {state};
\foreach \k in {0,1,2,3}{
  \fill[accent!12] (2.0+2.3*\k,0) rectangle (3.8+2.3*\k,.6);
  \draw[accent] (2.0+2.3*\k,0) rectangle (3.8+2.3*\k,.6);
  \node at (2.9+2.3*\k,.3) {move};
  \fill[warm!30] (3.8+2.3*\k,0) rectangle (4.3+2.3*\k,.6);
  \draw[warm] (3.8+2.3*\k,0) rectangle (4.3+2.3*\k,.6);
  \node at (4.05+2.3*\k,.3) {\(\ast\)};
}
\node at (11.6,.3) {\(\cdots\)};
\node[anchor=north] at (6,-.12) {Each round has \(\nstate\) state bits and \(\ntest\) groups of \(\nmove\) move bits and one test bit (\(\ast\)).};
\end{scope}
\end{tikzpicture}
\caption{The layout of a block and the order of used positions in a round. The vertical word
specifies the tests. A test is active where the two fine words differ.}\label{fig:layout}
\end{figure}

\subsection{The instance}\label{sec:scinstance}

The coarse symbols of a block encode a variable and a layout. We use an algebraic variant of the
tagged pairs of Section~\ref{sec:tools} in which every pair has a tag.

Let \(\mathbb K\) be a field whose size \(q_0\) is the smallest power of two with
\begin{equation}\label{eq:q0}
   q_0\ \ge\ \nvar\binom{s}{\nused}\qquad\text{and}\qquad |L|^{14}\,q_0^{-1/2}\ \le\ h^{-4500}.
\end{equation}
The coarse alphabet is \(Q=\mathbb K\times\mathbb K\). The \emph{tag} of a pair \((x,y)\in Q\times
Q\) with \(x=(x',x'')\) and \(y=(y',y'')\) is
\[
   \tagof(x,y)=y''-x'y'-x''\ \in\ \mathbb K .
\]
Let \(\mu_c\) be uniform on the \(q_0^3\) pairs of tag \(c\). By~\eqref{eq:q0}, for each part
\(i\) we can assign distinct tags \(c_i(v,S)\in\mathbb K\) to all pairs of a variable \(v\in V_i\)
and a layout \(S\).

\begin{lemma}[Algebraic pairs]\label{lem:scpairs}
For every \(c\in\mathbb K\), both marginals of \(\mu_c\) are uniform on \(Q\) and \(\cor(\mu_c)\le
q_0^{-1/2}\).
\end{lemma}
\begin{proof}
Either triple \((x',x'',y')\) or \((x',y',y'')\) determines a pair of tag \(c\) bijectively,
giving uniform marginals. For mean-zero \(\varphi,\psi\colon Q\to\R\), write
\(\E_{\mu_c}[\varphi(x)\psi(y)]=\E_y[\Phi(y)\psi(y)]\) with
\(\Phi(y)=\E_{x'}\varphi(x',y''-x'y'-c)\). For distinct \(x'\), the affine forms \(y''-x'y'-c\)
are pairwise independent under uniform \(y\), as in Lemma~\ref{lem:tagged}. Thus \(\Phi\) has mean
zero and variance at most \(\|\varphi\|^2/q_0\). Cauchy--Schwarz gives the claim.
\end{proof}

Our paths \((x,y,\bx,\by)\) have seven blocks, each with \(s\) fine positions, coarse alphabet
\(Q\) and fine alphabet \(\{0,1\}\). Block \(i\) \emph{encodes} \((v,S)\) if
\(\tagof(x_i,y_i)=c_i(v,S)\). This pair, when it exists, is unique. The layout \(S\) and fine
words \((\bx_i,\by_i)\) determine the tests, active positions and survivor set of the block.

\begin{definition}[The instance \((P,\cR)\)]\label{def:scinstance}
\begin{enumerate}
\item Take the fine steps of \emph{all} paths at active test positions
\(j\) in blocks \(i\) encoding some \((v,S)\). These steps form \(\cR\),
with repetitions removed. We call \(v\) the \emph{variable} of the
rectangle and the test at \(j\) its \emph{test}.
\item Include the point of a path in \(P\) if there is a constraint \(e\)
such that each block \(i\) encodes \((v_i(e),S_i)\) for some layout \(S_i\)
and
\[
  A_e\ \cap\ \prod_{i=1}^7\surv(S_i,\bx_i,\by_i)=\emptyset .
\]
\end{enumerate}
\end{definition}

The two prefix lengths identify the block \(i\) and position \(j\) of a
fine step. The prefixes themselves give \((x_i,y_i)\), hence \((v,S)\),
as well as \(\bx_i[j]\) and \(\by_i[1..j]\). Thus the rectangle determines
its test and whether the test is active. All these dyadic rectangles have
the same area. By the prefix criterion, the rectangles containing the
point of a path are precisely its active test steps in blocks that
encode a variable and a layout. In particular, a point of \(P\) lies in
at most \(7\nall\) rectangles and at least one. With no active test,
all labels would survive and \(A_e\ne\emptyset\).

Fix a block \(i\) and a test index \(t\in[\nall]\). Choose the exterior,
the pair \((v,S)\) and a coarse pair of tag \(c_i(v,S)\). If \(j\) is
the \(t\)-th test position in \(S\), it remains to choose
\(\bx_i[j..s]\) and \(\by_i[1..j]\), subject to \(\bx_i[j]\ne\by_i[j]\).
Each of the \(2^s\) choices gives a distinct rectangle. Thus the number
of rectangles for each \(i,t\) is
\[
    (|Q|\,2^s)^6\,\nvar\binom{s}{\nused}\,q_0^3\,2^s
    =\frac{|\cR|}{7\nall}.
\]

\begin{lemma}[Completeness]\label{lem:sccomplete}
If some labeling satisfies all constraints of \(\cG_\varphi\), then \((P,\cR)\) has a cover of
size \(|\cR|/h\).
\end{lemma}
\begin{proof}
Let \(\lambda\) be such a labeling and let \(F\) consist of the rectangles whose test rejects the
label \(\lambda(v)\) of their variable \(v\).

Consider a point of \(P\) with encoded pairs \((v_i,S_i)\) and constraint \(e\). Since \(e\)
accepts \((\lambda(v_1),\dots,\lambda(v_7))\), some active test in some block \(i\) rejects
\(\lambda(v_i)\). The corresponding fine step belongs to \(F\) and covers the point.

Fix the block, exterior, pair \((v,S)\), coarse pair and index \(t\). Among the \(2^s\)
corresponding rectangles the state and move bits preceding the test in its round are uniform. Each
sequence of moves permutes the states, and equally many states carry each test. Thus every test
occurs equally often, and exactly a \(1/h\) fraction of the rectangles belong to \(F\).
\end{proof}

The converse requires only a small probability of satisfying the game.
We prove the following bound in Sections~\ref{sec:scrouting}--\ref{sec:scindependent}.
Table~\ref{tab:scparams} collects the parameters.

\begin{lemma}[Soundness]\label{lem:scsound}
If \((P,\cR)\) has a cover of size at most \(|\cR|/1024\), then \(\val(\cG_\varphi)\ge h^{-638}\).
\end{lemma}

\begin{table}[ht]
\centering\small
\renewcommand{\arraystretch}{1.1}
\begin{tabular}{@{}lll@{}}
\toprule
Symbol & Meaning & Value\\
\midrule
\(h\) & gap parameter & largest power of two with \(h\log h\le\log(|\varphi|+2)\)\\
\(L\), \(T\) & labels, tests & \(\F_h^{c_2}\), \ \(\F_h\times\F_h^{c_2}\)\\
\(\nvar\) & variables per part & \(|\varphi|^{O(1)}\)\\
\(\ntest\), \(\nround\) & tests per round, rounds & \(h/2^{20}\), \ \(\lceil2^{26}\log(4|L|)\rceil\)\\
\(\nall\) & tests per block & \(\nround\cdot\ntest\)\\
\(\nused\), \(s\) & used and all fine positions per block & \(O(h\log h)\), \ \(c_4\nused\)\\
\(q_0\) & size of the field \(\mathbb K\), where \(Q=\mathbb K^2\) & \(|\varphi|^{O(1)}\), see~\eqref{eq:q0}\\
\(c_3\), \(c_4\) & moment exponent, padding factor & \(7c_2+5001\), \ \(4c_3^22^{c_3}+1\)\\
\bottomrule
\end{tabular}
\caption{Parameters of the reduction to rectangle set cover.}\label{tab:scparams}
\end{table}

\subsection{Routing around a cover}\label{sec:scrouting}

Fix \(F\subseteq\cR\). We want to avoid all rectangles of \(F\), yet keep
the word seen at each step uniform. The following rule accomplishes both.
At a test position we check both possible active steps, even though the
current horizontal bit permits only one. For fixed values of the other
visible bits, the rule then either flips the current bit in both cases or
leaves it unchanged in both.

\begin{definition}[Routing kernel]\label{def:kernel}
Fix a block \(i\), a variable \(v\in V_i\), an exterior \(z\) and a horizontal block symbol
\(\hx_i=(x_i,\bx_i)\) with \(x_i=(x',x'')\). The \emph{routing kernel} generates a vertical block
symbol \(\hy_i=(y_i,\by_i)\) in two steps.
\begin{enumerate}
\item Draw a layout \(S\) and an element \(y'\in\mathbb K\) uniformly and independently. Put
\(y_i=(y',\,x'y'+x''+c_i(v,S))\). Thus block \(i\) encodes \((v,S)\).
\item Process \(j=1,\dots,s\) in order. At a nontest position, choose \(\by_i[j]\) as a fresh
uniform bit. At a test position, fix \(z\), the coarse pair \((x_i,y_i)\), the prefix
\(\by_i[1..j-1]\) and the suffix \(\bx_i[j+1..s]\). Consider the two rectangles of \(\cR\)
obtained by completing these data with \((0,1)\) or \((1,0)\) at position \(j\). If either belongs
to \(F\), put \(\by_i[j]=\bx_i[j]\). Otherwise put \(\by_i[j]=1-\bx_i[j]\).
\end{enumerate}
\end{definition}

\begin{definition}[Routed path]\label{def:routed}
Let \(e\) be a constraint with variables \(v_1,\dots,v_7\). The \emph{routed path} of \(e\) is the
random path obtained by drawing the horizontal block symbols \(\hx_1,\dots,\hx_7\) independently
and uniformly at random and then, for \(i=1,\dots,7\) in this order, drawing \(\hy_i\) from the
routing kernel for \(v_i\), the exterior \((\hy_1,\dots,\hy_{i-1},\hx_{i+1},\dots,\hx_7)\) and
\(\hx_i\).
\end{definition}

\begin{lemma}[The routed path is uncovered]\label{lem:scavoid}
The routed path of a constraint \(e\) lies in no rectangle of \(F\). If \(F\) is a cover, then
some tuple accepted by \(e\) lies in the product of the seven survivor sets of the routed path.
\end{lemma}
\begin{proof}
Every active test gives a step outside \(F\), so no rectangle of \(F\) contains the resulting
point. If \(F\) covers \(P\), this point lies outside \(P\). The blocks encode precisely the
variables of \(e\), so the last condition of Definition~\ref{def:scinstance} must fail for \(e\).
\end{proof}

Although the kernel depends on \(F\), the data it reads at each position remain uniformly distributed.

\begin{lemma}[Uniformity]\label{lem:scuniform}
Fix a block \(i\), a variable \(v\in V_i\) and an exterior \(z\), and let \(\hx_i\) be uniformly
distributed. Let \(\hy_i\) be drawn from the routing kernel, with layout \(S\).
\begin{enumerate}
\item[(i)] Conditionally on \(S\), the pair \((x_i,y_i)\) is uniform among the pairs of tag \(c_i(v,S)\).
\item[(ii)] Conditionally on \(S\) and \((x_i,y_i)\), for every \(j\in[s+1]\) the bits
\(\by_i[1],\dots,\by_i[j-1],\bx_i[j],\dots,\bx_i[s]\) are independent and uniform.
\end{enumerate}
In particular \(\hy_i\) is uniformly distributed, also conditionally on \(S\).
\end{lemma}
\begin{proof}
For (i), the independent uniform choices \(x_i,y'\) determine a pair of the prescribed tag
bijectively. For (ii), induct on \(j\). The case \(j=1\) follows from the uniformity of \(\bx_i\)
and its independence of \(S\) and the coarse pair. At a nontest position a fresh uniform bit
replaces \(\bx_i[j]\). At a test position the kernel sets \(\by_i[j]=\bx_i[j]\oplus\beta\), where
\(z,S\), the coarse pair, \(\by_i[1..j-1]\) and \(\bx_i[j+1..s]\) determine \(\beta\). Given all
these data, the update permutes the two possible values of a uniform bit. This proves the
induction step. Taking \(j=s+1\) and using the uniform second marginal in (i) proves the last
assertion.
\end{proof}

\begin{corollary}\label{cor:scstates}
In the routed path of any constraint, for every block \(i\) the seven block symbols
\[
   \hy_1,\dots,\hy_{i-1},\ \hx_i,\dots,\hx_7
\]
are independent and uniformly distributed.
\end{corollary}
\begin{proof}
This holds for \(i=1\) by definition. If it holds for \(i\), then \(\hx_i\) is uniform given the
exterior of block \(i\), so by Lemma~\ref{lem:scuniform} the symbol \(\hy_i\) is uniform given
that exterior, which is the claim for \(i+1\).
\end{proof}

\subsection{The survivor sets are small}\label{sec:scsurvivors}

For each block \(i\), let \(\delta_i\) be the fraction of its rectangles in \(F\). Consider the
routed path of a random constraint. We first bound the number of idle positions, then show that
the active tests usually leave only \(O(h)\) labels when \(\delta_i\) is small.

\begin{lemma}[Few idle positions]\label{lem:scidle}
The expected number of idle test positions in block \(i\) is at most \(2\nall\delta_i\).
\end{lemma}
\begin{proof}
Fix an index \(t\in[\nall]\) and let \(j\) be the \(t\)-th test position of the layout of block
\(i\). The kernel makes \(j\) idle only if one of two rectangles belongs to \(F\). These two
rectangles are determined by the variable \(v_i\), the exterior, the layout, the coarse pair and
the bits \(\by_i[1..j-1]\) and \(\bx_i[j+1..s]\). By property (G1), Corollary~\ref{cor:scstates}
and Lemma~\ref{lem:scuniform}, these data are uniformly distributed over all their possible
values. The rectangles of block \(i\) with index \(t\) correspond bijectively to the choices of
these data together with one of the two unequal pairs of bits. Hence the probability that \(j\) is
idle is at most twice the fraction of the rectangles of block \(i\) with index \(t\) that belong
to \(F\). Summing over \(t\), and using that every index has the same number of rectangles, gives
the bound.
\end{proof}

\begin{lemma}[Survivors]\label{lem:scsurv}
The survivor set in block \(i\) has more than \(2^{16}h\) elements with probability at most
\(2^{-10}+16\delta_i\).
\end{lemma}
\begin{proof}
For \(0\le j\le\nround\), let \(L_j\) consist of the labels surviving the active tests in the
first \(j\) rounds. Thus \(L_0=L\). Write \(n_0=|L_{j-1}|\). Round \(j\) is \emph{deficient} if
\(n_0>2^{16}h\) and at least one of the following holds.
\begin{enumerate}
\item[(D1)] More than \(\ntest/4\) tests of the round reject fewer than \(n_0/(2h)\) labels of \(L_{j-1}\).
\item[(D2)] More than \(\ntest/4\) test positions of the round are idle.
\item[(D3)] There are more than \(\ntest n_0/(8h)\) triples
\((\ell,a,b)\) with \(\ell\in L_{j-1}\) and \(1\le a<b\le\ntest\)
such that tests \(a\) and \(b\) of the round both reject \(\ell\).
\end{enumerate}

Suppose \(n_0>2^{16}h\) and round \(j\) is not deficient. Since neither
(D1) nor (D2) holds, at least \(\ntest/2\) active tests each reject at
least \(n_0/(2h)\) labels of \(L_{j-1}\). This gives \(\ntest n_0/(4h)\)
or more rejections with multiplicity. A label rejected by \(a\ge1\) active
tests accounts for at least \(\binom a2\ge a-1\) triples in (D3). Thus
at least \(\ntest n_0/(8h)\) distinct labels are rejected, giving
\begin{equation}\label{eq:shrink}
   |L_j|\ \le\ \bigl(1-\ntest/(8h)\bigr)\,|L_{j-1}| .
\end{equation}

To bound the probabilities of (D1) and (D3), condition on the history before round \(j\), with
\(n_0>2^{16}h\). The state and move bits of the round are fresh, so the walk is stationary and
each test is uniform in \(T\). Pairwise independence of rejections gives mean \(n_0/h\) and
variance at most \(n_0/h\) for the number of labels of \(L_{j-1}\) rejected by one test. By
Chebyshev's inequality this number falls below \(n_0/(2h)\) with probability at most
\(4h/n_0<2^{-14}\). Markov's inequality bounds the probability of (D1) by \(2^{-12}\).

For (D3), consider two tests \(a\) moves apart and let \(u\) indicate
the states rejecting a fixed label. With \(u_0=u-1/h\), the probability
that both tests reject this label is
\[
   \langle u,W^a u\rangle
     = h^{-2}+\langle u_0,W^a u_0\rangle
     \le h^{-2}+2^{-20a}\|u_0\|^2
     \le h^{-2}+2^{-20a}/h ,
\]
where the inner product uses the uniform measure on \(Z\) and the first
inequality follows from~\eqref{eq:walkgap}. There are fewer than
\(\ntest\) pairs at each distance and \(\binom{\ntest}{2}\) pairs in all.
Thus the expected number of triples is at most
\[
   n_0\Bigl(\frac{\ntest^2}{2h^2}+\frac{\ntest}{h}\sum_{a\ge1}2^{-20a}\Bigr)\ =\ \frac{\ntest n_0}{h}\Bigl(\frac{\ntest}{2h}+\frac{2^{-20}}{1-2^{-20}}\Bigr)\ \le\ 2^{-19}\,\frac{\ntest n_0}{h},
\]
since \(\ntest/h=2^{-20}\). By Markov's inequality, (D3) has probability at most \(2^{-16}\).

We count rounds satisfying (D2) over the entire path. By Lemma~\ref{lem:scidle} their expected
number is at most \(4\cdot2\nall\delta_i/\ntest=8\nround\delta_i\). Thus the expected number of
deficient rounds is at most \(\nround(2^{-11}+8\delta_i)\).

With probability at least \(1-2^{-10}-16\delta_i\), fewer than half the rounds are deficient. If
\(|L_{\nround}|>2^{16}h\) on this event, then~\eqref{eq:shrink} applies in at least \(\nround/2\)
rounds, giving
\[
   |L_{\nround}|\ \le\ |L|\exp\bigl(-\nround\ntest/(16h)\bigr)=|L|\exp\bigl(-2^{-24}\nround\bigr)<1 ,
\]
a contradiction.
\end{proof}

\begin{definition}[Survivor rule]\label{def:survrule}
The \emph{survivor rule} for a block of a path outputs a uniformly random element of its survivor
set if this set is nonempty and has at most \(2^{16}h\) elements, and a fixed label otherwise.
Different blocks use independent randomness.
\end{definition}

\begin{lemma}[Local labels succeed]\label{lem:sclocal}
Let \(F\) be a cover with \(|F|\le|\cR|/1024\). For the routed path of a random constraint \(e\),
the labels produced by the survivor rule in the seven blocks form a tuple accepted by \(e\) with
probability at least \(h^{-8}\).
\end{lemma}
\begin{proof}
All blocks contain the same number of rectangles, so \(\sum_i\delta_i\le7/1024\). By
Lemma~\ref{lem:scsurv}, with probability at least \(1-7\cdot2^{-10}-16\cdot7/1024>1/2\) all seven
survivor sets have at most \(2^{16}h\) elements. By Lemma~\ref{lem:scavoid} their product contains
a tuple accepted by \(e\), and the survivor rule produces this tuple with probability at least
\((2^{16}h)^{-7}\). Hence the success probability is at least \(\frac12(2^{16}h)^{-7}\ge h^{-8}\)
for large \(h\).
\end{proof}

This is still a statement about individual constraints. Two constraints
sharing \(v_i\) may lead to different labels for \(v_i\). Even though
each exterior is uniform, its correlation with the rest of the path
may depend on the constraint.

\subsection{Short messages reveal little about the routing}\label{sec:scmessages}

Fix a block \(i\), a variable \(v\in V_i\) and an exterior \(z\). We want to
replace the routed vertical symbol \(\hy\) by an independent uniform
symbol \(\hy^\circ\). An observer with access to both \(\hx\) and \(\hy\)
could check all the routing decisions. But suppose the observer knows
only \(\hy\) and a short message \(g(\hx)\). The sender of the message
does not know the layout, so it cannot single out the test positions in
the horizontal word.

We quantify this observation first for the fine words. In this step
we can even reveal the layout to the observer.

\begin{lemma}[Sparse positions]\label{lem:scsparse}
Fix a block \(i\), \(v\in V_i\), an exterior \(z\), a coarse symbol \(x_i\) and an element
\(y'\in\mathbb K\). Let \(\bx\in\{0,1\}^s\) and the layout \(S\) be uniform and independent, let
\(\by\) be the fine word produced by step~2 of the routing kernel with these data, and let
\(\by^{\circ}\in\{0,1\}^s\) be uniform and independent of \((\bx,S)\). Then for every function
\(g\) from \(\{0,1\}^s\) to a finite set \(U\) and every set \(A\) of triples,
\[
   \Pr\bigl[(S,g(\bx),\by)\in A\bigr]\ \le\ h\cdot\Pr\bigl[(S,g(\bx),\by^{\circ})\in A\bigr]+(s+1)\sqrt{|U|}\;h^{-c_3}.
\]
\end{lemma}
\begin{proof}
Fix \(S\). At each test position \(j\) the relation
\(\by[j]=\bx[j]\oplus\beta_j\) holds, where \(\beta_j\) depends only on
\(\by[1..j-1]\) and \(\bx[j+1..s]\) once the parameters and layout are
fixed. We can sample the pair backwards. Draw \(\by\) uniformly and for
\(j=s,\dots,1\) set \(\bx[j]=\by[j]\oplus\beta_j\) at test positions,
using fresh uniform bits elsewhere. All the arguments of \(\beta_j\)
are available at this point. In either direction every pair satisfying
the relations has probability \(2^{-s}2^{-(s-\nall)}\). We call this
backwards procedure the \emph{reverse rule}.

To compare this experiment with independent sampling, write \(p_u=\Pr[g(\bx)=u]\). For \(u=g(\bx)\), let
\[
   \omega_j(\bx)=2\,\Pr_{\bx'}\bigl[\bx'[j]=\bx[j]\ \big|\ \bx'[j+1..s]=\bx[j+1..s],\ g(\bx')=u\bigr],
\]
where \(\bx'\) is uniform. By the chain rule, \(\prod_{j=1}^s(\omega_j(\bx)/2)=\Pr[\bx'=\bx\mid
g(\bx')=u]=2^{-s}/p_u\), so
\begin{equation}\label{eq:chain}
   \prod_{j=1}^s\omega_j(\bx)=1/p_u .
\end{equation}
In the comparison experiment, draw a uniform \(S\), a message \(u\) of law \((p_u)_{u\in U}\) and
a uniform \(\by\), independently. Generate \(\bx\) backwards using the reverse rule on \(S\). At
\(j\notin S\), draw the bit according to the law of \(\bx'[j]\) given \(\bx'[j+1..s]=\bx[j+1..s]\)
and \(g(\bx')=u\), using a uniform bit if the conditioning event has probability zero. The triple
\((S,u,\by)\) has the desired independent law of \((S,g(\bx),\by^{\circ})\), even though the
generated word need not satisfy \(g(\bx)=u\).

Consider an outcome \((S,\bx,\by)\) of the original experiment and put \(u=g(\bx)\). Compare its
probability with that of \((S,u,\bx,\by)\) in the comparison experiment. The factors for \(S\),
\(\by\) and the positions of \(S\) cancel. Outside \(S\) the original factors are \(1/2\) and the
comparison factors are \(\omega_j(\bx)/2\). Accounting for the message probability \(p_u\) and
applying~\eqref{eq:chain} gives the ratio
\[
   \Bigl(p_u\prod_{j\notin S}\omega_j(\bx)\Bigr)^{-1}=\prod_{j\in S}\omega_j(\bx)\ =:\ \Omega(S,\bx).
\]
The correspondence is injective, though the comparison experiment may
also produce outcomes with \(g(\bx)\ne u\). Summing over outcomes for
which \(\Omega\le h\) and bounding the remaining mass separately gives
\[
   \Pr\bigl[(S,g(\bx),\by)\in A\bigr]\ \le\ h\cdot\Pr\bigl[(S,g(\bx),\by^{\circ})\in A\bigr]+\Pr\bigl[\Omega(S,\bx)>h\bigr],
\]
where the last probability refers to uniform and independent \(\bx\) and \(S\).

It remains to estimate a moment of the product over the random layout.
Put \(\rho=1/c_4=\nused/s\). In a sample that includes each position
independently with probability \(\rho\), the most likely size is the integer
mean \(\nused\), with probability at least \(1/(s+1)\). Conditioning on
this size gives a uniform layout. For fixed \(\bx\), abbreviate
\(\omega_j=\omega_j(\bx)\) and let \(u=g(\bx)\). Then
\[
\begin{aligned}
   \E_S\,\Omega(S,\bx)^{c_3}
     &\le (s+1)\prod_{j=1}^s(1-\rho+\rho\,\omega_j^{c_3})\\
     &=(s+1)\,p_u^{-1/2}
           \prod_{j=1}^s \omega_j^{-1/2}(1-\rho+\rho\,\omega_j^{c_3}),
\end{aligned}
\]
where the equality follows from~\eqref{eq:chain}. The last product has
conditional expectation at most one given \(g(\bx)=u\).
To see this, condition also on \(\bx[j+1..s]\),
and let \(\pi\) be the conditional probability that \(\bx[j]=1\). Then \(\omega_j\) equals
\(2\pi\) with probability \(\pi\) and \(2-2\pi\) with probability \(1-\pi\), so the conditional
expectation of the \(j\)-th factor is \(\frac12G(2\pi)+\frac12G(2-2\pi)\) with
\[
   G(t)=(1-\rho)\,t^{1/2}+\rho\,t^{c_3+1/2}.
\]
On \(0<t\le2\), the sign of \(G''(t)\) is that of \(-(1-\rho)+\rho(4c_3^2-1)t^{c_3}\), which is
negative since \(4c_3^2 2^{c_3}=c_4-1=(1-\rho)/\rho\). Concavity on \([0,2]\) now bounds the
conditional expectation by \(G(1)=1\). All later factors depend only on \(\bx[j+1..s]\) and \(u\),
so integrating out \(\bx[1],\bx[2],\dots\) in order proves the claim. By Cauchy--Schwarz,
\[
   \E\,\Omega(S,\bx)^{c_3}\ \le\ (s+1)\sum_{u\in U}\sqrt{p_u}\ \le\ (s+1)\sqrt{|U|}.
\]
Markov's inequality gives the stated bound.
\end{proof}

\begin{lemma}[Short messages]\label{lem:scmessage}
Fix a block \(i\), a variable \(v\in V_i\) and an exterior \(z\). Let \(\hx\) be a uniformly
random horizontal block symbol, let \(\hy\) be drawn from the routing kernel, and let
\(\hy^{\circ}\) be uniform and independent of \(\hx\). For every function \(g\) on horizontal
block symbols with at most \(|L|^{14}\) values and every set \(A\) of pairs,
\[
   \Pr\bigl[(g(\hx),\hy)\in A\bigr]\ \le\ h\cdot\Pr\bigl[(g(\hx),\hy^{\circ})\in A\bigr]+h^{-4000}.
\]
\end{lemma}
\begin{proof}

Write \(\hx=(x,\bx)\) and condition on \(x\) and on the element \(y'\) drawn by the kernel. Given
these, the coarse symbol \(y\) of \(\hy\) is a function of the layout \(S\), and
Lemma~\ref{lem:scsparse} applies to the function \(\bx\mapsto g(x,\bx)\). After averaging over
\(x\) and \(y'\) it shows that the left-hand side is at most
\[
   h\cdot\Pr\bigl[(g(\hx),(y,\by^{\circ}))\in A\bigr]+(s+1)\,|L|^{7}h^{-c_3},
\]
where \(\by^{\circ}\) is uniform and independent of \(\hx\), \(S\) and \(y\).

In this probability, fix \(\bx\) and \(\by^{\circ}\). The event then concerns the coarse pair
\((x,y)\) only, and it is the disjoint union, over the values \(u\) of \(g\), of the product sets
\(\{x:g(x,\bx)=u\}\times\{y:(u,(y,\by^{\circ}))\in A\}\). Given the layout, the pair \((x,y)\) has
the distribution \(\mu_c\) with \(c=c_i(v,S)\). By Lemmas~\ref{lem:scpairs} and~\ref{lem:mixing}
the probability of each product set differs from its probability under the uniform distribution by
at most \(q_0^{-1/2}\). Hence replacing \(y\) by a uniform symbol that is independent of \(\hx\)
changes the probability by at most \(|L|^{14}q_0^{-1/2}\le h^{-4500}\), by~\eqref{eq:q0}. After
the replacement the vertical block symbol is \(\hy^{\circ}\). Since \(|L|^7=h^{7c_2}\),
\(c_3=7c_2+5001\) and \(s=O(h\log h)\), the total additive error is at most
\(h^{-4499}+(s+1)h^{-5001}\le h^{-4000}\).
\end{proof}

\subsection{Making the blocks independent}\label{sec:scindependent}

We replace each routing kernel, in order, by a uniform draw independent of
all other choices made so far. At each replacement we are free to change
how the block in question chooses its label. After the last replacement
all block symbols are independent of the constraint. Fixing them and the
randomness of the labeling rules will then give an ordinary labeling.

\begin{definition}[Systems]\label{def:system}
A \emph{kernel} for a block \(i\) assigns to every variable \(v\in V_i\), every exterior of block
\(i\) and every horizontal block symbol a distribution on vertical block symbols. The
\emph{independent kernel} always assigns the uniform distribution. A \emph{local rule} for block
\(i\) is a randomized map that produces a label from a variable \(v\in V_i\), an exterior of block
\(i\) and the two block symbols \(\hx_i,\hy_i\).

In a \emph{\(j\)-system}, \(0\le j\le7\), the first \(j\) blocks use the
independent kernel and the remaining blocks use the routing kernel of \(F\).
Each block has its own local rule. Draw a random constraint \(e\), then
generate the path as in Definition~\ref{def:routed} with these kernels.
Finally apply all seven local rules, using independent random bits, to
obtain labels \(\ell_1,\ldots,\ell_7\). The \emph{success probability} is
the probability that \(e\) accepts this tuple.
\end{definition}

On a routed path the two symbols of a block determine its survivor set,
so the survivor rule is local. We may extend it arbitrarily to block
symbols that encode no variable. By Lemma~\ref{lem:sclocal}, if \(F\)
is a cover of size at most \(|\cR|/1024\), the \(0\)-system with these
rules succeeds with probability at least \(h^{-8}\).

For each variable and exterior, both kernels send a uniform horizontal symbol to a uniform
vertical symbol by Lemma~\ref{lem:scuniform}. As in Corollary~\ref{cor:scstates}, for every \(i\)
the symbols \(\hy_1,\dots,\hy_{i-1},\hx_i,\dots,\hx_7\) are uniform, mutually independent and
independent of the constraint.

Consider block \(j\) in a \((j-1)\)-system (Figure~\ref{fig:scblocks}). Write \(v=v_j\), let \(z\)
be its exterior and set \(\hx=\hx_j\), \(\hy=\hy_j\). The pair \((z,\hx)\) is uniform and
independent of the constraint, and the routing kernel draws \(\hy\) given \(v,z,\hx\).
Conditioning on \(v,z,\hx,\hy\) leaves the following randomness.
\begin{itemize}
\item The constraint \(e\) is a random constraint conditioned on its variable in part \(j\) being \(v\).
\item The earlier horizontal symbols \(\hx_1,\dots,\hx_{j-1}\) remain independent and uniform
because their kernels ignore them. Given \(e,z\) and their own randomness, the earlier rules use
only \(\hx_1,\dots,\hx_j\). Their exteriors exclude \(\hy\).
\item The later kernels use \(e,z,\hy\) and fresh randomness to generate
\(\hy_{j+1},\dots,\hy_7\). The later rules use these data and their own randomness. Their
exteriors exclude \(\hx\).
\end{itemize}
Thus for fixed \(v,z\) we can write the earlier and later labels as
\(\ell_{<}(e,\hx,\zeta)\) and \(\ell_{>}(e,\hy,\zeta)\). Here
\(\zeta\) consists of the earlier horizontal symbols and the random
seeds for the later kernels and the other six local rules. These
seeds and symbols are independent of \(e,v,z,\hx,\hy\). Draw \(e\)
conditionally on \(v_j(e)=v\). For \(\ell\in L\) and arbitrary \(\hx,\hy\),
write
\[
   p_\ell(\hx,\hy)=\Pr_{e,\zeta}\bigl[e\text{ accepts }\bigl(\ell_{<}(e,\hx,\zeta),\,\ell,\,\ell_{>}(e,\hy,\zeta)\bigr)\bigr].
\]
This is the probability of success when block \(j\) outputs \(\ell\). It is defined for all pairs
\((\hx,\hy)\), including pairs that the routing kernel never produces. Since the rule of block
\(j\) uses only \(v,z,\hx,\hy\) and its own randomness, the success probability of the system is
at most the expectation of \(\max_\ell p_\ell(\hx,\hy)\).

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small,>={Stealth[length=5pt]}]
\foreach \i/\lab in {1/1,2/{\cdots},3/{j-1},4/{j},5/{j+1},6/{\cdots},7/7}{
  \draw[black!55] (1.7*\i,0) rectangle (1.7*\i+1.4,1.5);
  \node[black!65] at (1.7*\i+.7,1.75) {block \(\lab\)};
}
\foreach \i in {1,2,3}{
  \node[black!45] at (1.7*\i+.7,1.05) {free \(\hx\)};
  \node at (1.7*\i+.7,.4) {\(\hy\) in \(z\)};
}
\foreach \i in {5,6,7}{
  \node at (1.7*\i+.7,1.05) {\(\hx\) in \(z\)};
  \node[black!45] at (1.7*\i+.7,.4) {routed \(\hy\)};
}
\fill[accent!14] (1.7*4,0) rectangle (1.7*4+1.4,1.5);
\draw[accent,thick] (1.7*4,0) rectangle (1.7*4+1.4,1.5);
\node[accent] at (1.7*4+.7,1.05) {\(\hx\)};
\node[accent] at (1.7*4+.7,.4) {\(\hy\)};
\draw[->,accent,thick,rounded corners=3pt]
  (1.7*4+.25,1.2) -- (6.65,1.2) -- (6.65,2.43) -- (4.1,2.43);
\node[anchor=south] at (1.7*2+.7,2.45) {earlier labels \(\ell_{<}(e,\hx,\zeta)\)};
\draw[->,accent,thick] (1.7*4+1.15,.3) to[bend right=18] (1.7*6+.7,-.75);
\node[anchor=north] at (1.7*6+.7,-.7) {later labels \(\ell_{>}(e,\hy,\zeta)\)};
\end{tikzpicture}
\caption{A \((j-1)\)-system seen from block \(j\), after fixing the exterior \(z\) of block \(j\).
The labels of the earlier blocks depend on the pair \((\hx,\hy)\) of block \(j\) only through
\(\hx\), and the labels of the later blocks only through \(\hy\).}\label{fig:scblocks}
\end{figure}

\begin{lemma}[The first block]\label{lem:scfirst}
For every \(0\)-system there is a \(1\)-system whose success probability is at least as large.
\end{lemma}
\begin{proof}
For \(j=1\) there are no earlier blocks, so \(p_\ell(\hx,\hy)=p_\ell(\hy)\) does not depend on
\(\hx\), and the success probability is at most the expectation of \(\max_\ell p_\ell(\hy_1)\).
Replace the kernel of block \(1\) by the independent kernel and its rule by the rule that outputs
a label maximizing \(p_\ell(\hy_1)\). In both systems \(\hy_1\) is uniform given \(v_1\) and the
exterior, and the later blocks are generated in the same way. Hence the new success probability
equals the expectation of \(\max_\ell p_\ell(\hy_1)\).
\end{proof}

For \(j\ge2\), a maximizing label can depend on both symbols, so Lemma~\ref{lem:scmessage} need
not apply directly. Instead we ask whether two independent runs of the other blocks admit a common
completing label. Property (G2) makes this probability exactly \(\sum_\ell p_\ell^2\).

\begin{lemma}[A later block]\label{lem:sclater}
Let \(2\le j\le7\). For every \((j-1)\)-system with success probability \(p\) there is a
\(j\)-system with success probability at least \((p^2-h^{-4000})/h\).
\end{lemma}
\begin{proof}
Fix \(v\) and \(z\) and use the notation introduced above. Since \(j\ge2\), the earlier labels
include the label of block~\(1\). By property (G2), for fixed \(e\), \(\zeta\), \(\hx\) and
\(\hy\) there is at most one label \(\ell\) for which \(e\) accepts
\((\ell_{<}(e,\hx,\zeta),\ell,\ell_{>}(e,\hy,\zeta))\). Consequently
\begin{equation}\label{eq:sumpl}
   \sum_{\ell\in L}p_\ell(\hx,\hy)\ \le\ 1\qquad\text{for all }\hx,\hy .
\end{equation}
Let \((e,\zeta)\) and \((e',\zeta')\) be two independent copies of the pair \((e,\zeta)\), and let
\(B\) be the event that some label \(\ell\) is accepted in both copies, that is, \(e\) accepts
\((\ell_{<}(e,\hx,\zeta),\ell,\ell_{>}(e,\hy,\zeta))\) and \(e'\) accepts the corresponding tuple
of the second copy. For different labels these events are disjoint, so \(B\) has probability
\[
   \eta(\hx,\hy)=\sum_{\ell\in L}p_\ell(\hx,\hy)^2 .
\]
We have \(\max_\ell p_\ell^2\le\eta\le\max_\ell p_\ell\), the second inequality by~\eqref{eq:sumpl}.

For fixed \((e,\zeta)\) and \((e',\zeta')\), the event \(B\) depends on \(\hx\) only through the
two tuples of earlier labels \(\ell_{<}(e,\hx,\zeta)\) and \(\ell_{<}(e',\hx,\zeta')\). Together
they take at most \(|L|^{12}\) values. Lemma~\ref{lem:scmessage} therefore applies to \(B\), and
after averaging over the two copies it gives
\[
   \E\,\eta(\hx,\hy)\ \le\ h\cdot\E\,\eta(\hx,\hy^{\circ})+h^{-4000},
\]
where \(\hy\) is drawn from the routing kernel and \(\hy^{\circ}\) is uniform and independent of \(\hx\).

Replace the kernel of block \(j\) by the independent kernel and its rule by one maximizing
\(p_\ell(\hx_j,\hy_j)\). Given \(v,z\), the new pair has law \((\hx,\hy^{\circ})\), and the
conditional laws of the other labels are still given by \(\ell_{<},\ell_{>}\). Thus the new
success probability is \(\E\max_\ell p_\ell(\hx,\hy^{\circ})\). Averaging also over \(v,z\) and
using Cauchy--Schwarz gives
\[
   \begin{aligned}
   p^2&\le \E\max_\ell p_\ell(\hx,\hy)^2\le \E\,\eta(\hx,\hy)\\
      &\le h\cdot\E\,\eta(\hx,\hy^{\circ})+h^{-4000}
       \le h\cdot\E\max_\ell p_\ell(\hx,\hy^{\circ})+h^{-4000}.
   \end{aligned}
\]
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:scsound}]
Let \(F\) be a cover with \(|F|\le|\cR|/1024\). By Lemma~\ref{lem:sclocal} there is a \(0\)-system
with success probability at least \(h^{-8}\), and by Lemma~\ref{lem:scfirst} a \(1\)-system with
the same bound. If a \((j-1)\)-system has success probability at least \(h^{-i}\) with
\(i\le320\), Lemma~\ref{lem:sclater} gives a \(j\)-system with success probability at least
\((h^{-2i}-h^{-4000})/h\ge h^{-2i-2}\). Starting from \(i=8\), six applications give the exponents
\(18,38,78,158,318,638\), so there is a \(7\)-system with success probability at least
\(h^{-638}\).

In a \(7\)-system, sample the fourteen symbols and the random seeds of
the local rules once, to be used for every constraint. They are independent
of the constraint. By averaging, some realization succeeds on constraints
of total probability at least \(h^{-638}\). With these choices fixed, the
rule in part \(i\) is a function of \(v_i\) alone, giving the required
labeling.
\end{proof}

\subsection{Proof of Theorem~\ref{thm:setcover}}\label{sec:scproof}

Given a \SAT{} formula \(\varphi\), the reduction computes \(\cG_\varphi\) and the instance
\((P,\cR)\) of Definition~\ref{def:scinstance}. If \(\varphi\) is satisfiable, the game has value
one, and Lemma~\ref{lem:sccomplete} gives \(\opt\le|\cR|/h\). If \(\varphi\) is not satisfiable,
the value is at most \(h^{-3000}<h^{-638}\) by Lemma~\ref{lem:scgame}, and Lemma~\ref{lem:scsound}
gives \(\opt>|\cR|/1024\).

Each path has seven pairs of block symbols. Each symbol consists of two elements of \(\mathbb K\)
and \(s\) bits. Since \(s=O(h\log h)=O(\log|\varphi|)\), \(\binom{s}{\nused}\le2^s\) and
\(|L|=h^{O(1)}\), the choice in~\eqref{eq:q0} makes \(q_0\) polynomial in \(|\varphi|\). Thus
there are \(|\varphi|^{O(1)}\) paths with \(O(\log|\varphi|)\)-bit coordinates. We can enumerate
them and compute \(P\) and \(\cR\) in polynomial time by forming survivor sets and checking all
\(|L|^7\) tuples.

We will also need a size bound that survives deletion of empty rectangles.
In fact \(|P|\ge2^s\). Fix a constraint and, in each block, a coarse pair
encoding the corresponding variable and a layout. In the first block
make the first test active and equal to \((0,0)\). This is possible since
the first move permutes the states and some state carries this test.
No label survives in the first block, so the path contributes a point to
\(P\) regardless of the other fine words. Varying \(\bx_2\) alone gives
\(2^s\) distinct points.

Consequently \(\log |P|=\Theta(\log n)=\Theta(h\log h)\), and
\(\log n/\log\log n\le c_5h\) for an absolute constant \(c_5\). An
approximation within \(\log n/(1024\,c_5\log\log n)\le h/1024\)
would return a cover of size at most \(|\cR|/1024\) exactly for
satisfiable formulas. Each point lies in at most \(7\nall=O(\log n)\)
rectangles. \qed

\section{Domination in rectangle intersection graphs}\label{sec:separated}

To turn the points into vertices we replace them by small squares. The
neighbors of each square will form a clique. We also want the graph
induced by the original rectangles to be perfect. This requires a little
care when we pass from half-open to closed intervals, as two disjoint
dyadic intervals may have a common endpoint.

For a binary word \(w\), define a closed interval \(I'(w)\) of length \(3^{-|w|}\). Start with the
unit interval for the empty word. If \(I'(w)=[\tau,\tau+3\zeta]\), set
\[
   I'(w0)=\bigl[\tau+\tfrac14\zeta,\ \tau+\tfrac54\zeta\bigr],\qquad
   I'(w1)=\bigl[\tau+\tfrac74\zeta,\ \tau+\tfrac{11}4\zeta\bigr].
\]
The children lie strictly inside their parent and leave an open gap between them. Thus
\(I'(w)\subseteq I'(w')\) precisely when \(w'\) is a prefix of \(w\), and intervals for
incomparable words are disjoint. The gap of \(w\) meets \(I'(w')\) only if \(w'\) is a prefix of
\(w\).

Consider a dyadic instance \((P,\cR)\) of equal area, with no empty rectangles. Let \(D\) be the
common sum of the two prefix lengths. Keep the first \(D\) bits of each point coordinate, using a
terminating expansion when possible. Append to both addresses a fixed-length binary index of the
point, distinct for different points. In the separated instance \((P',\cR')\), a point with
resulting addresses \((s,t)\) has coordinates at the midpoints of \(I'(s)\) and \(I'(t)\). A
rectangle with prefixes \((w_{\hor},w_{\ver})\) becomes \(I'(w_{\hor})\times I'(w_{\ver})\). This
preserves incidences, gives distinct coordinates on each axis, keeps points off rectangle
boundaries and uses \(O(D+\log(|P|+1))\) bits per coordinate.

For \(R,R'\in\cR'\), write \(R\preceq R'\) if the horizontal projection of \(R\) is contained in
that of \(R'\) and the vertical projection of \(R\) contains that of \(R'\).

\begin{lemma}\label{lem:separated}
The order on a separated instance has the following properties.
\begin{enumerate}
\item[(i)] Two rectangles intersect if and only if they are comparable in \(\preceq\).
\item[(ii)] If \(R\preceq R''\), then the rectangles \(R'\) with \(R\preceq R'\preceq R''\) form a
chain, and each of them contains every point of \(R\cap R''\).
\item[(iii)] A chain has at most \(D+1\) elements.
\end{enumerate}
\end{lemma}
\begin{proof}
If two rectangles intersect, their horizontal projections intersect and are therefore nested, and
so are their vertical projections. The prefix lengths have the same sum for both rectangles, so
the rectangle with the longer horizontal prefix has the shorter vertical prefix, which means that
the rectangles are comparable. Conversely, if \(R\preceq R'\), then the product of the horizontal
projection of \(R\) and the vertical projection of \(R'\) lies in both. This proves (i). In (ii),
every \(R'\) contains the product of the horizontal projection of \(R\) and the vertical
projection of \(R''\), which is \(R\cap R''\). In particular these rectangles intersect pairwise
and form a chain by (i). For (iii), the horizontal prefix lengths in a chain are distinct numbers
between \(0\) and \(D\).
\end{proof}

We now represent each point by a small square. Choose a positive rational \(\delta\) less than one
quarter of the minimum positive separation between point or side coordinates on either axis. For
every point \(p\in P'\) let \(Q_p\) be the square with center \(p\) and side length \(2\delta\).
The squares are pairwise disjoint, and \(Q_p\) intersects exactly the rectangles of \(\cR'\) that
contain \(p\).

\begin{lemma}[Domination and covering]\label{lem:domcover}
Let \(G\) be a graph whose vertices are divided into \emph{choices} and \emph{clients} such that
the clients are pairwise non-adjacent, the neighbors of every client form a nonempty clique, and
every choice is adjacent to some client. Then the minimum size of a dominating set of \(G\) equals
the minimum number of choices such that every client is adjacent to one of them.
\end{lemma}
\begin{proof}
Suppose every client has a neighbor in a set \(S\) of choices. Each choice outside \(S\) shares a
client with a choice in \(S\), so the clique condition implies that \(S\) dominates the graph.
Conversely, replace each client in a dominating set by any of its neighbors. Since the clients are
independent, every client now has a selected neighbor.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:domination}]
Start with the instance from Section~\ref{sec:scproof}. Discard the
rectangles containing no point, separate the remaining rectangles, and
add the squares \(Q_p\). Let \(G\) be the intersection graph, taking
the rectangles as choices and the squares as clients. All neighbors of
\(Q_p\) contain \(p\), so they form a clique. By Lemma~\ref{lem:domcover},
the domination number of \(G\) equals the original cover optimum, and
we can turn any dominating set into a cover of at most the same size.

Consider an arbitrary induced subgraph \(H\) of \(G\) with clique number
\(\omega\). Its rectangles induce a comparability graph by
Lemma~\ref{lem:separated}(i). Color each rectangle by the length of a
longest chain of rectangles of \(H\) ending at it. Comparable rectangles
get different colors, and each chain has size at most \(\omega\).
Each square in \(H\) has at most \(\omega-1\) neighbors, all rectangles,
so we can color it with one of these \(\omega\) colors. Thus \(G\) is
perfect. A clique contains at most one square and, by
Lemma~\ref{lem:separated}(iii), at most \(D+1\) rectangles.

Write \(N=|V(G)|\) and let \(n\) be the bit length of the original instance.
Then \(|P|\le N\le n\). By Section~\ref{sec:scproof},
\(\log N=\Theta(\log n)\), and the prefix length sum satisfies
\(D=O(\log n)=O(\log N)\). This proves the clique bound and transfers
the approximation lower bound to graphs on \(N\) vertices.
\end{proof}

\section{Integrality gaps for two hierarchies}\label{sec:hierarchy}

For the integrality gaps we can dispense with the game. Take binary
paths of length \(d\) and let every step that changes a bit define a
rectangle. We will choose a sparse set of paths whose points require
\(\Omega(d2^d)\) rectangles to cover. For small sets of variables,
however, we can give consistent distributions corresponding to a
budget of only \(O_\eta(2^d)\) rectangles. To impose this budget exactly,
we partition the rectangles into groups and prescribe the number chosen
from each group. For consistency and positivity we adapt the method of
Kothari, Mori, O'Donnell and Witmer~\cite{KMOW}.

\subsection{The two hierarchies}\label{sec:hierdefs}

Let \((P,\cR)\) be an instance of rectangle set cover and let \(b\) be an integer. We consider the system
\begin{equation}\label{eq:system}
   z_R^2=z_R,\quad 0\le z_R\le1\quad(R\in\cR),\qquad \sum_{R\ni p}z_R\ge1\quad(p\in P),\qquad \sum_{R\in\cR}z_R=b
\end{equation}
in real variables \(z_R\). Its solutions indicate covers of size exactly \(b\). The
Sherali--Adams~\cite{SA} and sum-of-squares~\cite{Lass} hierarchies relax this requirement by
asking for a linear functional \(\pE\) that satisfies certain properties of expectation on
low-degree polynomials. We call \(z_R\) and \(1-z_R\) \emph{literals}. The \emph{inequality
polynomials} \(g\) are the literals and the polynomials \(\sum_{R\ni p}z_R-1\) for \(p\in P\).

\begin{definition}\label{def:hierarchies}
Let \(j\ge1\). A linear functional \(\pE\) on the polynomials of degree at most \(j+1\) is a
\emph{Sherali--Adams solution of~\eqref{eq:system} with \(j\) rounds} if \(\pE[1]=1\) and, for
every product \(\Lambda\) of at most \(j\) literals, every inequality polynomial \(g\), every
\(R\in\cR\) and every polynomial \(f\) of degree at most \(j-1\),
\[
  \pE[\Lambda]\ge0,\qquad \pE[g\,\Lambda]\ge0,\qquad \pE\Bigl[\Bigl(\sum_{R'\in\cR}z_{R'}-b\Bigr)\Lambda\Bigr]=0,\qquad \pE[(z_R^2-z_R)f]=0 .
\]
A linear functional \(\pE\) on the polynomials of degree at most \(j\) is a \emph{sum-of-squares
solution of~\eqref{eq:system} of degree \(j\)} if \(\pE[1]=1\) and
\[
  \pE[f^2]\ge0,\qquad \pE[g\,f^2]\ge0,\qquad \pE\Bigl[\Bigl(\sum_{R'\in\cR}z_{R'}-b\Bigr)f\Bigr]=0,\qquad \pE[(z_R^2-z_R)f]=0
\]
for every inequality polynomial \(g\), every \(R\in\cR\) and every polynomial \(f\) for which the
expression inside the respective brackets has degree at most \(j\). We call~\eqref{eq:system}
\emph{feasible} at the specified number of rounds or degree if the corresponding functional
exists. By restriction, feasibility persists at every smaller number of rounds or degree.
\end{definition}

\subsection{Binary paths, segments and components}\label{sec:hierpaths}

Fix \(0<\eta<1/2\) and put
\[
   \gamma=\eta/32,\qquad k=\lceil64/\gamma^2\rceil,\qquad \eps=1/(100k),\qquad \delta=\eps/128 .
\]
Let \(d\) be a sufficiently large multiple of \(4k\). We take binary
paths \((x,y)\in\{0,1\}^d\times\{0,1\}^d\) with \(d\) blocks and no fine
positions. In this section we call the blocks \emph{positions} and use
\(s=d/k\) for the length of a segment.

A \emph{flip} is a position \(j\) with \(x_j\ne y_j\).
The family \(\cR\) consists of all steps at flips. Each such step fixes \(y_1,\dots,y_j\) and
\(x_j,\dots,x_d\) with \(y_j=1-x_j\), so there are \(2^d\) rectangles at each position and
\[
   |\cR|=d\,2^d .
\]
The rectangles of \(\cR\) that contain the point of a path are its steps at its flips.

Partition the positions into \(k\) consecutive \emph{segments} of length \(s\). A path is
\emph{eligible} if it has at least \(s/4\) flips per segment. In segment \(i\), all steps read the
same exterior symbols \(y_1,\dots,y_{(i-1)s}\) and \(x_{is+1},\dots,x_d\). A \emph{component}
\((i,w)\) specifies a segment and a word \(w\in\{0,1\}^{d-s}\) giving these symbols. Every
rectangle belongs to the unique component determined by its view. There are \(k\,2^{d-s}\)
components, each with \(2^s\) rectangles per position of its segment.

View the components as vertices of a hypergraph. Each path gives an
edge joining its \(k\) components, one per segment
(Figure~\ref{fig:components}). Different paths count as different edges,
even if they join the same components. For a set \(A\) of paths, write
\(V(A)\) for the union of its edges and \(\partial A\) for its
\emph{leaves}, the components on exactly one path of \(A\). We call
\[
   \exc(A)=k\,|A|-|V(A)|
\]
the \emph{excess} of \(A\). It counts repetitions of components beyond their first occurrence.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=.95cm,y=.8cm,font=\small]
\begin{scope}
\foreach \j in {5,...,8}{\fill[ink!28] (\j-1,1) rectangle (\j,2);}
\foreach \j in {1,2}{\fill[ink!28] (\j-1,0) rectangle (\j,1);}
\foreach \j in {3,4}{\fill[black!8] (\j-1,0) rectangle (\j,2);}
\draw[black!45,step=1] (0,0) grid (8,2);
\foreach \j in {1,...,8}{\node at (\j-.5,1.5) {\(x_\j\)};\node at (\j-.5,.5) {\(y_\j\)};}
\foreach \i in {0,2,4,6,8}{\draw[black,thick] (\i,-.12) -- (\i,2.12);}
\foreach \i in {1,...,4}{\node at (2*\i-1,2.45) {segment \i};}
\node[anchor=north] at (4,-.3) {a path and its component in segment 2 (dark)};
\end{scope}
\begin{scope}[shift={(10.6,0)}]
\node[anchor=east] at (-.35,2.75) {segment};
\foreach \c in {1,2,3,4}{\node at (1.4*\c-1.4,2.75) {\c};}
\draw[accent,thick] (0,2) -- (1.4,2) -- (2.8,1) -- (4.2,2);
\draw[ink,thick] (0,1) -- (1.4,1) -- (2.8,1) -- (4.2,1);
\draw[warm,thick] (0,0) -- (1.4,1) -- (2.8,0) -- (4.2,0);
\foreach \c/\r in {1/1,2/1}{\fill[black] (1.4*\c,\r) circle (.1);}
\foreach \c/\r in {0/0,0/1,0/2,1/2,2/0,3/0,3/1,3/2}{\draw[black,thick,fill=white] (1.4*\c,\r) circle (.1);}
\node[anchor=north] at (2.1,-.3) {hollow vertices are leaves};
\end{scope}
\end{tikzpicture}
\caption{On the left, both steps in segment~2 read \(y_1,y_2\) and \(x_5,\dots,x_8\) (shaded).
These six symbols specify the component in that segment. On the right, three paths form a family
\(A\) with \(|V(A)|=10\), \(|\partial A|=8\) and \(\exc(A)=2\).}\label{fig:components}
\end{figure}

\subsection{Sparse families of paths}\label{sec:sparse}

Two properties of small sets of paths will be useful. For consistency of
the local distributions we need many leaves. To prove positivity, we need
a stronger bound on the excess, but only for smaller sets. Put
\[
   \nexc=\bigl\lfloor2^{(1/2-\eta/2)d}\bigr\rfloor,\qquad \nleaf=\bigl\lfloor2^{(1-\eta/2)d}\bigr\rfloor .
\]

\begin{definition}[Sparse family]\label{def:sparse}
A set \(E\) of eligible paths is \emph{sparse} if it has the following properties.
\begin{enumerate}
\item[(S1)] Every \(F\subseteq\cR\) with \(|F|\le\delta|\cR|\) misses the point of some path of \(E\).
\item[(S2)] \(|E|\le2^{(1+2\eps)d}\).
\item[(S3)] Every nonempty \(A\subseteq E\) with \(|A|\le\nexc\) satisfies \(\exc(A)<(k-1)|A|/2\).
\item[(S4)] Every nonempty \(A\subseteq E\) with \(|A|\le\nleaf\) satisfies \(|\partial A|\ge\gamma|A|\).
\end{enumerate}
\end{definition}

\begin{lemma}\label{lem:sparse}
For all sufficiently large \(d\) that are multiples of \(4k\), a sparse set of paths exists.
\end{lemma}

We will sample eligible paths and delete some to control how many components two paths can share.
To retain (S1) after deletion, we first show that small families of rectangles miss many eligible
paths.

\begin{claim}[Small families miss many paths]\label{cl:missmany}
Every \(F\subseteq\cR\) with \(|F|\le\delta|\cR|\) misses the points
of at least \(2^{(2-\eps/4)d-1}\) eligible paths.
\end{claim}
\begin{proof}
Draw \(x\in\{0,1\}^d\) uniformly. For \(j=1,\dots,d\), inspect both flip steps with prefix
\(y_1,\dots,y_{j-1}\) and suffix \(x_{j+1},\dots,x_d\), corresponding to \((x_j,y_j)=(0,1)\) and
\((1,0)\). Call \(j\) \emph{blocked} if either step belongs to \(F\). Toss a fresh fair coin at
every position, including blocked positions. Set \(y_j=1-x_j\) if the coin shows heads and \(j\)
is unblocked, and \(y_j=x_j\) otherwise. Every flip avoids \(F\), so \(F\) misses the point of
this path.

As in Lemma~\ref{lem:scuniform}, the string \(y_1,\dots,y_{j-1},x_j,\dots,x_d\) remains uniform
because the decision to flip is independent of the current bit given the others. The probability
of blocking \(j\) is thus at most twice the fraction of its rectangles in \(F\). The expected
number of blocked positions is at most \(2|F|/2^d\le2\delta d\). By Markov's inequality, at most
\(\eps d/4\) positions are blocked with probability at least \(1-8\delta/\eps=15/16\). By a
Chernoff bound, every segment has at least \(s/3\) heads with probability at least
\(1-k\,e^{-\Omega(s)}\). Together the events give at least \(s/3-\eps d/4>s/4\) flips per segment,
since \(\eps d/4=s/400\).

For large \(d\) both events occur together with probability at least \(1/2\).
A path in the support with \(i\) blocked positions fixes the initial word
and all \(d-i\) coins at unblocked positions. Its probability is therefore
\(2^{-d}2^{-(d-i)}\). For paths arising on these events this is at most
\(2^{-2d+\eps d/4}\), so \(F\) misses the points of at least
\(\frac12\,2^{2d-\eps d/4}\) eligible paths.
\end{proof}

Include each eligible path independently in \(E_0\) with probability \(2^{-(1-\eps)d}\). Delete
both paths of any pair sharing components in two segments \(i,i'\) with \(i'\ge i+2\). In the
remaining set \(E\), two paths can share at most two components, and these must be in consecutive
segments.

\begin{claim}\label{cl:s1s2}
With probability tending to one as \(d\to\infty\), the set \(E\) has properties \textup{(S1)} and
\textup{(S2)}.
\end{claim}
\begin{proof}
The expected size of \(E_0\) is at most \(4^d\cdot2^{-(1-\eps)d}=2^{(1+\eps)d}\), so (S2) fails
with probability at most \(2^{-\eps d}\) by Markov's inequality.

For (S1), fix a family \(F\) of at most \(\delta|\cR|\) rectangles. By Claim~\ref{cl:missmany} the
number of paths of \(E_0\) that \(F\) misses has expectation at least \(2^{(1+3\eps/4)d-1}\), and
by Chernoff's bound it is smaller than half of this with probability at most
\(\exp(-2^{(1+3\eps/4)d-4})\). There are at most \(2^{|\cR|}=2^{d2^d}\) families \(F\), so with
probability tending to one every such family misses at least \(2^{(1+3\eps/4)d-2}\) paths of
\(E_0\).

For the deletion bound, two paths sharing components in segments \(i\) and \(i'\ge i+2\) agree on
\(x_{is+1},\dots,x_d\) and \(y_1,\dots,y_{(i'-1)s}\), hence on at least \(d+s\) of their \(2d\)
symbols. There are at most \(k^2\,2^{3d-s}\) such ordered pairs of distinct paths. Their expected
number in \(E_0\) is at most
\[
   k^2\,2^{3d-s}\cdot2^{-2(1-\eps)d}=k^2\,2^{d-s+2\eps d}=k^2\,2^{d-49s/50}.
\]
By Markov's inequality, with probability tending to one fewer than \(2^d\) paths are deleted, and
then every family of at most \(\delta|\cR|\) rectangles still misses a path of \(E\).
\end{proof}

To prove (S3) and (S4) we count violating families by encoding their paths in a suitable order.
The following observation bounds the cost of encoding a path once we know two of its components.

\begin{claim}[Describing a path]\label{cl:describe}
Given the components of a path \(e\) in segments \(i\le i'\), the path is determined by
\(d-(i'-i-1)s\) additional bits.
\end{claim}
\begin{proof}
The two components determine \(x_{is+1},\dots,x_d\) and \(y_1,\dots,y_{(i'-1)s}\). This leaves
\(is\) bits of \(x\) and \(d-(i'-1)s\) bits of \(y\).
\end{proof}

\begin{claim}\label{cl:s3}
With probability tending to one as \(d\to\infty\), the set \(E\) has property \textup{(S3)}.
\end{claim}
\begin{proof}
Call a nonempty family \(A\) \emph{dense} if \(\exc(A)\ge(k-1)|A|/2\). Failure of (S3) gives an
inclusion-minimal dense family of size at most \(\nexc\) in \(E\). We bound the expected number of
such families in \(E_0\) in which no pair shares more than two components.

Fix such a family \(A\) of size \(j\ge2\). Removing a path \(e\) decreases the excess by the
number of components it shares with other paths of \(A\). By minimality this decrease exceeds
\((k-1)/2\). Since \(e\) shares at most two components with any single path, it has at least
\((k-1)/4\) \emph{partners}, paths in \(A\) sharing a component with \(e\).

Order \(A\) uniformly at random. A path is \emph{exposed} if no partner precedes it, an event of
probability at most \(4/(k-1)\). By Markov's inequality at least half the \(j!\) orders have at
most \(8j/(k-1)\) exposed paths.

Fix such an order. An exposed path costs \(2d\) bits. For each other path \(e\), let \(t_e\) count
its components shared with preceding paths, and let \(i\le i'\) be the first and last segments
where this happens. Specify the two segment indices and, for each, a preceding path sharing that
component. There are at most \((jk)^2\) choices. These data tell the
decoder exactly how many further bits to read, namely \(d-(i'-i-1)s\)
by Claim~\ref{cl:describe}. Since \(i'-i+1\ge t_e\), this is at most
\(d+2s-t_es\).

Put \(t_e=0\) on exposed paths, so that \(\sum_e t_e=\exc(A)\ge(k-1)j/2\).
With one bit per path to mark exposure, the total cost is at most
\[
\begin{aligned}
  B&=j\bigl(1+2\log(jk)+d+2s\bigr)
       -s(k-1)j/2+8jd/(k-1)\\
   &=j\Bigl(\frac d2+\frac{5s}{2}+\frac{8d}{k-1}+2\log(jk)+1\Bigr).
\end{aligned}
\]
Here a choice among \(a\) alternatives costs \(\log a\), without rounding.
Indeed, choosing uniformly at each step of the decoding tree gives each
valid description probability at least \(2^{-B}\). Each description
determines the ordered paths, and each family gives at least \(j!/2\)
distinct descriptions. Dividing \(2^B\) by \(j!/2\ge2^{j\log j-2j}\)
bounds the number of families of size \(j\) by \(2^{j\zeta}\), where
\[
   \zeta=\Bigl(\frac12+\frac5{2k}+\frac8{k-1}\Bigr)d+\log j+2\log k+3 .
\]
Each of them is contained in \(E_0\) with probability \(2^{-(1-\eps)dj}\). For \(j\le\nexc\) we
have \(\log j\le(1/2-\eta/2)d\), and \(5/(2k)+8/(k-1)+\eps<\eta/8\) by the choice of \(k\). Hence
for large \(d\) the expected number of such sets of size \(j\) in \(E_0\) is at most \(2^{-\eta
dj/4}\), and the sum over all \(j\ge2\) tends to zero.
\end{proof}

\begin{claim}\label{cl:s4}
With probability tending to one as \(d\to\infty\), the set \(E\) has property \textup{(S4)}.
\end{claim}
\begin{proof}
We bound the expected number of sets \(A\subseteq E_0\) with \(1\le|A|\le\nleaf\) and \(|\partial
A|<\gamma|A|\) in which any two paths share at most two components. Let \(A\) be such a set and
\(j=|A|\).

Fewer than \(\gamma j\) paths of \(A\) contain a leaf. Each remaining path \(e\) shares every
component with some other path. Its \emph{early partners} are paths sharing a component with \(e\)
in the first \(\lceil\gamma k\rceil\) segments. Since no pair shares more than two components,
\(e\) has at least \(\gamma k/2\) early partners. The same bound holds for its \emph{late
partners}, defined using the last \(\lceil\gamma k\rceil\) segments.

In a uniform random order of \(A\), call a path \emph{exposed} if it contains a leaf, has no
preceding early partner or has no preceding late partner. The expected number of exposed paths is
at most \(\gamma j+4j/(\gamma k)\le\frac{17}{16}\gamma j\). Thus at least half the orders have at
most \(3\gamma j\) exposed paths.

Encode every exposed path by its \(2d\) bits. For every other path, specify a preceding early
partner and a preceding late partner, each with a corresponding segment index.
Claim~\ref{cl:describe} then requires at most \(2\lceil\gamma k\rceil s\le(2\gamma+2/k)d\) further
bits. Including one bit per path to mark exposure, the total cost is at most
\[
   j\bigl((8\gamma+2/k)d+2\log(jk)+1\bigr).
\]
As in the proof of Claim~\ref{cl:s3}, the number of sets \(A\) of size \(j\) is at most
\(2^{j\zeta}\) with \(\zeta=(8\gamma+2/k)d+\log j+2\log k+3\). For \(j\le\nleaf\) we have \(\log
j\le(1-\eta/2)d\), and \(8\gamma+2/k+\eps<3\eta/8\). Hence for large \(d\) the expected number of
such sets of size \(j\) in \(E_0\) is at most \(2^{-\eta dj/8}\), and the sum over all \(j\ge1\)
tends to zero.
\end{proof}

The three events of Claims~\ref{cl:s1s2}, \ref{cl:s3} and~\ref{cl:s4}
hold simultaneously with probability tending to one. This proves
Lemma~\ref{lem:sparse}. Fix such a set \(E\), and take \(P\) to be the
set of its points. We use the terms \emph{edge} and \emph{path} interchangeably
for elements of \(E\).

\subsection{Local distributions}\label{sec:local}

In each component we select all rectangles at three positions of its
segment. This fixes the total number of selected rectangles. To cover a
single edge we correlate the choices in its \(k\) components, preserving
the joint law on every proper subset. We then combine these correlations
on small families of edges.

A \emph{symbol} is a three-element subset of \([s]\). An \emph{assignment} \(\omega\) gives each
component \(v\) a symbol \(\omega_v\). Under the \emph{prior}, these symbols are independent and
uniform. Let \(z_R(\omega)\) indicate that the position of \(R\) within its segment belongs to the
symbol of its component. Each component contributes \(3\cdot2^s\) rectangles, so every assignment
satisfies
\begin{equation}\label{eq:budget}
   \sum_{R\in\cR}z_R(\omega)=k\,2^{d-s}\cdot3\cdot2^s=3k\,2^d\ =:\ b .
\end{equation}

For an edge \(e\) and a component \(v\in e\), the symbol \(\omega_v\) \emph{hits} \(e\) if it
contains a flip of \(e\) in the segment of \(v\). In that case the corresponding step covers the
point of \(e\). Otherwise \(\omega_v\) \emph{misses} \(e\). Let \(p_{e,v}\) be the probability
that a uniform symbol misses \(e\). Eligibility gives \(p_{e,v}\le(3/4)^3<1/2\). Define
\[
 \varphi_{e,v}(\omega_v)=
 \begin{cases}
  1 & \text{if }\omega_v\text{ misses }e,\\
  -p_{e,v}/(1-p_{e,v}) & \text{if }\omega_v\text{ hits }e,
 \end{cases}
 \qquad\qquad
 \psi_e(\omega)=-\prod_{v\in e}\varphi_{e,v}(\omega_v).
\]
Since \(|\varphi_{e,v}|\le1\), with strict inequality at a hit, the factor \(1+\psi_e\) is
nonnegative and vanishes exactly when all components miss \(e\). Moreover, \(\varphi_{e,v}\) has
mean zero under a uniform symbol, so
\begin{equation}\label{eq:zero}
   \E_{\omega_v}\,\psi_e(\omega)=0\qquad\text{for every }v\in e\text{ and all values of the other symbols.}
\end{equation}

Weighting the prior by \(1+\psi_e\) therefore covers \(e\) and
preserves every proper marginal on \(e\). To handle several edges, consider
a product of such factors and expand it. A term \(\prod_{e\in A}\psi_e\)
can affect the marginal on a set \(T\) only if every leaf of \(A\)
lies in \(T\), by~\eqref{eq:zero}. This explains why the next definition
includes some edges extending beyond \(T\).

\begin{definition}\label{def:closure}
Let \(T\) be a set of at most \(\gamma\nleaf/4\) components. Its \emph{closure} \(\cl(T)\) is the
union of all sets \(A\subseteq E\) with \(|A|\le\nleaf\) and \(\partial A\subseteq T\).
\end{definition}

\begin{lemma}[Closure]\label{lem:closure}
Let \(T\) be a set of at most \(\gamma\nleaf/4\) components. Then \(\partial\cl(T)\subseteq T\)
and \(|\cl(T)|\le|T|/\gamma\).
\end{lemma}
\begin{proof}
Let \(A\) and \(A'\) be two sets as in Definition~\ref{def:closure}. By (S4), each has at most
\(|T|/\gamma\le\nleaf/4\) elements. A leaf of \(A\cup A'\) lies on exactly one path of the union,
hence it is a leaf of \(A\) or of \(A'\), and so it belongs to \(T\). Thus \(A\cup A'\) is again a
set as in Definition~\ref{def:closure}. Since \(E\) is finite, \(\cl(T)\) is itself such a set,
and (S4) bounds its size.
\end{proof}

The definition also shows that \(\cl(T')\subseteq\cl(T)\) for \(T'\subseteq T\), and that every
edge all of whose components lie in \(T\) belongs to \(\cl(T)\).

\begin{definition}[Local distribution]\label{def:localdist}
Let \(T\) be a set of at most \(\gamma\nleaf/4\) components. Let \(\hat\mu_T\) be the measure on
assignments that has density \(\prod_{e\in\cl(T)}(1+\psi_e)\) with respect to the prior. The
\emph{local distribution} \(\mu_T\) is the marginal of \(\hat\mu_T\) on the symbols of \(T\).
\end{definition}

\begin{lemma}[Consistency]\label{lem:consistent}
For every set \(T\) of at most \(\gamma\nleaf/4\) components, \(\mu_T\) is a probability
distribution, and for every \(T'\subseteq T\) the marginal of \(\mu_T\) on the symbols of \(T'\)
is \(\mu_{T'}\).
\end{lemma}
\begin{proof}
Fix \(T'\subseteq T\). The density of the marginal on \(T'\), relative
to the prior on \(T'\), is
\[
   \sum_{A\subseteq\cl(T)}
      \E\Bigl[\prod_{e\in A}\psi_e\,\Big|\,\omega_{T'}\Bigr],
\]
with expectation under the prior. If \(A\) has a leaf \(v\notin T'\),
the symbol \(\omega_v\) occurs in only one factor, so the term vanishes
by~\eqref{eq:zero}. In all remaining terms \(\partial A\subseteq T'\)
and \(|A|\le|\cl(T)|\le\nleaf\) by Lemma~\ref{lem:closure}.
Thus \(A\subseteq\cl(T')\). Since \(\cl(T')\subseteq\cl(T)\), replacing
\(\cl(T)\) in the sum by \(\cl(T')\) leaves the density unchanged.
This is precisely the density of \(\mu_{T'}\).

For \(T'=\emptyset\), property (S4) leaves just the term \(A=\emptyset\),
which equals one. The measures are therefore normalized, and every
factor \(1+\psi_e\) is nonnegative.
\end{proof}

\begin{lemma}[Edges are covered]\label{lem:edgecovered}
Let \(T\) be a set of at most \(\gamma\nleaf/4\) components that contains all components of an
edge \(e\). Then with probability one under \(\mu_T\), some component of \(e\) hits \(e\).
\end{lemma}
\begin{proof}
The edge \(e\) belongs to \(\cl(T)\), so the density of \(\hat\mu_T\) contains the factor
\(1+\psi_e\), which vanishes when all components of \(e\) miss \(e\).
\end{proof}

For a monomial \(f_0\) in the rectangle variables \(z_R\), let \(T(f_0)\) be the components of its
rectangles. Since \(|T(f_0)|\le\deg f_0\), we can define a linear functional on polynomials
\(f=\sum_{f_0} a_{f_0}f_0\) of degree at most \(\gamma\nleaf/4\) by
\[
   \pE[f]=\sum_{f_0}a_{f_0}\E_{\mu_{T(f_0)}}\bigl[f_0(z(\omega))\bigr].
\]
By Lemma~\ref{lem:consistent}, any larger set of at most \(\gamma\nleaf/4\) components can replace
\(T(f_0)\). If such a set contains the components of all monomials of \(f\), one local
distribution suffices to evaluate \(\pE[f]\).

\begin{lemma}[Sherali--Adams]\label{lem:sa}
Let \(\rsa=\lfloor\gamma\nleaf/4\rfloor-k\). The functional \(\pE\) is a Sherali--Adams solution
of~\eqref{eq:system} with \(\rsa\) rounds for the instance \((P,\cR)\) and the integer \(b\)
of~\eqref{eq:budget}.
\end{lemma}
\begin{proof}
Let \(\Lambda\) be a product of at most \(\rsa\) literals and \(T\) the components of its
rectangles. Under \(\mu_T\), the product \(\Lambda(z(\omega))\) takes values in \(\{0,1\}\), so
\(\pE[\Lambda]\ge0\). The same holds for \(z_R\Lambda\) and \((1-z_R)\Lambda\), which use at most
one further component. For the point \(p\) of an edge \(e\), the polynomial \((\sum_{R\ni
p}z_R-1)\Lambda\) uses only \(T\cup e\), of size at most \(\rsa+k\). Under \(\mu_{T\cup e}\), some
component of \(e\) hits it almost surely by Lemma~\ref{lem:edgecovered}, so the expectation is
nonnegative.

For the cardinality constraint, use \(\mu_{T\cup\{v\}}\) separately
for each component \(v\). Every assignment selects \(3\cdot2^s\)
rectangles in \(v\), so
\[
  \pE\Bigl[\Bigl(\sum_{R\text{ in }v}z_R-3\cdot2^s\Bigr)\Lambda\Bigr]=0.
\]
Summing over \(v\) gives the desired equality by~\eqref{eq:budget}.
Similarly, for each monomial of \(f\) we may include the component of
\(R\) in its local distribution and use \(z_R(\omega)^2=z_R(\omega)\).
Linearity gives \(\pE[(z_R^2-z_R)f]=0\).
\end{proof}

\subsection{Positivity}\label{sec:positivity}

Even a linear polynomial can involve every component. Thus consistency
alone does not allow us to evaluate its square in a single local
distribution. We follow~\cite{KMOW} and orthogonalize one monomial at a
time. The important point will be to show that a projection computed
locally gives orthogonality to \emph{all} earlier monomials.

A \emph{partial assignment} \(\tau\) specifies a symbol on each component of its domain
\(\operatorname{dom}(\tau)\). Its \emph{monomial} \(m_\tau\) indicates agreement with \(\tau\) on
this domain and has \emph{degree} \(|\operatorname{dom}(\tau)|\). Every function of the symbols on
\(T\) is a linear combination of monomials with domain \(T\). A product of two monomials is either
a monomial or zero. Thus each polynomial of degree at most \(j\) in the \(z_R\) induces a linear
combination of monomials of degree at most \(j\). Put
\[
   \rsos=\Bigl\lfloor\frac{\gamma\,\nexc}{100k}\Bigr\rfloor .
\]
To extend \(\pE\) to the span of the monomials of degree at most \(2\rsos\), we need a unique
representation. Fix a symbol \(\sigma_0\) and call a monomial \emph{reduced} if it never assigns
\(\sigma_0\). On one component the constant \(1\) and the indicators of the other symbols form a
basis. Their products across components are therefore linearly independent. Replacing each
indicator of \(\sigma_0\) by one minus the sum of the other indicators expands any monomial into
reduced ones without enlarging its domain. Thus the reduced monomials of degree at most \(2\rsos\)
form a basis of the required space. Set \(\pE[m_\tau]=\mu_{\operatorname{dom}(\tau)}(\tau)\) on
this basis and extend linearly. Lemma~\ref{lem:consistent} gives
\[
   \pE[f]=\E_{\mu_T}[f]
\]
whenever \(|T|\le\gamma\nleaf/4\) and \(f\) is a combination of monomials of degree at most
\(2\rsos\) with domains in \(T\). In particular,
\(\pE[m_\tau]=\mu_{\operatorname{dom}(\tau)}(\tau)\) holds for every such monomial, and \(\pE\)
agrees with the functional of Lemma~\ref{lem:sa} on rectangle polynomials of degree at most
\(2\rsos\).

Suppose we are about to orthogonalize a monomial supported on \(T_0\).
We would like to project onto earlier monomials inside a slightly
larger set \(W\). For this to work, conditioning on \(W\) should turn
any earlier monomial using an outside component into a combination of
earlier monomials on \(W\). The next lemma gives a strict drop in
degree, which suffices if we order by degree.

\begin{lemma}[Degree drop]\label{lem:drop}
For each set \(T_0\) of at most \(\rsos\) components there is a superset \(W\) of size at most
\((k+1)\rsos\) with the following property. Let \(m_\tau\) have degree at most \(\rsos\) and
\(\operatorname{dom}(\tau)\not\subseteq W\). Put \(U=W\cup\operatorname{dom}(\tau)\). Then
\(\E_{\mu_U}[m_\tau\mid\omega_W]\) agrees \(\mu_W\)-almost surely with a linear combination of
monomials on \(W\) of degree strictly less than \(|\operatorname{dom}(\tau)|\).
\end{lemma}
\begin{proof}
Among all sets \(A\subseteq E\) with
\[
   |A|\le\nexc\qquad\text{and}\qquad|V(A)\setminus T_0|\le k|A|/2 ,
\]
choose one of maximum size, allowing \(A=\emptyset\). Put \(W=T_0\cup V(A)\).

If \(A\ne\emptyset\), then (S3) gives \(|V(A)|>(k+1)|A|/2\), so more than \(|A|/2\) components of
\(A\) lie in \(T_0\). Thus \(|A|\le2|T_0|\) in either case. It follows that \(|V(A)\setminus
T_0|\le k|T_0|\) and \(|W|\le(k+1)\rsos\).

Fix \(\tau\) and \(U\) as in the statement. Since \(|U|\le(k+2)\rsos\le\gamma\nexc/4\),
Lemma~\ref{lem:closure} gives \(|\cl(U)|\le\nexc/4\). Also \(A\subseteq\cl(U)\) because all leaves
of \(A\) lie in \(W\). For any nonempty \(A'\subseteq\cl(U)\setminus A\), the union \(A\cup A'\)
respects the size bound on \(A\), so maximality implies
\[
  |V(A)\setminus T_0|+|V(A')\setminus W|
  =|V(A\cup A')\setminus T_0|>k(|A|+|A'|)/2 .
\]
Consequently \(|V(A')\setminus W|>k|A'|/2\). Write \(i\) for the number of incidences of edges in
\(A'\) with components in \(W\). Among the remaining \(k|A'|-i\) incidences, each nonleaf outside
\(W\) occurs at least twice. Thus
\begin{equation}\label{eq:outerleaves}
   |\partial A'\setminus W|\ \ge\ 2\,|V(A')\setminus W|-(k|A'|-i)\ >\ i .
\end{equation}

Factor the density of \(\hat\mu_U\) as
\[
   \prod_{e\in A}(1+\psi_e)\,
   \sum_{A'\subseteq\cl(U)\setminus A}\prod_{e\in A'}\psi_e .
\]
The first product depends only on \(\omega_W\). In the sum, every
nonempty \(A'\) has a leaf outside \(W\) by~\eqref{eq:outerleaves}, so
its conditional mean given \(\omega_W\) under the prior vanishes
by~\eqref{eq:zero}. The sum therefore has conditional mean one.
By consistency the first product is exactly the density of \(\mu_W\)
relative to the prior on \(W\). Dividing by this density wherever it
is positive gives, \(\mu_W\)-almost surely,
\[
   \E_{\hat\mu_U}[f\mid\omega_W]
   =\sum_{A'\subseteq\cl(U)\setminus A}
     \E\Bigl[f\prod_{e\in A'}\psi_e\,\Big|\,\omega_W\Bigr]
\]
for any function \(f\) of the assignment. The expectations on the right
are under the prior.

Take \(f=m_\tau\) and write \(m_\tau=m_{\tau_{\mathrm{in}}}m_{\tau_{\mathrm{out}}}\), restricting
\(\tau\) to \(W\) and its complement. Let \(j\ge1\) be the degree of \(m_{\tau_{\mathrm{out}}}\).
The empty term contributes a constant times \(m_{\tau_{\mathrm{in}}}\). For nonempty \(A'\), the
integral vanishes by~\eqref{eq:zero} unless \(\operatorname{dom}(\tau_{\mathrm{out}})\) contains
every outside leaf of \(A'\). In that case~\eqref{eq:outerleaves} gives \(i<j\). The integral is
then \(m_{\tau_{\mathrm{in}}}\) times a function on the at most \(i\) components of \(A'\) in
\(W\). Its expansion has degree at most
\(|\operatorname{dom}(\tau_{\mathrm{in}})|+i<|\operatorname{dom}(\tau)|\). This gives the required
representation since \(\mu_U\) is the marginal of \(\hat\mu_U\) on \(U\).
\end{proof}

\begin{lemma}[Positivity]\label{lem:positive}
For every linear combination \(f\) of monomials of degree at most \(\rsos\), we have \(\pE[f^2]\ge0\).
\end{lemma}
\begin{proof}
We construct a spanning family \(g_\tau\) orthogonal for the bilinear form
\((f,f')\mapsto\pE[ff']\), with \(\pE[g_\tau^2]\ge0\) for each \(\tau\). The claim then follows by
expanding \(f\) in this family.

Order the monomials of degree at most \(\rsos\) by nondecreasing degree. For \(m_\tau\), take
\(W\) from Lemma~\ref{lem:drop} with \(T_0=\operatorname{dom}(\tau)\). Let \(M_\tau\) be the span
of the preceding monomials with domains in \(W\). In \(L^2(\mu_W)\)
project \(m_\tau\) onto the image of \(M_\tau\). Choose any representative
\(p_\tau\in M_\tau\) of the projection and put \(g_\tau=m_\tau-p_\tau\).
These triangular changes preserve the span, even if some of the resulting
functions have zero norm in the local distribution. Since \(g_\tau\)
depends only on \(\omega_W\), we have
\(\pE[g_\tau^2]=\E_{\mu_W}[g_\tau^2]\ge0\).

Let \(m_{\tau'}\) precede \(m_\tau\), and let \(U=W\cup\operatorname{dom}(\tau')\). All monomials
of \(g_\tau m_{\tau'}\) have their domains in \(U\), and \(|U|\le\gamma\nleaf/4\), so
\[
   \pE[g_\tau m_{\tau'}]=\E_{\mu_U}[g_\tau m_{\tau'}]=\E_{\mu_W}\bigl[g_\tau\cdot\E_{\mu_U}[m_{\tau'}\mid\omega_W]\bigr].
\]
If \(\operatorname{dom}(\tau')\subseteq W\), the conditional expectation equals \(m_{\tau'}\in
M_\tau\). Otherwise Lemma~\ref{lem:drop} expresses it almost surely as a combination of monomials
on \(W\) of lower degree than \(m_{\tau'}\). These also precede \(m_\tau\), so the combination
lies in \(M_\tau\). In both cases orthogonality in \(L^2(\mu_W)\) makes the expectation zero. As
\(g_{\tau'}\) is a combination of monomials preceding \(m_\tau\), we obtain \(\pE[g_\tau
g_{\tau'}]=0\).
\end{proof}

\begin{lemma}[Sum of squares]\label{lem:sos}
The functional \(\pE\) is a sum-of-squares solution of~\eqref{eq:system} of degree \(2(\rsos-k)\)
for the instance \((P,\cR)\) and the integer \(b\) of~\eqref{eq:budget}.
\end{lemma}
\begin{proof}
Positivity on squares of polynomials of degree at most \(\rsos-k\) is Lemma~\ref{lem:positive}.
The identities \(z_R(\omega)^2=z_R(\omega)\) and~\eqref{eq:budget} hold for every assignment, so
the polynomials \((z_R^2-z_R)f\) and \((\sum_{R}z_R-b)f\) vanish as functions of the assignment,
and \(\pE\) vanishes on them. For the same reason \(z_Rf^2\) and \((1-z_R)f^2\) coincide, as
functions of the assignment, with the squares of \(z_Rf\) and \((1-z_R)f\), and
Lemma~\ref{lem:positive} applies to these when \(\deg f\le\rsos-k-1\).

For a point \(p\) of an edge \(e\), the slack \(\sum_{R\ni p}z_R(\omega)-1\) depends only on the
\(k\) symbols on \(e\). Write it as \(\sum_\sigma\lambda_\sigma m_\sigma\), where \(\sigma\)
ranges over assignments on \(e\) and \(\lambda_\sigma\) is the slack at
\(\sigma\). Fix \(f\) of degree at most \(\rsos-k-1\).
If every component misses \(e\) under \(\sigma\), then
\(\pE[m_\sigma f^2]=0\). Indeed, each monomial of \(f^2\) together
with \(m_\sigma\) uses at most \(2\deg f+k\le 2\rsos\le\gamma\nleaf/4\)
components. In this local distribution \(m_\sigma\) vanishes almost
surely by Lemma~\ref{lem:edgecovered}. In all other cases
\(\lambda_\sigma\ge0\) and
\[
   \pE[m_\sigma f^2]=\pE[(m_\sigma f)^2]\ge0 .
\]
Here \(m_\sigma^2=m_\sigma\) as functions of the symbols, and
\(m_\sigma f\) has degree at most \(k+\deg f\le\rsos\), as required
by Lemma~\ref{lem:positive}. Summing with coefficients
\(\lambda_\sigma\) gives \(\pE[(\sum_{R\ni p}z_R-1)f^2]\ge0\).
\end{proof}

\subsection{Proof of Theorem~\ref{thm:hierarchy}}\label{sec:hierproof}

Let \(E\) be a sparse set of paths for a large \(d\), let \(P\) be the set of their points, and
let \(b=3k\,2^d\). By (S1) every cover has more than \(\delta|\cR|=\delta d\,2^d\) rectangles, so
\[
   \opt>\frac{\delta d}{3k}\,b .
\]
The instance has \(d\,2^d\) rectangles and, by (S2), at most \(2^{(1+2\eps)d}\) points, each
described by \(O(d)\) bits, so its input length \(n\) satisfies \(2^d\le
n\le2^{(1+2\eps)d}d^{O(1)}\). In particular \(d\ge\frac12\log n\) for large \(d\), and \(\opt\ge
c_\eta b\log n\) with \(c_\eta=\delta/(6k)\).

By Lemmas~\ref{lem:sa} and~\ref{lem:sos}, the system~\eqref{eq:system} is feasible for \(\rsa\)
rounds of the Sherali--Adams hierarchy and for degree \(2(\rsos-k)\) of the sum-of-squares
hierarchy. We have \(\rsa\ge\gamma2^{(1-\eta/2)d}/5\) and
\(2(\rsos-k)\ge\gamma2^{(1/2-\eta/2)d}/(100k)\) for large \(d\), while
\[
   n^{1-\eta}\le2^{(1-\eta+2\eps)d}d^{O(1)}\qquad\text{and}\qquad n^{1/2-\eta}\le2^{(1/2-\eta+\eps)d}d^{O(1)} .
\]
Since \(2\eps<\eta/2\), for large \(d\) the number of rounds is at least \(n^{1-\eta}\) and the
degree is at least \(n^{1/2-\eta}\), which proves the theorem by the last remark in
Definition~\ref{def:hierarchies}. \qed

\clearpage
\part{Budgeted coverage and bounded incidences}

We first decode a selection of rectangles into a set of vertices of a hypergraph.
Section~\ref{sec:uniform} uses this decoding for bounded incidences and develops its counterpart
for selecting points. Section~\ref{sec:maxhit} returns to the budgeted problem with the roles of
points and rectangles reversed.

\section{Maximum coverage}\label{sec:maxcov}

In the reduction for Theorem~\ref{thm:maxcov}, we replace each vertex of a hypergraph
by \(m\) rectangles, its \emph{copies}. We also give every edge an equal number of
points. A point representing \(e\) lies in one copy of each vertex of \(e\) and in
no other rectangle. Thus taking all copies of a set of vertices preserves the fraction
covered. What if we take only some copies? We show how to turn an arbitrary family
of rectangles into a random set of vertices while controlling both the expected size
of the set and the expected coverage.

\subsection{A source instance with a coverage curve}\label{sec:curve}

Feige~\cite{Feige} showed that for every fixed \(0<\gamma<1/e\) it is NP-hard to
distinguish set systems in which \(b\) sets suffice to cover the ground set from those
in which any \(b\) sets cover at most a \(1-1/e+\gamma\) fraction. We need a bound for
\emph{every} budget, as in Kapralov, Post and Vondr\'ak~\cite[Section~2]{KPV}.
We give the reduction to keep track of the two incidence bounds.

\begin{definition}\label{def:coverageinstance}
A \emph{coverage instance} \((H,b)\) consists of a hypergraph \(H=(V,E)\) with at least one edge
and an integer \(1\le b\le |V|\). The instance is \emph{complete} if some \(b\) vertices meet
every edge. For \(\gamma>0\) it is \emph{\(\gamma\)-sound} if every \(S\subseteq V\) satisfies
\[
   \cov_H(S)\ \le\ 1-e^{-|S|/b}+\gamma .
\]
\end{definition}

\begin{lemma}[Coverage with bounded incidences]\label{lem:curve}
For every rational \(0<\gamma<1/4\), we can fix an integer \(k_\gamma\ge1\) and reduce
\SAT{} in polynomial time to coverage instances \((H,b)\) with \(|V|\le k_\gamma b\).
Both the edge sizes and the vertex degrees are at most \(k_\gamma\).
The instance is complete if the formula is satisfiable and \(\gamma\)-sound otherwise.
\end{lemma}

\begin{proof}
We use Feige's partition construction. We need only consider budgets up to
\(\theta_{\max}b\), where \(\theta_{\max}=\lceil\ln(1/\gamma)\rceil\), since
\(e^{-\theta_{\max}}\le\gamma\). Set
\[
  s=1+\lceil3\theta_{\max}/\gamma\rceil,\qquad w=\lceil3s\theta_{\max}/\gamma\rceil,\qquad \sigma=\gamma/(3s^2w^2).
\]
By~\cite[Theorem~2.6]{DGKR} we can construct in polynomial time a biregular projection game of
value \(1\) if the formula is satisfiable and at most \(\sigma\) otherwise. The label set sizes
and the two degrees are bounded in terms of \(\sigma\).

Take \(V=V_{\lft}\times L_{\lft}\) and \(b=|V_{\lft}|\). For each right variable \(v\), sequence
\(e_1,\dots,e_s\) of constraints \(e_i=(u_i,v)\) with repetitions allowed, and function
\(\chi\colon L_{\rgt}\to[s]\), form the set
\[
   \bigl\{(u_i,\ell)\;:\;i\in[s],\ \ell\in L_{\lft},\ \chi(\pi_{e_i}(\ell))=i\bigr\}.
\]
Suppose first that every such set is nonempty. Take these sets as the edges of \(H\),
retaining multiplicities. Each has size at most \(s|L_{\lft}|\), and \(|V|=|L_{\lft}|\,b\).
If \(D_{\lft},D_{\rgt}\) are the two degrees of the game, a vertex \((u,\ell)\) lies in at most
\[
   sD_{\lft}D_{\rgt}^{s-1}s^{|L_{\rgt}|}
\]
edges. Indeed, choose a position occupied by a constraint at \(u\), the constraint itself,
the other \(s-1\) constraints at its right endpoint, and \(\chi\). All these bounds depend
only on \(\gamma\). By right regularity, to sample a uniform edge we can draw \(v\) uniformly,
take \(s\) independent uniform constraints at \(v\), and draw \(\chi\) uniformly and independently.

If the formula is satisfiable, fix a satisfying labeling \(\lambda\) and let
\(S=\{(u,\lambda(u)):u\in V_{\lft}\}\). In the set defined by \(v\), \(e_1,\dots,e_s\) and
\(\chi\), take \(i=\chi(\lambda(v))\). Since \(\pi_{e_i}(\lambda(u_i))=\lambda(v)\), this set
contains \((u_i,\lambda(u_i))\). Hence all sets are nonempty and the \(b\) vertices of \(S\) meet
every edge.

An empty set therefore certifies unsatisfiability. In this case we output the fixed instance with
\(b=1\) and \(\lceil\theta_{\max}/\gamma\rceil\) disjoint singleton edges. It is \(\gamma\)-sound
since any \(\theta_{\max}\) vertices meet at most a \(\gamma\) fraction of the edges, and for
larger sets the bound in Definition~\ref{def:coverageinstance} exceeds one.

For the rest of the proof suppose that all the sets are nonempty and the game has value at
most \(\sigma\). Fix \(S\subseteq V\) and put \(\theta=|S|/b\le\theta_{\max}\).
For each left variable \(u\), form the list \(S_u=\{\ell:(u,\ell)\in S\}\). Call it
\emph{wide} if \(|S_u|>w\) and \emph{narrow} otherwise. For a random edge, we first bound
the probability of encountering a wide list or two narrow lists whose projections intersect.

Since the game is biregular, each \(u_i\) is uniformly distributed in \(V_{\lft}\), so
\(\E|S_{u_i}|=\theta\). By Markov's inequality the probability that some list \(S_{u_i}\) is wide
is at most \(s\theta/w\le\gamma/3\).

Call a pair of positions \(i\ne i'\) a \emph{collision} if both lists are narrow and
\(\pi_{e_i}(S_{u_i})\cap\pi_{e_{i'}}(S_{u_{i'}})\ne\emptyset\).
To see why collisions are rare, label each left variable \(u\) uniformly from \(S_u\) if
the list is narrow and nonempty, and give it a fixed label otherwise. To label a right
variable \(v\), draw a uniform constraint \(e'=(u',v)\) at \(v\), draw a fresh label \(\ell'\)
for \(u'\) by the same rule, and use \(\pi_{e'}(\ell')\).

Test this labeling on a uniform constraint \(e=(u,v)\). Conditional on \(v\), the two
constraints \(e,e'\) are independent and uniform at \(v\), just as \(e_i,e_{i'}\) are.
Even if \(u=u'\), the two labels are independent. Given a collision, some pair of labels
makes the projections agree, so the test succeeds with probability at least \(1/w^2\).
Since the expected value of the labeling is at most \(\sigma\), the collision probability
for a fixed pair is at most \(w^2\sigma\). A union bound gives at most
\(\binom{s}{2}w^2\sigma\le\gamma/6\) for any collision.

Fix \(v\) and \(e_1,\dots,e_s\) such that all lists \(S_{u_i}\) are narrow and their images
\(Y_i=\pi_{e_i}(S_{u_i})\) are pairwise disjoint. The set \(S\) misses the edge exactly when
\(\chi(\ell)\ne i\) for every \(i\) and every \(\ell\in Y_i\). These are conditions on the values
of \(\chi\) at \(\sum_i|Y_i|\) distinct labels, each excluding one of \(s\) values, so for a
uniformly random \(\chi\) the edge is missed with probability
\[
   (1-1/s)^{\sum_i|Y_i|}\ \ge\ (1-1/s)^{\sum_i|S_{u_i}|}.
\]

The exceptional sequences have probability at most \(\gamma/3+\gamma/6=\gamma/2\).
Since the conditional lower bound above never exceeds one, averaging and using convexity gives
\[
   1-\cov_H(S)
   \ \ge\ \E\bigl[(1-1/s)^{\sum_i|S_{u_i}|}\bigr]-\gamma/2
   \ \ge\ (1-1/s)^{s\theta}-\gamma/2 .
\]
Indeed, \(\E\sum_i |S_{u_i}|=s\theta\). Now \(1-1/s\ge e^{-1/(s-1)}\), so
\[
  (1-1/s)^{s\theta}\ \ge\ e^{-\theta-\theta/(s-1)}
  \ \ge\ e^{-\theta}-\frac{\theta_{\max}}{s-1}
  \ \ge\ e^{-\theta}-\gamma/3 .
\]
This proves \(\gamma\)-soundness.
\end{proof}

In Section~\ref{sec:mcdecode} we can bound only the expected size of the set we obtain.
The next observation lets us use the same coverage curve for a random budget.

\begin{lemma}[Random sets]\label{lem:randomsets}
Let \((H,b)\) be a \(\gamma\)-sound coverage instance, let \(\theta,\delta\ge0\), and let \(S\) be
a random set of vertices with \(\E|S|\le(\theta+\delta)b\). Then
\(\E\cov_H(S)\le1-e^{-\theta}+\gamma+\delta\).
\end{lemma}
\begin{proof}
By \(\gamma\)-soundness and Jensen's inequality for the concave function \(t\mapsto1-e^{-t}\), we
have \(\E\cov_H(S)\le1-e^{-\E|S|/b}+\gamma\le1-e^{-\theta-\delta}+\gamma\), and
\(e^{-\theta}-e^{-\theta-\delta}\le1-e^{-\delta}\le\delta\).
\end{proof}

\subsection{From a hypergraph to rectangles}\label{sec:mcinstance}

Let \(H=(V,E)\) be a hypergraph in which every edge has at most \(k\) vertices and every vertex
has degree at most \(\Delta\), and let \(0<\rho<1\) be rational. We define an instance of
rectangle set cover, the \emph{rectangle instance} of \(H\) with accuracy \(\rho\). The pair of
symbols at a block identifies the vertex whose copy occurs there.

\begin{definition}[Rectangle instance]\label{def:rectinstance}
\begin{enumerate}
\item Let \(d=1+(k-1)\Delta\) and fix a map \(\pos\colon V\to[d]\) that is injective on every
edge. Such a map is found greedily, since every vertex shares an edge with at most \((k-1)\Delta\)
other vertices.
\item Let \(\xi=\rho\,4^{-\lceil1/\rho^2\rceil}\). Fix a tagged permutation family with tag set
\(V\cup\{\blank\}\) and \(\cor(\mu_c)\le\xi\) for every tag \(c\), as given by
Lemma~\ref{lem:tagged}. Let \(Q\) be its alphabet, \(q=|Q|\), and \(r\) its degree.
\item We use paths \((x,y)\in Q^d\times Q^d\) with \(d\) blocks and no fine positions. For an edge
\(e\) and a block \(j\), the \emph{tag of \(e\) at block \(j\)} is the vertex \(v\) of \(e\) with
\(\pos(v)=j\) if there is one, and \(\blank\) otherwise. A path is a \emph{path of \(e\)} if for
every block \(j\) the pair \((x_j,y_j)\) has the tag of \(e\) at block \(j\).
\item For every edge \(e\), counted with its multiplicity, and every path of \(e\), the set \(P\)
contains one point, placed in the cell of the path.
\item For a vertex \(v\), take the coarse step at block \(\pos(v)\) of every path whose pair
at that block has tag \(v\). Include each distinct such rectangle once in \(\cR\).
These rectangles are the \emph{copies} of \(v\).
\end{enumerate}
\end{definition}

A copy of \(v\) is determined by the view at block \(\pos(v)\), that is, by the \(d-1\) outer
symbols and by a pair of tag \(v\). Hence every vertex has exactly
\[
   m=q^{d-1}\cdot qr=q^dr
\]
copies. Every edge has \((qr)^d\) paths, so a uniformly random point of \(P\) is obtained by
choosing a uniformly random edge \(e\) and then, independently for every block \(j\), a pair from
the pair distribution of the tag of \(e\) at block \(j\). All rectangles are coarse steps, hence
dyadic rectangles of equal area with at most \(d\) distinct widths. Figure~\ref{fig:mcpath}
illustrates the construction.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=.9cm,y=.9cm,font=\small]
\foreach \k/\paneltext/\xs/\ys in {0/{copy of \(u\) (block 1)}/{1,2,3,4}/{1},
                                 1/{copy of \(v\) (block 3)}/{3,4}/{1,2,3},
                                 2/{copy of \(w\) (block 4)}/{4}/{1,2,3,4}}{
 \begin{scope}[shift={({5.3*\k},0)}]
  \foreach \j in \xs {\fill[accent!22] (\j-1,1) rectangle (\j,2);}
  \foreach \j in \ys {\fill[accent!22] (\j-1,0) rectangle (\j,1);}
  \draw[black!55,step=1] (0,0) grid (4,2);
  \foreach \j in {1,2,3,4}{
    \node at (\j-.5,1.5) {\(x_\j\)};
    \node at (\j-.5,.5) {\(y_\j\)};
  }
  \node at (2,2.45) {\paneltext};
  \node[black!65] at (.5,-.35) {\(u\)};
  \node[black!65] at (1.5,-.35) {\(\blank\)};
  \node[black!65] at (2.5,-.35) {\(v\)};
  \node[black!65] at (3.5,-.35) {\(w\)};
 \end{scope}}
\node[black!65,anchor=east] at (-.15,-.35) {tag};
\end{tikzpicture}
\caption{An edge \(e=\{u,v,w\}\) with \(\pos(u)=1\), \(\pos(v)=3\), \(\pos(w)=4\) in a
construction with \(d=4\) blocks. A path of \(e\) has pairs \((x_j,y_j)\) with the tags shown
below the columns. Its point lies in three rectangles, one copy of each vertex of \(e\). Shading
indicates the symbols read by each copy.}\label{fig:mcpath}
\end{figure}

\begin{lemma}[Incidences]\label{lem:mcincidence}
Let \(p\) be the point created for an edge \(e\) and a path of \(e\). A rectangle of \(\cR\)
contains \(p\) if and only if it is the step of that path at block \(\pos(v)\) for some vertex
\(v\in e\). This step is a copy of \(v\).
\end{lemma}
\begin{proof}
By Section~\ref{sec:paths}, the only coarse step at block \(j\) containing \(p\) is that of its
path. It belongs to \(\cR\) exactly when \((x_j,y_j)\) has a vertex tag \(v\) with \(\pos(v)=j\).
Uniqueness of the tag identifies \(v\) as the vertex of \(e\) assigned to \(j\).
\end{proof}

Thus each edge \(e\) gives \((qr)^d\) points, each lying in exactly \(|e|\le k\) rectangles.
Conversely, a copy of \(v\) prescribes one symbol in every block other than \(\pos(v)\). For each
edge containing \(v\), exactly \(r\) pairs with the required tag have that symbol in the specified
coordinate. The copy therefore contains \(r^{d-1}\) points per incident edge and at most \(\Delta
r^{d-1}\) points in total. For fixed \(k\), \(\Delta\) and \(\rho\), the instance has polynomial
size since \(d\) and \(r\) are constants and \(q=O(|V|)\).

\subsection{Decoding a family of rectangles}\label{sec:mcdecode}

Fix \(F\subseteq\cR\). Ideally, we would choose one random path and include a vertex \(v\)
if its copy on this path belongs to \(F\). But a path has a copy of \(v\) only if the pair at
\(\pos(v)\) has tag \(v\). Two vertices assigned to the same block cannot both have a copy
on the path. Lemma~\ref{lem:comparison} lets us define a selection probability for \(v\)
even on paths that have no copy of \(v\).

Let \(v\) be a vertex with \(\pos(v)=j\), and let \(z\in Q^{d-1}\) be a choice of the outer
symbols of the view at block \(j\). For a pair \((x_j,y_j)\) of tag \(v\), let
\(f_{v,z}(x_j,y_j)\in\{0,1\}\) indicate whether the copy of \(v\) with outer symbols \(z\) and
pair \((x_j,y_j)\) belongs to \(F\). We apply Lemma~\ref{lem:comparison} with the two outcomes
\(O=\{0,1\}\), the single feature \(\chi(o)=o\), the distribution \(\mu_v\) and the function
\(f_{v,z}\). Its hypothesis holds by the choice of \(\xi\). We obtain a function \(g_{v,z}\colon
Q\times Q\to[0,1]\) such that for all \(\varphi,\psi\colon Q\to[0,1]\),
\begin{equation}\label{eq:mcsmooth}
  \Bigl|\E_{\mu_v}\bigl[(1-f_{v,z})\,\varphi(x_j)\psi(y_j)\bigr]-\E_{\nu}\bigl[(1-g_{v,z})\,\varphi(x_j)\psi(y_j)\bigr]\Bigr|\ \le\ 2\rho .
\end{equation}

\begin{definition}[Decoded set]\label{def:decoded}
Draw a path \((x,y)\in Q^d\times Q^d\) uniformly at random. Given the path, include every vertex
\(v\) independently with probability \(g_{v,z}(x_j,y_j)\), where \(j=\pos(v)\) and \(z\) consists
of the outer symbols of the view of the path at block \(j\). The \emph{decoded set} \(S_F\) is the
random set of included vertices.
\end{definition}

\begin{lemma}[Size of the decoded set]\label{lem:mcsize}
\(\E|S_F|\le|F|/m+2\rho|V|\).
\end{lemma}
\begin{proof}
Fix a vertex \(v\) with \(\pos(v)=j\). For a uniformly random path, the outer symbols \(z\) of the
view at block \(j\) are uniform in \(Q^{d-1}\) and independent of the pair \((x_j,y_j)\), which
has distribution \(\nu\). Hence \(\Pr[v\in S_F]=\E_z\E_\nu[g_{v,z}]\). The fraction of the copies
of \(v\) that belong to \(F\) is \(\E_z\E_{\mu_v}[f_{v,z}]\), because the copies of \(v\)
correspond to the choices of \(z\) and of a pair of tag \(v\). By~\eqref{eq:mcsmooth} with
\(\varphi=\psi=1\) the two quantities differ by at most \(2\rho\). Summing over all vertices gives
the claim.
\end{proof}

\begin{lemma}[Coverage of the decoded set]\label{lem:mccoverage}
If \(F\) covers a fraction \(p\) of the points of \(P\), then \(\E\cov_H(S_F)\ge p-2d\rho\).
\end{lemma}
\begin{proof}
Fix an edge \(e\). We compare the probability that \(F\) misses a uniformly random point of \(e\)
with the probability that \(S_F\) misses \(e\).

At a block \(j\) assigned to \(v\in e\), put \(\alpha_j=1-f_{v,z}(x_j,y_j)\) and
\(\beta_j=1-g_{v,z}(x_j,y_j)\), where \(z\) denotes the outer symbols. Put \(\alpha_j=1\)
off the support of \(\mu_v\). At blocks with tag \(\blank\) put \(\alpha_j=\beta_j=1\).
By Lemma~\ref{lem:mcincidence}, \(\prod_j\alpha_j\) indicates that \(F\)
misses the point of a path of \(e\). Its expectation under the independent pair distributions of
the tags of \(e\) is the first probability.

Given a uniform path, the vertices of \(e\) are independently excluded from \(S_F\) with
probabilities \(\beta_j\). The second probability is therefore the expectation of
\(\prod_j\beta_j\) under independent uniform pairs. Equation~\eqref{eq:mcsmooth}
verifies~\eqref{eq:blockwise} with \(\eps_j=2\rho\) at each vertex block, and
Lemma~\ref{lem:mixing} gives the same bound for a blank block. Lemma~\ref{lem:replacement} now
bounds the difference by \(2d\rho\).

All edges have the same number of points, so averaging over the edges shows that the expected
fraction of edges missed by \(S_F\) is at most \(1-p+2d\rho\).
\end{proof}

\subsection{Proof of Theorem~\ref{thm:maxcov}}\label{sec:mcproof}

Fix \(0<\eps<1/e\), choose a rational \(0<\gamma\le\eps/4\), and obtain \((H,b)\) from
Lemma~\ref{lem:curve}. Put \(k=k_\gamma\) and \(d=1+(k-1)k\). Choose a rational \(0<\rho<1\)
with \(2\rho(d+k)\le\eps/4\). Construct the rectangle instance of \(H\) with accuracy
\(\rho\), using \(k\) as the bound on both edge sizes and degrees. Set the budget to \(bm\).

If the formula is satisfiable, some set of \(b\) vertices meets every edge of \(H\). Its \(bm\)
copies cover all points, because by Lemma~\ref{lem:mcincidence} every point of an edge \(e\) lies
in a copy of each vertex of \(e\).

If the formula is not satisfiable, \((H,b)\) is \(\gamma\)-sound. Let \(\theta\ge0\) and let \(F\)
be a family of at most \(\theta bm\) rectangles that covers a fraction \(p\) of the points. By
Lemma~\ref{lem:mcsize} and \(|V|\le kb\) we have \(\E|S_F|\le(\theta+2\rho k)b\), so
Lemmas~\ref{lem:randomsets} and~\ref{lem:mccoverage} give
\[
   p\ \le\ \E\cov_H(S_F)+2d\rho\ \le\ 1-e^{-\theta}+\gamma+2\rho k+2d\rho\ \le\ 1-e^{-\theta}+\eps/2 .
\]
This holds simultaneously for all \(\theta\). The incidence bounds follow from
Lemma~\ref{lem:mcincidence} and the count following it. Since \(k,d,\rho,r\) depend only
on \(\eps\), the reduction runs in polynomial time. \qed

\section{Bounded incidences}\label{sec:uniform}

Consider a \(k\)-uniform hypergraph \(H\) of bounded degree. We again give each vertex
\(m\) copies. Each edge gives rise to several constraints, each involving one copy of each of
its \(k\) vertices. Taking all copies of a vertex cover of size \(t\) gives a solution of
size \(tm\). For Theorem~\ref{thm:uniform} we need a converse, with a small additive loss.

When the copies are rectangles, we can decode a cover as in Section~\ref{sec:maxcov}
and repair the few missed edges. For hitting set the copies are points, and the path
of a single point must encode every edge incident to its vertex. We choose the fine words
of these paths from a common table. The key property of the table is that, after fixing
part of a path, we can usually find a vertex of the edge for which the hitting set
contains \emph{all} compatible copies.

\subsection{Transferring the vertex cover gap}\label{sec:unisource}

Recall that \(\tau(H)\) denotes the minimum size of a vertex cover of a hypergraph \(H\). A vertex
is \emph{isolated} if it lies in no edge.

\begin{lemma}[Source hypergraphs]\label{lem:ugsource}
Fix an integer \(k\ge2\) and a rational \(0<\gamma<1\). For some constant \(\Delta\)
there is a polynomial-time reduction from \SAT{} that outputs an integer \(b\ge1\) and a
\(k\)-uniform hypergraph \(H\) with at least one edge, no isolated vertices and maximum
degree at most \(\Delta\). If the formula is satisfiable then \(\tau(H)\le b\). Otherwise
\(\tau(H)>(k-\gamma)b\).
\end{lemma}

The proof in Appendix~\ref{app:sources} uses the announced Unique Games theorem~\cite{UG,UGexp}
and adapts the argument of Khot and Regev~\cite{KR} to bounded degrees. The geometric
reduction below applies to any hypergraph satisfying its hypotheses.

\begin{proposition}[Transfer]\label{prop:transfer}
Let \(k\ge2\) and \(\Delta\ge1\) be integers and let \(\delta>0\) be rational. For each of the two
problems below there is a polynomial-time algorithm that maps every \(k\)-uniform hypergraph
\(H=(V,E)\) with \(E\ne\emptyset\) and maximum degree at most \(\Delta\) to an instance
\((P,\cR)\) with dyadic rectangles of equal area and to a positive integer \(m\) such that
\[
   m\,\bigl(\tau(H)-\delta|V|\bigr)\ \le\ \opt\ \le\ m\,\tau(H).
\]
\begin{enumerate}
\item[(i)] Rectangle set cover, where every point lies in exactly \(k\) rectangles and the number
of points in a rectangle is bounded by a constant that depends only on \(k\), \(\Delta\) and
\(\delta\).
\item[(ii)] Discrete rectangle hitting set, where every rectangle contains exactly \(k\) points of
\(P\) and the number of rectangles that contain a point is bounded by a constant that depends only
on \(k\), \(\Delta\) and \(\delta\).
\end{enumerate}
\end{proposition}

\begin{proof}[Proof of Theorem~\ref{thm:uniform}]
Fix \(k\ge2\). We may decrease \(\eps\) to a positive rational. Apply Lemma~\ref{lem:ugsource}
with \(\gamma=\eps/2\), and let \(H,b,\Delta\) be as in that lemma. Choose a rational
\(\delta>0\) such that \(\delta k\Delta<\eps/(2k)\) and apply
Proposition~\ref{prop:transfer} in the desired orientation.

Since \(H\) has no isolated vertices and a vertex meets at most \(\Delta\) edges, \(|V|\le k|E|\le
k\Delta\,\tau(H)\). Hence
\[
   m\,(1-\delta k\Delta)\,\tau(H)\ \le\ \opt\ \le\ m\,\tau(H).
\]
If the formula is satisfiable, then \(\opt\le mb\). Otherwise
\[
   \opt\ >\ m\Bigl(1-\frac{\eps}{2k}\Bigr)\Bigl(k-\frac{\eps}{2}\Bigr)b\ >\ m\,(k-\eps)\,b .
\]
An algorithm with approximation ratio \(k-\eps\) would therefore decide satisfiability.
\end{proof}

\subsection{Selecting rectangles}\label{sec:unicover}

\begin{proof}[Proof of Proposition~\ref{prop:transfer}\textup{(i)}]
Let \(d=1+(k-1)\Delta\) and choose a rational \(0<\rho<1\) with \(2\rho(1+d\Delta)\le\delta\). The
algorithm outputs the rectangle instance \((P,\cR)\) of \(H\) with accuracy \(\rho\)
(Definition~\ref{def:rectinstance}), and \(m\) is the number of copies of a vertex in that
instance. Since \(H\) is \(k\)-uniform, Lemma~\ref{lem:mcincidence} shows that every point lies in
exactly \(k\) rectangles, namely in one copy of each vertex of its edge. The bound on the number
of points in a rectangle and the running time were verified after that lemma.

If \(C\) is a vertex cover of \(H\), the \(m|C|\) copies of its vertices cover \(P\), so \(\opt\le
m\,\tau(H)\).

Conversely let \(F\subseteq\cR\) be a cover, and let \(S_F\) be its decoded set
(Definition~\ref{def:decoded}). By Lemma~\ref{lem:mcsize} we have \(\E|S_F|\le|F|/m+2\rho|V|\),
and by Lemma~\ref{lem:mccoverage} with \(p=1\) the expected number of edges that \(S_F\) does not
meet is at most \(2d\rho|E|\le2d\rho\Delta|V|\). Adding one vertex of every such edge to \(S_F\)
gives a random vertex cover of expected size at most
\(|F|/m+2\rho(1+d\Delta)|V|\le|F|/m+\delta|V|\). Therefore \(\tau(H)\le|F|/m+\delta|V|\).
\end{proof}

\subsection{The construction for selecting points}\label{sec:uniinstance}

For part~(ii), a copy of a vertex \(v\) is a point. Its path must encode all edges incident to
\(v\). We assign these edges to distinct blocks and use the coarse pair at each such block to name
the corresponding edge. A rectangle of an edge \(e\) is a fine step in its block. It reads the
coarse pair, so it can contain only copies of vertices in \(e\). We use the fine words to ensure
that it contains exactly one copy of each.

We describe the construction for general parameters, since Section~\ref{sec:maxhit} uses it with
different choices.

\begin{definition}[Frame]\label{def:frame}
Let \(H=(V,E)\) be a \(k\)-uniform hypergraph. A \emph{frame} for \(H\) consists of
\begin{enumerate}
\item an integer \(d\ge1\) and a map \(\pos\colon E\to[d]\) such that any two edges with the same
value are disjoint;
\item an integer \(\nrole\ge1\) and a map \(\role\colon V\to[\nrole]\) that is injective on every edge;
\item a tagged permutation family with tag set \(E\cup\{\blank\}\), with alphabet \(Q\) of size
\(q\), degree \(r\) and permutations \(\pi_{c,t}\), where \(c\) is a tag and \(t\in[r]\);
\item an alphabet \(B\) with \(|B|\ge2\) and an integer \(s\ge1\).
\end{enumerate}
\end{definition}

We call \(\pos(e)\) the \emph{block of \(e\)} and \(\role(v)\) the \emph{role} of \(v\). For a
vertex \(v\) and a block \(i\), the \emph{tag of \(v\) at block \(i\)} is the edge \(e\ni v\) with
\(\pos(e)=i\) if there is one, and \(\blank\) otherwise. Roles allow us to use different fine
words for the different vertices of an edge while keeping the number of lists of fine words
bounded. An \emph{index vector} is an element \(t=(t_1,\dots,t_d)\) of \([r]^d\).

Given a frame, we use paths with \(d\) blocks, \(s\) fine positions per block, the coarse alphabet
\(Q\) and the fine alphabet \(B\). Recall from Section~\ref{sec:paths} that the window of a pair
of fine words \((\bx,\by)\) before a position \(j\) is the word
\((\by[1],\dots,\by[j-1],\bx[j],\dots,\bx[ds])\). There are
\[
   \nwin=|B|^{ds}
\]
windows.

\begin{definition}[Table]\label{def:table}
A \emph{table} \(\cT\) for a frame consists of a list \(T_{u,t}\) for every role \(u\in[\nrole]\)
and every index vector \(t\). Each list is a sequence of \(\nlist\) pairs \((\bx,\by)\) of words
in \(B^{ds}\), its \emph{entries}, where \(\nlist\) is the same for all lists. Repeated
occurrences of the same pair count as distinct entries.

For a role \(u\), a block \(i\) and an index \(t^*\in[r]\), the \emph{pooled list} \(T_{u,i,t^*}\)
is the concatenation of the lists \(T_{u,t}\) over all index vectors \(t\) with \(t_i=t^*\).

A \emph{slot} is a triple \((j,w,\beta)\) of a fine position \(j\), a window \(w\) and a fine
symbol \(\beta\in B\). It is a \emph{slot of block \(i\)} if \(j\) belongs to block \(i\). An
entry \((\bx,\by)\) \emph{fits} the slot if its window before \(j\) is \(w\) and \(\by[j]=\beta\).
\end{definition}

\begin{definition}[The instance of a frame and a table]\label{def:uniinstance}
Let a frame for \(H\) and a table \(\cT\) for this frame be given.
\begin{enumerate}
\item For a vertex \(v\), a word \(x\in Q^d\) and an index vector \(t\), let \(y\in Q^d\) be given
by \(y_i=\pi_{c,t_i}(x_i)\), where \(c\) is the tag of \(v\) at block \(i\).
\item For every vertex \(v\), every \(x\in Q^d\), every index vector \(t\) and every entry
\((\bx,\by)\) of the list \(T_{\role(v),t}\), the set \(P\) contains one point, placed in the cell
of the path \((x,y,\bx,\by)\) with \(y\) as in item~1. These points are the \emph{copies} of
\(v\). Each copy thus has a path and a table entry.
\item Let \(e\) be an edge and \(i=\pos(e)\). Consider the fine steps, at the positions of block
\(i\), of all paths whose pair \((x_i,y_i)\) has tag \(e\). Such a fine step belongs to \(\cR\) if
and only if it contains exactly one copy of every vertex of \(e\). We call these rectangles the
\emph{rectangles of \(e\)}.
\end{enumerate}
\end{definition}

Every vertex has exactly
\[
   m=q^d\,r^d\,\nlist
\]
copies. All rectangles are fine steps of paths with the same numbers of blocks and fine positions,
hence dyadic rectangles of equal area. Copies with the same path occupy distinct points of its
cell.

We compare two distributions on paths for each vertex \(v\). Both begin with independent uniform
\(x\) and \(t\) as in item~1. Thus the coarse pairs are independent, each drawn from the
distribution of the corresponding tag of \(v\). In the \emph{copy distribution}, we take the fine
words from a uniform entry of \(T_{\role(v),t}\), obtaining the path of a uniform copy of \(v\).
In the \emph{path distribution}, the fine words are uniform and independent of each other and of
the coarse words.

\begin{lemma}[Incidences]\label{lem:uniincidence}
Every rectangle of an edge \(e\) contains exactly \(k\) points of \(P\), one copy of each vertex
of \(e\). Every point of \(P\) lies in at most \(ds\) rectangles. If \(C\) is a vertex cover of
\(H\), then the copies of the vertices of \(C\) form a hitting set. In particular \(\opt\le
m\,\tau(H)\).
\end{lemma}
\begin{proof}
A copy of \(v\) in a rectangle of \(e\) has that rectangle as its fine step
(Section~\ref{sec:paths}). At block \(\pos(e)\) the coarse pair therefore has tag \(e\), which
forces \(v\in e\) by uniqueness of the tag. The rule defining \(\cR\) gives the first claim, and
the third follows immediately. For the second, a path has only one fine step at each of its \(ds\)
positions.
\end{proof}

Let \(e\) be an edge and \(i=\pos(e)\). A \emph{view of \(e\)} is an element
\[
   z=(y_1,\dots,y_{i-1},\,x_i,\,y_i,\,x_{i+1},\dots,x_d)\in Q^{d+1}
\]
whose pair \((x_i,y_i)\) has tag \(e\). The \emph{index} of the view is the index \(t^*\in[r]\) of
this pair in the tagged permutation family. A path \emph{has} the view \(z\) if \(z\) is its view
at block \(i\). An edge has \(q^dr\) views.

\begin{lemma}[Copies in a view]\label{lem:uniview}
Let \(z\) be a view of an edge \(e\) with index \(t^*\), let \(i=\pos(e)\), and let \(v\in e\).
Mapping a copy of \(v\) to its entry gives a bijection between the copies of \(v\) whose paths
have the view \(z\) and the entries of the pooled list \(T_{\role(v),i,t^*}\).
\end{lemma}
\begin{proof}
Since the permutation graphs are disjoint, a copy with view \(z\) has \(t_i=t^*\). Conversely,
each vector \(t\) with \(t_i=t^*\) determines exactly one word \(x\) compatible with the view. The
symbols \(x_i,\dots,x_d\) occur in \(z\). For each \(i'<i\) recover \(x_{i'}\) by inverting
\(\pi_{c,t_{i'}}\) at \(y_{i'}\), where \(c\) is the tag of \(v\) at \(i'\). The only remaining
choice is an entry of \(T_{\role(v),t}\). As \(t\) varies these are precisely the entries of the
pooled list.
\end{proof}

At a position \(j\) in block \(i\), call the view \(z\) and the window \(w\) before \(j\)
the \emph{data} of the path at \(j\). The fine step also reads \(\beta=\by[j]\). Write
\(R(z,j,w,\beta)\) for this step. Distinct positions give different widths, and at a given
position the two prefixes determine \(z,w,\beta\). Thus we can count candidate rectangles
by counting views and slots.

Suppose \(z\) is a view of \(e\) with index \(t^*\), and \(i=\pos(e)\).
By Lemma~\ref{lem:uniview}, \(R(z,j,w,\beta)\) contains precisely the copies of vertices
\(v\in e\) with view \(z\) whose entries fit the slot. In particular,
\begin{equation}\label{eq:unirule}
  R(z,j,w,\beta)\in\cR
  \quad\Longleftrightarrow\quad
  \begin{gathered}
    \text{for each }v\in e,\text{ exactly one entry of}\\
    T_{\role(v),i,t^*}\text{ fits }(j,w,\beta).
  \end{gathered}
\end{equation}
Only the roles, block and index determine which lists occur in this test.
This is why the same table works for all views (Figure~\ref{fig:forcing}).

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small]
\foreach \k/\paneltext in {0/{every vertex has a copy outside \(F\)},1/{all copies of \(v_2\) are in \(F\)}}{
\begin{scope}[shift={(7.6*\k,0)}]
 \draw[black!60] (0,0) rectangle (5.2,2.4);
 \draw[black!60,dashed] (2.6,0) -- (2.6,2.4);
 \foreach \r/\lab in {0/{v_3},1/{v_2},2/{v_1}}{
   \draw[black!20] (0,.8*\r) -- (5.2,.8*\r);
   \node[anchor=east] at (-.1,.8*\r+.4) {\(\lab\)};
 }
 \node at (1.3,2.65) {\(\by[j]=0\)};
 \node at (3.9,2.65) {\(\by[j]=1\)};
 \node at (2.6,-.35) {\paneltext};
\end{scope}}
\begin{scope}
 \fill[warm!14] (0.03,0.03) rectangle (2.57,2.37);
 \foreach \x/\y in {1.3/2.0,1.0/1.2,1.6/.4}{\draw[black,thick,fill=white] (\x,\y) circle (.1);}
 \foreach \x/\y in {3.4/2.0,4.4/2.0,3.9/.4}{\fill[black] (\x,\y) circle (.1);}
 \draw[black,thick,fill=white] (3.6,1.2) circle (.1);
\end{scope}
\begin{scope}[shift={(7.6,0)}]
 \fill[accent!12] (0.03,0.03) rectangle (2.57,2.37);
 \draw[black,thick,fill=white] (1.2,2.0) circle (.1);
 \fill[black] (1.5,1.2) circle (.1);
 \draw[black,thick,fill=white] (.9,.4) circle (.1);
 \draw[black,thick,fill=white] (3.5,2.0) circle (.1);
 \fill[black] (3.3,1.2) circle (.1);
 \fill[black] (4.3,1.2) circle (.1);
 \fill[black] (4.0,.4) circle (.1);
\end{scope}
\end{tikzpicture}
\caption{Two windows for a fixed view of \(e=\{v_1,v_2,v_3\}\) before position \(j\). The bit
\(\by[j]\) assigns each copy to a slot. The shaded slots give rectangles of \(\cR\), since each
contains exactly one copy per vertex. Filled dots belong to \(F\). On the left, \(F\) misses the
shaded rectangle. On the right, \(F\) contains every copy of \(v_2\) with this view and
window.}\label{fig:forcing}
\end{figure}

For Proposition~\ref{prop:transfer}(ii) we use the following frame.
\begin{enumerate}
\item Let \(d=1+k(\Delta-1)\). Every edge intersects at most \(k(\Delta-1)\) other edges, so a
greedy procedure finds a map \(\pos\) as required.
\item Let \(\nrole=1+(k-1)\Delta\). Every vertex shares an edge with at most \((k-1)\Delta\) other
vertices, so a greedy procedure finds a map \(\role\) as required.
\item Choose a rational \(0<\rho<1\) with \((3d+1)\rho\le\delta\), and let
\(\xi=\rho\,4^{-\lceil1/\rho^2\rceil}\). We take a tagged permutation family with
\(\cor(\mu_c)\le\xi\) for every tag \(c\), as given by Lemma~\ref{lem:tagged}.
\item The fine alphabet is \(B=\{0,1\}\). The integer \(s\) and the table are fixed in
Section~\ref{sec:unitables}.
\end{enumerate}
For fixed \(k,\Delta,\delta,s,\nlist\), the construction takes polynomial time. Indeed,
\(d,r,\nwin\) are constants and \(q=O(|E|)\) by Lemma~\ref{lem:tagged}. There are \(|V|m\) points,
and we find the rectangles by testing~\eqref{eq:unirule} for \(O(|E|\,q^d)\) choices of an edge, a
view and a slot.

\subsection{Good tables}\label{sec:unitables}

The first property we need concerns tests that inspect one window per block. For such
tests a random entry in a list should behave almost like a uniform pair of fine words.
The second property concerns hitting sets. For each view there should be a position
where almost every window looks like the one on the right of Figure~\ref{fig:forcing}.
The vertex whose copies all belong to the hitting set may depend on the window.

\begin{definition}[Good table]\label{def:goodtable}
Let \(\rho>0\). A table for a frame has property (T1) if the following holds.
\begin{enumerate}
\item[(T1)] Let \(T_{u,t}\) be a list of the table. For every block \(i\) let \(j_i\) be a
position of block \(i\) and let \(A_i\) be a set of windows, which may be empty. Consider the
event that, for some block \(i\), the window of a pair of fine words before \(j_i\) belongs to
\(A_i\). The fraction of the entries of \(T_{u,t}\) for which this event occurs differs by at most
\(\rho\) from its probability for a uniformly random pair of fine words.
\end{enumerate}
A table for a frame with \(B=\{0,1\}\) is \emph{\(\rho\)-good} if it has property (T1) and the
following property.
\begin{enumerate}
\item[(T2)] Let \(i\) be a block, \(t^*\in[r]\), and \(U\) a set of \(k\) roles, and let some
entries of the pooled lists \(T_{u,i,t^*}\) with \(u\in U\) be \emph{marked}. Call a window \(w\)
\emph{decided} at a position \(j\) if there is a role \(u\in U\) such that all entries of
\(T_{u,i,t^*}\) with the window \(w\) before \(j\) are marked. Suppose that every slot of block
\(i\) that is fitted by exactly one entry of \(T_{u,i,t^*}\) for every \(u\in U\) is fitted by a
marked entry. Then there is a position of block \(i\) at which all but at most \(\rho\,\nwin\)
windows are decided.
\end{enumerate}
\end{definition}

In (T2) a window is decided, in particular, if some role \(u\in U\) has no entry with this window.

\begin{lemma}[Good tables exist]\label{lem:goodtable}
For all positive integers \(d,k,r,\nrole\) with \(k\le\nrole\) and every rational \(0<\rho<1\)
there is an integer \(s\ge1\) such that, for every frame with these parameters and with
\(B=\{0,1\}\), a \(\rho\)-good table with lists of length
\(\nlist=\lceil(d+1)/\rho^2\rceil\cdot2^{ds}\) exists.
\end{lemma}

\begin{proof}
The two properties refer only to the parameters of the frame, so it suffices to consider one
frame. We choose all entries of all lists independently and uniformly at random and show that,
when \(s\) is large, each of the two properties fails with probability less than \(1/2\). Write
\(n_0=\lceil(d+1)/\rho^2\rceil\), so that \(\nlist=n_0\,\nwin\).

For (T1), fix a list and the positions \(j_i\) and sets \(A_i\). By Hoeffding's inequality the
fraction of the \(\nlist\) entries for which the event occurs differs from its probability by more
than \(\rho\) with probability at most \(2\exp(-2\rho^2\nlist)\le2\exp(-2(d+1)\nwin)\). There are
\(\nrole\,r^d\) lists and at most \((s\,2^{\nwin})^d\) choices of the positions and sets. Hence
(T1) fails with probability at most
\[
   2\,\nrole\,r^d\,s^d\,2^{d\,\nwin}\exp\bigl(-2(d+1)\nwin\bigr)\ \le\ 2\,\nrole\,r^d\,s^d\exp(-\nwin),
\]
which tends to zero as \(s\to\infty\), because \(\nwin=2^{ds}\).

For (T2), fix \(i,t^*,U\) and specify the marked entries by their places in the lists before
drawing any words. The \(k\) pooled lists have \(k\,r^{d-1}\nlist\) entries in total. We reveal
first the words \(\bx\) of all these entries and then the bits of the words \(\by\), position by
position.

Consider a position \(j\) of block \(i\) just before the bits \(\by[j]\) are revealed. The windows
of all entries before \(j\) are known. A window is not decided at \(j\) exactly when for every
\(u\in U\) some entry of \(T_{u,i,t^*}\) with this window is not marked. Call a window
\emph{crowded} if more than \(n_1=\lceil2k\,r^{d-1}n_0/\rho\rceil\) entries of the \(k\) pooled
lists have this window. At most \(\rho\,\nwin/2\) windows are crowded. Suppose that more than
\(\rho\,\nwin\) windows are not decided. Then at least \(\rho\,\nwin/2\) windows are neither
decided nor crowded.

In each of them choose one unmarked entry for every \(u\in U\). With probability at least
\(2^{-n_1}\) the bit \(\by[j]\) equals \(0\) for the \(k\) chosen entries and \(1\) for all other
entries with this window. In that case the slot formed by \(j\), the window and the bit \(0\) is
fitted by exactly one entry of each pooled list, none of which is marked, so the hypothesis of
(T2) is violated. These events are independent for different windows. Hence, conditionally on
everything revealed before, the probability that more than \(\rho\,\nwin\) windows are not decided
at \(j\) and no slot with position \(j\) violates the hypothesis is at most
\[
   \bigl(1-2^{-n_1}\bigr)^{\rho\,\nwin/2}\ \le\ \exp\bigl(-\rho\,\nwin\,2^{-n_1-1}\bigr).
\]

Property (T2) fails for the fixed data only if this happens at each of the \(s\) positions of
block \(i\). Multiplying the conditional probabilities, we obtain the bound
\(\exp(-s\rho\,\nwin2^{-n_1-1})\). There are at most \(2^{k\,r^{d-1}n_0\nwin}\) sets of marked
entries and \(d\,r\binom{\nrole}{k}\) choices of \(i\), \(t^*\) and \(U\). Therefore (T2) fails
with probability at most
\[
   d\,r\binom{\nrole}{k}\exp\Bigl(\nwin\bigl(k\,r^{d-1}n_0-s\rho\,2^{-n_1-1}\bigr)\Bigr).
\]
The numbers \(n_0\) and \(n_1\) do not depend on \(s\), so this tends to zero as \(s\to\infty\).
\end{proof}

For \(s=1,2,\dots\), enumerate the tables of the prescribed size and test (T1) and (T2)
exhaustively. By Lemma~\ref{lem:goodtable} we eventually find a \(\rho\)-good table \(\cT\).
The search time depends only on \(k,\Delta,\delta\), since these parameters fix
\(d,r,\nrole,\rho\). Use this table to construct \((P,\cR)\).

\subsection{The choices forced by a hitting set}\label{sec:unichoice}

Fix a hitting set \(F\subseteq P\) and let \(F_v\) consist of the copies of \(v\) in \(F\).
For each edge and view, (T2) gives a rule for choosing one vertex of the edge from the
window of a path.

\begin{definition}[Vertex chosen by an edge]\label{def:unichoice}
Let \(z\) be a view of an edge \(e\), with index \(t^*\), and let \(i=\pos(e)\). Mark the entries
of the pooled lists \(T_{\role(v),i,t^*}\), \(v\in e\), that correspond under
Lemma~\ref{lem:uniview} to copies in \(F\). Since \(F\) meets every rectangle of \(e\), the
hypothesis of (T2) holds by~\eqref{eq:unirule}. Let \(j_{e,z}\) be a position of block \(i\) at
which all but at most \(\rho\,\nwin\) windows are decided.

We say that a window \(w\) is \emph{decided for \((e,z)\)} if it is decided at \(j_{e,z}\), that
is, if there is a vertex \(v\in e\) such that all copies of \(v\) that have the view \(z\) and the
window \(w\) before \(j_{e,z}\) belong to \(F\). We fix such a vertex and denote it by
\(o_{e,z}(w)\). For a window that is not decided, \(o_{e,z}(w)\) is an arbitrary fixed vertex of
\(e\).

For a path whose pair at block \(i\) has tag \(e\), the \emph{choice of \(e\) on the path} is
\(o_{e,z}(w)\), where \(z\) is the view of the path at block \(i\) and \(w\) is its window before
\(j_{e,z}\).
\end{definition}

For a decided window assigned to \(v\), all corresponding copies of \(v\) lie in \(F\). We use
(T1) to transfer the resulting probability bound from copies to paths, accounting separately for
undecided windows.

\begin{lemma}[Cost of a vertex]\label{lem:unicost}
Let \(v\) be a vertex. Under the path distribution of \(v\), the probability that some edge \(e\ni
v\) chooses \(v\) on the path is at most
\[
   |F_v|/m+(d+1)\rho .
\]
\end{lemma}
\begin{proof}
Fix the word \(x\) and the index vector \(t\) that determine the coarse words, and let \(\sigma\)
be the fraction of the \(\nlist\) copies of \(v\) with these \(x\) and \(t\) that belong to \(F\).

For every edge \(e\ni v\) let \(z_e\) be the view of the coarse path at block \(\pos(e)\), and let
\(A_e\) be the set of windows \(w\) that are decided for \((e,z_e)\) and have \(o_{e,z_e}(w)=v\).
The edges through \(v\) lie in different blocks, so the event
\[
   G:\quad\text{for some edge }e\ni v,\text{ the window before }j_{e,z_e}\text{ belongs to }A_e
\]
has the form required in (T1), with empty sets of windows for the unused blocks.
Whenever an entry of \(T_{\role(v),t}\) satisfies \(G\), the corresponding copy of \(v\)
has view \(z_e\) and a window in \(A_e\) for some \(e\ni v\). It therefore belongs to \(F\).
The fraction of entries satisfying \(G\) is at most \(\sigma\), so (T1) bounds the
probability of \(G\) for uniform fine words by \(\sigma+\rho\).

If an edge chooses \(v\) and \(G\) fails, its window is undecided. For each \(e\ni v\),
the position \(j_{e,z_e}\) is fixed once \(x,t\) are fixed. The window there is uniform,
so its probability of being undecided is at most \(\rho\). A union bound over at most
\(d\) incident edges gives a total probability of at most \(\sigma+(d+1)\rho\) that some
edge chooses \(v\). Now average over \(x,t\), for which \(\E\sigma=|F_v|/m\).
\end{proof}

\subsection{A common experiment for all vertices}\label{sec:unicommon}

So far we have charged each vertex for the edges that choose it under its own path
distribution. To get a vertex cover, we must make these choices on a single path.
As in Section~\ref{sec:mcdecode}, we extend the choices to all coarse pairs. We do this
jointly for all \(k\) vertices of an edge so that their probabilities sum to one for
every pair.

Let \(e\) be an edge and \(i=\pos(e)\). Fix the outer symbols of a view at block \(i\) and a pair
of fine words. For a pair \((x_i,y_i)\) of tag \(e\), the choice of \(e\) is then a function of
this pair with values in \(e\). We apply Lemma~\ref{lem:comparison} to this function with the set
of outcomes \(O=e\), the \(k\) features \(\chi_v(o)=\ind[o=v]\) for \(v\in e\), and distribution
\(\mu_e\). Each outcome has exactly one nonzero feature, and the choice of \(\xi\) ensures the
correlation bound. We obtain for every pair \((x_i,y_i)\in Q\times Q\) a probability distribution
on \(e\). Let \(\kappa_{e,v}\in[0,1]\) denote the probability that it assigns to \(v\). Thus
\(\kappa_{e,v}\) is a function of the view at block \(i\) and of the fine words, \(\sum_{v\in
e}\kappa_{e,v}=1\), and for every \(v\in e\) and all \(\varphi,\psi\colon Q\to[0,1]\),
\begin{equation}\label{eq:unismooth}
  \Bigl|\E_{\mu_e}\bigl[\ind[o_e\ne v]\,\varphi(x_i)\psi(y_i)\bigr]-\E_{\nu}\bigl[(1-\kappa_{e,v})\,\varphi(x_i)\psi(y_i)\bigr]\Bigr|\ \le\ 2\rho ,
\end{equation}
where \(o_e\) denotes the choice of \(e\).

\begin{definition}[Decoded cover]\label{def:unidecoded}
Draw a path \((x,y,\bx,\by)\) with all four words uniformly distributed and independent. Given the
path, every edge \(e\) selects one of its vertices, independently of the other edges, where \(v\in
e\) is selected with probability \(\kappa_{e,v}\). The \emph{decoded cover} \(S_F\) is the set of
selected vertices.
\end{definition}

\begin{lemma}[Size of the decoded cover]\label{lem:unisize}
\(\E|S_F|\le|F|/m+(3d+1)\rho\,|V|\).
\end{lemma}
\begin{proof}
It suffices to bound \(\Pr[v\in S_F]\) by \(|F_v|/m+(3d+1)\rho\) for each vertex \(v\) and sum over \(v\).

Condition on the fine words, which have the same uniform distribution in both experiments and are
independent of the coarse words. At block \(i=\pos(e)\) for \(e\ni v\), set \(\alpha_i=\ind[o_e\ne
v]\) and \(\beta_i=1-\kappa_{e,v}\), taking \(\alpha_i=1\) outside the support of
\(\mu_e\). Both depend only on the view at \(i\). At all other blocks set \(\alpha_i=\beta_i=1\). Under
the path distribution of \(v\), the product \(\prod_i\alpha_i\) indicates that no edge chooses
\(v\). In Definition~\ref{def:unidecoded}, conditional independence of the edge choices given the
path makes \(\prod_i\beta_i\) the conditional probability of \(v\notin S_F\).

Equation~\eqref{eq:unismooth} verifies~\eqref{eq:blockwise} with \(\eps_i=2\rho\) at blocks
assigned to edges through \(v\), and Lemma~\ref{lem:mixing} does so elsewhere.
Lemma~\ref{lem:replacement} bounds the difference of expectations by \(2d\rho\). Averaging over
the fine words and applying Lemma~\ref{lem:unicost} gives
\[
   \Pr[v\notin S_F]\ \ge\ 1-|F_v|/m-(d+1)\rho-2d\rho .\qedhere
\]
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:transfer}\textup{(ii)}]
The algorithm outputs the instance \((P,\cR)\) of Definition~\ref{def:uniinstance} for the
\(\rho\)-good table fixed in Section~\ref{sec:unitables}, and \(m=q^dr^d\nlist\). The properties
of the instance, the upper bound \(\opt\le m\,\tau(H)\) and the running time were established in
Section~\ref{sec:uniinstance}. A point lies in at most \(ds\) rectangles, and \(d\) and \(s\)
depend only on \(k\), \(\Delta\) and \(\delta\). For the lower bound let \(F\) be a hitting set.
Its decoded cover is a vertex cover, so Lemma~\ref{lem:unisize} and the choice of \(\rho\) give
\[
   \tau(H)\ \le\ \E|S_F|\ \le\ |F|/m+\delta|V| .\qedhere
\]
\end{proof}

\subsection{The integrality gap and an alternative source of hardness}\label{sec:uniremarks}

The standard relaxation of a covering problem assigns a weight in \([0,1]\) to every object that
may be selected, requires total weight at least one for every constraint, and minimizes the total
weight. When every constraint involves at most \(k\) objects, selecting all objects of weight at
least \(1/k\) shows that the optimum is at most \(k\) times the optimum of the relaxation.
Proposition~\ref{prop:transfer} implies that this cannot be improved for our instances.

\begin{corollary}\label{cor:unigap}
Let \(k\ge2\) and \(\eps>0\). There are instances of rectangle set cover with dyadic rectangles of
equal area in which every point lies in exactly \(k\) rectangles, and instances of discrete
rectangle hitting set with dyadic rectangles of equal area in which every rectangle contains
exactly \(k\) points, for which the optimum is at least \(k-\eps\) times the optimum of the
standard relaxation.
\end{corollary}
\begin{proof}
Let \(H\) be the complete \(k\)-uniform hypergraph on \(j\) vertices, so that \(\tau(H)=j-k+1\),
and apply Proposition~\ref{prop:transfer} with the maximum degree of \(H\) and a rational
\(\delta>0\). In both orientations every constraint involves exactly \(k\) of the \(jm\) copies,
so weight \(1/k\) on every copy is a feasible solution of the relaxation of value \(jm/k\). The
ratio is therefore at least
\[
   \frac{m\,(j-k+1-\delta j)}{jm/k}=k\Bigl(1-\frac{k-1}{j}-\delta\Bigr),
\]
which exceeds \(k-\eps\) when \(j\) is large and \(\delta\) is small.
\end{proof}

\begin{remark}[Hardness from the multilayered PCP]\label{rem:multilayer}
Theorem~\ref{thm:uniform} uses the Unique Games theorem only in Lemma~\ref{lem:ugsource}.
For \(k\ge3\), Section~\ref{sec:srcmultilayer} gives a second source of bounded-degree
hypergraphs, based on the multilayered PCP of Dinur, Guruswami, Khot and Regev~\cite{DGKR}.
The gap there is \(k-1-\gamma\). Taking \(\gamma=\eps/2\) for rational \(0<\eps<1\)
and applying Proposition~\ref{prop:transfer} with \(\delta k\Delta<\eps/(2k)\) proves
NP-hardness within \(k-1-\eps\) for both problems, independently of Unique Games.
The claim for any fixed \(\eps>0\) follows by decreasing \(\eps\) if necessary.
\end{remark}

\section{Maximum hitting}\label{sec:maxhit}

If \(b\) vertices meet every edge, the \(bm\) copies of these vertices hit every rectangle
in the construction of Section~\ref{sec:uniinstance}. The difficulty with a partial solution
\(F\subseteq P\) is that it may miss many rectangles in each view. We can no longer invoke
(T2) to find windows in which \(F\) contains all copies of some vertex.

Instead, fix an edge, a view and a window. If the next fine symbol singled out a uniform
copy of each vertex, independently, then the probability of missing all \(k\) copies would
be the product of the fractions left unselected by \(F\). We enlarge the fine alphabet and
build a table that gives this estimate, on average over positions and windows, for every
choice of \(F\).

There is still a problem. The fraction selected for a vertex can depend on which incident
edge we are examining. We repeat the sequence of blocks and show that, on average, these
fractions change little if we condition only on the symbols common to all steps of a
repetition. This gives a single selection probability for each vertex.

\subsection{The source and the instance}\label{sec:mhinstance}

\begin{lemma}[Uniform source]\label{lem:mhsource}
For every rational \(0<\gamma<1/4\), we can fix an integer \(k\ge2\) and reduce \SAT{}
in polynomial time to coverage instances \((H,b)\) in
which \(H\) is \(k\)-uniform, every degree is at most \(k\), and \(|V|\le2k^3b\).
The instance is complete if the formula is satisfiable and \(\gamma\)-sound otherwise.
\end{lemma}
\begin{proof}
Let \((H_0,b)\) be the coverage instance of Lemma~\ref{lem:curve}, with vertex set \(V_0\) and the
constant \(k_\gamma\), and let \(k=\max\{2,k_\gamma\}\). Pad each edge to size \(k\) with new
vertices used only in that edge. Then \(H\) is \(k\)-uniform with degrees at most \(k\). Every
edge contains a vertex of \(V_0\), so there are at most \(k|V_0|\) edges and
\(|V|\le(1+k^2)|V_0|\le2k^3b\).

Any cover of \(H_0\) still meets every edge of \(H\). For soundness, let \(S\subseteq V\)
and replace each new vertex of \(S\) by any original vertex of its edge. The resulting
\(S_0\subseteq V_0\) has size at most \(|S|\) and meets all the edges met by \(S\). Thus
\[
   \cov_H(S)\le\cov_{H_0}(S_0)\le1-e^{-|S_0|/b}+\gamma\le1-e^{-|S|/b}+\gamma .\qedhere
\]
\end{proof}

Fix a rational \(0<\gamma<1/4\), let \(k\) be the constant of Lemma~\ref{lem:mhsource}, and let
\((H,b)\) with \(H=(V,E)\) be a coverage instance as in that lemma. We also fix an integer
\(\nrep\ge1\), the number of \emph{repetitions}, and a rational \(0<\rho<1\). We choose both in
Section~\ref{sec:mhproof} in terms of \(\gamma\) and \(k\).

Obtain \(H^{\mathrm{rep}}\) by replacing every edge \(e\) with \(\nrep\) copies \((e,i)\),
\(i\in[\nrep]\), on the same vertices. A set of vertices meets the same fraction of the edges in
\(H\) and in \(H^{\mathrm{rep}}\). We apply the construction of Section~\ref{sec:uniinstance} to
\(H^{\mathrm{rep}}\), with the following frame (Definition~\ref{def:frame}).
\begin{enumerate}
\item Let \(d_0=1+k(k-1)\), and let \(\pos_0\colon E\to[d_0]\) be a map such that any two edges
with the same value are disjoint. Such a map exists because every edge intersects at most
\(k(k-1)\) other edges. The number of blocks is \(d=d_0\,\nrep\), and
\(\pos(e,i)=(i-1)d_0+\pos_0(e)\). The blocks \((i-1)d_0+1,\dots,id_0\) form \emph{repetition
\(i\)}.
\item Let \(\nrole=1+(k-1)k\), and let \(\role\colon V\to[\nrole]\) be injective on every edge.
\item The tagged permutation family is given by Lemma~\ref{lem:tagged} for the tag set
\((E\times[\nrep])\cup\{\blank\}\) and \(\xi=1/4\). As before \(Q\) is its alphabet, \(q=|Q|\),
and \(r\) its degree, which is a power of two and an absolute constant.
\item Let \(n_0\) be the smallest power of two with \(n_0\ge(d+1)/\rho^2\). The fine alphabet
\(B\) has size \(|B|=n_0\,r^{d-1}\). The number \(s\) of fine positions per block is fixed in
Section~\ref{sec:mhtables}.
\end{enumerate}
We use tables with lists of length \(\nlist=n_0\,\nwin\), where \(\nwin=|B|^{ds}\). Let
\((P,\cR)\) be the instance of this frame and of a table \(\cT\)
(Definition~\ref{def:uniinstance}), and let \(m=q^dr^d\nlist\) be the number of copies of a
vertex. The reduction will output \((P,\cR)\) with the budget \(bm\).

Each original edge has one block in each repetition, at the same relative position
(Figure~\ref{fig:repetitions}). Lemmas~\ref{lem:uniincidence} and~\ref{lem:uniview} apply
to \(H^{\mathrm{rep}}\). The reason for the choice of \(|B|\) is that a pooled list has
\(r^{d-1}\nlist=|B|\nwin\) entries, exactly the number of slots at any one position.
Thus each slot receives one entry on average.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small]
\foreach \i in {1,...,6}{
  \draw[black!55] (2.1*\i,0) rectangle (2.1*\i+1.9,.6);
  \draw[black!55] (2.1*\i,.75) rectangle (2.1*\i+1.9,1.35);
}
\foreach \i in {1,2,3}{\fill[accent!22] (2.1*\i,0) rectangle (2.1*\i+1.9,.6);\draw[accent] (2.1*\i,0) rectangle (2.1*\i+1.9,.6);}
\foreach \i in {5,6}{\fill[accent!22] (2.1*\i,.75) rectangle (2.1*\i+1.9,1.35);\draw[accent] (2.1*\i,.75) rectangle (2.1*\i+1.9,1.35);}
\fill[warm!16] (2.1*4,0) rectangle (2.1*4+1.9,.6);
\fill[warm!16] (2.1*4,.75) rectangle (2.1*4+1.9,1.35);
\draw[warm,thick] (2.1*4-.06,-.08) rectangle (2.1*4+1.96,1.43);
\foreach \i in {1,2,3}{\node at (2.1*\i+.95,.3) {\(\hy\)};\node[black!45] at (2.1*\i+.95,1.05) {\(\hx\)};}
\foreach \i in {5,6}{\node[black!45] at (2.1*\i+.95,.3) {\(\hy\)};\node at (2.1*\i+.95,1.05) {\(\hx\)};}
\node at (2.1*4+.95,.3) {\(\hy\)};\node at (2.1*4+.95,1.05) {\(\hx\)};
\node[anchor=east] at (1.95,1.05) {horizontal};
\node[anchor=east] at (1.95,.3) {vertical};
\foreach \i/\lab in {1/1,2/2,3/{\cdots},4/{i},5/{\cdots},6/{\nrep}}{\node at (2.1*\i+.95,1.65) {\(\lab\)};}
\node[anchor=east] at (1.95,1.65) {repetition};
\node[anchor=north] at (2.1*4+.95,-.15) {\(d_0\) blocks};
\end{tikzpicture}
\caption{A path with \(\nrep\) repetitions. The steps in repetition \(i\) all read the vertical
block symbols of earlier repetitions and the horizontal block symbols of later ones. These shaded
symbols form the exterior of repetition \(i\). The symbols read within repetition \(i\) depend on
the step.}\label{fig:repetitions}
\end{figure}

\subsection{Balanced tables}\label{sec:mhtables}

Suppose \(a\) entries with the same window receive independent uniform symbols. The
probability that exactly one receives a prescribed symbol is
\[
  p_1(a)=\frac{a}{|B|}\Bigl(1-\frac1{|B|}\Bigr)^{a-1}\qquad(a\ge0).
\]
If there are \(|B|\) such entries in each of \(k\) independent lists, the probability of
getting one from each list is
\[
  p_0=p_1(|B|)^k=\Bigl(1-\frac1{|B|}\Bigr)^{k(|B|-1)}\ge e^{-k}.
\]
The next condition allows the counts to vary from window to window.

\begin{definition}[Balanced table]\label{def:balanced}
A table for the frame of Section~\ref{sec:mhinstance} is \emph{\(\rho\)-balanced} if it has
property \textup{(T1)} of Definition~\ref{def:goodtable} and the following property.
\begin{enumerate}
\item[(T3)] Let \(i\) be a block, \(t^*\in[r]\), and \(U\) a set of \(k\) roles, and let some
entries of the pooled lists \(T_{u,i,t^*}\) with \(u\in U\) be marked. For a position \(j\) of
block \(i\), a window \(w\) and \(u\in U\), let \(\sigma_u(j,w)\) be the fraction of marked
entries among the entries of \(T_{u,i,t^*}\) that have the window \(w\) before \(j\), and zero if
there is no such entry. Call a slot of block \(i\) \emph{exact} if for every \(u\in U\) exactly
one entry of \(T_{u,i,t^*}\) fits it, and \emph{missed} if it is exact and none of these \(k\)
entries is marked. Then the fraction of the \(s\,|B|\,\nwin\) slots of block \(i\) that are missed
differs by at most \((2k+1)\rho\) from
\[
   p_0\cdot\E_{j,w}\Bigl[\prod_{u\in U}\bigl(1-\sigma_u(j,w)\bigr)\Bigr],
\]
where \(j\) is a uniformly random position of block \(i\) and \(w\) is a uniformly random window.
\end{enumerate}
\end{definition}

When no entry is marked, (T3) says that the fraction of exact slots is within \((2k+1)\rho\) of \(p_0\).

\begin{lemma}[Balanced tables exist]\label{lem:balanced}
For the parameters \(d,k,r,\nrole,\rho,n_0\) and \(|B|\) of Section~\ref{sec:mhinstance} there is
an integer \(s\ge1\) for which a \(\rho\)-balanced table exists.
\end{lemma}
\begin{proof}
Draw all entries independently and uniformly. The proof of Lemma~\ref{lem:goodtable} gives (T1)
with probability tending to one since \(\nlist\ge(d+1)\nwin/\rho^2\) and \(\nwin=|B|^{ds}\). We
prove a concentration bound and then combine it with (T1) to obtain (T3).

Fix \(i,t^*,U\) and specify the marked entries by their indices before drawing the table.
For \(j\) in block \(i\) let \(n_u(j,w)\) count the entries of \(T_{u,i,t^*}\) with window \(w\)
before \(j\). We will show that with probability tending to one, for all choices of
\(i,t^*,U\) and markings simultaneously, the number of missed slots differs by at most
\(\rho\,s\,|B|\,\nwin\) from
\begin{equation}\label{eq:mhmean}
   \sum_{j,w}|B|\prod_{u\in U}\Bigl[p_1\bigl(n_u(j,w)\bigr)\bigl(1-\sigma_u(j,w)\bigr)\Bigr],
\end{equation}
where the sum runs over the positions of block \(i\) and all windows.
The expression in~\eqref{eq:mhmean} is itself random, since the windows depend on earlier
symbols.

Reveal the words \(\bx\) in the \(k\) pooled lists, then the symbols of \(\by\) in order.
Just before position \(j\) we know all the windows there. For a slot \((j,w,\beta)\)
and a role \(u\), the probability that exactly one entry fits is \(p_1(n_u(j,w))\).
Conditional on this event, the entry is uniform among those with window \(w\), so it is
unmarked with probability \(1-\sigma_u(j,w)\). If the window is empty the contribution
is zero. The fresh symbols are independent across roles. Summing over the \(|B|\)
choices of \(\beta\) and all \(w\) gives exactly the \(j\)-th term of~\eqref{eq:mhmean}
as the conditional expectation of the number of missed slots at \(j\).

For each \(j\) in block \(i\), reveal its \(k\,|B|\,\nwin\) symbols one at a time.
Track the conditional expectation of the number of missed slots \emph{at this position}.
Changing a symbol affects at most two of these slots, so each increment lies in a
conditional interval of length two. Their sum at \(j\) is the actual count minus its
conditional expectation just before \(j\). We can concatenate the increments over the
\(s\) positions because each has mean zero given all previous revelations. This gives
\(s\,k\,|B|\,\nwin\) martingale differences whose sum is the total count minus
\eqref{eq:mhmean}. By Azuma--Hoeffding, the probability that its absolute value exceeds
\(\rho\,s\,|B|\,\nwin\) is at most
\[
   2\exp\Bigl(-\frac{2(\rho\,s\,|B|\,\nwin)^2}{4\,s\,k\,|B|\,\nwin}\Bigr)=2\exp\Bigl(-\frac{\rho^2s\,|B|\,\nwin}{2k}\Bigr).
\]
There are \(2^{k|B|\nwin}\) markings and \(d\,r\binom{\nrole}{k}\) choices of \(i,t^*,U\).
The union bound therefore gives a failure probability of at most
\[
   2d\,r\binom{\nrole}{k}
   \exp\!\left(|B|\,\nwin\left(k\ln 2-\frac{\rho^2s}{2k}\right)\right),
\]
which tends to zero as \(s\to\infty\).

To deduce (T3), fix \(u\in U\) and a position \(j\) of block \(i\). Apply (T1) at \(j\) to each of
the \(r^{d-1}\) constituent lists of \(T_{u,i,t^*}\). For any set of windows, its frequency in the
pooled list differs from its uniform measure by at most \(\rho\). Taking the windows with
\(n_u(j,w)>|B|\) and their complement gives
\[
   \sum_{w}\Bigl|\frac{n_u(j,w)}{|B|}-1\Bigr|\ \le\ 2\rho\,\nwin .
\]
For every integer \(a\ge0\) we have \(|p_1(a+1)-p_1(a)|\le1/|B|\). Indeed, adding an entry
can affect the event only if the new entry receives the prescribed symbol.
Thus \(\bigl|p_1(n_u(j,w))-p_1(|B|)\bigr|\le\bigl|n_u(j,w)/|B|-1\bigr|\).
By telescoping the products of factors in \([0,1]\), replacing each \(p_1(n_u(j,w))\)
in~\eqref{eq:mhmean} by \(p_1(|B|)\) changes the sum by at most
\[
   |B|\sum_{j,w}\sum_{u\in U}\Bigl|\frac{n_u(j,w)}{|B|}-1\Bigr|\ \le\ 2k\rho\,s\,|B|\,\nwin .
\]
After the replacement the sum equals \(s\,|B|\,\nwin\cdot p_0\,\E_{j,w}\prod_u(1-\sigma_u(j,w))\).
Together with the concentration property this is (T3).
\end{proof}

As in Section~\ref{sec:unitables}, exhaustive search finds the least such \(s\) and a
\(\rho\)-balanced table \(\cT\) in time depending only on \(k,\nrep,\rho\).

Fix \(F\subseteq P\), an edge \((e,i)\) of \(H^{\mathrm{rep}}\), a view \(z\) of this edge and a
position \(j\) of its block. For each \(v\in e\) and window \(w\), let \(\sigma_v(z,j,w)\) be the
fraction of copies of \(v\) with view \(z\) and window \(w\) before \(j\) that lie in \(F\). Set
this fraction to zero if there is no such copy.

\begin{lemma}[Counting rectangles]\label{lem:mhcount}
Let \(z\) be a view of an edge \((e,i)\) of \(H^{\mathrm{rep}}\). Among the \(s\,|B|\,\nwin\) fine
steps \(R(z,j,w,\beta)\) with this view, the fraction that are rectangles of \(\cR\) differs from
\(p_0\) by at most \((2k+1)\rho\), and the fraction that are rectangles of \(\cR\) containing no
point of \(F\) differs by at most \((2k+1)\rho\) from
\[
   p_0\cdot\E_{j,w}\Bigl[\prod_{v\in e}\bigl(1-\sigma_v(z,j,w)\bigr)\Bigr],
\]
where \(j\) is a uniformly random position of the block of \((e,i)\) and \(w\) a uniformly random window.
\end{lemma}
\begin{proof}
Let \(t^*\) be the index of \(z\). By~\eqref{eq:unirule} the fine step of a slot is a rectangle of
\(\cR\) exactly when the slot is exact for the pooled lists \(T_{\role(v),\pos(e,i),t^*}\), \(v\in
e\). Mark the entries that correspond to copies in \(F\) under Lemma~\ref{lem:uniview}. Then the
rectangle contains no point of \(F\) exactly when the slot is missed, and \(\sigma_v(z,j,w)\) is
the fraction \(\sigma_u(j,w)\) of (T3) for \(u=\role(v)\). The second claim is (T3), and the first
is (T3) without marked entries.
\end{proof}

\subsection{A second-moment bound for independent pairs}\label{sec:mhpairs}

Two steps in different repetitions may read many of the same symbols. What helps us is
that, in every intervening repetition, one step reads the horizontal symbols and the
other reads the vertical symbols. To exploit the small correlation between these two
groups of symbols we decompose functions according to the repetitions on which they
depend.

Let \(\omega_1,\dots,\omega_j\) be independent random variables with finitely many values, where
each \(\omega_i=(X_i,Y_i)\) is a pair. Real functions of \(\omega=(\omega_1,\dots,\omega_j)\) form
a Euclidean space with the inner product \(\E[D\,D']\) and the norm \(\|D\|=(\E D^2)^{1/2}\). We
say that a function \(D\) \emph{depends on \(\omega_i\) only through \(X_i\)} if it is a function
of \(X_i\) and of the \(\omega_{i'}\) with \(i'\ne i\), and similarly for \(Y_i\). The
\emph{correlation} \(\cor(X_i,Y_i)\) is the maximum of \(|\E[\varphi(X_i)\psi(Y_i)]|\) over all
functions with \(\E\varphi(X_i)=\E\psi(Y_i)=0\) and \(\|\varphi(X_i)\|=\|\psi(Y_i)\|=1\).
We take it to be zero if one variable is constant. For a pair with uniform marginals and
distribution \(\mu\) on \(Q\times Q\) this agrees with Definition~\ref{def:cor}.

For \(i\in[j]\) let \(\E_i\) be the operator that averages a function over \(\omega_i\), that is,
\(\E_iD=\E[D\mid\omega_{i'},\,i'\ne i]\). The operators \(\E_1,\dots,\E_j\) are orthogonal
projections and commute. For \(S\subseteq[j]\) put
\[
   D_S=\prod_{i\in S}(1-\E_i)\prod_{i\notin S}\E_i\;D .
\]
Expanding the product of the identities \(1=\E_i+(1-\E_i)\) gives \(D=\sum_SD_S\). Commutativity
and orthogonality give the following properties.
\begin{enumerate}
\item[(O1)] \(\E[D_S\,D'_{S'}]=0\) for all functions \(D,D'\) and all \(S\ne S'\). Hence
\(\E[D\,D']=\sum_S\E[D_SD'_S]\) and \(\|D\|^2=\sum_S\|D_S\|^2\).
\item[(O2)] \(\E_iD_S=0\) for \(i\in S\), and \(D_S\) does not depend on \(\omega_i\) for \(i\notin S\).
\item[(O3)] If \(\E_iD=0\), then \(D_S=0\) for every \(S\) with \(i\notin S\).
\item[(O4)] If \(D\) depends on \(\omega_i\) only through \(X_i\), then so does every \(D_S\), and
likewise for \(Y_i\).
\end{enumerate}
For (O4) note that averaging over \(\omega_{i'}\) with \(i'\ne i\) preserves the property, and
that \(\E_iD\) does not depend on \(\omega_i\) at all.

\begin{lemma}[Correlation across several pairs]\label{lem:mhchain}
Let \(J\subseteq[j]\) and \(0\le\rho_0\le1\), and suppose that \(\cor(X_i,Y_i)\le\rho_0\) for
every \(i\in J\). Let \(D\) and \(D'\) be functions of \(\omega\) such that, for every \(i\in J\),
the function \(D\) depends on \(\omega_i\) only through \(X_i\), the function \(D'\) depends on
\(\omega_i\) only through \(Y_i\), and \(\E_iD'=0\). Then
\[
   \bigl|\E[D\,D']\bigr|\ \le\ \rho_0^{|J|}\,\|D\|\,\|D'\|.
\]
\end{lemma}
\begin{proof}
We use induction on \(|J|\). For \(J=\emptyset\) the claim is the Cauchy--Schwarz inequality. Let
\(i\in J\), and let \(D''\) be the conditional expectation of \(D'\) given \(X_i\) and all
\(\omega_{i'}\) with \(i'\ne i\). Since \(D\) is a function of these variables,
\(\E[DD']=\E[DD'']\). Fix the values of the \(\omega_{i'}\) with \(i'\ne i\). Then \(D'\) is a
function \(\psi(Y_i)\) with mean zero and \(D''=\E[\psi(Y_i)\mid X_i]\), so by the definition of
the correlation
\[
   \E\bigl[D''^{\,2}\bigr]=\E\bigl[D''\,\psi(Y_i)\bigr]\ \le\ \rho_0\,\|D''\|\,\|\psi(Y_i)\| ,
\]
where the expectations are over \(\omega_i\) and we used that \(D''\) has mean zero as well. Thus
\(\E[D''^2]\le\rho_0^2\,\E[D'^2]\) for fixed \(\omega_{i'}\), and averaging gives
\(\|D''\|\le\rho_0\|D'\|\).

The functions \(D\) and \(D''\) satisfy the hypotheses of the lemma for the set
\(J\setminus\{i\}\). Indeed, for \(i'\) in this set, \(D''\) depends on \(\omega_{i'}\) only
through \(Y_{i'}\), and \(\E_{i'}D''=0\) because the average over \(\omega_{i'}\) can be taken
before the conditional expectation. By the induction hypothesis,
\(|\E[DD'']|\le\rho_0^{|J|-1}\|D\|\,\|D''\|\le\rho_0^{|J|}\|D\|\,\|D'\|\).
\end{proof}

\begin{lemma}[Tensorization of correlation]\label{lem:mhproduct}
If \(\cor(X_i,Y_i)\le\rho_0\) for every \(i\in[j]\), then the pair formed by \(X=(X_1,\dots,X_j)\)
and \(Y=(Y_1,\dots,Y_j)\) satisfies \(\cor(X,Y)\le\rho_0\).
\end{lemma}
\begin{proof}
Let \(D=\varphi(X)\) and \(D'=\psi(Y)\) have mean zero, so that \(D_\emptyset=D'_\emptyset=0\). By
(O1), \(\E[DD']=\sum_{S\ne\emptyset}\E[D_SD'_S]\). By (O4) and (O2), the functions \(D_S\) and
\(D'_S\) satisfy the hypotheses of Lemma~\ref{lem:mhchain} with \(J=S\). Hence
\[
\begin{aligned}
   \bigl|\E[DD']\bigr|
    &\le \sum_{S\ne\emptyset}\rho_0^{|S|}\,\|D_S\|\,\|D'_S\|\\
    &\le \rho_0\Bigl(\sum_S\|D_S\|^2\Bigr)^{1/2}
                 \Bigl(\sum_S\|D'_S\|^2\Bigr)^{1/2}
     =\rho_0\,\|D\|\,\|D'\| .
 \end{aligned}\qedhere
\]
\end{proof}

In our application \(\omega_i\) describes repetition \(i\), and \(D_i\) measures the additional
information a step obtains beyond the exterior of the repetition.

\begin{lemma}[Second moment]\label{lem:mhsecond}
Suppose that \(\cor(X_i,Y_i)\le1/2\) for every \(i\in[j]\). For \(i\in[j]\) let
\[
   Z_i=(Y_1,\dots,Y_{i-1},\,X_{i+1},\dots,X_j),
\]
and let \(D_i\) be a function of \(Z_i\) and \(\omega_i\) with \(\E[D_i\mid Z_i]=0\). Then
\[
   \E\Bigl[\Bigl(\sum_{i=1}^jD_i\Bigr)^2\Bigr]\ \le\ 5\sum_{i=1}^j\E\bigl[D_i^2\bigr].
\]
\end{lemma}
\begin{proof}
Write \(D_{i,S}\) for the component \((D_i)_S\). The function \(D_i\) depends on the
\(\omega_{i'}\) with \(i'\ne i\) only through \(Z_i\), and \(\omega_i\) is independent of them, so
\(\E_iD_i=\E[D_i\mid Z_i]=0\). By (O3), \(D_{i,S}=0\) unless \(i\in S\).

Let \(i<i'\) be two elements of a set \(S\), and let \(J\) be the set of elements of \(S\) that
lie strictly between them. For \(i''\in J\), the function \(D_i\) depends on \(\omega_{i''}\) only
through \(X_{i''}\), which is part of \(Z_i\), and \(D_{i'}\) depends on \(\omega_{i''}\) only
through \(Y_{i''}\), which is part of \(Z_{i'}\). By (O4) and (O2) the components \(D_{i,S}\) and
\(D_{i',S}\) satisfy the hypotheses of Lemma~\ref{lem:mhchain} for \(J\), and therefore
\[
   \bigl|\E[D_{i,S}D_{i',S}]\bigr|\ \le\ 2^{-|J|}\,\|D_{i,S}\|\,\|D_{i',S}\| .
\]
For a fixed \(i\in S\) and each \(\ell\ge0\), there are at most two indices \(i'\in S\setminus\{i\}\)
with exactly \(\ell\) elements of \(S\) strictly between \(i\) and \(i'\), one on each side.
Including the diagonal term, the coefficients in this row sum to at most
\(1+2\sum_{\ell\ge0}2^{-\ell}=5\).
Using (O1) and \(2\|D\|\|D'\|\le\|D\|^2+\|D'\|^2\), we get
\[
 \begin{aligned}
   \E\Bigl[\Bigl(\sum_iD_i\Bigr)^2\Bigr]
    &=\sum_S\sum_{i,i'\in S}\E[D_{i,S}D_{i',S}]\\
    &\le 5\sum_S\sum_{i\in S}\|D_{i,S}\|^2
     =5\sum_i\|D_i\|^2 .
 \end{aligned}\qedhere
\]
\end{proof}

\subsection{Conditioning on the exterior of a repetition}\label{sec:mhexterior}

Fix a set \(F\subseteq P\) in the instance constructed with the balanced table \(\cT\), and
fix a vertex \(v\). At a position \(j\), the data consist of the view of its block and the
window before \(j\). Recall Figure~\ref{fig:repetitions}. In repetition \(i\), every
position's data include the vertical block symbols of the earlier repetitions and the
horizontal block symbols of the later ones. We call these common symbols the
\emph{exterior of repetition \(i\)}.

For a path, let \(\sigma_{v,j}\) be the fraction of copies of \(v\) in \(F\) among those with the
same data at \(j\). Define \(\bar\sigma_{v,i}\) analogously using the exterior of repetition
\(i\). Set either fraction to zero if the corresponding set of copies is empty. For \(j\) in the
block of \((e,i)\) with \(v\in e\) and data \((z,w)\) of that edge,
\(\sigma_{v,j}=\sigma_v(z,j,w)\) from Lemma~\ref{lem:mhcount}. Under the copy distribution these
fractions are conditional probabilities of membership in \(F\) given the data and the exterior,
respectively.

We write \(\E^{\mathrm{copy}}_v\) and \(\E^{\mathrm{path}}_v\) for expectations under the copy
distribution and the path distribution of \(v\).

\begin{lemma}[Copies and paths]\label{lem:mhcopies}
Let \(\varphi_1\) be a function of the data at a fine position \(j_1\), with values in
\([0,1]\). Then
\[
   \bigl|\E^{\mathrm{copy}}_v[\varphi_1]-\E^{\mathrm{path}}_v[\varphi_1]\bigr|\le\rho .
\]
If \(\varphi_2\) is a second such function at a position \(j_2\) in a different block, then
\[
   \bigl|\E^{\mathrm{copy}}_v[\varphi_1\varphi_2]
        -\E^{\mathrm{path}}_v[\varphi_1\varphi_2]\bigr|\le\rho .
\]
\end{lemma}
\begin{proof}
Condition on \(x,t\), whose joint law is the same in both distributions. The functions
\(\varphi_1,\varphi_2\) now depend only on their respective windows. For indicators the first
bound follows directly from (T1). The second follows by applying (T1) to the union of the two
complementary events. For general functions integrate the indicator bounds over their level sets,
as in Lemma~\ref{lem:comparison}, and average over \(x,t\).
\end{proof}

The next lemma shows that we lose little, on average, by keeping only the exterior.
It allows us to choose any one position in each repetition. Put
\[
   \eta=2\sqrt{5/\nrep+4\rho}+5\rho .
\]

\begin{lemma}[Averaging over repetitions]\label{lem:mhaverage}
For every repetition \(i\) let \(j_i\) be a fine position of repetition \(i\). Then
\[
   \frac1{\nrep}\sum_{i=1}^{\nrep}\E^{\mathrm{path}}_v\bigl|\sigma_{v,j_i}-\bar\sigma_{v,i}\bigr|\ \le\ \eta .
\]
\end{lemma}
\begin{proof}
Write \(\sigma_i=\sigma_{v,j_i}\), \(\bar\sigma_i=\bar\sigma_{v,i}\),
\(\E^{\mathrm{c}}=\E^{\mathrm{copy}}_v\) and \(\E^{\mathrm{p}}=\E^{\mathrm{path}}_v\).
Under the copy distribution let \(\ind_F\) indicate membership of the copy in \(F\).
Write \(Z_i\) for the exterior of repetition \(i\), and put
\[
   \chi_i=\ind[\sigma_i\ge\bar\sigma_i],\qquad
   \bar\chi_i=\E^{\mathrm{p}}[\chi_i\mid Z_i],\qquad
   D_i=\chi_i-\bar\chi_i .
\]
Both \(\chi_i\) and \(\bar\chi_i\) take values in \([0,1]\) and depend only on the data
at \(j_i\). We use the copy distribution to relate the discrepancy to membership in \(F\).
We center \(\chi_i\) under the path distribution, where the repetitions are independent.

Under the copy distribution \(\sigma_i\) and \(\bar\sigma_i\) are conditional expectations of
\(\ind_F\) and therefore have the same mean. Hence
\[
   \E^{\mathrm{c}}|\sigma_i-\bar\sigma_i|=2\,\E^{\mathrm{c}}\bigl[(\sigma_i-\bar\sigma_i)\chi_i\bigr]=2\,\E^{\mathrm{c}}[\ind_F\,\chi_i]-2\,\E^{\mathrm{c}}[\bar\sigma_i\chi_i],
\]
because \(\chi_i\) depends only on the data at \(j_i\). To compare the last expectation with
\(\E^{\mathrm{c}}[\ind_F\,\bar\chi_i]\), apply
Lemma~\ref{lem:mhcopies} twice to obtain
\[
 \begin{aligned}
   \E^{\mathrm{c}}[\bar\sigma_i\chi_i]
   &\ge \E^{\mathrm{p}}[\bar\sigma_i\chi_i]-\rho
    =\E^{\mathrm{p}}[\bar\sigma_i\bar\chi_i]-\rho\\
   &\ge \E^{\mathrm{c}}[\bar\sigma_i\bar\chi_i]-2\rho
    =\E^{\mathrm{c}}[\ind_F\,\bar\chi_i]-2\rho .
 \end{aligned}
\]
The equalities use that \(\bar\sigma_i\) and \(\bar\chi_i\), respectively, are functions
of \(Z_i\). Thus
\(\E^{\mathrm{c}}|\sigma_i-\bar\sigma_i|\le2\,\E^{\mathrm{c}}[\ind_FD_i]+4\rho\).
Applying Lemma~\ref{lem:mhcopies} once more, now to \(|\sigma_i-\bar\sigma_i|\), gives
\[
   \E^{\mathrm{p}}|\sigma_i-\bar\sigma_i|\ \le\ 2\,\E^{\mathrm{c}}[\ind_F\,D_i]+5\rho .
\]

Summing over \(i\) and using the Cauchy--Schwarz inequality,
\[
   \sum_i\E^{\mathrm{c}}[\ind_F\,D_i]\ \le\ \Bigl(\E^{\mathrm{c}}\Bigl[\Bigl(\sum_iD_i\Bigr)^2\Bigr]\Bigr)^{1/2}.
\]
For \(i\ne i'\), expanding \(D_iD_{i'}\) gives four signed products of \([0,1]\)-valued functions
of data in distinct blocks. For \(i=i'\), \(D_i^2\) itself is a \([0,1]\)-valued function of one
block's data. Thus Lemma~\ref{lem:mhcopies} bounds the change in each expectation by at most
\(4\rho\), giving
\[
   \E^{\mathrm{c}}\Bigl[\Bigl(\sum_iD_i\Bigr)^2\Bigr]\ \le\ \E^{\mathrm{p}}\Bigl[\Bigl(\sum_iD_i\Bigr)^2\Bigr]+4\rho\,\nrep^2 .
\]

Under the path distribution, let \(X_i,Y_i\) collect the horizontal and vertical block symbols of
repetition \(i\), respectively. The pairs \((X_i,Y_i)\) are independent across repetitions. Each
consists of independent coarse and fine pairs. Every coarse pair has correlation at most \(1/4\)
by construction, and the two symbols of a fine pair are independent. Lemma~\ref{lem:mhproduct}
thus gives \(\cor(X_i,Y_i)\le1/4\). Since \(D_i\) depends only on \((X_i,Y_i)\) and the exterior
\((Y_1,\dots,Y_{i-1},X_{i+1},\dots,X_{\nrep})\), has conditional mean zero given this exterior,
and satisfies \(|D_i|\le1\), Lemma~\ref{lem:mhsecond} yields
\(\E^{\mathrm{p}}[(\sum_iD_i)^2]\le5\,\nrep\).

Combining the bounds gives
\[
   \sum_{i}\E^{\mathrm{p}}|\sigma_i-\bar\sigma_i|\ \le\ 2\sqrt{5\,\nrep+4\rho\,\nrep^2}+5\rho\,\nrep=\eta\,\nrep .\qedhere
\]
\end{proof}

\subsection{Decoding and the proof of Theorem~\ref{thm:maxhit}}\label{sec:mhproof}

\begin{definition}[Decoded set]\label{def:mhdecoded}
Draw a repetition \(i\) uniformly and draw its exterior symbols independently and
uniformly. Use this same exterior for all vertices. Conditional on it, include
each \(v\) in the \emph{decoded set} \(S_F\) independently with probability \(\bar\sigma_{v,i}\).
\end{definition}

\begin{lemma}[Size of the decoded set]\label{lem:mhsize}
\(\E|S_F|\le|F|/m+\rho\,|V|\).
\end{lemma}
\begin{proof}
Fix a vertex \(v\) and a repetition \(i\). Under the path distribution of \(v\) the exterior of
repetition \(i\) is uniformly distributed, since it uses one symbol from each of several
independent pairs with uniform marginals. Hence the probability that \(v\) is included, given
\(i\), equals \(\E^{\mathrm{path}}_v[\bar\sigma_{v,i}]\). By Lemma~\ref{lem:mhcopies} this is at
most \(\E^{\mathrm{copy}}_v[\bar\sigma_{v,i}]+\rho\), and
\(\E^{\mathrm{copy}}_v[\bar\sigma_{v,i}]\) is the fraction of the copies of \(v\) that belong to
\(F\). Summing over \(v\) proves the lemma.
\end{proof}

\begin{lemma}[Coverage of the decoded set]\label{lem:mhcoverage}
Suppose that \((2k+1)\rho<e^{-k}\). If the points of \(F\) meet a fraction \(p\) of the rectangles
of \(\cR\), then
\[
   \E\cov_H(S_F)\ \ge\ p-k\eta-2(2k+1)e^k\rho .
\]
\end{lemma}
\begin{proof}
Fix an edge \(e\in E\). Consider a uniformly random repetition \(i\), a uniformly random view
\(z\) of \((e,i)\), a uniformly random position \(j\) of the block of \((e,i)\) and a uniformly
random window \(w\). We compare
\[
   M_e=\E_{i,z,j,w}\Bigl[\prod_{v\in e}\bigl(1-\sigma_v(z,j,w)\bigr)\Bigr]
\]
with the probability that \(S_F\) contains no vertex of \(e\).

Fix \(i,j\). Under the path distribution of any \(v\in e\), the pair in the block of
\((e,i)\) is uniform among the pairs of that tag. Each remaining coarse pair contributes
one uniform symbol to the view, and the fine words give an independent uniform window.
Thus \((z,w)\) has the same law for every \(v\in e\). In particular the exterior determined
by these data is uniform, as in Definition~\ref{def:mhdecoded}. Conditional independence in
that definition gives
\[
   \Pr[S_F\cap e=\emptyset]
    =\E_{i,z,j,w}\prod_{v\in e}(1-\bar\sigma_{v,i}),
\]
where all factors use the same exterior. Telescoping the two products, we see that
this probability differs from \(M_e\) by at most
\[
   \sum_{v\in e}\E_{i,z,j,w}\bigl|\sigma_v(z,j,w)-\bar\sigma_{v,i}\bigr|\ \le\ k\eta .
\]
For the last inequality, fix \(a\in[s]\) and take \(j_i\) to be the \(a\)-th position of
the block of \((e,i)\). Apply Lemma~\ref{lem:mhaverage} for each \(v\in e\), then average
over \(a\).

Averaging over edges gives \(M=\E_e M_e\ge1-\E\cov_H(S_F)-k\eta\). Put
\(\delta_0=(2k+1)\rho\). Each repeated edge has \(q^d r\) views, each with
\(s\,|B|\,\nwin\) distinct candidate steps. By Lemma~\ref{lem:mhcount}, the fraction
\(a\) of all candidates that belong to \(\cR\) lies in
\([p_0-\delta_0,p_0+\delta_0]\). In particular \(a>0\), since \(\delta_0<e^{-k}\le p_0\).
The fraction of all candidates that are rectangles missed by \(F\) is \(a(1-p)\).
Another application of Lemma~\ref{lem:mhcount} gives
\[
  p_0M-\delta_0\ \le\ a(1-p)\ \le\ (p_0+\delta_0)(1-p).
\]
Hence \(p\le1-M+2\delta_0/p_0\). Substituting the lower bounds on \(M\) and \(p_0\)
proves the claim.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:maxhit}]
Let \(0<\eps<1/e\). Choose a rational \(\gamma\) with \(0<\gamma\le\eps/4\), let \(k\) be
the constant of Lemma~\ref{lem:mhsource}, and choose an integer \(\nrep\) and a rational
\(\rho>0\) such that
\[
   \frac5{\nrep}+4\rho\ \le\ \Bigl(\frac{\eps}{16k}\Bigr)^2\qquad\text{and}\qquad\rho\,\bigl(2k^3+5k+(4k+2)e^k\bigr)\ \le\ \frac\eps8 .
\]
Then \((2k+1)\rho<e^{-k}\) and \(k\eta\le\eps/8+5k\rho\), and therefore
\begin{equation}\label{eq:mherror}
   2k^3\rho+k\eta+2(2k+1)e^k\rho\ \le\ \eps/4 .
\end{equation}
Apply Lemma~\ref{lem:mhsource} to obtain \((H,b)\). Use the construction of
Section~\ref{sec:mhinstance} with the balanced table of Section~\ref{sec:mhtables} and budget
\(bm\). Since \(q=O(|E|)\) and the remaining construction parameters depend only on \(\eps\), the
reduction is polynomial as in Section~\ref{sec:uniinstance}. Each rectangle contains \(k\) points.
The \(ds\) fine positions bound both the number of distinct widths and the number of rectangles
through a point.

For a satisfiable formula, take the \(bm\) copies of a cover of \(H\) of size \(b\). They hit
every rectangle by Lemma~\ref{lem:uniincidence}.

Otherwise \((H,b)\) is \(\gamma\)-sound. Suppose \(F\) consists of at most \(\theta bm\)
points and hits a fraction \(p\) of the rectangles. By Lemma~\ref{lem:mhsize} and
\(|V|\le2k^3b\), we have \(\E|S_F|\le(\theta+2k^3\rho)b\).
Combining Lemmas~\ref{lem:randomsets} and~\ref{lem:mhcoverage} with~\eqref{eq:mherror} gives
\[
 p\le\E\cov_H(S_F)+k\eta+2(2k+1)e^k\rho
 \le 1-e^{-\theta}+\gamma+\eps/4
 \le 1-e^{-\theta}+\eps/2 .\qedhere
\]
\end{proof}

\clearpage
\part{Hardness and algorithms for discrete hitting set}

Section~\ref{sec:hitting} extends the construction of Section~\ref{sec:uniform} to a gap
that grows with the input. Section~\ref{sec:algorithms} gives the approximation algorithms
and the resulting bounds on the size of a reduction. It can be read independently.

\section{A doubly logarithmic gap for hitting set}\label{sec:hitting}

Fix a sufficiently large power of two \(h\). Given a \SAT{} formula \(\varphi\), we seek an
instance \((P,\cR)\) of discrete rectangle hitting set with the following gap.
\begin{equation}\label{eq:hsgap}
   \opt\ \le\ |P|/h\quad\text{if }\varphi\text{ is satisfiable},\qquad\qquad\opt\ >\ 10^{-12}\,|P|\quad\text{otherwise}.
\end{equation}
The construction uses a table that depends only on \(h\). With the table in hand, we can build
the instance in time
\(\lvert\varphi\rvert^{h^{O(1)}}\,2^{2^{O(h)}}\).
Thus we can afford \(h=\Theta(\log\log|\varphi|)\), provided we can find the table fast enough.

Each point is a copy of a pair \((v,\omega)\), where \(v\) is a variable of a projection game and
\(\omega\) is a test. As in Section~\ref{sec:setcover}, a random test rejects each label with
probability \(1/h\). Given a labeling, select all copies of \((v,\omega)\) for which \(\omega\)
rejects the label of \(v\). For each constraint \(e=(u,v)\) we introduce rectangles containing
copies from \(u\) and \(v\). We require that no pair of labels surviving the respective tests in a
rectangle satisfies \(e\). Thus every labeling that satisfies \(e\) hits all its rectangles.

Why correlate the tests? Consider the identity projection on \(h^2\) labels. With \(a\)
independent tests on each side, the number of labels surviving on both sides has mean
\(h^2(1-1/h)^{2a}\). For \(a=O(h)\) the probability that none survives is at most
\(\exp(-\Omega(h^2))\), since the labels survive independently. We need a probability of at least
\(2^{-O(h)}\) for the restrictions on available tests specified below.
Lemma~\ref{lem:hstest} gives such a distribution on sequences of \(O(h)\) tests.

We use these sequences to fill a table of fine words, as in Section~\ref{sec:uniform}.
The table forces every small hitting set to reveal short lists of labels. The difficulty is
that a variable can receive different lists from its different constraints. In
Sections~\ref{sec:hsblocked} and~\ref{sec:hslists} we bound the size of their union and obtain
a labeling of value greater than \(h^{-3}\). Finally, Section~\ref{sec:hsproof} explains how
the assumed approximation algorithm lets us find the table deterministically.

\subsection{The source game}\label{sec:hssource}

\begin{lemma}[Source game]\label{lem:hssource}
There is an absolute integer \(c_6\) such that for every power of two \(h\ge2\) we can fix
a label set \(L\), a set \(\Pi\) of maps from \(L\) to itself and an integer \(d\), with
\(\max\{|L|,|\Pi|,d\}\le h^{c_6}\). Given \(h\) and a \SAT{} formula \(\varphi\), we can
construct in time \(|\varphi|^{O(\log h)}\) a projection game \(\cG\) satisfying the following
conditions.
\begin{enumerate}
\item[(P1)] Both label sets are equal to \(L\), and the projection \(\pi_e\) of every constraint
\(e\) belongs to \(\Pi\).
\item[(P2)] The sets \(V_{\lft}\) and \(V_{\rgt}\) have the same size, and all variables occur in
the same number of constraints.
\item[(P3)] The algorithm also outputs a map \(\pos\) from the constraints to \([d]\) such that
two constraints with the same value have no variable in common.
\item[(P4)] The value of \(\cG\) is \(1\) if \(\varphi\) is satisfiable and at most \(h^{-3}\) otherwise.
\end{enumerate}
\end{lemma}
\begin{proof}
Take the biregular projection game \(\cG_0\) of Dinur, Guruswami, Khot and
Regev~\cite[Theorem~2.6]{DGKR}, with the constant in that theorem chosen so that the
soundness is at most \(1/16\). The game has perfect completeness and is computable in polynomial
time. Fix a constant \(D\) bounding both degrees and both alphabet sizes. Repeat the game in
parallel \(j=6\log h\) times to obtain \(\cG_1\). Its variables, labels and constraints are
the \(j\)-tuples of variables, labels and constraints of \(\cG_0\), and its projections act
coordinatewise. By the theorem of Dinur and Steurer~\cite[Theorem~1.1]{DS}, a projection game of
value at most \(\zeta\) has a \(j\)-fold repetition of value at most
\((2\sqrt\zeta/(1+\zeta))^{j/2}\le(4\zeta)^{j/4}\). For \(\zeta=1/16\) this is
\(4^{-j/4}=h^{-3}\). The game \(\cG_1\) has size \(|\varphi|^{O(\log h)}\), and its label sets,
its degrees and the number of maps that can occur as projections are bounded by a fixed power of
\(h\).

Identify each base alphabet with an initial segment of \([D]\). Extend every base projection
to a map \([D]\to[D]\) by making each new left label a copy of the first left label. A new
right label has no preimage. These extensions preserve the value of the repeated game, since any
new left symbol can be replaced by the first symbol, and any new right symbol can be replaced
without losing a satisfied constraint. Take \(L=[D]^j\) and let \(\Pi\) consist of all
coordinatewise products of \(j\) maps \([D]\to[D]\). Then \(|\Pi|\le D^{Dj}\), independently of
\(\varphi\).

For (P2), replace each variable by as many copies as its degree and each constraint by all pairs
of copies of its endpoints, retaining the projection. Each side now has as many variables as
\(\cG_1\) has constraints. Every variable has degree \(\Delta\), the product of the original
degrees. A labeling extends to all copies with the same value. Conversely, choosing the label of
an independent uniform copy for each original variable preserves the value in expectation.
A constraint shares an endpoint with fewer than \(2\Delta\) others. Greedy coloring gives
(P3) with \(d=2D^{2j}\), since \(\Delta\le D^{2j}\).
\end{proof}

Throughout Sections~\ref{sec:hstests} to~\ref{sec:hslists}, \(h\) is a fixed power of two, \(L\),
\(\Pi\) and \(d\) are as in Lemma~\ref{lem:hssource}, and \(\cG\) is a projection game with
properties (P1) to (P3). We write \(V=V_{\lft}\cup V_{\rgt}\) and \(E\) for the multiset of
constraints. Two sets \(A_{\lft},A_{\rgt}\subseteq L\) of labels are \emph{compatible} for a map
\(\pi\in\Pi\) if \(\pi(A_{\lft})\cap A_{\rgt}\ne\emptyset\), and \emph{incompatible} otherwise.

\subsection{Correlated tests}\label{sec:hstests}

A \emph{test} is an element \(\omega\) of \(\Omega=[h]^L\). It \emph{rejects} the label \(\ell\)
if \(\omega_\ell=1\). The \emph{survivor set} of a sequence of tests is the set of labels that
none of them rejects. For a uniformly random test, the indicators \(X_\ell\) of the events that
\(\ell\) is rejected are independent and have mean \(1/h\).

For a set \(S\subseteq\Omega\) of tests and a label \(\ell\) we measure the effect of rejecting
\(\ell\) on membership in \(S\) by
\[
   \mathrm{eff}_\ell(S)=\Pr[\omega\in S\mid X_\ell=1]-\Pr[\omega\in S\mid X_\ell=0],
\]
where \(\omega\) is uniformly random, and we call
\[
   \Inf(S)=\bigl\{\ell\in L:\ |\mathrm{eff}_\ell(S)|>1/100\bigr\}
\]
the set of \emph{influential labels} of \(S\).

We use the Fourier expansion with respect to the variables \(X_\ell\). Let \(p=1/h\), and for
\(A\subseteq L\) let \(\psi_A=\prod_{\ell\in A}\bigl((X_\ell-p)/\sqrt{p(1-p)}\bigr)\). These
functions are orthonormal. For a function \(f\) of \((X_\ell)_{\ell\in L}\) let \(\hat
f(A)=\E[f\psi_A]\), so that \(f=\sum_A\hat f(A)\psi_A\) and \(\sum_A\hat f(A)^2=\E f^2\). For
\(S\subseteq\Omega\) let \(f_S\) be the conditional probability of \(\omega\in S\) given
\((X_\ell)_{\ell\in L}\). A direct computation gives
\begin{equation}\label{eq:hslinear}
   \hat f_S(\emptyset)=|S|/|\Omega|,\qquad\hat f_S(\{\ell\})=\sqrt{p(1-p)}\;\mathrm{eff}_\ell(S).
\end{equation}

\begin{lemma}\label{lem:hsinf}
Every set \(S\subseteq\Omega\) satisfies \(\sum_{\ell\in L}p(1-p)\,\mathrm{eff}_\ell(S)^2\le1\)
and \(|\Inf(S)|\le20000\,h\).
\end{lemma}
\begin{proof}
The sum is \(\sum_\ell\hat f_S(\{\ell\})^2\le\E f_S^2\le1\). Each influential label contributes
more than \(p(1-p)/10^4\ge1/(2\cdot10^4h)\).
\end{proof}

Let \(c_7=2^{35}+1\) and \(c_8=40004+4c_7\), and put
\[
   \nseq=c_7\,h,\qquad\pseq=2^{-c_8h}.
\]
For completeness, the two survivor sets must always be incompatible. For soundness, we use
the contrapositive of (C3) below. If no outcome uses only tests from two prescribed large
sets, then those sets have compatible influential labels. The quantitative bound \(\pseq\) will
let us enforce this implication with a finite table.

\begin{lemma}[Correlated tests]\label{lem:hstest}
For every map \(\pi\colon L\to L\) there is a distribution on pairs of sequences
\((\omega_{\lft,1},\dots,\omega_{\lft,\nseq})\) and
\((\omega_{\rgt,1},\dots,\omega_{\rgt,\nseq})\) of tests with the following properties.
\begin{enumerate}
\item[(C1)] Each of the \(2\nseq\) tests is uniformly distributed in \(\Omega\).
\item[(C2)] In every outcome the survivor sets of the two sequences are incompatible for \(\pi\).
\item[(C3)] Let \(S_{\lft},S_{\rgt}\subseteq\Omega\) be sets of at least \(\frac34|\Omega|\) tests
such that \(\Inf(S_{\lft})\) and \(\Inf(S_{\rgt})\) are incompatible for \(\pi\). Then with
probability at least \(\pseq\) all tests of the left sequence belong to \(S_{\lft}\) and all tests
of the right sequence belong to \(S_{\rgt}\).
\end{enumerate}
\end{lemma}

\begin{proof}
We assign each projection pair \((\ell,\pi(\ell))\) to a side that must reject its label.
On each side we partition the assigned labels among tests. A partition suited to
\(S_{\lft},S_{\rgt}\) would be easy to use but would depend on these sets. Instead, we will
show that there are only \(2^{O(h)}\) ways of splitting the initial buckets that we need to
consider. Choosing one uniformly gives the required probability.

Draw an independent fair bit for each label. Let \(I_{\rgt}\) contain all labels with bit \(1\),
and \(I_{\lft}\) all labels \(\ell\) for which \(\pi(\ell)\) has bit \(0\). Since every \(\ell\)
belongs to \(I_{\lft}\) or has \(\pi(\ell)\in I_{\rgt}\), it suffices for each side to reject
every label in its set.

Let \(S_{\lft},S_{\rgt}\) be as in (C3). Let \(G_0\) be the event that all labels of
\(\pi(\Inf(S_{\lft}))\) have bit \(1\) and all labels of \(\Inf(S_{\rgt})\) have bit \(0\). The
two sets are disjoint and have at most \(40000h\) elements together by Lemma~\ref{lem:hsinf}, so
\(\Pr[G_0]\ge2^{-40000h}\). On \(G_0\) we have \(I_{\lft}\cap\Inf(S_{\lft})=\emptyset\) and
\(I_{\rgt}\cap\Inf(S_{\rgt})=\emptyset\).

Consider one side, with sets \(I\) and \(S\). Start with \(h\) infinite binary trees.
Each label in \(I\) chooses a uniform root and follows a random branch, independently of the
other labels, tossing a fresh fair coin at each node. The \emph{bucket} of a node consists of
the labels passing through it. At a fixed node of depth \(j\) (the roots have depth \(0\)),
the membership indicators \(Z_\ell\), \(\ell\in I\), are independent with mean
\[
   p_j=p\,2^{-j}.
\]
To \emph{complete} a bucket to a test, reject all its labels. Independently reject each remaining
label of \(I\) with probability \((p-p_j)/(1-p_j)\) and each label outside \(I\) with probability
\(p\). Assign each surviving label an independent uniform value in \(\{2,\dots,h\}\). For each
fixed node the resulting test is uniform in \(\Omega\), since rejections are independent and
\(p_j+(1-p_j)(p-p_j)/(1-p_j)=p\).

A \emph{forest} is a finite ancestor-closed set of nodes containing all \(h\) roots and either
both children or neither child of each of its nodes. Its leaf buckets partition \(I\), so
completing them gives tests that together reject every label in \(I\) (Figure~\ref{fig:forest}).

Call a node \emph{bad} if, given its bucket, the completed test belongs to \(S\) with
probability less than \(1/2\). We would like to split each bad bucket into its two children and
stop at the first good bucket on each branch. To bound the expected number of splits, we show
that if \(I\cap\Inf(S)=\emptyset\) and \(|S|\ge\frac34|\Omega|\), the probability that a
fixed node of depth \(j\) is bad is at most
\begin{equation}\label{eq:hsbad}
   \exp\bigl(\tfrac12\zeta^2e^{\zeta/100}2^{-j}\bigr)\,2^{-4j}+64\cdot4^{-j},\qquad\text{where }\zeta=32j\ln2 .
\end{equation}
Conditional on the rejection indicators \(X_\ell\), the surviving symbols are uniform and
independent of \(Z=(Z_\ell)_{\ell\in I}\). Thus the probability of membership in \(S\) given
the bucket is \(\E[f_S\mid Z]\). To evaluate it, observe that the \(X_\ell\) are independent
given \(Z\).
For \(\ell\notin I\) we have \(\E[X_\ell-p\mid Z]=0\), and for \(\ell\in I\) a short computation
gives
\[
   \E[X_\ell-p\mid Z]=\frac{1-p}{1-p_j}\,(Z_\ell-p_j).
\]
Hence \(\E[\psi_A\mid Z]=0\) unless \(A\subseteq I\), and for \(A\subseteq I\) it equals
\(\theta_j^{|A|}\) times the product of the standardized variables
\((Z_\ell-p_j)/\sqrt{p_j(1-p_j)}\), \(\ell\in A\), where
\[
   \theta_j^2=\frac{p_j(1-p)}{p\,(1-p_j)}\ \le\ 2^{-j}.
\]
These products are orthonormal functions of \(Z\). We split \(\E[f_S\mid Z]\) into the
contributions of \(A=\emptyset\), of the sets with \(|A|=1\), and of the sets with \(|A|\ge2\).
The first is \(|S|/|\Omega|\ge3/4\). The last has mean zero and variance at most
\(\theta_j^4\sum_A\hat f_S(A)^2\le4^{-j}\), so by Chebyshev's inequality it is smaller than
\(-1/8\) with probability at most \(64\cdot4^{-j}\). By~\eqref{eq:hslinear}, the contribution of
the sets of size one is
\[
   Y=\sum_{\ell\in I}Y_\ell,\qquad Y_\ell=\frac{1-p}{1-p_j}\,\mathrm{eff}_\ell(S)\,(Z_\ell-p_j).
\]
The summands are independent with mean zero. Since no label of \(I\) is influential,
\(|Y_\ell|\le1/100\), and by Lemma~\ref{lem:hsinf} the variances of the \(Y_\ell\) add up to at
most \(2^{-j}\). The inequality \(e^{\tau}\le1+\tau+\frac12\tau^2e^{|\tau|}\), valid for all real
\(\tau\), gives \(\E e^{-\zeta Y_\ell}\le\exp(\frac12\zeta^2e^{\zeta/100}\Var(Y_\ell))\), hence
\[
   \Pr[Y<-1/8]\ \le\ e^{-\zeta/8}\,\E e^{-\zeta Y}\ \le\ 2^{-4j}\exp\bigl(\tfrac12\zeta^2e^{\zeta/100}2^{-j}\bigr).
\]
If neither of the two exceptional events occurs, then \(\E[f_S\mid Z]\ge3/4-1/8-1/8\) and the node
is not bad. This proves the claim.

The exponent \(\frac12\zeta^2e^{\zeta/100}2^{-j}=\frac12(32j\ln2)^2\,2^{-0.68j}\) decreases for
\(j\ge5\) and is less than one for \(j=32\), so for \(j\ge32\) the bound~\eqref{eq:hsbad} is at
most \(3\cdot2^{-4j}+64\cdot4^{-j}\). There are \(h2^j\) nodes of depth \(j\). Bounding the
probability by one for \(j<32\), we find that the expected number of bad nodes is at most
\[
   h\Bigl(2^{32}+\sum_{j\ge32}\bigl(3\cdot2^{-3j}+64\cdot2^{-j}\bigr)\Bigr)\ \le\ 2^{33}h .
\]
By Markov's inequality, with probability at least \(1/2\) there are at most \(2^{34}h\) bad
nodes. On this event, start with the roots and split every bad leaf until none remains.
Call the resulting forest the \emph{indicated forest}. Each split adds two nodes, so the
forest has at most \(h+2\cdot2^{34}h=\nseq\) nodes.

The actual sampling rule does not refer to \(S\). Given the initial bits, the two sides act
independently. On each side choose a uniform forest with at most \(\nseq\) nodes, independently
of the buckets. Complete its leaf buckets independently conditional on their contents. List the
tests in a fixed order of the leaves and append independent uniform tests to reach length
\(\nseq\).

Independence of the forest and the buckets gives (C1), and the partition of \(I\) among the leaves
gives (C2). For (C3), condition on a choice of bits in \(G_0\). On each side the indicated forest
exists with probability at least \(1/2\). A forest can be encoded in breadth-first order with one
bit per node specifying whether it has children. There are fewer than \(2^{\nseq+1}\) eligible
forests, so the indicated one is chosen with probability greater than \(2^{-\nseq-1}\) whenever it
exists. Given the buckets and this choice, every leaf test lies in \(S\) with probability at least
\(1/2\) because no leaf is bad. The same holds for the appended tests since
\(|S|\ge\frac34|\Omega|\). These events are conditionally independent, giving a probability of at
least
\[
   2^{-40000h}\cdot\bigl(\tfrac12\cdot2^{-\nseq-1}\cdot2^{-\nseq}\bigr)^2=2^{-40000h-4\nseq-4}\ \ge\ \pseq .\qedhere
\]
\end{proof}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small,
  nd/.style={draw=ink,rounded corners=2pt,inner sep=3pt,fill=white},
  lf/.style={draw=accent,rounded corners=2pt,inner sep=3pt,fill=accent!14}]
\node[nd] (r1) at (2.2,2.6) {\(\{1,2,4,7,8\}\)};
\node[lf] (r2) at (5.9,2.6) {\(\{3,9\}\)};
\node[lf] (r3) at (8.0,2.6) {\(\{5\}\)};
\node[lf] (r4) at (10.1,2.6) {\(\{6\}\)};
\node[lf] (a) at (.7,1.3) {\(\{1,7\}\)};
\node[nd] (b) at (3.7,1.3) {\(\{2,4,8\}\)};
\node[lf] (c) at (2.7,0) {\(\{2\}\)};
\node[lf] (e) at (4.9,0) {\(\{4,8\}\)};
\draw[ink] (r1) -- (a); \draw[ink] (r1) -- (b); \draw[ink] (b) -- (c); \draw[ink] (b) -- (e);
\node[anchor=west] at (11.3,2.6) {depth \(0\) (roots)};
\node[anchor=west] at (11.3,1.3) {depth \(1\)};
\node[anchor=west] at (11.3,0) {depth \(2\)};
\end{tikzpicture}
\caption{A forest for \(h=4\) and \(I=\{1,\dots,9\}\). The shaded leaf buckets partition
\(I\). A fixed bucket at depth \(j\) contains a \(2^{-j}/h\) fraction of \(I\) on
average.}\label{fig:forest}
\end{figure}

\subsection{The instance}\label{sec:hsinstance}

We now specify the frame and the size of its table. The two error parameters \(\rho\) and
\(\rho_1\) control the comparisons of coarse pairs and of fine words, respectively. Each
projection receives \(s_0\) positions in each block. Table~\ref{tab:hsparams} collects the
parameters.
\begin{itemize}
\item Let \(\nprobe=10^6(|L|+1)\), \(\rho=10^{-8}/d^2\), \(\rho_1=\rho/(12|\Omega|)\) and
\(\xi=\rho\,4^{-\lceil(2+2\nprobe)/\rho^2\rceil}\). Let \(r\) be the degree of the tagged
permutation families of Lemma~\ref{lem:tagged} for this \(\xi\).
\item Let \(\gamma=\pseq(3/32)^{2\nseq}/(10000\,\nseq)\), \(s_0=\lceil1000/(\rho\gamma)\rceil\)
and \(s=|\Pi|\,s_0\).
\item Take \(n_0\) to be the least power of two satisfying
\[
    n_0\ge\max\bigl\{1000\,ds\,(32\nseq)^2/\rho_1^2,\ 2^{h^2}(|\Omega|/\pseq)^4\bigr\}
\]
and set \(\npool=n_0\,r^{d-1}\).
\item Choose \(|B|\) to be the largest power of two with \(\nseq|B|\le\npool|\Omega|\), so
\(\npool|\Omega|<2\nseq|B|\).
\item Let \(\nwin=|B|^{ds}\), \(\nlist=n_0\,\nwin\) and \(\ntrial=\lfloor\npool|\Omega|/(256\,\nseq)\rfloor\).
\end{itemize}

\begin{table}[ht]
\centering\small
\renewcommand{\arraystretch}{1.12}
\begin{tabular}{@{}lll@{}}
\toprule
Symbol & Meaning & Value\\
\midrule
\(h\) & gap parameter & a power of two\\
\(L\), \(\Pi\), \(d\) & labels, projections, blocks & at most \(h^{c_6}\) each\\
\(\Omega\) & tests & \([h]^L\)\\
\(\nseq\), \(\pseq\) & tests per side of a rectangle, bound in (C3) & \(c_7h\), \ \(2^{-c_8h}\)\\
\(\nprobe\) & probes & \(10^6(|L|+1)\)\\
\(\rho\), \(\rho_1\) & accuracies of the comparison and of (T4) & \(10^{-8}/d^2\), \ \(\rho/(12|\Omega|)\)\\
\(q\), \(r\) & coarse alphabet size, degree of the family & Lemma~\ref{lem:tagged}\\
\(s_0\), \(s\) & fine positions per projection and per block & \(2^{O(h)}\), \ \(|\Pi|s_0\)\\
\(n_0\), \(\npool\) & multiplicity, mean pooled count per window & \(\npool=n_0r^{d-1}\)\\
\(B\), \(\nwin\) & fine alphabet, windows & \(|B|=\Theta(\npool|\Omega|/\nseq)\), \ \(|B|^{ds}\)\\
\(\ntrial\) & trials per template & \(\lfloor\npool|\Omega|/(256\nseq)\rfloor\)\\
\(m\) & copies of a pair \((v,\omega)\) & \(q^dr^dn_0\nwin\)\\
\bottomrule
\end{tabular}
\caption{Parameters for discrete hitting set. For fixed \(h\), the formula enters through the game
\(\cG\) and the alphabet size \(q\), which in turn determines \(m\).}\label{tab:hsparams}
\end{table}

We use the points of Section~\ref{sec:uniinstance} for the hypergraph on \(V\times\Omega\) with
edge \(\{u,v\}\times\Omega\) for each constraint \(e=(u,v)\). Its frame
(Definition~\ref{def:frame}) uses \(d\) and \(\pos\) from (P3). The role of \((v,\omega)\) is
\((\lft,\omega)\) or \((\rgt,\omega)\) according to the side of \(v\). Take a tagged permutation
family of degree \(r\) on a coarse alphabet \(Q\) of size \(q\), with tags \(E\cup\{\blank\}\) and
correlations at most \(\xi\). At block \(i\), the tag of \((v,\omega)\) is the unique constraint
\(e\ni v\) with \(\pos(e)=i\), or \(\blank\) if none exists. In particular, the tag is independent
of \(\omega\). Use the fine alphabet \(B\) with \(s\) positions per block.

A table \(\cT\) for this frame has a list \(T_{\lft,\omega,t}\) and a list \(T_{\rgt,\omega,t}\)
for every test \(\omega\) and every index vector \(t\). Each list has length \(\nlist\). The
points of the instance are those of items~1 and~2 of Definition~\ref{def:uniinstance}. Thus every
pair \((v,\omega)\) has \(m=q^dr^d\nlist\) copies, and
\[
   |P|=|V|\cdot|\Omega|\cdot m .
\]
The pooled lists \(T_{\lft,\omega,i,t^*}\) and \(T_{\rgt,\omega,i,t^*}\) consist of \(r^{d-1}\)
lists each and have \(\npool\,\nwin\) entries, that is, \(\npool\) entries per window on average.
We say that \(\omega\) is the \emph{test} of the entries of these lists and of the copies of the
pairs \((v,\omega)\).

Partition the \(s\) positions of each block identically into \(|\Pi|\) groups of \(s_0\)
consecutive positions, one for each \(\pi\in\Pi\). The group assigned to \(\pi\) consists of the
\emph{positions of \(\pi\)}. Reserving separate positions for each projection allows the table to
be chosen independently of the game.

\begin{definition}[Rectangles]\label{def:hsrect}
Let \(e=(u,v)\) be a constraint and \(i=\pos(e)\). Consider the fine steps, at the positions of
\(\pi_e\) in block \(i\), of all paths whose pair \((x_i,y_i)\) has tag \(e\). Such a fine step
belongs to \(\cR\) if and only if
\begin{enumerate}
\item[(R1)] it contains exactly \(\nseq\) copies of pairs \((u,\omega)\) and exactly \(\nseq\)
copies of pairs \((v,\omega)\), and
\item[(R2)] the survivor set of the tests of the former copies and the survivor set of the tests
of the latter copies are incompatible for \(\pi_e\).
\end{enumerate}
\end{definition}

As in Lemma~\ref{lem:uniincidence}, a point that lies in such a fine step is a copy of a pair
\((u,\omega)\) or \((v,\omega)\), because its pair at block \(i\) has tag \(e\). Hence every
rectangle contains exactly \(2\nseq\) points of \(P\). All rectangles are fine steps and therefore
dyadic rectangles of equal area.

\begin{lemma}[Completeness]\label{lem:hscomplete}
If some labeling \(\lambda\) satisfies all constraints of \(\cG\), then the copies of the pairs
\((v,\omega)\) for which \(\omega\) rejects \(\lambda(v)\) form a hitting set of size \(|P|/h\).
\end{lemma}
\begin{proof}
Each label is rejected by \(|\Omega|/h\) tests, giving the claimed size. If the set missed a
rectangle of \(e=(u,v)\), then \(\lambda(u)\) and \(\lambda(v)=\pi_e(\lambda(u))\) would survive
all the tests on their respective sides, contradicting (R2).
\end{proof}

We translate the rectangle rule into a condition on the table. Fix a view \(z\) of \(e=(u,v)\)
with index \(t^*\), and write \(i=\pos(e)\). By Lemma~\ref{lem:uniview}, the copies of
\((u,\omega)\) and \((v,\omega)\) with view \(z\) correspond to the entries of
\(T_{\lft,\omega,i,t^*}\) and \(T_{\rgt,\omega,i,t^*}\), respectively. The fine step
\(R(z,j,w,\beta)\) contains precisely those copies whose entries fit the slot \((j,w,\beta)\)
(Section~\ref{sec:uniinstance}).

For fixed \(i,t^*\), call a slot \emph{exact for \(\pi\)} if on each side exactly \(\nseq\)
entries of the pooled lists, summed over \(\omega\in\Omega\), fit it and the two resulting
sequences of tests have incompatible survivor sets for \(\pi\). Thus
\begin{equation}\label{eq:hsrule}
   R(z,j,w,\beta)\in\cR\quad\Longleftrightarrow\quad j\text{ is a position of }\pi_e\text{ and }(j,w,\beta)\text{ is exact for }\pi_e .
\end{equation}

\subsection{Forcing tables}\label{sec:hstables}

Fix a constraint and a view. Mark the entries corresponding to points of a hitting set.
Every exact slot at a position of the given projection must contain a mark. We want to conclude
that the two sets of influential labels are compatible at almost every window of some position, provided
that enough tests remain available there. To see why, suppose instead that many windows at
every position have incompatible influential labels. Condition (C3) supplies sequences using
only available tests. By placing enough such sequences in the table we can force one exact
slot to avoid all marks, a contradiction.

\begin{definition}[Open tests and safe windows]\label{def:hsopen}
Let \(i\) be a block, \(t^*\in[r]\) and \(\pi\in\Pi\), and let some entries of the \(2|\Omega|\)
pooled lists \(T_{\lft,\omega,i,t^*}\) and \(T_{\rgt,\omega,i,t^*}\) be marked. Let \(j\) be a
position of block \(i\) and \(w\) a window. A test \(\omega\) is \emph{open on the left} at
\((j,w)\) if more than \(\npool/4\) of the entries of \(T_{\lft,\omega,i,t^*}\) that have the
window \(w\) before \(j\) are not marked, and \emph{closed on the left} otherwise. Define openness
and closedness on the right analogously. Let \(S_{\lft}\) and \(S_{\rgt}\) be the sets of tests
that are open on the left and on the right. The window \(w\) is \emph{safe} at \(j\) if
at least one of the inequalities
\[
   |S_{\lft}|<\tfrac34|\Omega|
   \qquad\text{or}\qquad
   |S_{\rgt}|<\tfrac34|\Omega|
\]
holds or if \(\Inf(S_{\lft})\) and \(\Inf(S_{\rgt})\) are compatible for \(\pi\).
\end{definition}

\begin{definition}[Forcing table]\label{def:forcing}
A table for the frame of Section~\ref{sec:hsinstance} is \emph{forcing} if it has the following
two properties.
\begin{enumerate}
\item[(T4)] Let \(T\) be a list of the table, let \(j_1,j_2\) be fine positions and \(A_1,A_2\)
sets of windows. The fraction of the entries of \(T\) whose window before \(j_1\) belongs to
\(A_1\) and whose window before \(j_2\) belongs to \(A_2\) differs by at most \(\rho_1\) from the
probability of the same event for a uniformly random pair of fine words.
\item[(T5)] Let \(i\) be a block, \(t^*\in[r]\) and \(\pi\in\Pi\), and let some entries of the
pooled lists \(T_{\lft,\omega,i,t^*}\) and \(T_{\rgt,\omega,i,t^*}\), \(\omega\in\Omega\), be
marked. Suppose that every slot at a position of \(\pi\) in block \(i\) that is exact for \(\pi\)
is fitted by a marked entry. Then there is a position of \(\pi\) in block \(i\) at which all but
at most \(\rho\,\nwin\) windows are safe.
\end{enumerate}
\end{definition}

Property (T4) is a variant of (T1) in Section~\ref{sec:unitables}, with two arbitrary positions
and with the smaller error \(\rho_1\). Taking \(A_2\) to be the set of all windows gives a
statement about one position.

\begin{lemma}[Forcing tables exist]\label{lem:forcing}
For every sufficiently large power of two \(h\) there is a forcing table. Moreover, the randomized
procedure described in the proof produces a forcing table with probability that tends to one as
\(h\to\infty\).
\end{lemma}

\begin{proof}
Independent uniform entries would give (T4) with high probability but would give us little control
over exact slots. To obtain (T5), we embed the sequences of Lemma~\ref{lem:hstest} in the table
while preserving the uniform distribution of each individual entry.

Fix \(\pi\in\Pi\). A \emph{trial} is a pair of sequences of \(\nseq\) tests each, a left and a
right sequence, whose survivor sets are incompatible for \(\pi\). A \emph{template} for \(\pi\) is
a sequence of \(\ntrial\) trials. It is \emph{good} if
\begin{enumerate}
\item[(i)] every test occurs at most \(\npool/16\) times in the left sequences of the template
altogether, and at most \(\npool/16\) times in the right sequences, and
\item[(ii)] for all sets \(S_{\lft},S_{\rgt}\) as in (C3) of Lemma~\ref{lem:hstest}, at least
\(\pseq\,\ntrial/2\) trials have all tests of their left sequence in \(S_{\lft}\) and all tests of
their right sequence in \(S_{\rgt}\).
\end{enumerate}
Draw \(\ntrial\) independent trials from the distribution of Lemma~\ref{lem:hstest}. By (C1) a
fixed test occurs \(\nseq/|\Omega|\) times in a sequence on average, so its expected number of
occurrences on one side is \(\ntrial\nseq/|\Omega|\le\npool/256\). The trials contribute
independently, each a number between \(0\) and \(\nseq\). By Hoeffding's inequality, (i) fails for
a given test and side with probability at most \(\exp(-\npool/(|\Omega|\nseq))\). By (C3) and
Hoeffding's inequality, (ii) fails for a given pair of sets with probability at most
\(\exp(-\pseq^2\ntrial/2)\). Since \(\npool\ge2^{h^2}(|\Omega|/\pseq)^4\), a union bound over the
\(2|\Omega|\) tests and sides, the at most \(4^{|\Omega|}\) pairs of sets and the at most
\(h^{c_6}\) maps \(\pi\) shows that all the sampled templates are good with probability
\(1-o(1)\). In the rest of the proof fix any such choice of templates.

In each list let every \(\bx\in B^{ds}\) occur exactly \(n_0\) times. Generate the symbols
\(\by[j]\) of all entries in order of increasing \(j\). For a position \(j\) of \(\pi\) in block
\(i\), all windows before \(j\) are already determined. For \(t^*\in[r]\) and a window \(w\), the
\emph{group} of \((t^*,w)\) consists of all entries with this window in the \(2|\Omega|\) pooled
lists for \(i,t^*\). These groups partition the table. A group is \emph{balanced} if each pooled
list contributes between \(\npool/2\) and \(2\npool\) entries. Process the groups independently.
\begin{itemize}
\item In a group that is not balanced, the entries receive independent uniformly random symbols.
\item In a balanced group distribute the entries among \(|B|\) \emph{bins}
(Figure~\ref{fig:bins}). Reserve bin \(l\) for trial \(l\) of the template for \(\pi\), for \(1\le
l\le\ntrial\). For each side and test \(\omega\), assign its occurrences in the template to
distinct entries of the corresponding pooled list in this group, using independent uniform
injections. Property (i) ensures enough entries. Place each assigned entry in the bin of its trial
and distribute the remaining entries as evenly as possible among bins \(\ntrial+1,\dots,|B|\) by a
fixed rule. Draw a uniform bijection from the bins to \(B\) and give every entry the symbol of its
bin.
\end{itemize}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small]
\foreach \i in {0,1,2}{
  \fill[accent!14] (1.5*\i,0) rectangle (1.5*\i+1.3,1.5);
  \draw[accent] (1.5*\i,0) rectangle (1.5*\i+1.3,1.5);
  \foreach \k in {0,1,2}{\fill[ink] (1.5*\i+.3+.35*\k,1.1) circle (.07);\draw[ink,fill=white] (1.5*\i+.3+.35*\k,.4) circle (.07);}
}
\node at (4.95,.75) {\(\cdots\)};
\foreach \i in {4,5,6}{
  \draw[black!55] (1.5*\i-.5,0) rectangle (1.5*\i+.8,1.5);
  \foreach \k/\y in {0/.3,1/.6,2/.9,3/1.2}{\fill[black!45] (1.5*\i-.2+.23*\k,\y) circle (.06);\fill[black!45] (1.5*\i+.5-.2*\k,\y) circle (.06);}
}
\node at (10.45,.75) {\(\cdots\)};
\draw[decorate,decoration={brace,amplitude=4pt,mirror}] (0,-.15) -- (4.3,-.15)
  node[midway,below=5pt] {reserved bins \(1,\dots,\ntrial\)};
\draw[decorate,decoration={brace,amplitude=4pt,mirror}] (5.5,-.15) -- (9.8,-.15)
  node[midway,below=5pt] {remaining bins};
\node[anchor=west,align=left] at (11.0,.75) {bins \(\to B\) by a\\ random bijection};
\end{tikzpicture}
\caption{A balanced group. Each reserved bin contains the left (filled) and right (hollow) entries
of one trial, with three per side for illustration. Assigning a symbol to the bin gives an exact
slot.}\label{fig:bins}
\end{figure}

We record three properties of this assignment.
\begin{enumerate}
\item[(B1)] Every bin holds at most \(32\nseq\) entries. Indeed, a reserved bin holds \(2\nseq\)
entries. A balanced group has at most \(4\npool|\Omega|<8\nseq|B|\) entries, and at least
\(|B|/2\) bins are not reserved, because \(\ntrial\le\npool|\Omega|/(256\nseq)<|B|/128\).
\item[(B2)] For a reserved bin of the group of \((t^*,w)\) with symbol \(\beta\), the slot
\((j,w,\beta)\) is exact for \(\pi\), and the entries that fit it are those in the bin.
\item[(B3)] Given everything that was generated before position \(j\), and given the contents of
all bins at position \(j\), the symbol \(\by[j]\) of any single entry is uniformly distributed in
\(B\). Consequently, given everything generated up to some position, the remaining symbols of the
word \(\by\) of any single entry are independent and uniform.
\end{enumerate}

To prove (T4), fix \(T,j_1,j_2,A_1,A_2\) and let \(N\) count the entries of \(T\) satisfying the
stated window conditions. At each position reveal first the bin contents, then one at a time the
symbols of bins meeting \(T\) and the individual symbols of entries of \(T\) in unbalanced groups,
and finally the remaining choices at this position.

Track the conditional expectation of \(N\). By (B3) and the equal multiplicities of the words
\(\bx\), its initial value is \(\nlist\) times the probability in (T4). Revealing bin contents
leaves it unchanged. During a partial revelation of a bin permutation, each remaining bin is
uniform over the unused symbols of its group. Couple two possible choices for the next symbol by
interchanging them in the permutation. This changes the current symbol in at most two bins. For
each entry the future symbols remain independent and uniform by (B3), so only the entries of these
two bins can change their contribution to the conditional expectation. Its conditional range thus
has length at most \(64\nseq\) by (B1). An individual symbol in an unbalanced group gives range at
most one, and revealing the remaining choices has no effect. At each position there are at
most \(\nlist\) symbol revelations affecting \(T\). Pad the sequence with null revelations to
make this number exactly \(\nlist\). By the Azuma--Hoeffding inequality and the choice of
\(n_0\),
\[
   \Pr\bigl[\,|N-\E N|\ge\rho_1\nlist\bigr]\ \le\ 2\exp\Bigl(-\frac{2\rho_1^2\,\nlist^2}{ds\,\nlist\,(64\nseq)^2}\Bigr)\ \le\ 2\exp(-500\,\nwin).
\]
There are \(2|\Omega|r^d\) lists, \((ds)^2\) pairs of positions and \(4^{\nwin}\) pairs of sets,
so (T4) holds with probability tending to one.

Property (T4) also bounds the number of unbalanced groups. Fix a position \(j\) in a block \(i\),
an index \(t^*\), a side and a test \(\omega\). The pooled list has \(\npool\) entries per window
on average, and by (T4) the fraction of its entries whose window before \(j\) lies in a given set
differs from the fraction of all windows in this set by at most \(\rho_1\). Applying this to the
set of windows with more than \(2\npool\) entries and to the set of windows with fewer than
\(\npool/2\) entries shows that there are at most \(\rho_1\nwin\) windows of the first kind and at
most \(2\rho_1\nwin\) of the second. Summing over the \(2|\Omega|\) pooled lists, at most
\(6|\Omega|\rho_1\nwin=\rho\,\nwin/2\) of the groups \((t^*,w)\) at position \(j\) are not
balanced.

To prove (T5), fix \(i\), \(t^*\), \(\pi\) and a set of marked entries, specified by their places
in their lists. Consider a position \(j\) of \(\pi\) in block \(i\) and condition on everything
generated before \(j\). This determines the groups at \(j\), which of them are balanced, and for
every window the sets \(S_{\lft},S_{\rgt}\) of open tests.

Let \(w\) be a window whose group is balanced and which is not safe. Then \(S_{\lft}\) and
\(S_{\rgt}\) satisfy the hypotheses of (C3), so by (ii) at least \(\pseq\ntrial/2\) trials of the
template use only open tests. Consider such a trial and the \(2\nseq\) entries that are placed in
its bin. Each of them is drawn, by a random injective map, among the entries of an open test in
the group. There are at most \(2\npool\) of these, more than \(\npool/4\) of them are unmarked,
and by (i) at most \(\npool/16\) are used by the whole template. Hence each entry of the bin is
unmarked with probability at least \((\npool/4-\npool/16)/(2\npool)=3/32\), whatever entries were
selected before, and the bin consists of unmarked entries with probability at least
\((3/32)^{2\nseq}\), given the contents of the bins of the preceding trials. By (B2) the bin is
then an exact slot at position \(j\) that is fitted by no marked entry, in violation of the
hypothesis of (T5). Since \(\ntrial\ge\npool|\Omega|/(512\nseq)\), the probability that no slot of
the group violates the hypothesis is at most
\[
   \bigl(1-(3/32)^{2\nseq}\bigr)^{\pseq\ntrial/2}\ \le\ \exp\bigl(-\gamma\,\npool|\Omega|\bigr).
\]
Different groups are independent. Therefore, given everything generated before \(j\), the
probability that at least \(\rho\,\nwin/2\) windows have balanced groups and are not safe, and
that nevertheless no slot at position \(j\) violates the hypothesis, is at most
\(\exp(-\gamma\npool|\Omega|\rho\,\nwin/2)\).

If (T4) holds and (T5) fails for the fixed data, then this event occurs at each of the \(s_0\)
positions of \(\pi\) in block \(i\). Indeed, the hypothesis of (T5) holds, more than
\(\rho\,\nwin\) windows are not safe, and at most \(\rho\,\nwin/2\) groups are not balanced.
We use (T4) only for this implication. The conditional probability bound at each position
holds for every preceding history, so iterating it over the \(s_0\) positions gives
\(\exp(-s_0\gamma\rho\,\npool|\Omega|\nwin/2)\le\exp(-500\,\npool|\Omega|\nwin)\). There are at
most \(4^{\npool|\Omega|\nwin}\) sets of marked entries and \(d\,r\,|\Pi|\) choices of \(i\),
\(t^*\) and \(\pi\). Hence the probability that (T4) holds and (T5) fails tends to zero.
\end{proof}

Section~\ref{sec:hsproof} addresses the cost of finding a forcing table. For now, fix \(h\)
sufficiently large for Lemma~\ref{lem:forcing}, a forcing table \(\cT\), and its instance
\((P,\cR)\) from Section~\ref{sec:hsinstance}.

\subsection{Blocked tests}\label{sec:hsblocked}

Fix a hitting set \(F\subseteq P\). At the position given by (T5), almost every window is
safe. A safe window might still have too few open tests on one side to yield compatible labels.
We will bound the probability of running into this problem at \emph{any} of the constraints
incident to a given variable.

\begin{definition}[Chosen positions and outcomes]\label{def:hsoutcome}
Let \(z\) be a view of a constraint \(e=(u,v)\), with index \(t^*\), and let \(i=\pos(e)\). Mark
the entries of the pooled lists \(T_{\lft,\omega,i,t^*}\) and \(T_{\rgt,\omega,i,t^*}\) that
correspond to copies in \(F\). Since \(F\) meets every rectangle, the hypothesis of (T5) holds for
\(\pi_e\) by~\eqref{eq:hsrule}. Let \(j_{e,z}\) be a position of \(\pi_e\) in block \(i\) at which
all but at most \(\rho\,\nwin\) windows are safe.

At \((e,z,w)\), openness and closedness refer to \((j_{e,z},w)\) with these markings. For example,
\(\omega\) is open on the left if more than \(\npool/4\) copies of \((u,\omega)\) with view \(z\)
and window \(w\) before \(j_{e,z}\) lie outside \(F\). Call \(w\) \emph{exceptional} for \((e,z)\)
if it is unsafe there. The \emph{outcome} of \((e,z)\) at \(w\) is a pair \((o_{\lft},o_{\rgt})\).
On the left, set \(o_{\lft}=\ast\) if \(w\) is exceptional or \(|S_{\lft}|<\frac34|\Omega|\), and
\(o_{\lft}=\Inf(S_{\lft})\) otherwise. Define \(o_{\rgt}\) analogously.

A pair whose two entries are \(\ast\) or sets of labels is \emph{admissible} for \(e\) if one of
the entries is \(\ast\) or the two sets are compatible for \(\pi_e\).
\end{definition}

Every outcome is admissible. Indeed, if neither entry is \(\ast\), safety implies compatibility.
For a path with tag \(e\) at block \(\pos(e)\), the \emph{outcome of \(e\) on the path} is that of
\((e,z)\) at \(w\), where \(z\) is the view at this block and \(w\) the window before \(j_{e,z}\).

\begin{definition}[Blocked tests]\label{def:hsblocked}
Let \(v\) be a variable and \(e\) a constraint that contains \(v\). Consider a path whose pair at
block \(\pos(e)\) has tag \(e\), and let \((z,w)\) be its data at \(j_{e,z}\). A test \(\omega\)
is \emph{blocked by \(e\)} on the path if \(w\) is exceptional for \((e,z)\), or \(\omega\) is
closed at \((e,z,w)\) on the side of \(v\).
\end{definition}

The path distribution of \((v,\omega)\) in Section~\ref{sec:uniinstance} is independent of
\(\omega\). We call it the \emph{path distribution of \(v\)}.

\begin{lemma}[Blocked tests are rare]\label{lem:hsrare}
Let \((v,\omega)\in V\times\Omega\), and let \(\sigma\) be the fraction of the copies of
\((v,\omega)\) that belong to \(F\). Under the path distribution of \(v\), the probability that
\(\omega\) is blocked by some constraint that contains \(v\) is at most \(6\sqrt\sigma+3d\rho\).
\end{lemma}

A union bound over the constraints through \(v\) could charge the same copy of
\((v,\omega)\) up to \(d\) times. We count just the first block at which the test is closed.
Since this first occurrence depends on other blocks, we replace its indicator by a conditional
expectation at the current block. A maximal inequality bounds the second moment of the sum
of these conditional expectations. The argument applies to any \emph{product path}
\((x,y,\bx,\by)\), in which the \(d\) coarse pairs \((x_i,y_i)\) are independent with arbitrary
distributions and the fine symbols are uniform and independent of each other and of the coarse
pairs. The path distribution of each vertex of a frame has this form.

\begin{lemma}[Maximal inequality]\label{lem:hsmax}
Consider a product path. For a real function \(f\) of the path and a fine position \(j\), let
\(f_j\) be the conditional expectation of \(f\) given the data at \(j\). Then
\[
   \bigl\|\max_j|f_j|\bigr\|\ \le\ 4\,\|f\| ,
\]
where the maximum is over all fine positions.
\end{lemma}
\begin{proof}
For a position \(j\) in a block \(i\), let \(U_j\) consist of the words \(x\) and \(\bx\), the
symbols \(y_1,\dots,y_i\), and the symbols \(\by[1],\dots,\by[j-1]\). Let \(V_j\) consist of the
words \(y\) and \(\by\), the symbols \(x_i,\dots,x_d\), and the symbols \(\bx[j],\dots,\bx[ds]\).
As \(j\) increases, \(U_j\) increases and \(V_j\) decreases. We claim that
\begin{equation}\label{eq:hstwostep}
   f_j=\E\bigl[\,\E[f\mid U_j]\,\big|\,V_j\bigr].
\end{equation}
It suffices to check products of functions of the \(d\) coarse pairs and \(2ds\) fine symbols,
since these products span all functions on paths. Independence reduces the identity to one factor
at a time. For blocks before \(i\), the inner expectation retains both coarse symbols and the
outer one conditions only on the \(y\)-symbol. For blocks after \(i\), the inner expectation
conditions only on the \(x\)-symbol and the outer one preserves it. Both retain the entire pair in
block \(i\). Of the fine symbols, the inner expectation averages out \(\by[j],\dots,\by[ds]\) and
the outer one averages out \(\bx[1],\dots,\bx[j-1]\). The retained information is exactly the data
at \(j\).

Let \(f^*=\max_j|\E[f\mid U_j]|\). The functions \(\E[f\mid U_j]\) form a martingale as \(j\)
increases, so \(\|f^*\|\le2\|f\|\) by Doob's inequality. By~\eqref{eq:hstwostep},
\(|f_j|\le\E[f^*\mid V_j]\). The functions \(\E[f^*\mid V_j]\) form a martingale as \(j\)
decreases, and a second application of Doob's inequality gives \(\|\max_j\E[f^*\mid
V_j]\|\le2\|f^*\|\).
\end{proof}

\begin{lemma}[First occurrence]\label{lem:hsfirst}
Consider a product path. For every block \(i\) of a set \(I\) of blocks, let \(j_i\) be a fine
position of block \(i\) that is a function of the view of the path at block \(i\), and let \(E_i\)
be an event that is determined by the data of the path at \(j_i\). Let \(E'_i\) be the event that
\(E_i\) occurs and no \(E_{i'}\) with \(i'<i\) occurs, let \(g_i\) be the conditional probability
of \(E'_i\) given the data at \(j_i\), and let \(G=\sum_{i\in I}g_i\). Then
\[
   \E[G]=\Pr\Bigl[\bigcup_{i\in I}E_i\Bigr]\qquad\text{and}\qquad\E[G^2]\le16 .
\]
\end{lemma}
\begin{proof}
The events \(E'_i\) are disjoint and their union is the union of the \(E_i\), which gives the
first claim. For the second, let \(f\) be a function of the path with \(\|f\|\le1\). The
conditional expectation of \(f\) given the data at \(j_i\) coincides with \(f_j\) on the event
\(j_i=j\), which is determined by the view. Hence its absolute value is at most
\(f^{**}=\max_j|f_j|\) everywhere, and
\[
   \bigl|\E[f\,G]\bigr|=\Bigl|\sum_{i\in I}\E\bigl[\ind_{E'_i}\cdot\E[f\mid\text{data at }j_i]\bigr]\Bigr|\ \le\ \sum_{i\in I}\E\bigl[\ind_{E'_i}\,f^{**}\bigr]\ \le\ \E[f^{**}]\ \le\ 4
\]
by Lemma~\ref{lem:hsmax}. If \(G\ne0\) in \(L^2\), take \(f=G/\|G\|\) to get \(\|G\|\le4\).
\end{proof}

To transfer these moment bounds to copies we use the following analogue of
Lemma~\ref{lem:mhcopies}. Write \(\E^{\mathrm{copy}}\) and \(\E^{\mathrm{path}}\) for expectations
under the copy distribution of \((v,\omega)\) and the path distribution of \(v\), respectively.

\begin{lemma}[Copies and paths]\label{lem:hscopies}
Let \((v,\omega)\in V\times\Omega\). Let \(\varphi_1\) and \(\varphi_2\) be functions on paths
with values in \([0,1]\) such that, for \(l\in\{1,2\}\), the value of \(\varphi_l\) depends only
on the data of the path at a position \(j_l\), where \(j_l\) may depend on the coarse words of the
path. Then
\[
   \bigl|\E^{\mathrm{copy}}[\varphi_1\varphi_2]-\E^{\mathrm{path}}[\varphi_1\varphi_2]\bigr|\ \le\ \rho_1 .
\]
\end{lemma}
\begin{proof}
Condition on the coarse words, which have the same distribution in both experiments. This fixes
the two positions and leaves each function dependent on just one window. A copy uses a uniform
entry of one list, whereas a path uses uniform fine words. Apply (T4) to indicators of sets of
windows and average over level sets as in Lemma~\ref{lem:comparison}.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:hsrare}]
Let \(I\) be the set of blocks \(\pos(e)\) of the constraints \(e\ni v\). For \(i=\pos(e)\in I\),
let \(j_i=j_{e,z}\), where \(z\) is the view of the path at block \(i\), and let \(E_i\) be the
event that \(\omega\) is closed on the side of \(v\) at the data of the path at \(j_i\). Define
\(g_i\) and \(G\) as in Lemma~\ref{lem:hsfirst}, for the path distribution of \(v\), and let
\(p_{\mathrm{cl}}=\Pr[\bigcup_iE_i]\). Thus \(\E^{\mathrm{path}}[G]=p_{\mathrm{cl}}\) and
\(\E^{\mathrm{path}}[G^2]\le16\). The functions \(g_i\) depend only on the data at \(j_i\) and
vanish outside \(E_i\).

We compare with the copy distribution of \((v,\omega)\). By Lemma~\ref{lem:hscopies}, applied to
the functions \(g_i\) and to the products \(g_ig_{i'}\),
\[
   \E^{\mathrm{copy}}[G]\ \ge\ p_{\mathrm{cl}}-d\rho_1,\qquad\E^{\mathrm{copy}}[G^2]\ \le\ 16+d^2\rho_1 .
\]
Fix \(i=\pos(e)\in I\) and a view \(z\) of \(e\). Under the copy distribution, given that the view
at block \(i\) is \(z\), the copy is uniformly distributed among the \(\npool\nwin\) copies of
\((v,\omega)\) with this view (Lemma~\ref{lem:uniview}). For every window \(w\) with \(g_i>0\) at
the data \((z,w)\), the test \(\omega\) is closed there, so at most \(\npool/4\) of the copies
with the data \((z,w)\) are outside \(F\). Hence the conditional expectation of \(g_i\) times the
indicator that the copy is outside \(F\) is at most
\[
   \frac1{\npool\nwin}\sum_{w}\frac{\npool}4\,g_i(z,w)=\frac14\cdot\frac1{\nwin}\sum_wg_i(z,w),
\]
which is one quarter of the conditional expectation of \(g_i\) under the path distribution, given
the view \(z\), because there the window is uniform. The view has the same distribution in both
cases. Summing over \(i\), and writing \(\ind_F\) for the indicator that the copy belongs to
\(F\), we obtain
\[
   \E^{\mathrm{copy}}[\ind_F\,G]\ \ge\ \E^{\mathrm{copy}}[G]-\tfrac14\,\E^{\mathrm{path}}[G]\ \ge\ \tfrac34\,p_{\mathrm{cl}}-d\rho_1 .
\]
By Cauchy--Schwarz, \(\E^{\mathrm{copy}}[\ind_F\,G]\le\sqrt{\sigma\,(16+d^2\rho_1)}\). Since
\(d^2\rho_1\le d^2\rho=10^{-8}\), this gives \(p_{\mathrm{cl}}\le6\sqrt\sigma+2d\rho\).

Finally, if \(\omega\) is blocked by some \(e\ni v\), then some \(E_i\) occurs or the window of
the path before \(j_i\) is exceptional for some \(i\in I\). For every \(i\) the latter has
probability at most \(\rho\), because the window is uniform given the view and at most
\(\rho\,\nwin\) windows are exceptional. The lemma follows.
\end{proof}

\subsection{Lists, probes and a common experiment}\label{sec:hslists}

We first bound, for each variable, the union of the label sets contributed by its incident
constraints. We then transfer this bound from paths sampled separately for each variable to a
single experiment shared by all constraints.

\begin{lemma}[Short lists]\label{lem:hsshort}
Let \(v\) be a variable, and consider a path whose pairs carry the tags of \(v\). Let
\(D\subseteq\Omega\) be the set of tests that are blocked on this path by some constraint that
contains \(v\), and suppose that \(|D|\le10^{-3}|\Omega|\). Then, for every constraint \(e\ni v\),
the entry on the side of \(v\) of the outcome of \(e\) on the path is a set of labels, and the
union of these sets over all \(e\ni v\) has at most \(13h\) elements.
\end{lemma}
\begin{proof}
Let \(e\ni v\). If the window were exceptional, all tests would be blocked, and if fewer than
\(\frac34|\Omega|\) tests were open on the side of \(v\), more than \(\frac14|\Omega|\) tests
would be blocked. So the entry is \(\Inf(S)\), where \(S\) is the set of open tests on the side of
\(v\), and \(\Omega\setminus S\subseteq D\).

Let \(\ell\in\Inf(S)\), and let \(\omega\) be a uniformly random test. Since \(p\le1/2\), we have
\(\Pr[\omega\notin S\mid X_\ell=0]\le|D|/((1-p)|\Omega|)\le0.002\). The two conditional
probabilities of \(\omega\notin S\) given \(X_\ell=1\) and given \(X_\ell=0\) differ by more than
\(0.01\), so the first is the larger one, and
\[
   \Pr[\omega\in D\mid X_\ell=1]\ \ge\ \Pr[\omega\notin S\mid X_\ell=1]\ >\ 0.01 .
\]
Let \(\delta=|D|/|\Omega|\). As in~\eqref{eq:hslinear}, the Fourier coefficient of \(f_D\) at
\(\{\ell\}\) is \(p\,(\Pr[\omega\in D\mid X_\ell=1]-\delta)/\sqrt{p(1-p)}\), and its square
exceeds \(p\cdot0.009^2\). The squares of the coefficients at nonempty sets add up to at most \(\E
f_D^2\le\delta\). Hence the number of labels \(\ell\) that belong to \(\Inf(S)\) for some \(e\ni
v\) is at most \(\delta h/0.009^2\le13h\).
\end{proof}

A large union meets many random subsets of \(L\), even when each individual list is small.
For each such subset we need only ask whether \emph{some} list meets it. This question is
well suited to the product comparison in Lemma~\ref{lem:replacement}.

\begin{lemma}[Probes]\label{lem:hsprobes}
There is a sequence of \(\nprobe\) subsets of \(L\), called \emph{probes}, such that every set of at
most \(13h\) labels meets at most \(0.018\,\nprobe\) probes and every set of at least \(1000h\)
labels meets at least \(0.62\,\nprobe\) probes.
\end{lemma}
\begin{proof}
Let every probe contain every label independently with probability \(1/(1000h)\). A set of \(j\)
labels meets a given probe with probability \(1-(1-1/(1000h))^j\), which is at most \(0.013\) for
\(j\le13h\) and at least \(1-1/e>0.63\) for \(j\ge1000h\). By Hoeffding's inequality, the fraction
of probes that a fixed set meets differs from this probability by more than \(0.005\) with
probability at most \(2\exp(-2\cdot0.005^2\,\nprobe)=2\exp(-50(|L|+1))\), which is less than
\(2^{-|L|}\). A union bound over all subsets of \(L\) proves existence.
\end{proof}

Fix such a sequence, counting repetitions. On each side of an admissible pair, record whether the entry is \(\ast\) and,
for each probe, whether the entry is a set meeting that probe. This gives \(2+2\nprobe\) binary
\emph{features}.

For \(i=\pos(e)\), fix the outer symbols of a view at block \(i\) and the fine words. The outcome
of \(e\) is then a function of \((x_i,y_i)\) on pairs of tag \(e\). Apply
Lemma~\ref{lem:comparison} to this function under \(\mu_e\) with \(t_0=2+2\nprobe\). The choice of
\(\xi\) ensures the required correlation bound. For every \((x_i,y_i)\in Q\times Q\) we obtain a
distribution \(\kappa_e\) on admissible pairs, depending on the view and fine words, for
which~\eqref{eq:comparison} holds for every feature.

\begin{definition}[Common experiment]\label{def:hscommon}
Draw a path \((x,y,\bx,\by)\) with all four words uniformly distributed and independent. Given the
path, every constraint \(e\) draws a pair that is admissible for \(e\) from the distribution
\(\kappa_e\), independently of the other constraints. We call it the \emph{drawn pair} of \(e\).
\end{definition}

\begin{lemma}[Transfer]\label{lem:hstransfer}
Fix a variable \(v\) and a feature on its side. Consider the event that the feature occurs
for at least one constraint incident to \(v\). Its probabilities in the common experiment
(using the drawn pairs) and under the path distribution of \(v\) (using the outcomes) differ by
at most \(2d\rho\).
\end{lemma}
\begin{proof}
Condition on the fine words. In a block \(i=\pos(e)\) with \(e\ni v\), let \(\alpha_i\)
indicate that the outcome of \(e\) lacks the feature. Extend \(\alpha_i\) by zero to pairs
without tag \(e\). Let \(\beta_i\) be the probability that a draw from \(\kappa_e\) lacks the
feature. In the other blocks put \(\alpha_i=\beta_i=1\). The probability that the feature
never occurs is \(\E\prod_i\alpha_i\) under the path distribution of \(v\). In the common
experiment it is \(\E\prod_i\beta_i\), by conditional independence of the draws. For the
former blocks, Lemma~\ref{lem:comparison} gives~\eqref{eq:blockwise} with \(\eps_i=2\rho\).
For the other blocks, Lemma~\ref{lem:mixing} gives the same bound. Apply
Lemma~\ref{lem:replacement} and average over the fine words.
\end{proof}

\begin{lemma}[Soundness]\label{lem:hssound}
If \(h\ge2^{21}\) and \((P,\cR)\) has a hitting set of size at most \(10^{-12}|P|\), then
\(\val(\cG)>h^{-3}\).
\end{lemma}
\begin{proof}
Fix such a hitting set \(F\).

For a variable \(v\) and a path drawn from its path distribution, let \(D_v\) be the set of tests
that are blocked by some constraint \(e\ni v\). By Lemma~\ref{lem:hsrare}, the expected density of
\(D_v\) is at most the average of \(6\sqrt{\sigma}+3d\rho\) over the tests \(\omega\), where
\(\sigma\) is the fraction of copies of \((v,\omega)\) in \(F\). All pairs have the same number of
copies, so the average of these fractions over all pairs \((v,\omega)\) is \(|F|/|P|\le10^{-12}\).
By Jensen's inequality, for a uniformly random variable \(v\) the expected density of \(D_v\) is
at most \(6\cdot10^{-6}+3d\rho<10^{-5}\), and by Markov's inequality
\[
   \Pr\bigl[\,|D_v|>10^{-3}|\Omega|\,\bigr]\ <\ 0.011 .
\]
When \(|D_v|\le10^{-3}|\Omega|\), Lemmas~\ref{lem:hsshort} and~\ref{lem:hsprobes} exclude \(\ast\)
on the side of \(v\) for all \(e\ni v\) and bound the number of probes meeting the union of the
corresponding label sets by \(0.018\,\nprobe\).

In the common experiment, let \(U_v\) be the union of the label sets on the side of \(v\) in the
drawn pairs for \(e\ni v\). Call \(v\) \emph{bad} if any of these entries is \(\ast\) or
\(|U_v|\ge1000h\). For a uniform variable \(v\) and a uniform probe, Lemma~\ref{lem:hstransfer}
and the preceding bounds give
\[
   \Pr[\ast\text{ occurs}]\le0.011+2d\rho,\qquad\Pr[\text{the probe meets }U_v]\le0.011+0.018+2d\rho .
\]
A set of at least \(1000h\) labels meets at least \(0.62\,\nprobe\) probes, so
\(\Pr[|U_v|\ge1000h]\le(0.029+2d\rho)/0.62<0.05\). Hence the expected fraction of bad variables is
less than \(0.07\), and we can fix the path and the drawn pairs in such a way that fewer than
\(0.07\,|V|\) variables are bad.

Independently assign each variable \(v\) a uniform label from \(U_v\), using a fixed label when
\(U_v\) is empty. By (P2), the fraction of constraints touching a bad variable is at most twice
the fraction of bad variables, hence less than \(0.14\). For every remaining \(e=(u,v)\),
admissibility of its drawn pair gives some \(\ell\in U_u\) with \(\pi_e(\ell)\in U_v\). Both lists
have size less than \(1000h\), so the labeling satisfies \(e\) with probability greater than
\((1000h)^{-2}\). Its expected value exceeds \(0.86\cdot10^{-6}h^{-2}\ge h^{-3}\).
\end{proof}

\subsection{Finding the table and completing the reduction}\label{sec:hsproof}

A forcing table suffices to turn the assumed approximation algorithm into a satisfiability
algorithm. How can we obtain the table? A failure of (T4) or (T5) has a short certificate.
We will use this fact twice, first to recognize a forcing table and then to find one, using
satisfiability circuits on shorter inputs. Write \(N\) for the bit length of a \SAT{} formula,
with an encoding that permits padding to any larger length. We may repeat literals to encode
unit and binary clauses.

\begin{lemma}[Sizes]\label{lem:hssizes}
There is an absolute integer \(c_9\ge1\) such that for every sufficiently large power of two
\(h\) the following bounds hold.
\begin{enumerate}
\item[(i)] A table for the frame in Section~\ref{sec:hsinstance} requires at most
\(2^{2^{c_9h}}\) bits. Every table that fails to be forcing has a certificate of failure of
at most \(2^{2^{c_9h}}\) bits, verifiable in time polynomial in the table length.
\item[(ii)] Given a table and a \SAT{} formula \(\varphi\) of length \(N\), we can construct
the instance of Section~\ref{sec:hsinstance} for the game of Lemma~\ref{lem:hssource} in time
\(2^{h^{c_9}\log N+2^{c_9h}}\). This bound also allows \(N\) disjoint copies of the game.
\end{enumerate}
\end{lemma}
\begin{proof}
We have \(\log|\Omega|=|L|\log h\) and \(\log(1/\xi)=O(\nprobe/\rho^2)\), so \(\log|\Omega|\),
\(\log r\), \(d\), \(|\Pi|\) and \(\log(1/\rho_1)\) are bounded by fixed powers of \(h\). Further
\(\log(1/\gamma)=O(h)\), hence \(s=2^{O(h)}\), and \(\log n_0\), \(\log\npool\) and \(\log|B|\)
are bounded by fixed powers of \(h\). Therefore \(\log\nwin=ds\log|B|=2^{O(h)}\). The table
consists of \(2|\Omega|r^d\) lists of \(n_0\nwin\) entries of \(2ds\log|B|\) bits each, which
gives the first part of (i).

A certificate of failure of (T4) specifies a list, two positions and two sets of windows. Compare
the count in the list with the count among all \(\nwin^2\) pairs of fine words. For (T5) the
certificate specifies a block, an index, a projection \(\pi\) and a set of marked entries.
Check that every exact slot for \(\pi\) at a position of \(\pi\) in that block has a marked
entry. At each such position check that more than \(\rho\nwin\) windows are unsafe, by
enumerating tests and counting the conditional frequencies defining \(\Inf\). All these
checks take polynomial time in the table length. The dimensions of the table and the checks
depend only on \(h\), even though the tagged permutation family used later depends on the game.

For (ii), the game has \(N^{O(\log h)}\) constraints, so \(\log q=O(\log N\log h)+O(\log r)\) by
Lemma~\ref{lem:tagged}, and \(\log m=d\log q+d\log r+\log n_0+\log\nwin\) is at most
\(h^{O(1)}\log N+2^{O(h)}\). There are \(|V|\,|\Omega|\,m\) points. To find the rectangles,
test~\eqref{eq:hsrule} for each constraint, view and slot, at most
\(|E|\cdot q^dr\cdot s\,\nwin|B|\) choices. This enumeration, including writing the coordinates,
takes the stated time after enlarging \(c_9\). Using \(N\) copies merely multiplies the numbers
of variables and constraints by \(N\) before constructing the frame.
\end{proof}

For sufficiently large \(N\) let \(h(N)\) be the largest power of two with
\[
   h(N)\ \le\ \frac{\log\log N}{20\,c_9}.
\]
We use \(N\) disjoint copies of the game to ensure that the output length \(n\) is at least
\(N\). This preserves (P1)--(P4). Since \(2^{c_9h(N)}\le(\log N)^{1/20}\), a table has at most
\(2^{(\log N)^{1/20}}\) bits. Also, by Lemma~\ref{lem:hssizes}(ii),
\[
   \log n\le\log N\cdot(\log\log N)^{c_9},
   \qquad \log\log n\le2\log\log N
\]
for all sufficiently large \(N\).

\begin{proof}[Proof of Theorem~\ref{thm:hitting}, deterministic part]
Let \(c=10^{-12}/(80\,c_9)\), and suppose that a deterministic polynomial-time algorithm
\(\mathcal A\) returns a hitting set of size at most \(c\log\log n\cdot\opt\) on all
sufficiently large instances of bit length \(n\) with dyadic rectangles of equal area.

First suppose we are given a forcing table for \(h=h(N)\). For a formula \(\varphi\) of
sufficiently large length \(N\), construct the instance as above. Run \(\mathcal A\) and accept
if it returns a hitting set of size at most \(10^{-12}|P|\). If \(\varphi\) is unsatisfiable,
then \(\val(\cG)\le h^{-3}\), and by
Lemma~\ref{lem:hssound} there is no such hitting set. If \(\varphi\) is satisfiable, then
\(\opt\le|P|/h\) by Lemma~\ref{lem:hscomplete}, and \(\mathcal A\) returns a hitting set of size
at most
\[
   c\log\log n\cdot|P|/h\ \le\ 2c\log\log N\cdot\frac{40\,c_9}{\log\log N}\,|P|=10^{-12}|P| ,
\]
since \(h>\log\log N/(40c_9)\). By Lemma~\ref{lem:hssizes}, the algorithm takes time at most
\(2^{\log N(\log\log N)^{c_{\mathcal A}}}\) for a constant \(c_{\mathcal A}\).
Simulating the computation by a Boolean circuit with the table hardwired gives, for each
sufficiently large \(N\), a circuit \(\mathcal C_N\) of size at most
\[
   F(N)=2^{\log N\,(\log\log N)^{c_{\mathcal A}+1}}
\]
that decides satisfiability on inputs of length \(N\). Given \(N\) and the table, the
simulation constructs \(\mathcal C_N\) in time polynomial in \(F(N)\).

Fix \(N_*\) so the preceding argument, including the bound \(F(N)\), applies for all
\(N\ge N_*\). We construct \(\mathcal C_N\) in increasing order for \(N\ge N_*\).
For an initial finite interval \(N_*\le N<N_0\), find the \emph{tables} by exhaustive
search using Lemmas~\ref{lem:forcing} and~\ref{lem:hssizes}, then construct the circuits as
above. This keeps their sizes within \(F(N)\) regardless of the cost of the initial search.
We choose \(N_0\) large enough for the following induction step.

Suppose \(N\ge N_0\). By Lemma~\ref{lem:hssizes}(i) and the Cook--Levin theorem, we can form a
\SAT{} formula \(\psi\) with designated table bits and auxiliary variables. An assignment to
the table bits extends to a satisfying assignment exactly when the table fails to be forcing.
Every bit string of the specified length encodes a table, since \(|B|\) is a power of two.
The length \(N_1\) of \(\psi\) is polynomial in the table and certificate lengths, hence at
most \(2^{(\log N)^{1/10}}\) for large \(N\). To recognize a given table, fix its bits by unit
clauses and pad the formula to a common length \(N_2\ge N_*\), polynomial in \(N_1+N_*\).
This length is less than \(N\). Feeding the resulting formula into \(\mathcal C_{N_2}\) and
negating its answer gives a circuit of size at most \(F(N_2)+N_2^{O(1)}\) that accepts exactly
the forcing tables.

We now ask whether the circuit accepts any table extending a specified prefix. Encoding the
gates by clauses and fixing the prefix gives a second \SAT{} formula. Pad these queries to
the same length \(N_3\ge N_*\), polynomial in \(F(N_2)+N_2\). Then
\[
   \log N_2=O((\log N)^{1/10}),\qquad
   \log N_3\le(\log N)^{1/10}(\log\log N)^{O(1)} .
\]
Thus \(N_3<N\) as well. Starting with the empty prefix, use \(\mathcal C_{N_3}\) to test
whether we can append a zero, appending a one if the answer is negative.
Lemma~\ref{lem:forcing} guarantees an extension at the start, and each step preserves this
property. Once all bits are fixed, construct \(\mathcal C_N\) using just the resulting table.
Neither of the shorter circuits enters \(\mathcal C_N\).

There are \(N^{o(1)}\) prefix queries and \(F(N_2),F(N_3)=N^{o(1)}\). The work at length
\(N\) is therefore polynomial in \(F(N)\). Constructing the circuits through length \(N\)
and evaluating the last one takes \(N\cdot F(N)^{O(1)}=N^{(\log\log N)^{O(1)}}\) time.
Inputs shorter than \(N_*\) can be solved directly. Since \SAT{} is NP-complete, we obtain
\(\NP\subseteq\QP\).
\end{proof}

This search uses the hypothetical algorithm \(\mathcal A\). An unconditional deterministic
construction in time polynomial in the table size remains open.

\begin{proof}[Proof of Theorem~\ref{thm:hitting}, randomized part]
Suppose that \(\mathcal A\) achieves the stated factor with probability at least \(2/3\).
For a sufficiently large input length \(N\), sample a table for \(h=h(N)\) as in
Lemma~\ref{lem:forcing}. Draw the trials independently using Lemma~\ref{lem:hstest}.
Reject if any template violates condition~(i) of the proof of Lemma~\ref{lem:forcing}.
We do not test condition~(ii).

To sample a forest we can enumerate its possible encodings, of which there are fewer than
\(2^{\nseq+1}\), and choose uniformly among the valid ones. We only need buckets down to
depth \(\nseq\). These operations and the rest of the sampling take a polynomial number of
uniform draws and elementary operations in the table size. All the probabilities used to
complete buckets are rational. For a uniform draw from \([a]\), take
\(\lceil\log a\rceil\) random bits per attempt and reject out-of-range values. Abort the run
after \(N\) unsuccessful attempts at any one draw. The probability of aborting is at most
\(2^{-N}N^{o(1)}=o(1)\).

Construct the instance, run \(\mathcal A\) with fresh randomness, and accept only after
checking that the output hits every rectangle and has size at most \(10^{-12}|P|\).
For satisfiable formulas, completeness holds for every table. Thus the acceptance probability
is at least \(2/3-o(1)\). For unsatisfiable formulas, acceptance requires a nonforcing table,
an event of probability \(o(1)\) by Lemma~\ref{lem:forcing}.

Finally, fix the variables in turn, testing at each step whether setting the next variable
to zero still permits a satisfying assignment. Express the fixed values by unit clauses so
that the input lengths remain between \(N\) and \(N^{O(1)}\). Use fresh randomness and
\(O(\log N)\) independent repetitions with a majority vote per query, making the probability
of an error at most \(1/N^2\) even conditional on the preceding answers. A union bound over at
most \(N\) queries shows that a satisfiable input yields a satisfying assignment with probability
at least \(1-1/N\). Checking the final assignment rules out false acceptances. The running time
remains \(N^{(\log\log N)^{O(1)}}\).
\end{proof}

\section{Algorithms for discrete hitting set}\label{sec:algorithms}

We first round a fractional solution by exploiting vertical lines that meet all the rectangles.
Two choices of lines give Theorems~\ref{thm:rounding} and~\ref{thm:void}. A separate algorithm
in Section~\ref{sec:tradeoff} trades running time for approximation quality.

Assume \(\cR\ne\emptyset\), as otherwise we return the empty set. Unless specified otherwise,
rectangles are closed and axis-parallel. A \emph{fractional hitting set} assigns weights
\(w_p\ge0\) to \(p\in P\) with \(w(R\cap P)\ge1\) for all \(R\in\cR\), where
\(w(A)=\sum_{p\in A}w_p\). Linear programming gives an optimal rational solution of weight
\(\fopt\) in polynomial time. Recall that \(\mathrm{ll}(t)=1+\log\log(t+2)\).

\subsection{Rounding along stabbing lines}\label{sec:lines}

We adapt the sampling and repair argument of Aronov, Ezra and Sharir~\cite{AES}
(see also~\cite{MDG}). The point of using a common sample for all the lines is that we
can compute the expected cost of repairing it, even after fixing some of the sampling
decisions.

Order \(P\) by increasing vertical coordinate, breaking ties arbitrarily. A \emph{vertical range}
consists of consecutive points in this order. For example, the points of \(P\) in a horizontal
strip form a vertical range. A \emph{list} is a sequence of distinct points of \(P\), and a
\emph{trace} is the intersection of a prefix of a list with a vertical range. We first show how to
meet the heavy traces of a single list.

\begin{lemma}[Repair]\label{lem:repair}
Given a list \(A\) with nonnegative rational weights \(w_p\), we can select in polynomial
time at most \(8w(A)\) points of \(A\) meeting every trace of weight at least \(1/2\).
\end{lemma}
\begin{proof}
Scan the list, maintaining a set of selected points. These points divide the vertical order into
\emph{gaps}, including the two outer gaps. Initially there is one gap. The \emph{content} of a gap
consists of the points read so far in its interior. After reading each point, while some gap has
content of weight at least \(1/2\), select a weighted median of that content. The weight strictly
on either side of the median is at most half the weight of the content.

After each prefix, all gap contents have weight less than \(1/2\). Any trace of this prefix that
avoids the selected points lies in one gap, so we meet every trace of weight at least \(1/2\).

Suppose we selected at least one point. A final gap \(J\) arose when we selected a median
\(p_J\) in a gap of weight at least \(1/2\). At least half that weight lay on the side of
\(J\), counting \(p_J\) itself. Since \(J\) never split again, its final content has weight
\(w(J)\ge1/4-w_{p_J}\). The final gaps are disjoint and each median created at most two of
them. If there are \(a\) final gaps, then
\[
   a/4\le \sum_J w(J)+\sum_J w_{p_J}\le 2w(A).
\]
We selected \(a-1\) points.
\end{proof}

\begin{lemma}[Rounding along lines]\label{lem:lines}
Let \((w_p)\) be a fractional hitting set for \((P,\cR)\) with rational weights, and suppose that
every rectangle of \(\cR\) meets at least one of \(j\ge1\) given vertical lines. Then a hitting
set of size \(O\bigl(w(P)\cdot\mathrm{ll}(j)\bigr)\) can be computed in deterministic polynomial
time.
\end{lemma}
\begin{proof}
Recursively split the vertical lines at their median. Assign to the median all rectangles meeting
it, then recurse on each open side with the remaining lines, rectangles and points on that side.
This gives a binary tree with at most \(d=1+\lceil\log j\rceil\) levels. At each node form two
lists of its points, one on or to the left of its line and one to its right, each in increasing
order of distance from the line (Figure~\ref{fig:lines}).

For a rectangle \(R\) assigned to the node, \(R\cap P\) is the union of two traces, one in each
list. Indeed, the horizontal projection selects a prefix of each list and the vertical projection
selects a vertical range. Assign \(R\) to one of these traces of weight at least \(1/2\). Discard
lists with no assigned trace. Each remaining list has weight at least \(1/2\), and their total
weight is at most \(d\,w(P)\) since the lists at any one level are disjoint.

Applying Lemma~\ref{lem:repair} separately to every list would cost \(O(d\,w(P))\) points. A
single sample shared by all lists reduces the dependence on \(d\) to logarithmic.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small]
\fill[accent!10] (-2.6,.9) rectangle (1.7,2.5);
\draw[accent,thick] (-2.6,.9) rectangle (1.7,2.5);
\draw[ink,very thick] (0,-.2) -- (0,3.4);
\draw[black!45,dashed] (-4.2,-.2) -- (-4.2,3.4);
\draw[black!45,dashed] (3.9,-.2) -- (3.9,3.4);
\foreach \x/\y in {-.5/1.3,-1.4/2.1,-2.2/1.7}{\fill[ink] (\x,\y) circle (.07);}
\foreach \x/\y in {.6/1.9,1.3/1.2}{\fill[accent] (\x,\y) circle (.07);}
\foreach \x/\y in {-.9/.4,-1.8/3.0,-3.3/1.5,-3.6/2.8,.9/3.0,2.4/1.6,3.1/.5,2.0/2.9,.4/.3}{\fill[black!45] (\x,\y) circle (.06);}
\node[anchor=south] at (0,3.4) {median line};
\node[anchor=south,black!60] at (-4.2,3.4) {line of an ancestor};
\node[accent] at (-1.6,2.75) {\(R\)};
\draw[decorate,decoration={brace,amplitude=4pt,mirror}] (0,-.35) -- (1.7,-.35) node[midway,below=5pt] {right prefix};
\draw[decorate,decoration={brace,amplitude=4pt,mirror}] (-2.6,-.35) -- (0,-.35) node[midway,below=5pt] {left prefix};
\end{tikzpicture}
\caption{A rectangle \(R\) meeting the median line. In each list, restricting the indicated prefix
to the vertical range of \(R\) gives a trace. One trace carries at least half the weight of
\(R\).}\label{fig:lines}
\end{figure}

Let \(t=16\lceil\log(d+1)\rceil\). Include each \(p\in P\) independently in \(S\) with probability
\(\min\{1,t\,w_p\}\), so \(\E|S|\le t\,w(P)\). To group the traces missed by \(S\), scan each
list, maintaining the gaps defined by the sampled points read so far. When a sampled point
splits a gap, save the earlier points in its interior as a \emph{record}, excluding the
splitting point itself. At the end of the scan save the contents of every remaining gap as
well. Each record inherits the list order.

A trace missed by \(S\) lies in one gap at the end of its prefix. Until the next split of
that gap, or the end of the list, the gap acquires points only at the end of its list order.
Thus the missed trace is the intersection of a prefix of the resulting record with the
original vertical range. Applying Lemma~\ref{lem:repair} to each record of weight at least
\(1/2\) augments \(S\) to a hitting set of size at most
\begin{equation}\label{eq:estimator}
   |S|+8\sum_{A}w(A)\,\ind[w(A)\ge1/2],
\end{equation}
where the sum is over the records \(A\) of all lists.

Fix a list and a point \(p\) with positive sampling probability. Condition on \(p\in S\).
Its record consists of the earlier points between its nearest earlier sampled neighbors in
the vertical order, using the ends of the order for missing neighbors. Read the earlier
points above \(p\) in increasing vertical order, stopping as soon as their weight reaches
\(\zeta>0\). If the part of the record above \(p\) has weight at least \(\zeta\), this scan
must reach its target without seeing a sampled point. For the scanned set \(A'\) this has
probability at most
\[
   \prod_{p'\in A'}(1-\min\{1,tw_{p'}\})\le e^{-t w(A')}\le e^{-t\zeta}.
\]
The same estimate applies below \(p\). Thus the probability that the record has weight at
least \(\zeta\) is at most \(2e^{-t\zeta/2}\).

Each sampled point also determines a final gap immediately above it. The same bound applies to
that gap by scanning upwards from \(p\) in the full list, and to the lowest final gap by scanning
from the bottom without any conditioning. Integrating the tail bound for either kind of record
\(A\) gives
\[
   \E\bigl[w(A)\,\ind[w(A)\ge1/2]\bigr]\ \le\ \tfrac12\cdot2e^{-t/4}+\int_{1/2}^\infty2e^{-t\zeta/2}\,d\zeta=\Bigl(1+\frac4t\Bigr)e^{-t/4},
\]
conditional on sampling the defining point, or unconditionally for the lowest gap. A list
\(\Lambda\) contributes \(2|S\cap\Lambda|+1\) records, hence at most
\(2t\,w(\Lambda)+1\le(2t+2)\,w(\Lambda)\) in expectation. Summing over all lists, the expectation
of~\eqref{eq:estimator} is at most
\[
   t\,w(P)+8\Bigl(1+\frac4t\Bigr)(2t+2)\,e^{-t/4}\,d\,w(P)=O\bigl(t\,w(P)\bigr),
\]
because \(e^{-t/4}\le(d+1)^{-4}\). Finally \(t=O(\mathrm{ll}(j))\).

To derandomize, compute the conditional expectation of~\eqref{eq:estimator} after any
partial choice of \(S\). For each list, enumerate the point that splits a gap (or the end
of the list) and the two boundaries of that gap. A boundary is an earlier sampled point
or an end of the vertical order. Require the splitting point, if present, to lie between
the boundaries. A record with these data occurs exactly when all the prescribed points are
sampled and all earlier points strictly between the boundaries are absent from \(S\). At
the list end, all points count as earlier. This specifies both the weight of the record
and its conditional probability, a product of rational factors unless a fixed decision
rules it out. There are \(O(|\Lambda|^3)\) specifications for a list \(\Lambda\), and all
products and sums have polynomial bit length. The term \(|S|\) is even simpler. Fix each
remaining sampling decision to a value of positive probability that does not increase the
conditional expectation, then repair the resulting sample.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:rounding}]
Compute an optimal fractional hitting set. Among the remaining rectangles, choose one whose right
side is leftmost and draw the vertical line through that side. Delete the rectangles meeting this
line and repeat. The rectangles determining the lines have pairwise disjoint horizontal
projections and each has weight at least one. Thus there are at most \(\fopt\) lines, and
Lemma~\ref{lem:lines} gives the bound \(O(\fopt\cdot\mathrm{ll}(\fopt))\).
\end{proof}

\subsection{The void number}\label{sec:void}

For the dyadic case, use the half-open convention of Section~\ref{sec:words} throughout
this subsection, including when counting rows and columns. No incidence with \(P\) changes,
since the points lie off the rectangle boundaries.

The distinct horizontal and vertical coordinates of \(P\) form the \emph{columns} \(X\) and
\emph{rows} \(Y\) of the grid \(X\times Y\). Each rectangle \(R\in\cR\) \emph{spans} consecutive
columns and rows whose product consists of the grid positions in \(R\). A \emph{\(j\)-square} is
the product of \(j\) consecutive columns and \(j\) consecutive rows. Recall that \(v\) is one more
than the largest \(j\) for which a \(j\)-square misses \(P\), or \(1\) if every grid position
belongs to \(P\). Thus every \(v\)-square meets \(P\).

Call a rectangle \emph{broad} if it spans at least \(2v-1\) columns and at least \(2v-1\) rows.
For these rectangles we can replace a grid position outside \(P\) by at most four points of \(P\).

\begin{lemma}[Broad rectangles]\label{lem:broad}
Given a set of \(j\) grid positions such that every broad rectangle of \(\cR\) contains one of
them, a set of at most \(4j\) points of \(P\) that meets every broad rectangle can be computed in
polynomial time.
\end{lemma}
\begin{proof}
For each of the given grid positions consider the at most four \(v\)-squares that have it as a
corner (Figure~\ref{fig:void}), and take one point of \(P\) in each of them. A broad rectangle
that contains the position spans at least \(v-1\) further columns on one side of it and at least
\(v-1\) further rows above or below it. Hence it contains one of the four squares and the point
taken there.
\end{proof}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=.58cm,y=.58cm,font=\small]
\fill[accent!8] (0,0) rectangle (8,6);
\fill[accent!25] (2,1) rectangle (5,4);
\draw[step=1,black!18] (-1,-1) grid (9,7);
\draw[ink,very thick] (0,0) rectangle (8,6);
\foreach \i in {2,5}{\foreach \j in {1,4}{\draw[dashed,accent] (\i,\j) rectangle ++(3,3);}}
\foreach \i/\j in {3/2,6/2,3/6,7/5}{\fill[accent] (\i,\j) circle (.14);}
\draw[black,fill=white,thick] (5,4) circle (.15);
\draw[black!60] (5.17,4.05) -- (9.5,4.8);
\node[anchor=west] at (9.55,4.8) {given grid position outside \(P\)};
\draw[accent] (3.12,1.92) -- (9.5,.8);
\node[anchor=west] at (9.55,.8) {point of \(P\) taken in this square};
\draw[ink] (8,3) -- (9.5,2.8);
\node[anchor=west] at (9.55,2.8) {a broad rectangle};
\end{tikzpicture}
\caption{Replacing a grid position when \(v=4\). We show one chosen point per dashed
\(4\)-square. The broad rectangle contains the shaded square.}\label{fig:void}
\end{figure}

\begin{proof}[Proof of Theorem~\ref{thm:void}]
Compute an optimal fractional hitting set \((w_p)\). We can find \(v\) in polynomial time
by enumerating consecutive squares. We handle rectangles spanning few rows or columns by
Lemma~\ref{lem:lines}. For a half-open rectangle in this step, we may first replace it by
the closed bounding box of the grid positions it spans.

First consider rectangles spanning fewer than \(2v-1\) columns. Partition the columns from left to
right into groups of \(2v\), with a possibly shorter last group. Assign each such rectangle to the
group of its leftmost column. It meets one of the vertical lines through that group and contains
points only from that group and its successor. Apply Lemma~\ref{lem:lines} to each group using the
points and weights of these two groups. Each column contributes at most twice, yielding
\(O(\fopt\cdot\mathrm{ll}(v))\) points in total. The same argument with rows handles all other
rectangles that are not broad.

For dyadic rectangles of equal area, order the distinct broad rectangles by
\(R\preceq R'\) if the horizontal projection of \(R\) is contained in
that of \(R'\) and the vertical projection of \(R\) contains that of \(R'\). Intersecting
rectangles are comparable by nesting and equality of areas, as in Proposition~\ref{prop:vc}. An
antichain consists of disjoint rectangles, each of weight at least one, and thus has size at most
\(\fopt\). By Dilworth's theorem~\cite{Dilworth}, bipartite matching yields a partition into at
most \(\fopt\) chains. Each chain has a common grid position obtained by choosing a column from
its smallest horizontal projection and a row from its smallest vertical projection.
Lemma~\ref{lem:broad} now gives at most \(4\fopt\) points meeting all broad rectangles. Combining
with the preceding construction and taking the better of this solution and that of
Theorem~\ref{thm:rounding} gives \(O(\fopt\cdot\mathrm{ll}(\min\{\fopt,v\}))\) points.

For arbitrary broad rectangles, replace columns and rows by their ranks. Replace each
rectangle by the closed bounding box of its grid positions, expanded by \(1/4\) in every
direction to allow for boxes of zero width or height. This preserves all incidences with
\(P\). An optimal discrete hitting set pierces the new rectangles, so the assumed algorithm
finds at most \(c_{\mathrm{pierce}}\opt\) piercing points. Discard unused points and round
each coordinate to the nearest integer. Since the original rank intervals have integer
endpoints, rounding sends each piercing point into every unexpanded box it served. Apply
Lemma~\ref{lem:broad} to these grid positions to obtain at most \(4c_{\mathrm{pierce}}\opt\)
points of \(P\) meeting all broad rectangles.
\end{proof}

\begin{remark}
Using the piercing results of Zerbib~\cite{Zerbib} and Govindarajan and
Sreesankar~\cite{GS}, we also obtain the first bound of Theorem~\ref{thm:void}
for arbitrary rectangles. Indeed, a pairwise disjoint family of the expanded
boxes has size at most \(\fopt\), since the boxes have the same incidences
with \(P\) as the original broad rectangles. By~\cite{Zerbib} their full family
can be pierced by \(O(\fopt)\) points. The deterministic algorithm
of~\cite{GS} finds such a set within a constant factor. Rounding and applying
Lemma~\ref{lem:broad} costs \(O(\fopt)\) points for the broad rectangles.
Taking the better of this construction and Theorem~\ref{thm:rounding} gives
\(O(\fopt\cdot\mathrm{ll}(\min\{\fopt,v\}))\) points overall.
\end{remark}

The dependence on \(v\) is necessary in the worst case, subject to the assumption of
Theorem~\ref{thm:hitting}. Indeed, let \(a(v)=o(\mathrm{ll}(v))\). Since \(v\le |P|+1\le n+1\),
we have \(\max_{1\le u\le n+1}a(u)=o(\log\log n)\). A deterministic polynomial-time
bound of \(a(v)\fopt\) on equal-area dyadic instances would therefore imply
\(\NP\subseteq\QP\).

\subsection{Time versus approximation}\label{sec:tradeoff}

For Theorem~\ref{thm:tradeoff} we group rectangles by the scales of their two projections. Each
class splits into disjoint tiles with few cells per tile. Guessing up to four extreme points of an
optimal solution in each cell leaves only the corner pieces of the rectangles to consider. The
number of scales grouped together controls the cost of guessing.

We may assume that every rectangle contains a point of \(P\). As in Section~\ref{sec:void},
represent points by coordinate ranks and rectangles by the intervals of columns and rows they
span. For \(d=\lceil\log\max\{2,|P|\}\rceil\), the ranks lie in \(\{1,\dots,2^d\}\). A
\emph{dyadic interval of depth \(i\)}, for \(0\le i\le d\), is one of the \(2^i\) sets of
\(2^{d-i}\) consecutive ranks into which \(\{1,\dots,2^d\}\) is divided. The \emph{depth} of an
interval of ranks is the largest \(i\) for which it is contained in a dyadic interval of depth
\(i\). An interval of depth \(i<d\) meets both halves of the dyadic interval of depth \(i\) that
contains it.

Divide the depths \(0,\dots,d\) into \(\min\{g,d+1\}\) consecutive groups, called
\emph{bands}, each containing at most \(n_{\mathrm{band}}=\lceil(d+1)/g\rceil\) depths.
This definition gives singleton bands when \(g>d+1\). Classify a rectangle by the two bands
containing the depths of its column and row intervals. There are at most \(g^2\) classes.
For each we will find a hitting set of size at most \(17\,\opt\).

Fix a class with column and row bands \(i_1,\dots,i_2\) and \(i_3,\dots,i_4\), respectively. A
\emph{tile} is the product of a dyadic column interval of depth \(i_1\) and a dyadic row interval
of depth \(i_3\). The tiles are disjoint and each rectangle in the class lies in one tile. The
optimum sizes within tiles therefore sum to at most \(\opt\), so it suffices to give a
\(17\)-approximation within each tile.

Subdivide a tile into \emph{cells} using dyadic column intervals of depth \(\min\{i_2+1,d\}\) and
row intervals of depth \(\min\{i_4+1,d\}\). There are at most \(4^{n_{\mathrm{band}}}\) cells. The
column interval of a rectangle in the class is either a single column, in which case cells have
width one, or meets both halves of a dyadic interval of depth at most \(i_2\). Thus it consists of
whole cell intervals with a possible suffix on the left and prefix on the right. The same holds
for rows. Consequently each nonempty intersection of the rectangle with a cell is the whole cell,
the part on one side of an axis-parallel line, or the part in a quadrant. The last case yields at
most four \emph{corner pieces} per rectangle (Figure~\ref{fig:tile}).

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=.9cm,y=.66cm,font=\small]
\fill[ink!10] (1.4,.55) rectangle (6.65,3.42);
\foreach \u/\v in {1.4/2,6/6.65}{
 \fill[accent!45] (\u,.55) rectangle (\v,1);
 \fill[accent!45] (\u,3) rectangle (\v,3.42);
}
\draw[black!40,thin,step=1] (0,0) grid (8,4);
\draw[black,thick] (0,0) rectangle (8,4);
\draw[ink,thick] (1.4,.55) rectangle (6.65,3.42);
\node[anchor=west,align=left] at (8.3,2.9) {a tile with \(8\times4\) cells};
\node[anchor=west,align=left,text=accent] at (8.3,1.3) {the four corner pieces\\ of a rectangle};
\end{tikzpicture}
\caption{A rectangle of the class inside its tile. It meets a cell in the whole cell, in the part
on one side of a line, or in one of at most four corner pieces (dark).}\label{fig:tile}
\end{figure}

Fix a tile with rectangles \(\cR'\) of the class, and let \(F^*\) be an optimal hitting set for
\(\cR'\) within the tile. In each cell meeting \(F^*\), take the leftmost, rightmost, lowest and
highest points of \(F^*\) in the cell, breaking ties arbitrarily. Let \(G^*\) be their union over
the cells. The algorithm tries every set \(G\) of at most four points of \(P\) per cell. There are
at most \((|P|+1)^{4\cdot4^{n_{\mathrm{band}}}}\) choices, including \(G^*\). We complete each
feasible choice to a hitting set as follows and return the smallest one.

Let \(\cR'_G\) consist of the rectangles in \(\cR'\) missed by \(G\). For \(G=G^*\) each such
rectangle must contain a point of \(F^*\) in a corner piece. Indeed, a whole cell or a part cut
off by a single line that contains a point of \(F^*\) also contains an extreme point in \(G^*\).

For a rectangle \(R\in\cR'_G\) let \(C_R\) be the union of its corner pieces. The algorithm
computes an optimal solution \((z_p)\) of the linear program
\[
   \text{minimize}\ \sum_pz_p\qquad\text{subject to}\qquad\sum_{p\in C_R\cap P}z_p\ge1\ \ (R\in\cR'_G),\qquad z_p\ge0,
\]
where \(p\) ranges over the points of \(P\) in the tile. Discard \(G\) if the program is
infeasible. For \(G=G^*\) the indicator vector of \(F^*\) is feasible, so the optimum is at most
\(|F^*|\). Every rectangle of \(\cR'_G\) has a corner piece of weight at least \(1/4\) under
\((z_p)\), and we assign the rectangle to such a piece.

Fix a cell and one of the four quadrant orientations, say upwards and to the right. For the
assigned pieces of this orientation in the cell, it suffices to consider the maximal points of
\(P\) in the coordinatewise order within the cell. If a piece contains a point, it also
contains every maximal point of the cell dominating it. Sorted from left to right, the maximal
points have decreasing heights, so each piece is an interval in this order. Repeatedly select the last point
of the remaining interval that ends first and delete all intervals containing it. The intervals
determining these choices are disjoint. After transferring the weights \(4z_p\) to dominating
maximal points, each such interval has weight at least one. Hence the algorithm selects at most
\(4\sum_pz_p\) points, summing over this cell.

Summing over the four orientations and over the cells, we obtain at most \(16\sum_pz_p\) points
that meet all rectangles of \(\cR'_G\), and together with \(G\) they meet all rectangles of
\(\cR'\). For \(G=G^*\) their number is at most \(16|F^*|+|G^*|\le17|F^*|\), since \(G^*\subseteq
F^*\).

\begin{proof}[Proof of Theorem~\ref{thm:tradeoff}]
In each class the optima of the tiles sum to at most \(\opt\). Taking the union over all
tiles and classes therefore costs at most \(17g^2\opt\). There are at most \((d+1)^2\)
classes and at most \(|\cR|\) nonempty tiles per class. For each tile the algorithm performs
at most \((|P|+1)^{4\cdot4^{n_{\mathrm{band}}}}\) polynomial-time computations. Since
\(2^d\le2|P|\), we have
\[
   4^{n_{\mathrm{band}}}\le4\cdot 4^{(d+1)/g}\le4\cdot(4|P|)^{2/g}=O(1+n^{2/g}).
\]
The total running time is \(n^{O(1+n^{2/g})}\).
\end{proof}

\subsection{Limits of polynomial-size reductions}\label{sec:limits}

\begin{corollary}\label{cor:limits}
Let \(f(n)\ge1\) tend to infinity. Suppose a polynomial-time reduction maps every \SAT{}
formula to a discrete rectangle hitting set instance of bit length \(n\) and a nonnegative
integer \(b\), with \(\opt\le b\) for satisfiable formulas and \(\opt>f(n)b\) otherwise.
Then for every \(\delta>0\) there is a deterministic algorithm deciding \SAT{} in time
\(2^{N^\delta}\) for all sufficiently large input lengths \(N\).
\end{corollary}
\begin{proof}
For a formula of bit length \(N\) the instance has bit length \(n\le N^{j_0}\), for an integer
\(j_0\) that depends on the reduction. Choose an integer \(g>2j_0/\delta\), and choose \(n_0\ge
g\) such that \(f(n)>17g^2\) for all \(n\ge n_0\). When \(n<n_0\), compute \(\opt\) by
exhaustive search and compare it to \(b\). For \(n\ge n_0\), the algorithm of
Theorem~\ref{thm:tradeoff} returns a hitting set of size at most \(17g^2b\) exactly when
the formula is satisfiable. Including the reduction, the running time is
\(N^{O(1)}+2^{O(N^{2j_0/g}\log N)}\), less than \(2^{N^\delta}\) for large \(N\).
\end{proof}

For \(f(n)=c\log\log n\) at large \(n\), take \(g=\lfloor\sqrt{f(n)/34}\rfloor\).
Since \((\log n)/\sqrt{\log\log n}\) is eventually increasing and \(n\le N^{j_0}\), the
running time becomes \(2^{N^{O(1/\sqrt{\log\log N})}}\). Theorem~\ref{thm:hitting} uses
instances of quasi-polynomial size. In Theorem~\ref{thm:uniform} the gap is fixed, and the
polynomial degree depends on it.

The argument also applies to polynomial-time Turing reductions correct for every oracle
with the given approximation factor. Simulate each query by the same algorithm, choosing
\(j_0\) to bound all query lengths and absorbing the polynomial number of calls in the time
bound. In terms of the number \(j\) of variables, deleting duplicate clauses and renumbering
variables gives length \(j^{O(1)}\), so for every \(\delta>0\) the resulting bound is
\(2^{j^\delta}\) plus polynomial preprocessing time. For comparison, OpenAI~\cite{ETH} and
Anthropic~\cite{Anthropic} independently announced \(2^{o(j)}\)-time algorithms for \SAT{} up
to polynomial factors. The exponent \(j/(\log j)^{1/2+o(1)}\) in~\cite{ETH} exceeds
\(j^\delta\) for every fixed \(0<\delta<1\) and all sufficiently large \(j\).

\section*{Open questions}
\addcontentsline{toc}{section}{Open questions}

For rectangle set cover the gap between greedy and Theorem~\ref{thm:setcover} is
a factor of order \(\log\log n\). Is a logarithmic approximation optimal?
Theorem~\ref{thm:hierarchy} rules out an improvement relative to two strong
relaxations. In the hardness reduction, reducing \(h^{O(1)}\) possible labels to
\(O(h)\) survivors takes \(\Theta(h\log h)\) positions per block. Each constant
factor of shrinkage costs \(\Theta(h)\) positions, and the number of paths is
exponential in the number of positions. Can one decode compatible labels without
shrinking the survivor set of each block separately?

For discrete hitting set the product over \(h^{O(1)}\) blocks leads to a
quasi-polynomial instance size. The deterministic proof finds the table by solving
shorter satisfiability instances. By Corollary~\ref{cor:limits}, a polynomial-size
reduction with a growing gap would give a \(2^{N^\delta}\)-time algorithm for
\SAT{} for every fixed \(\delta>0\). What running time is necessary for an
approximation factor between a constant and \(\log\log n\)?

For the budgeted problems we bound the number of distinct widths and both
incidence degrees by functions of \(\eps\). These bounds are large. What is the
best approximation ratio for maximum coverage with a prescribed number of
widths? How small can the degrees be if the whole curve \(1-e^{-\theta}\)
is to remain tight within \(\eps\)?

\clearpage
\part{Applications and supporting proofs}

Appendix~\ref{app:sources} proves the bounded-degree hardness result used in
Section~\ref{sec:uniform}. Appendices~\ref{app:ordering}--\ref{app:packing} prove the consequences
in Table~\ref{tab:consequences}. Appendix~\ref{app:pnp} considers growing hardness factors for
hitting set under \(\PP\ne\NP\).
\appendix

\section{Source hypergraphs of bounded degree}\label{app:sources}

To prove Lemma~\ref{lem:ugsource}, we adapt the hypergraph construction of
Khot and Regev~\cite{KR}. First we bound the degrees of the game. We then choose
rational vertex weights so that replacing vertices by unweighted copies preserves a
constant degree bound. Section~\ref{sec:srcmultilayer} gives the alternative source used in
Remark~\ref{rem:multilayer}.

\subsection{Unique games, biased measures and expanders}\label{sec:srctools}

A \emph{unique game} is a projection game with a common label set \(\Sigma\) on both
sides and with a permutation \(\pi_e\) for every constraint \(e\). We use the bipartite
form of the announced Unique Games theorem~\cite{UG}. See also the exposition
by Moshkovitz~\cite{UGexp}. For fixed rational \(0<\eps_1,\eps_2<1/2\), there is a
deterministic polynomial-time reduction from \SAT{} to nonempty unweighted bipartite
unique games over a fixed finite alphabet \(\Sigma\). For a satisfiable formula the value
is at least \(1-\eps_1\), and for an unsatisfiable formula it is at most \(\eps_2\).
We discard variables that occur in no constraint.

For a finite set \(\Sigma\) and \(0<x<1\), let \(\mu_x\) be the distribution of a random subset of
\(\Sigma\) that contains every element independently with probability \(x\). A family \(\mathcal
F\) of subsets of \(\Sigma\) is \emph{increasing} if it contains every superset of each of its
members. An element \(c\in\Sigma\) is \emph{pivotal} for \(\mathcal F\) at a set \(S\) if exactly
one of \(S\cup\{c\}\) and \(S\setminus\{c\}\) belongs to \(\mathcal F\). The \emph{total
influence} of \(\mathcal F\) at bias \(x\) is the expected number of pivotal elements at a set
drawn from \(\mu_x\). For an increasing family, the derivative of \(\mu_x(\mathcal F)\)
is the total influence at \(x\) (the Margulis--Russo formula). Indeed, allow each
coordinate its own bias. The partial derivative in coordinate \(c\) is the difference
between the probabilities of membership with \(c\) present and absent, which is
the probability that \(c\) is pivotal. Setting all biases equal to \(x\) and adding the
partial derivatives proves the identity and shows that \(\mu_x(\mathcal F)\) is
nondecreasing.

\begin{lemma}[Juntas]\label{lem:junta}
Fix \(k\ge2\) and \(0<\zeta,\eps_3<1\) with \(p=1-1/k-\zeta>0\).
There is an integer \(j_0\ge1\), independent of \(\Sigma\), with the following property.
For any increasing family \(\mathcal F\) of subsets of a finite set \(\Sigma\),
we can choose a rational \(x\in[p,p+\zeta/2]\), a set \(J\subseteq\Sigma\) of size
at most \(j_0\), and a family \(\mathcal F'\) such that membership of \(S\) in
\(\mathcal F'\) depends only on \(S\cap J\) and
\[
   \mu_x(\mathcal F\,\triangle\,\mathcal F')\ \le\ \eps_3 .
\]
\end{lemma}
\begin{proof}
The integral of the total influence over \([p,p+\zeta/2]\) is at most one. Hence the influence is
at most \(2/\zeta\) somewhere in this interval and, by continuity, at most \(4/\zeta\) at a dyadic
rational \(x=i/2^j\) in it. Friedgut's theorem~\cite{Friedgut} states that a family of total
influence at most \(I\) at bias \(1/2\) differs on a set of measure at most \(\eps_3\) from one
depending on at most \(2^{O(I/\eps_3)}\) elements.

To sample from \(\mu_x\), give each element \(c\) a block of \(j\) independent uniform bits and
include it if its block represents a number less than \(i\). The \(\ell\)-th most significant bit can
affect the comparison only if the preceding bits agree with those of \(i\), an event of
probability \(2^{1-\ell}\). For this bit to be pivotal for membership in \(\mathcal F\), the element
\(c\) must also be pivotal, an independent event determined by the other blocks. Since
\(\sum_{\ell\ge1}2^{1-\ell}=2\), the total influence on the bits is at most \(8/\zeta\).

By Friedgut's theorem there is a predictor using at most
\(j_0=2^{O(1/(\zeta\eps_3))}\) bits whose error is at most \(\eps_3\). Let \(J\) consist
of the elements whose blocks contain those bits. Conditional on \(S\cap J\), the bits
in these blocks are independent of \(S\setminus J\). Thus predicting the more likely
value of \(\ind[S\in\mathcal F]\) given \(S\cap J\) does at least as well.
Take \(\mathcal F'\) to be the family on which this prediction is one.
\end{proof}

For each \(j\ge1\) and \(\eps_4>0\) we also need a symmetric \(j\times j\) \emph{expander matrix}
with nonnegative integer entries and constant row sum \(r_0\) depending only on \(\eps_4\). On
vectors orthogonal to constants its eigenvalues must have absolute value at most \(\eps_4r_0\).

For \(j>1\), let \(j'\) be the least power of four at least \(j\). The lazy walk in the
proof of Lemma~\ref{lem:tagged} on \([j']\) has an unnormalized matrix \(A\) with row
sums \(16\). Partition \([j']\) into \(j\) nonempty classes of size at most four, and
let \(C\) be the \(j'\times j\) matrix of their indicators. The matrix \(C^\top A C\)
has row sums equal to \(16\) times the corresponding class sizes. Add a nonnegative
diagonal matrix to obtain a matrix \(M\) with row sums \(64\). Since \(A\) is positive
semidefinite, so is \(M\). Moreover \(64I-M=C^\top(16I-A)C\). For \(f\in\R^j\)
orthogonal to constants, let \(g=Cf\). The spectral bound for the walk gives
\[
 f^\top(64I-M)f=g^\top(16I-A)g
 \ \ge\ 16(1-0.942)\min_{a\in\R}\sum_{\ell=1}^{j'}(g_\ell-a)^2
 \ \ge\ 16(1-0.942)\sum_{i=1}^j f_i^2.
\]
The last inequality holds because each class is nonempty and \(\sum_i f_i=0\).
Thus all eigenvalues of \(M/64\) on this subspace lie in
\([0,1-(1-0.942)/4]\). Choose an integer \(a\ge1\) such that
\((1-(1-0.942)/4)^a\le\eps_4\). The matrix \(M^a\) has the required spectrum
and row sum \(r_0=64^a\). For \(j=1\) take the matrix \((r_0)\).

\subsection{Proof of Lemma~\ref{lem:ugsource}}\label{sec:srcproof}

Fix \(k\ge2\) and \(0<\gamma<1\). Choose rationals \(\zeta,\delta>0\) such that
\[
   p=1-\frac1k-\zeta>0\qquad\text{and}\qquad\frac{1-\delta}{1/k+2\zeta}>k-\gamma .
\]
Put \(\eps_3=(\delta/4)^k/(2k)\) and take \(j_0\) from Lemma~\ref{lem:junta}.
Choose \(s_2>0\), an integer \(t\), and rationals \(0<\eps_1,\eps_2<1/2\), in that order,
so that
\[
  s_2<\frac{(\delta/2)^k}{\binom{k}{2}j_0^2},\qquad
  \frac{1}{t}<\frac{s_2}{2},\qquad
  t\eps_1\le\zeta,\qquad
  2\binom{t}{2}\eps_2<\frac{s_2}{2}.
\]
These parameters and the alphabet \(\Sigma\) for the resulting game depend only on
\(k,\gamma\).

Given a \SAT{} formula, construct the unique game \(\cG_1\) with these parameters.
We first replace each variable by one copy per incident constraint. Connecting just
the copies corresponding to the same constraint would make all constraints simultaneously
satisfiable. Instead we use an expander at each variable to distribute the constraints
among its copies.

For a variable \(v\), let \(E_v\) index the constraints of \(\cG_1\) incident to \(v\).
Take an expander matrix \(M_v\) on \(E_v\) with \(\eps_4=\eps_2/(2\sqrt{|\Sigma|})\)
and common row sum \(r_0\). The variables of \(\cG_2\) are the pairs \((v,e)\) with
\(e\in E_v\). For each constraint \(e=(u,v)\) of \(\cG_1\), each \(e'\in E_u\) and
each \(e''\in E_v\), put
\[
  M_u(e,e')\,M_v(e,e'')
\]
constraints with permutation \(\pi_e\) between \((u,e')\) and \((v,e'')\).
Every variable has degree \(r_0^2\). For example, the degree of \((u,e')\) is
\(r_0\sum_{e\in E_u}M_u(e,e')=r_0^2\) by symmetry.

\begin{claim}\label{cl:srcdegree}
If \(\val(\cG_1)\ge1-\eps_1\) then \(\val(\cG_2)\ge1-\eps_1\), and if \(\val(\cG_1)\le\eps_2\)
then \(\val(\cG_2)\le2\eps_2\).
\end{claim}
\begin{proof}
Every constraint of \(\cG_1\) gives rise to \(r_0^2\) constraints of \(\cG_2\). A labeling of
\(\cG_1\), copied to the variables \((v,e)\), therefore has the same value in both games.

Conversely, fix a labeling of \(\cG_2\). For a variable \(v\) of \(\cG_1\) let \(\kappa_v\) be the
distribution of the label of \((v,e')\) for a uniformly random \(e'\in E_v\), and for \(e\in E_v\)
let \(\kappa_{v,e}\) be the distribution of the label of \((v,e')\) when \(e'\) is chosen with
probability \(M_v(e,e')/r_0\). The fraction of satisfied constraints among those that come from a
constraint \(e=(u,v)\) is the probability that \(\pi_e\) maps a label drawn from \(\kappa_{u,e}\)
to an independent label drawn from \(\kappa_{v,e}\). If we replace the two distributions by
\(\kappa_u\) and \(\kappa_v\), this probability changes by at most the sum of the two total
variation distances, and it becomes the probability that \(e\) is satisfied when every variable
\(v\) of \(\cG_1\) receives an independent label drawn from \(\kappa_v\). The latter labeling has
expected value at most \(\val(\cG_1)\).

It remains to bound the distances. For a label \(c\), the numbers \(\kappa_{v,e}(c)\), \(e\in
E_v\), are obtained by applying \(M_v/r_0\) to the indicator vector of the variables \((v,e')\)
with label \(c\), whose mean is \(\kappa_v(c)\). By the eigenvalue bound, the mean of
\((\kappa_{v,e}(c)-\kappa_v(c))^2\) over \(e\in E_v\) is at most \(\eps_4^2\,\kappa_v(c)\).
Sum over labels and apply Cauchy--Schwarz to get
\[
   \frac12\E_{e\in E_v}\sum_{c\in\Sigma}|\kappa_{v,e}(c)-\kappa_v(c)|
   \ \le\ \frac12
       \left(|\Sigma|\sum_{c\in\Sigma}\eps_4^2\,\kappa_v(c)\right)^{1/2}
   =\frac12\sqrt{|\Sigma|}\,\eps_4 .
\]
When we average over constraints of \(\cG_1\), each endpoint \(v\) occurs once for
each \(e\in E_v\). Thus replacing the distributions at both ends changes the value by
at most \(\sqrt{|\Sigma|}\,\eps_4\le\eps_2\).
\end{proof}

For completeness of the hypergraph reduction we need most left variables to satisfy
\emph{all} their constraints. To arrange this, keep the right variables of \(\cG_2\) and
replace each left variable \(u\) by one copy for every ordered sequence
\((e_1,\dots,e_t)\) of constraints at \(u\), with repetitions allowed. Give the copy
these \(t\) constraints, with the original permutations and right endpoints.
In the resulting game \(\cG_3\), the left degree is \(t\) and the right degree is
\(r_0^2\,t(r_0^2)^{t-1}=t\,r_0^{2t}\). A labeling \emph{fully satisfies} a
left variable if it satisfies all its constraints.

\begin{claim}\label{cl:srcleft}
If \(\val(\cG_2)\ge1-\eps_1\), then some labeling of \(\cG_3\) fully satisfies at least a
\(1-\zeta\) fraction of the left variables. If \(\val(\cG_2)\le2\eps_2\), then
\(\val(\cG_3)<s_2\).
\end{claim}
\begin{proof}
Take a labeling of \(\cG_2\) of value at least \(1-\eps_1\) and copy each left label to all
copies of that variable. For a uniform left variable of \(\cG_3\), the constraint at each
position is uniform in \(\cG_2\) by regularity. A union bound shows that the fraction
fully satisfied is at least \(1-t\eps_1\ge1-\zeta\).

For the second part fix the right labels of an optimal labeling of \(\cG_3\). For a left variable \(u\) of \(\cG_2\),
a constraint \(e\) at \(u\) determines the unique label of \(u\) that satisfies it. Let \(m_u\) be
the maximum mass of a label in the resulting distribution for a uniform \(e\) at \(u\).
Choosing the most likely label for each \(u\) shows that \(\E_u m_u\le2\eps_2\).
Two independent draws give the same label with probability at most \(m_u\).
Unless some pair among the \(t\) draws agrees, at most one of the \(t\) constraints
can be satisfied. Averaging over the copies of \(u\), then over \(u\), we obtain
\[
   \val(\cG_3)\le\frac1t+\binom{t}{2}\E_u m_u
       \le\frac1t+2\binom{t}{2}\eps_2<s_2 .\qedhere
\]
\end{proof}

Let \(U\) be the set of left variables of \(\cG_3\). Construct a weighted hypergraph
\(H_1\) with a vertex \((u,S)\) of weight \(\mu_p(S)/|U|\) for each \(u\in U\) and
\(S\subseteq\Sigma\). The total weight is one. Fix a right variable \(v\) and a
sequence of \(k\) constraints \(e_i=(u_i,v)\), allowing repetitions. For every choice
of \(S_1,\dots,S_k\subseteq\Sigma\) satisfying
\[
   \pi_{e_1}(S_1)\cap\dots\cap\pi_{e_k}(S_k)=\emptyset ,
\]
include the edge \(\{(u_1,S_1),\dots,(u_k,S_k)\}\). It may have fewer than \(k\)
vertices if a pair is repeated. The degree of any vertex is at most
\(kt\,(t\,r_0^{2t}\,2^{|\Sigma|})^{k-1}\). Indeed, fix the position of the vertex
and its incident constraint, then choose the remaining constraints and subsets.
There is at least one edge, since we may take all \(S_i=\emptyset\).

\begin{claim}\label{cl:srcyes}
If some labeling of \(\cG_3\) fully satisfies at least a \(1-\zeta\) fraction of the left
variables, then \(H_1\) has a vertex cover of weight at most \(1/k+2\zeta\).
\end{claim}
\begin{proof}
Let \(\lambda\) be such a labeling. Take all vertices \((u,S)\) for which \(u\) is not fully
satisfied, and for the fully satisfied \(u\) the vertices with \(\lambda(u)\notin S\). The weight
is at most \(\zeta+(1-p)\). If an edge given by \(v\), \(e_1,\dots,e_k\) and \(S_1,\dots,S_k\)
contained none of these vertices, then every \(u_i\) would be fully satisfied with
\(\lambda(u_i)\in S_i\), and \(\lambda(v)=\pi_{e_i}(\lambda(u_i))\) would lie in all sets
\(\pi_{e_i}(S_i)\).
\end{proof}

\begin{claim}\label{cl:srcno}
If \(\val(\cG_3)<s_2\), then every vertex cover of \(H_1\) has weight more than \(1-\delta\).
\end{claim}
\begin{proof}
Suppose that the complement of a vertex cover has weight at least \(\delta\). It contains no edge.
For \(u\in U\) let \(\mathcal F_u\) be the family of all supersets of the sets \(S\) with
\((u,S)\) in the complement. The vertices \((u,S)\) with \(S\in\mathcal F_u\) still contain no
edge, because replacing the sets \(S_i\) of an edge by subsets gives an edge again. Call \(u\)
\emph{heavy} if \(\mu_p(\mathcal F_u)\ge\delta/2\). At least a \(\delta/2\) fraction of \(U\) is
heavy. For a heavy \(u\) let \(x_u\), \(J_u\) and \(\mathcal F'_u\) be given by
Lemma~\ref{lem:junta}. Since \(\mu_{x_u}(\mathcal F_u)\ge\mu_p(\mathcal F_u)\) and
\(\eps_3\le\delta/4\), we have \(\mu_{x_u}(\mathcal F'_u)\ge\delta/4\).

We claim that for every sequence \(e_i=(u_i,v)\), \(i\in[k]\), at a common right
variable \(v\) with all \(u_i\) heavy, two of the sets \(\pi_{e_i}(J_{u_i})\)
intersect. Suppose they are pairwise disjoint. Independently for each \(c\in\Sigma\),
draw a uniform \(i\in[k]\) and exclude \(\pi_{e_i}^{-1}(c)\) from \(S_i\).
For each \(i'\ne i\), independently include \(\pi_{e_{i'}}^{-1}(c)\) in \(S_{i'}\)
with probability \(x_{u_{i'}}/(1-1/k)\). This is a valid probability since
\(x_{u_{i'}}\le p+\zeta/2<1-1/k\).

Then \(\bigcap_i\pi_{e_i}(S_i)=\emptyset\), every \(S_i\) has the distribution \(\mu_{x_{u_i}}\),
and the sets \(S_i\cap J_{u_i}\) are independent, because they are determined by the choices for
disjoint sets of elements \(c\). Hence with probability at least \((\delta/4)^k\) we have
\(S_i\in\mathcal F'_{u_i}\) for all \(i\), and with probability at least
\((\delta/4)^k-k\eps_3>0\) we have \(S_i\in\mathcal F_{u_i}\) for all \(i\). Such sets form an
edge inside the vertices \((u,S)\) with \(S\in\mathcal F_u\), a contradiction.

Taking \(k\) copies of one constraint shows that \(J_u\ne\emptyset\) for every heavy
\(u\). Give each such \(u\) a uniform label in \(J_u\) and every other left variable
a fixed label. To label a right variable \(v\), draw a uniform constraint \(e'=(u',v)\)
at \(v\), independently draw a fresh label \(c'\) for \(u'\) by the same rule, and use
\(\pi_{e'}(c')\).

For a uniform right variable \(v\), let \(\alpha_v\) be the fraction of incident
constraints whose left endpoint is heavy. Biregularity gives
\(\E_v\alpha_v\ge\delta/2\). Thus for \(k\) independent uniform constraints at \(v\),
the probability that all their left endpoints are heavy is
\(\E_v\alpha_v^k\ge(\E_v\alpha_v)^k\ge(\delta/2)^k\).
Whenever this happens, two of the projected sets intersect. By a union bound and
symmetry, for two independent uniform constraints \(e=(u,v)\) and \(e'=(u',v)\)
at a uniform \(v\), the probability that both left endpoints are heavy and
\(\pi_e(J_u)\cap\pi_{e'}(J_{u'})\ne\emptyset\) is at least
\((\delta/2)^k/\binom{k}{2}\). In this event the random labeling satisfies \(e\)
with probability at least \(1/j_0^2\), even if \(u=u'\), since the second label is
a fresh draw. Its expected value is at least
\((\delta/2)^k/(\binom{k}{2}j_0^2)>s_2\), a contradiction.
\end{proof}

To remove the weights, let \(n_1'\ge k\) be a common denominator for the
\(\mu_p(S)\). Multiplication by \(n_1'|U|\) yields positive integer weights at most
\(n_1'\) and total weight \(n_1'|U|\). Replace a vertex of integer weight \(a\) by
\(a\) unit-weight \emph{clones}, and each edge by all choices of one clone per vertex.
A cover must contain all clones of some vertex in each old edge. Otherwise choosing
one omitted clone per vertex gives an uncovered edge. Conversely, taking all clones
of a cover gives a cover. Hence the minimum size after cloning equals the minimum
integer weight before cloning. A clone belongs to at most \((n_1')^{k-1}\) edges per
edge incident to its original vertex, a constant since \(p\) and \(\Sigma\) are fixed.

Pad each short edge to size \(k\) with vertices used only in that edge. This preserves the minimum
since any such vertex in a cover can be replaced by an original vertex of the edge. Delete
isolated vertices to obtain a \(k\)-uniform hypergraph \(H\) of degree bounded by a constant
\(\Delta\) depending only on \(k,\gamma\).

All steps take polynomial time for fixed \(k,\gamma\), since the degrees after the
first transformation and all subsequent replication factors are bounded in terms of
\(k,\gamma\). Put \(b=\lfloor(1/k+2\zeta)\,n_1'|U|\rfloor\ge1\).
If the formula is satisfiable, Claims~\ref{cl:srcdegree}, \ref{cl:srcleft}
and~\ref{cl:srcyes} give \(\tau(H)\le b\). Otherwise Claims~\ref{cl:srcdegree},
\ref{cl:srcleft} and~\ref{cl:srcno} give
\(\tau(H)>(1-\delta)\,n_1'|U|>(k-\gamma)b\). \qed

\subsection{The source without the Unique Games theorem}\label{sec:srcmultilayer}

Fix \(k\ge3\) and rational \(0<\gamma<1\). Choose small positive rationals
\(\zeta,\delta\) such that
\[
   \frac{1-\delta}{1/(k-1)+\zeta}>k-1-\gamma .
\]
The construction of Dinur, Guruswami, Khot and Regev~\cite[Section~5]{DGKR} with
bias \(p=1-1/(k-1)-\zeta\) gives a weighted hypergraph of total weight one.
The minimum cover weight is at most \(1-p\) for a satisfiable formula and greater
than \(1-\delta\) for an unsatisfiable one (use soundness parameter \(\delta/2\)). The number \(j\) of layers, the label set
sizes and the degrees are bounded in terms of \(k,\gamma\) alone~\cite[p.~1144]{DGKR}.

To see why the degree bound survives cloning, consider the underlying biregular
projection game on variable sets \(Y,Z\), of degrees \(d_Y,d_Z\), respectively.
Counting constraints gives \(|Z|/|Y|=d_Y/d_Z\). In layer \(i\), a vertex consists of
an element of \(Z^i\times Y^{j-i}\) and a subset \(S\) of the label set \(L_i\).
Its weight is
\[
   \frac{p^{|S|}(1-p)^{|L_i|-|S|}}{j\,|Z|^i\,|Y|^{j-i}} .
\]
Multiplying by \(j\,|Y|^j\) gives
\((d_Z/d_Y)^i p^{|S|}(1-p)^{|L_i|-|S|}\).
These numbers lie in a fixed finite set of positive rationals. Choose a common
denominator \(D\ge k\) and set \(W=Dj\,|Y|^j\). Scaling the weights by \(W\)
makes them bounded positive integers. Clone the vertices as above, pad any short
edges with private vertices, and delete isolated vertices. This preserves the scaled
optimum and keeps the degree bounded. With \(b=\lfloor(1-p)W\rfloor\ge1\) the resulting
unweighted \(k\)-uniform hypergraph satisfies \(\tau(H)\le b\) in the yes case and
\(\tau(H)>(1-\delta)W>(k-1-\gamma)b\) in the no case, as required in
Remark~\ref{rem:multilayer}.

\section{Ordering, quotas and allocation}\label{app:ordering}

The full coverage curves of Theorems~\ref{thm:maxcov} and~\ref{thm:maxhit} yield hardness results
for ordering and allocation. We call the objects available for selection the \emph{choices} and
those to be covered or hit the \emph{demands}. In set cover the choices are rectangles and the
demands are points. In hitting set the roles are reversed. A choice \emph{serves} a demand if they
are incident.

\subsection{Ordering rectangles or points}\label{sec:ordering}

An \emph{ordering} is a linear order of the choices. The \emph{service time} of a demand is the
position, counted from one, of the first choice that serves it. Min-sum set cover minimizes the
sum of the service times. More generally, one can minimize the \(\ell_p\) norm of the vector of
service times for a fixed \(p\ge1\). On arbitrary set systems the greedy ordering achieves a
factor of \(4\) for the sum~\cite{FLT} and \((p+1)^{1+1/p}\) for the \(\ell_p\) norm~\cite{BBFT}.

\begin{theorem}\label{thm:ordering}
For every fixed rational \(p\ge1\) and every fixed \(\eps>0\) it is NP-hard to approximate the
minimum \(\ell_p\) norm of the service times within \((p+1)^{1+1/p}-\eps\), both for orderings of
rectangles and for orderings of points, even for dyadic rectangles of equal area. In particular
the factor \(4\) is optimal for min-sum set cover with rectangles.
\end{theorem}

Following~\cite{FLT,BBFT}, we combine disjoint copies of a budgeted instance with different demand
multiplicities. To preserve the geometry, we first describe how to duplicate demands.

In set cover, replace each point of multiplicity \(j\) by \(j\) distinct points in its cell
(Section~\ref{sec:words}). For hitting set we need distinct rectangles containing the same points.
Let \(D\) be the common sum of the two prefix lengths and fix an integer \(j_0\) larger than every
required multiplicity. Extend both addresses of each point by zeros to length at least \(D\).
Encode each bit \(\beta\) by \(0^{j_0-1}\beta\) and append \(j_0\) zeros to each encoded address.

For a rectangle of multiplicity \(j\) with prefixes \(w_{\hor},w_{\ver}\), use \(j\) rectangles
indexed by \(0\le l<j\). Append \(l\) zeros to the encoding of \(w_{\hor}\) and \(j_0-1-l\) zeros
to that of \(w_{\ver}\). Every encoded prefix of a point address is followed by at least \(j_0-1\)
zeros, so each new rectangle contains exactly the points of the original one. The new horizontal
prefix length determines \(l\) modulo \(j_0\), and the two prefixes then recover the old
rectangle. All new rectangles are thus distinct and have prefix lengths summing to \(j_0D+j_0-1\).

\begin{proof}[Proof of Theorem~\ref{thm:ordering}]
Fix a sufficiently large integer \(n_2\) and set \(\delta=n_2^{-p-1}\). Apply
Theorem~\ref{thm:maxcov}, for orderings of rectangles, or Theorem~\ref{thm:maxhit}, for orderings
of points, with \(\delta\) in place of \(\eps\). Let \(n_0\) be the number of demands of the
resulting instance and \(b\) its budget. Fix an integer \(n_1\ge n_2^{p+2}\) and integers
\(m_1,\dots,m_{n_2}\) with
\[
   n_1\,i^{-p-1}\ \le\ m_i\ \le\ (1+1/n_2)\,n_1\,i^{-p-1}.
\]
Place \(n_2\) copies in disjoint dyadic squares of equal size, assigning multiplicity \(m_i\) to
every demand in copy \(i\). For hitting set use the same \(j_0=1+\max_i m_i\) in all copies. The
resulting rectangles are dyadic and of equal area. All multiplicities are constants for fixed
\(p\) and \(\eps\).

If the formula is satisfiable, there are \(b\) choices in each copy that serve all its demands. An
ordering that starts with these choices, copy by copy, serves every demand of copy \(i\) by time
\(ib\). Hence the sum of the \(p\)-th powers of the service times is at most
\[
   \sum_{i=1}^{n_2}n_0m_i(ib)^p\ \le\ (1+1/n_2)\,n_0n_1b^p\sum_{i=1}^{n_2}\frac1i\ \le\ (1+1/n_2)\,n_0n_1b^p\,(1+\ln n_2).
\]

Suppose the formula is unsatisfiable and fix an ordering. For a real \(\tau\ge0\) let \(N(\tau)\)
be the number of demands that are not served by the first \(\lfloor\tau\rfloor\) choices. A demand
with service time \(j\) contributes \(\int_0^jp\tau^{p-1}d\tau=j^p\) to \(\int_0^\infty
p\tau^{p-1}N(\tau)\,d\tau\), so this integral is the sum of the \(p\)-th powers of the service
times.

Let \(1\le\theta\le n_2\) and \(\tau=(p+1)b\theta\). If the first \(\lfloor\tau\rfloor\) choices
include \(\theta_i b\) choices from copy \(i\), then \(\sum_i\theta_i\le(p+1)\theta\). The
coverage curve leaves at least a fraction \(\max\{0,e^{-\theta_i}-\delta\}\) of its demands
unserved. Using \(m_i\ge n_1 i^{-p-1}\) and \(\sum_i i^{-p-1}<2\), we get
\begin{equation}\label{eq:ordleft}
   \frac{N(\tau)}{n_0n_1}\ \ge\ \sum_{i=1}^{n_2}i^{-p-1}e^{-\theta_i}-2\delta .
\end{equation}
To exploit the bound on \(\sum_i\theta_i\), add and subtract \(\theta^{-p-1}\sum_i\theta_i\). For
\(u>0\), minimizing at \(\vartheta=\max\{0,(p+1)\ln(\theta/u)\}\) gives
\[
   f_\theta(u)=\min_{\vartheta\ge0}\bigl\{u^{-p-1}e^{-\vartheta}+\vartheta\,\theta^{-p-1}\bigr\}=
   \begin{cases}\bigl(1+(p+1)\ln(\theta/u)\bigr)\,\theta^{-p-1}&\text{if }u\le\theta,\\ u^{-p-1}&\text{if }u\ge\theta.\end{cases}
\]
The function \(f_\theta\) is decreasing, so
\[
   \begin{aligned}
   \sum_{i=1}^{n_2}i^{-p-1}e^{-\theta_i}
   &\ \ge\ \sum_{i=1}^{n_2}f_\theta(i)-\frac{p+1}{\theta^{p}}
       \ \ge\ \int_1^{n_2}f_\theta(u)\,du-\frac{p+1}{\theta^{p}}\\
   &\ =\ \frac{1+1/p}{\theta^{p}}-\frac{p+2+(p+1)\ln\theta}{\theta^{p+1}}-\frac1{p\,n_2^{p}} .
   \end{aligned}
\]
We insert this into~\eqref{eq:ordleft}, multiply by \(p\,\theta^{p-1}\) and integrate over
\(1\le\theta\le n_2\). The first term gives \((p+1)\ln n_2\). The other terms, including
\(2\delta\), give at most \(p(2p+3)+1/p+2\delta n_2^p\le c_p\) for a constant \(c_p\) that depends
only on \(p\). With the substitution \(\tau=(p+1)b\theta\) we conclude that the sum of the
\(p\)-th powers of the service times is at least
\[
   \int_{(p+1)b}^{(p+1)bn_2}p\,\tau^{p-1}N(\tau)\,d\tau\ \ge\ n_0n_1\,(p+1)^pb^p\,\bigl((p+1)\ln n_2-c_p\bigr).
\]

The ratio of the lower bound to the upper bound tends to \((p+1)^{p+1}\)
as \(n_2\to\infty\). Choose \(n_2\) large enough that, after taking \(p\)-th
roots, the ratio exceeds \((p+1)^{1+1/p}-\eps\) by a fixed positive amount.
For a decision procedure, divide the sum of powers by \(n_0n_1b^p\) and choose
a rational threshold strictly between the two resulting bounds, allowing for the
claimed approximation factor in the yes case. Since \(p\) is fixed and rational,
we can evaluate the normalized sum to within this fixed margin in polynomial
time by bisection for the required roots.
\end{proof}

\subsection{Quotas and allocations}\label{sec:quota}

Let \(0<\sigma<1\) be a fixed rational. In the \emph{quota} versions of rectangle set cover and
discrete hitting set one asks for the minimum number of choices that serve at least a \(\sigma\)
fraction of the demands.

\begin{proposition}\label{prop:quota}
The bounds of Theorems~\ref{thm:setcover}, \ref{thm:uniform} and~\ref{thm:hitting} hold for the
corresponding quota problems on dyadic rectangles of equal area, with constants that may depend on
\(\sigma\).
\end{proposition}
\begin{proof}
Given \(j\) demands, put \(j'=\lfloor j/\sigma\rfloor\). Since
\(j-1<j-\sigma<\sigma j'\le j\), the quota on \(j'\) demands is exactly \(j\).
Place the instance in a dyadic square and use \(j'-j\) disjoint additional squares of the same
size, each with one new demand and choices serving only that demand. Write \(2^{-D}\) for the area
of each original rectangle relative to its square. In each new square place one point in a dyadic
rectangle of relative area \(2^{-D}\), subject to the following modifications for
Theorem~\ref{thm:uniform}.

For hitting set place \(k\) distinct points inside the new rectangle. For set cover use \(k\)
distinct rectangles of relative area \(2^{-D}\) containing the new point. Indeed, at most one
dyadic rectangle through a point has each possible horizontal prefix length \(0,\dots,D\), so
\(D\ge k-1\) in the original instance. In local coordinates the rectangles
\([0,2^{-i})\times[0,2^{i-D})\), \(0\le i<k\), share a nonempty interior, where we place the new
point.

Serving all original demands meets the quota. Conversely, a quota solution that leaves \(t\)
original demands unserved must serve at least \(t\) new ones using at least \(t\) choices confined
to their squares. Replace those choices by one choice for each missing original demand. This
preserves the optimum, and the construction has polynomial size.
\end{proof}

We next consider welfare maximization with coverage valuations. Each agent identifies the items
with the same rectangle family \(\cR\) by an individual bijection. A bundle is worth the number of
points of \(P\) covered by its corresponding rectangles. We seek an allocation maximizing the sum
of the agents' values.

\begin{proposition}\label{prop:welfare}
For every fixed \(0<\eps<1/e\) there is a number of agents for which it is NP-hard to distinguish
the case in which the items can be distributed so that every agent covers all of \(P\) from the
case in which every distribution has total value at most \((1-1/e+\eps)\) times the number of
agents times \(|P|\). This holds for dyadic rectangles of equal area.
\end{proposition}
\begin{proof}
Use the reduction of Theorem~\ref{thm:maxcov} with accuracy \(\eps/2\) and the cyclic shifts of
Kapralov, Post and Vondr\'ak~\cite[Section~2.1]{KPV}. Take a fixed left alphabet of size \(j\ge2\)
in Lemma~\ref{lem:curve}, duplicating labels with identical projections if necessary. This leaves
the game value unchanged. If the construction detects an empty edge, the formula is unsatisfiable.
In this case use \(j\) agents, one item, and a single rectangle containing a single point. The
maximum total value is \(1\le(1-1/e)j\).

Otherwise each vertex of the hypergraph is a pair \((u,\ell)\) of a left variable and a label, and
\(b\) is the number of left variables. Index the \(j\) agents and the labels by the integers
modulo \(j\). The items are the rectangles, numbered from \(1\) to \(m\) within the copies of each
vertex. Agent \(i\) maps copy \(l\) of \((u,\ell)\) to copy \(l\) of \((u,\ell+i)\).

Given a satisfying labeling \(\lambda\), allocate all copies of \((u,\lambda(u)-i)\) to agent
\(i\) for each \(u\). The bundles are disjoint, and every agent sees precisely the copies of the
vertices \((u,\lambda(u))\), which cover \(P\).

For an unsatisfiable formula, let agent \(i\) receive \(\theta_i bm\) items. Its rectangles cover
at most a \(1-e^{-\theta_i}+\eps/2\) fraction of \(P\) by Theorem~\ref{thm:maxcov}. Since there
are \(jbm\) items, the average of the \(\theta_i\) is at most one. Concavity bounds the average
covered fraction by \(1-1/e+\eps/2\).
\end{proof}

\section{Other geometric families and sign rank}\label{app:realizations}

A \emph{direct} representation of \((P,\cR)\) replaces points by points and rectangles by ranges,
preserving incidences. A \emph{transposed} representation replaces points by ranges and rectangles
by points. The first transfers hardness of rectangle set cover to selecting ranges, the second to
selecting points.

\begin{theorem}\label{thm:families}
For each of the following families, approximating the minimum cover within
\(c\log n/\log\log n\) is NP-hard for some absolute \(c>0\), and the coverage
promise of Theorem~\ref{thm:maxcov} is NP-hard for every fixed \(0<\eps<1/e\).
Both conclusions hold for selecting ranges to cover given points and for selecting
points of a given set to meet given ranges.
\begin{enumerate}
\item[(i)] Right triangles in the plane with a horizontal leg of length one and a vertical leg.
\item[(ii)] Axis-parallel ellipses in the plane with horizontal semi-axis one that touch a common
horizontal line from above.
\item[(iii)] Unit balls in \(\R^3\).
\item[(iv)] Lower orthants, boxes with a vertex at the origin, axis-parallel unit cubes,
halfspaces and unit balls in \(\R^4\).
\end{enumerate}
The hard instances have primal and dual VC-dimensions at most two.
\end{theorem}

\subsection{Triangles, ellipses and unit balls}\label{sec:twoscale}

Cao, Xiao and Zhao~\cite{CXZ} realize transposed incidences of dyadic rectangles by triangles,
ellipses and balls of nearly equal radii. Maley~\cite{Maley} gives a realization with equal radii
and better precision. We adapt these encodings to obtain both orientations for all three families.

We first put the dyadic instance \((P,\cR)\) in normal form. Let \(D\) be the common sum of the
two prefix lengths. Truncate each point address to length \(D\), padding with zeros if necessary.
To distinguish coincident address pairs, prepend \(\lceil\log(|P|+1)\rceil\) zeros to every
horizontal address and horizontal prefix, and append a distinct index of this length to each
point's vertical address. These changes preserve incidences.

Writing \(D\) for the new common length, each point has a distinct pair \((s,t)\) of words of
length \(D\), and each rectangle has prefixes \((w_{\hor},w_{\ver})\) with
\(|w_{\hor}|+|w_{\ver}|=D\). Incidence means that \(s\) begins with \(w_{\hor}\) and \(t\) with
\(w_{\ver}\). For the instances of Theorems~\ref{thm:setcover} and~\ref{thm:maxcov}, \(D=O(\log
n)\).

One word will determine which binary digits are nonzero in a coordinate.
The other will determine the exponent of a power of two. We use the wide
spacing of these powers to separate incidences from nonincidences by strict
inequalities, even after changing the shape of the range.

\begin{lemma}[Two scales]\label{lem:twoscale}
Let \((P,\cR)\) be in normal form. In time polynomial in \(16^D\) one can compute rationals \(0\le
x_p<1/8\) and \(0<y_p<1/8\) for every point \(p\), and rationals \(0<x_R<1/8\) and \(0<w_R<1/8\)
for every rectangle \(R\), such that the numbers \(\xi=x_R-x_p\) and \(\eta=\sqrt{y_p/w_R}\)
satisfy
\[
   p\in R\ \Longrightarrow\ 0<\xi\le\eta/4\ \text{ and }\ \eta\le1/4,\qquad\qquad p\notin R\ \Longrightarrow\ |\xi|\ge2\eta\ \text{ or }\ \eta\ge2 .
\]
All numbers \(y_p\) and \(w_R\) are squares of rationals, different points receive different pairs
\((x_p,y_p)\), and different rectangles receive different pairs \((x_R,w_R)\).
\end{lemma}
\begin{proof}
Let \(n_i=4\cdot16^i\) for \(0\le i\le D\). For words \(s,t\) of length \(D\) let
\[
   x(s)=\sum_{i=1}^Ds_i\,2^{-n_i},\qquad y(t)=2^{-8n_D+8\sum_{i=1}^Dt_i\,n_{D-i}} .
\]
A point with addresses \((s,t)\) receives \(x_p=x(s)\) and \(y_p=y(t)\). For a rectangle \(R\)
with prefixes \((w_{\hor},w_{\ver})\) and \(j=|w_{\hor}|\), let \(s_R\) be \(w_{\hor}\) followed
by \(D-j\) zeros and \(t_R\) be \(w_{\ver}\) followed by \(j\) ones, and put
\[
   x_R=x(s_R)+2^{-4n_j},\qquad w_R=2^{4n_j}\,y(t_R).
\]
Since \(8\sum_{i<D}n_i<n_D\), the four numbers lie in the required ranges and have \(O(n_D)\)
bits. The exponents in \(y_p\) and \(w_R\) are even. Both word encodings are injective by the
spacing of the \(n_i\). The extra digit of \(x_R\) at position \(4n_j\), distinct from every
\(n_i\), determines \(j\). We then recover \(w_{\hor}\) from \(x_R\) and \(w_{\ver}\) from
\(w_R\).

Write \(\bar n=n_j\). If \(w_{\hor}\) is a prefix of \(s\), then \(x_p-x(s_R)\) is a sum of terms
\(2^{-n_i}\) with \(i>j\), hence at most \(2^{1-16\bar n}\), and
\[
   2^{-4\bar n-1}\ \le\ \xi\ \le\ 2^{-4\bar n}.
\]
Otherwise let \(i\le j\) be the first position in which \(s\) and \(s_R\) differ. The difference
in this digit is \(2^{-n_i}\ge2^{-\bar n}\) in absolute value, and all later digits and the
additional term \(2^{-4\bar n}\) together amount to less than half of this. Hence
\(|\xi|\ge2^{-\bar n-1}\).

Write \(y_p/w_R=2^{-4\bar n+E}\), where \(E=8\sum_i(t_i-(t_R)_i)n_{D-i}\). If \(w_{\ver}\) is a
prefix of \(t\), only the last \(j\) positions contribute, so \(-\bar n<-8\sum_{i<j}n_i\le
E\le0\). Otherwise the first differing position contributes \(\pm8n_i\) for some \(i\ge j\), and
the remaining terms have absolute sum less than \(n_i\). Thus
\[
   2^{-5\bar n}\le\frac{y_p}{w_R}\le2^{-4\bar n}\ \text{ if }w_{\ver}\text{ is a prefix of }t,\qquad\frac{y_p}{w_R}\le2^{-11\bar n}\ \text{ or }\ \frac{y_p}{w_R}\ge2^{3\bar n}\ \text{ otherwise}.
\]

If \(p\in R\), then \(\eta\le2^{-2\bar n}\le1/4\) and \(\xi/\eta\le2^{-4\bar n}\cdot2^{5\bar
n/2}\le1/4\), since \(\bar n\ge4\). Let \(p\notin R\). If \(w_{\ver}\) is a prefix of \(t\), then
\(w_{\hor}\) is not a prefix of \(s\), and \(|\xi|/\eta\ge2^{-\bar n-1}\cdot2^{2\bar n}\ge2\). If
\(y_p/w_R\ge2^{3\bar n}\), then \(\eta\ge2\). In the remaining case \(\eta\le2^{-11\bar n/2}\),
and since \(|\xi|\ge2^{-4\bar n-1}\) in all cases, \(|\xi|/\eta\ge2\).
\end{proof}

Since \(16^D\) is polynomial in \(n\) for our hard instances, the representations below change
\(\log n\) by at most a constant factor. Each representation uses a single incidence inequality.
Fixing the rectangle data defines the direct range, and fixing the point data defines the
transposed range.

For right triangles use the pairs \((x_p,\sqrt{y_p})\) and \((x_R,1/\sqrt{w_R})\) and the condition
\[
   0\ \le\ x_R-x_p\ \le\ \sqrt{y_p}\cdot\frac1{\sqrt{w_R}}\ \le\ 1,
\]
equivalently \(0\le\xi\le\eta\le1\). By Lemma~\ref{lem:twoscale} this holds exactly when \(p\in
R\). Fixing the second pair gives the triangle with vertices \((x_R,0)\), \((x_R,\sqrt{w_R})\) and
\((x_R-1,\sqrt{w_R})\). Fixing the first gives the triangle with vertices \((x_p,0)\),
\((x_p,1/\sqrt{y_p})\) and \((x_p+1,1/\sqrt{y_p})\). Both have a horizontal leg of length one.

For ellipses use \((x_p,y_p)\) and \((x_R,1/w_R)\) and the condition
\[
   (x_R-x_p)^2+\Bigl(y_p\cdot\frac1{w_R}-1\Bigr)^2\ \le\ 1,
\]
equivalently \(\xi^2+\eta^4-2\eta^2\le0\). For \(p\in R\) the latter expression is at most
\(\eta^2/16+\eta^2/16-2\eta^2<0\). For \(p\notin R\) it is at least \(4\eta^2+\eta^4-2\eta^2>0\)
or at least \(\eta^2(\eta^2-2)>0\). Fixing either pair gives an ellipse with horizontal semi-axis
one, tangent to the horizontal axis from above.

For unit balls use the rational parametrization
\(U(\tau)=\bigl((1-\tau^2)/(1+\tau^2),\,2\tau/(1+\tau^2)\bigr)\) of the unit circle. Set
\[
   c_p=\bigl(U(x_p),\,y_p\bigr),\qquad c_R=\bigl(\varrho\,U(x_R),\,\varsigma\bigr)\quad\text{with}\quad\varrho=\frac{2w_R^2}{1+w_R^2},\ \ \varsigma=\frac{2w_R}{1+w_R^2}.
\]
These are points of \(\R^3\) with rational coordinates. Since \(\varrho^2+\varsigma^2=2\varrho\),
a direct computation gives
\begin{equation}\label{eq:unitballs}
   \frac{\|c_p-c_R\|^2-1}{\varrho}=\frac{4\,\xi^2}{(1+x_p^2)(1+x_R^2)}+\frac{1+w_R^2}{2}\,\eta^4-2\eta^2 .
\end{equation}
The first term on the right lies between \(\xi^2\) and \(4\xi^2\), and the coefficient of
\(\eta^4\) lies between \(1/2\) and \(1\). For \(p\in R\) the right-hand side is at most
\(\eta^2/4+\eta^4-2\eta^2<0\). For \(p\notin R\), either \(|\xi|\ge2\eta\), giving a lower bound
of \(2\eta^2>0\), or \(\eta\ge2\), giving a strict lower bound of \(\eta^2(\eta^2/2-2)\ge0\). Thus
\(\|c_p-c_R\|<1\) exactly for incident pairs, with strict separation otherwise. Centering unit
balls at the \(c_R\) gives the direct representation, and centering them at the \(c_p\) gives the
transposed one.

\subsection{Orthants, cubes and halfspaces}\label{sec:dominance}

For orthants, cubes and halfspaces in \(\R^4\) we may start with arbitrary closed rectangles.

On each axis order the coordinates of points and rectangle sides. At ties place lower endpoints
first, then points, then upper endpoints, breaking all remaining ties arbitrarily. Replacing
coordinates by their distinct ranks in \([n_3]\), where \(n_3=|P|+2|\cR|\), preserves incidences.
For a point \((i,j)\) and a rectangle \([i_1,i_2]\times[j_1,j_2]\), put
\[
   u_p=(i,\,-i,\,j,\,-j),\qquad v_R=(i_2,\,-i_1,\,j_2,\,-j_1).
\]
Then \(p\in R\) if and only if \(u_p\le v_R\) in every coordinate.

Lower orthants with apices \(v_R\) and points \(u_p\) give the direct representation. Since \(u\le
v\) is equivalent to \(-v\le-u\), apices \(-u_p\) and points \(-v_R\) give the transposed one.
Apply an increasing affine map to all signed ranks to place them in \((0,1/2)\). On this grid the
orthant with apex \(v\) agrees with both the box \(\prod_i[0,v_i]\) and the unit cube
\(\prod_i[v_i-1,v_i]\).

To obtain halfspaces, use the transformation of Pach and Tardos~\cite{PT}. For integer vectors
\(u,v\in\Z^4\) set
\[
   Z^+(u)=\bigl(8^{u_1},\dots,8^{u_4}\bigr),\qquad Z^-(v)=\bigl(8^{-v_1},\dots,8^{-v_4}\bigr).
\]
If \(u\le v\), all four terms \(8^{u_i-v_i}\) in the inner product are at most one. Otherwise some
term is at least eight. Thus
\begin{equation}\label{eq:orthant}
   u\le v\quad\Longleftrightarrow\quad\langle Z^-(v),Z^+(u)\rangle<5 ,
\end{equation}
with inner product at most \(4\) or at least \(8\). In the direct representation the points are
\(Z^+(u_p)\) and the halfspaces have normals \(Z^-(v_R)\). Interchanging these roles gives the
transposed representation. All coordinates have \(O(n_3)\) bits.

\begin{proof}[Proof of Theorem~\ref{thm:families}]
Section~\ref{sec:twoscale} proves (i)--(iii). For (iv), use the preceding constructions and embed
the points and ball centers from (iii) in a common hyperplane of \(\R^4\). In each orientation the
representations preserve the full incidence matrix up to transposition, hence the VC-dimensions,
the cover optimum and the number of demands served by every selection. Their polynomial size
affects only the constants in Theorems~\ref{thm:setcover} and~\ref{thm:maxcov}.
\end{proof}

There is also a direct representation by axis-parallel cubes of different sizes in \(\R^3\). With
the ranks above, map the point \((i,j)\) to \((i/n_3,\,-i/n_3,\,2j)\) and the rectangle
\([i_1,i_2]\times[j_1,j_2]\) to the cube
\[
   \Bigl[\frac{i_2}{n_3}-l,\ \frac{i_2}{n_3}\Bigr]\times\Bigl[-\frac{i_1}{n_3}-l,\ -\frac{i_1}{n_3}\Bigr]\times[2j_1-1,\ 2j_2+1],\qquad l=2(j_2-j_1)+2 .
\]
The lower bounds in the first two coordinates hold for all points, because \(l\ge2\), and the
remaining conditions are \(i\le i_2\), \(i\ge i_1\) and \(j_1\le j\le j_2\). Consequently
Theorems~\ref{thm:setcover} and~\ref{thm:maxcov} hold for selecting cubes in \(\R^3\) that cover
given points, and Theorems~\ref{thm:uniform}, \ref{thm:maxhit} and~\ref{thm:hitting} hold for
selecting points that meet given cubes in \(\R^3\). The last statement matches, in order of
magnitude, the \(O(\log\log\opt)\)-approximation for hitting boxes in \(\R^3\) of~\cite{AES}.

\subsection{Sign rank}\label{sec:signrank}

In a \emph{sign matrix}, rows represent elements, columns represent sets and entries \(+1\) and
\(-1\) indicate membership and nonmembership. Its \emph{sign rank} is the least \(r\) admitting
row and column vectors \(x_i,y_{i'}\in\R^r\) whose inner products are nonzero and have the
prescribed signs. Sign rank is invariant under transposition.

\begin{theorem}\label{thm:signrank}
\begin{enumerate}
\item[(i)] For sign matrices of sign rank at most four, minimum set cover and maximum coverage
admit polynomial-time approximation schemes. The algorithms receive only the matrix.
\item[(ii)] For matrices of sign rank at most five, the hardness bound of
Theorem~\ref{thm:setcover} and the coverage promise of Theorem~\ref{thm:maxcov} hold
even when a rational representation \(x_i,y_{i'}\in\R^5\) is given.
\end{enumerate}
Both parts hold also for the transposed problems, in which rows are selected.
\end{theorem}
\begin{proof}
For (ii), take the vectors \(u_p,v_R\) of Section~\ref{sec:dominance} for a rectangle instance.
By~\eqref{eq:orthant}, the vectors
\[
   x_p=\bigl(1,\,Z^+(u_p)\bigr),\qquad y_R=\bigl(5,\,-Z^-(v_R)\bigr)
\]
have inner product at least \(1\) if \(p\in R\) and at most \(-3\) otherwise.

For (i), a row with no positive entry certifies infeasibility for set cover
and can be deleted for maximum coverage. We may therefore assume that each row
has a positive entry. Enumerate all selections of at most five columns. This solves
set cover if five columns suffice, and maximum coverage if the budget is
at most five or five columns cover all rows. In the remaining case, fix a representation in
\(\R^4\) for the analysis.

The origin lies outside the convex hull of the column vectors. Otherwise Carath\'eodory's theorem
would express it as a convex combination of at most five of them. Since no inner product vanishes,
every row vector would have positive inner product with at least one of these columns,
contradicting our assumption. Choose a separating vector \(z\) with \(\langle z,y_{i'}\rangle>0\)
for every column. The normalized points \(y_{i'}/\langle z,y_{i'}\rangle\) lie in the affine
three-space \(\{y:\langle z,y\rangle=1\}\). A column covers row \(i\)
precisely when the normalized column point lies in the halfspace
\(\{y:\langle x_i,y\rangle>0\}\) of this space. The signs are strict, so
small perturbations can put the points and boundaries in general position
without changing the matrix.

Try each column \(o\) as the first choice and delete the rows it covers. The remaining halfspaces
exclude the point of \(o\), as required in the local search analysis of Mustafa and Ray~\cite{MR}.
For minimum set cover, start with all remaining columns and repeatedly exchange a bounded number
of columns for fewer while preserving coverage. When \(o\) belongs to an optimal cover the
resulting size, including \(o\), is at most \(1+(1+\eps)(\opt-1)\).

For maximum coverage reserve one unit of budget for \(o\) and use the local search of Chaplick,
De, Ravsky and Spoerhase~\cite[Theorem~4, case~(H2), full version]{CDRS}. If \(o\) belongs to an
optimum, the remaining budget suffices to cover the remaining rows of that optimum, so the
guarantee on the residual instance extends to the original one. Both searches
use only counts from the incidence matrix. Each improvement
changes an integer objective by at least one, so for fixed \(\eps\) there are
polynomially many steps, each of polynomial cost. Trying all \(o\) and taking
the best solution removes the need to know any optimal column in advance.
\end{proof}

In (ii) we can require sign rank exactly five by adding five columns and sixteen rows. Let
\(e_0,\dots,e_4\) be the standard basis of \(\R^5\) and \(\delta=8^{-n_3-1}\). The new columns
\(-e_0\) and \(-e_0+\delta e_i\), \(1\le i\le4\), contain no original rows. For every
\(\sigma\in\{-1,1\}^4\) add a row
\(\bigl(-1,(\sigma_1-1)/\delta,\dots,(\sigma_4-1)/\delta\bigr)\). Its inner products with the new
columns are \(1,\sigma_1,\dots,\sigma_4\), and those with the original columns are \(-5\) for
\(\sigma=(1,1,1,1)\) and at least \(11\) otherwise.

In any representation the five new column vectors must be linearly independent. Indeed, multiply a
putative nonzero relation by \(-1\) if needed to make the first coefficient nonnegative. Choose a
new row whose signs match all nonzero coefficients. Its inner product with the relation would be
positive, a contradiction.

The all-positive sign pattern on the new columns gives a row covered only by new columns, and the
first new column covers every new row. Thus the cover optimum increases by one. For maximum
coverage increase the budget from \(b\) to \(b+1\). At budget \(\theta(b+1)\) the additional
fraction covered is at most \(16/|P|\) from the new rows and
\(e^{-\theta}(1-e^{-\theta/b})\le1/(eb)\) from the budget increase in the bound of
Theorem~\ref{thm:maxcov}. To make both errors arbitrarily small, take a sufficiently large constant
number of disjoint copies of the original geometric instance before forming
the matrix and adding the new rows and columns. Multiply \(b\) by the same
constant. The coverage curve is preserved by concavity of \(1-e^{-\theta}\)
applied to the budgets in the copies. Starting with a smaller error now suffices.

Every finite system of points and halfspaces in \(\R^3\) has sign rank at most four. Move the
boundaries slightly to avoid all points while preserving incidences, then append a coordinate
equal to one to each point. The three-coordinate version of~\eqref{eq:orthant} gives the same
bound for lower orthants. Thus Theorem~\ref{thm:signrank}(i) gives approximation schemes in both
orientations in \(\R^3\), whereas Theorem~\ref{thm:families}(iv) gives nearly logarithmic hardness
in \(\R^4\).

\section{Domination, Pareto sets and codes}\label{app:domination}

The construction of Section~\ref{sec:separated} extends to several other intersection graphs. We
use the terms choice and demand as in Appendix~\ref{app:ordering}.

\subsection{Domination by other objects}\label{sec:domobjects}

\begin{corollary}\label{cor:domobjects}
There is an absolute constant \(c>0\) such that approximating Minimum Dominating Set within
\(c\log n/\log\log n\) is NP-hard on intersection graphs of \(n\) axis-parallel rectangles in the
plane, of axis-parallel cubes in \(\R^3\), of balls in \(\R^3\), and of right triangles in the
plane with horizontal and vertical legs. For balls the graphs can be taken to be split graphs. The
same holds for connected domination on connected graphs and for total domination on graphs without
isolated vertices of these classes.
\end{corollary}
\begin{proof}
For rectangles apply Corollary~\ref{cor:domination}. For cubes, balls and triangles use the direct
representations of Sections~\ref{sec:twoscale} and~\ref{sec:dominance} after removing empty
rectangles. Around each point place a small copy of an object of the same family. These clients
can be chosen pairwise disjoint and disjoint from all ranges missing their point. Indeed, the
points are distinct, the ranges are closed and the positive separations admit lower bounds of
polynomial bit length by the coordinate formulas. The neighbors of each client contain its point
and form a clique. Lemma~\ref{lem:domcover} applies. In the ball representation the centers of the
unit balls have diameter less than one, so the choices themselves form a clique and the resulting
graph is split.

For a connected graph, fix the vertices of a dominating set \(S\) and map
every other vertex to one of its neighbors in \(S\). The images of adjacent vertices are at distance at most three. Joining the
vertices of \(S\) along a spanning tree of these pairs thus adds at most \(2(|S|-1)\) vertices. A
connected domination algorithm applied separately to each component would therefore approximate
ordinary domination within three times its ratio. Likewise, since there are no isolated vertices,
adding a neighbor of each member of \(S\) gives a total dominating set of size at most \(2|S|\).
\end{proof}

Weights allow all objects to be congruent. In the ball representation of
Section~\ref{sec:twoscale} put balls of radius \(1/2\) around \(c_p\) and \(c_R\). Each side forms
a clique, and the cross edges are exactly the incidences. For unit cubes in \(\R^4\) use the
points and cube centers of Section~\ref{sec:dominance} with adjacency at \(\ell_\infty\)-distance
at most \(1/2\). In the cube graph, a vertex is represented by a cube of side \(1/2\)
about its assigned center. A common scaling makes these cubes unit cubes.
Give each rectangle vertex weight one and each point vertex weight
\((|P|+|\cR|+1)^2\). Every cover is a connected dominating set. Any solution containing a point
vertex can be replaced at lower cost by all rectangle vertices. Hence weighted domination and
weighted connected domination on these co-bipartite graphs inherit the set cover bound.

\subsection{Bipartite intersection graphs of boxes}\label{sec:boxes}

\begin{corollary}\label{cor:boxes}
For bipartite intersection graphs of axis-parallel boxes, Minimum Dominating Set and Minimum
Connected Dominating Set inherit the statement of Theorem~\ref{thm:hitting} in \(\R^3\) and the
statement of Theorem~\ref{thm:setcover} in \(\R^4\), with other constants. In \(\R^3\) they are
NP-hard to approximate within every constant factor.
\end{corollary}
\begin{proof}
In the incidence graph of choices and demands, discard isolated choices. Add a hub adjacent to
every choice and a private neighbor of the hub. Any set of choices serving all the demands gives a connected dominating
set when we add the hub. Conversely, a dominating set contains the hub or its private neighbor. Delete both
if present, then replace each selected demand by an adjacent choice. The remaining choices serve
all demands. Both domination optima therefore equal the original optimum plus one.

For hitting set, represent rectangle \(R_i\) by \(R_i\times\{i\}\) and point \(p\) by
\(\{p\}\times[0,j]\), where \(j\) is the number of rectangles. The layers separate the rectangles,
the vertical segments are disjoint, and intersections between the two families encode incidence. A
large rectangle at height zero meets precisely the segments. Extend this hub beyond the
construction to accommodate its private neighbor.

For set cover, exchange the roles of choices and demands and add a fourth coordinate. Give the
rectangles the interval \([0,2]\) and the segments the interval \([0,1]\). At fourth coordinate
\(2\) place a hub containing the whole construction in the first three coordinates, again with
room for its private neighbor. In both representations a slight thickening gives full-dimensional
boxes without changing intersections. The claims follow from Theorems~\ref{thm:hitting},
\ref{thm:setcover} and~\ref{thm:uniform}.
\end{proof}

Elbassioni, Gajjala and Ray~\cite[Theorem~4 and Corollaries~5 and~6]{EGR} exclude every constant
factor for stabbing boxes in \(\R^3\) by lines of two given directions, for hitting boxes in
\(\R^3\) by points on two parallel planes, and for hitting halfspaces in \(\R^6\). The maps
\[
   [i_1,i_2]\times[j_1,j_2]\ \longmapsto\ [i_1,i_2]\times[0,i_2-i_1]\times[j_1,j_2],\qquad(i,j)\ \longmapsto\ \{(i,\tau,j):\tau\in\R\}
\]
turn rectangles and points in the plane into boxes whose projections to the first two coordinates
are squares and into parallel lines, with the same incidences. Replacing the line by the point
\((i,0,j)\) gives points in one plane. Hence Theorems~\ref{thm:uniform}, \ref{thm:maxhit}
and~\ref{thm:hitting} hold for these more restricted problems, and for halfspaces
Theorem~\ref{thm:families} gives the stronger bound of Theorem~\ref{thm:setcover} already in
\(\R^4\).

\subsection{Approximate Pareto sets}\label{sec:pareto}

Let \(\eps>0\) be a fixed rational. Given a finite set \(A\) of vectors in \(\R^4\) with positive
rational coordinates, no one of which is at most another in all coordinates, we look for a
smallest subset \(A'\subseteq A\) such that every \(x\in A\) is \emph{represented} by some \(y\in
A'\), which means that \(y\le(1+\eps)\,x\) in every coordinate. This is the problem of finding a
smallest \((1+\eps)\)-approximate Pareto set among given solutions with four objectives~\cite{KP}.

\begin{corollary}\label{cor:pareto}
For every fixed rational \(\eps>0\) there is a constant \(c>0\) such that it is NP-hard to
approximate the minimum size of a \((1+\eps)\)-approximate Pareto set with four objectives within
\(c\log n/\log\log n\). This holds also when the vectors are the costs of the paths between two
vertices of a series-parallel graph in which all these paths have two edges.
\end{corollary}
\begin{proof}
Let \((P,\cR)\) be an instance of rectangle set cover with ranks as in
Section~\ref{sec:dominance}. In particular, the points have distinct second ranks. Discard empty rectangles. As long as
there are two rectangles \(R\ne R'\) such that all points of \(R\) lie in \(R'\), we remove \(R\).
This does not change the optimum, and afterwards no rectangle contains another in terms of ranks.
For a rank \(i\) let \(\bar\imath=n_3+1-i\) and \(\phi_i=1+\eps\,i/(n_3+1)\), so that
\(1<\phi_i<1+\eps\), and let \(n_4\) be an integer greater than \((1+\eps)^2\). The set \(A\)
consists of the vectors
\begin{align*}
   x_p&=\bigl(\phi_i,\ \phi_{\bar\imath},\ n_4^{\,j},\ n_4^{\,\bar\jmath}\bigr)&&\text{for a point }p=(i,j),\\
   y_R&=\bigl((1+\eps)\phi_{i_1},\ (1+\eps)\phi_{\bar\imath_2},\ n_4^{\,j_1}/(1+\eps),\ n_4^{\,\bar\jmath_2}/(1+\eps)\bigr)&&\text{for a rectangle }R=[i_1,i_2]\times[j_1,j_2],\\
   y_0&=\bigl((1+\eps)^2,\ (1+\eps)^2,\ 1,\ 1\bigr).
\end{align*}
The first two coordinates of \(y_R\le(1+\eps)x_p\) require \(i_1\le i\le i_2\). The third requires
\(n_4^{j_1-j}\le(1+\eps)^2\), or equivalently \(j_1\le j\). The fourth similarly requires \(j\le
j_2\). Hence \(y_R\) represents \(x_p\) exactly when \(p\in R\).

The vector \(y_0\) represents all \(y_R\) and no \(x_p\). It is mandatory, since all other vectors
have third coordinate greater than \(1+\eps\). Distinct points have distinct second ranks, so no
\(x_p\) represents another point. Consequently a cover together with \(y_0\) represents all
vectors. Conversely, replace each selected \(x_p\) by \(y_R\) for any rectangle containing \(p\).
The resulting rectangle vectors cover all points. Thus the optimum increases by exactly one.

No vector of \(A\) is at most another in all coordinates. For two rectangles this would mean that
one contains the other. For \(y_R\) and \(x_p\), the first coordinate of \(y_R\) is larger, and if
\(x_p\) were at most \(y_R\) in the last two coordinates then \(j<j_1\) and \(j>j_2\). The vector
\(y_0\) has the largest first coordinate and the smallest third coordinate. Two points differ in
their second ranks. The coordinates have \(O(n_3)\) bits.

For the last statement take a graph with two terminals and, for every vector \(x\in A\), a path of
two edges between them through a new vertex, where both edges have the cost vector \(x/2\).
\end{proof}

The reduction uses an exponential coordinate range. For fixed \(\eps\), polynomially bounded
positive integer coordinates admit a better approximation. Dividing each coordinate axis into the
intervals \([(1+\eps)^i,(1+\eps)^{i+1})\) gives \(O(\log^4n)\) classes of vectors, and any vector
represents all vectors of its class. So the optimum is \(O(\log^4n)\), and the algorithm
of~\cite{BG}, applied to the representation of dominance by orthants in \(\R^4\), yields an
\(O(\log\log n)\)-approximation. If \(\eps\) is part of the input, the choice \(\eps=1/(8n_3)\)
with \(n_3+j\) in place of \(n_4^{\,j}\) gives the bound of Corollary~\ref{cor:pareto} with
polynomially bounded integers after clearing denominators. For three objectives the vectors that
represent a given vector form a lower orthant in \(\R^3\), and Theorem~\ref{thm:signrank}(i) gives
an approximation scheme. See also~\cite{BKPV}.

\subsection{Budgeted versions}\label{sec:budgetdom}

In maximum domination one selects \(b\) vertices of a graph so as to maximize the number of
vertices that are selected or have a selected neighbor. In the budgeted version of the problem of
Section~\ref{sec:pareto} one selects \(b\) vectors so as to maximize the number of vectors
represented.

\begin{corollary}\label{cor:maxdom}
The coverage curve of Theorem~\ref{thm:maxcov} holds for maximum domination on the graph classes
of Corollaries~\ref{cor:domination}, \ref{cor:domobjects} and~\ref{cor:boxes} and for the budgeted
Pareto problem of Corollary~\ref{cor:pareto}.
\end{corollary}
\begin{proof}
Apply Theorem~\ref{thm:maxhit} for bipartite box graphs in \(\R^3\) and Theorem~\ref{thm:maxcov}
otherwise, in both cases with \(\eps/4\). We multiply the demands to make the contribution of the
choices negligible. We may take \(b>4/\eps\) by making a constant number of disjoint copies
and multiplying the budget accordingly. Concavity of \(1-e^{-\theta}\)
preserves the bound for every distribution of the budget among the copies. For
\(j\) demands and \(j'\) choices, replace each demand by \(i\) copies with \((j'+2)/(ij)<\eps/4\),
as in Section~\ref{sec:ordering}. Points in the same cell receive distinct addresses in
Section~\ref{sec:separated}, and copies of a rectangle occupy distinct layers in
Corollary~\ref{cor:boxes}. Use budget \(b+1\) when adding a hub or \(y_0\), and \(b\) otherwise.

If the formula is satisfiable, the selected objects dominate or represent everything. Otherwise
consider \(\theta(b+1)\) selected objects. Replacing demands among them by incident choices, and
disregarding the hub, its neighbor or \(y_0\), we see that they serve at most a
\(1-e^{-\theta(1+1/b)}+\eps/4\) fraction of the \(ij\) demands, and there are at most \(j'+2\)
other objects. Since \(e^{-\theta}-e^{-\theta(1+1/b)}\le\theta e^{-\theta}/b\le1/(eb)\), the
fraction of all objects that are dominated or represented is at most \(1-e^{-\theta}+\eps\).
\end{proof}

\subsection{Codes and metric dimension}\label{sec:codes}

For \(F\subseteq\cR\), the signature of \(p\in P\) is the set of rectangles in \(F\) containing
\(p\). Test Cover asks for distinct signatures, and a discriminating code~\cite{DFNS} also
requires them to be nonempty. In a graph the signature of \(v\) under a vertex set \(S\) is its
closed neighborhood intersected with \(S\). An identifying code requires distinct nonempty
signatures for all vertices, and a locating-dominating set requires them for vertices outside
\(S\). A resolving set distinguishes every pair of vertices by their distances to some member of
\(S\). Its minimum size is the metric dimension.

\begin{corollary}\label{cor:codes}
Minimum discriminating code and Test Cover for points and rectangles in the plane are NP-hard to
approximate within \(c\log n/\log\log n\) for an absolute constant \(c>0\). The same holds for
minimum identifying code, minimum locating-dominating set and metric dimension on rectangle
intersection graphs of diameter two.
\end{corollary}
\begin{proof}
Let \((P,\cR)\) be an instance of Theorem~\ref{thm:setcover} in which every rectangle contains a
point. Let \(j=|P|\), \(j'=|\cR|\), and let \(b_0\ge1\) be its optimum. We may assume, after a
perturbation, that the points have distinct horizontal coordinates and that the left sides of the
rectangles have distinct horizontal coordinates, different from those of the points, without
changing the incidences.

Stack \(i=j+2j'+3\) translated copies of the instance vertically, far enough apart to form
disjoint rows. In each row give every point \(p\) a twin \(p'\) directly above it, above all
rectangles in the row. Add one horizontal strip containing each entire row and missing all others.
Across all rows run a thin vertical strip through each point column, two just to the right of each
original left side and one to the right of the construction. Choose the vertical strips pairwise
disjoint. Each pair at a left side meets its rectangle, misses all points and lies to the left of
the next left side, if any. The strips form a family of at most \(2i\) markers.

Each point has a unique row and column, so the markers distinguish all pairs except twins. Only
rectangles of the row containing \(p\) distinguish \(p\) from \(p'\). Thus a cover of every row
together with the markers is a discriminating code, and every test cover contains a cover of every
row. Both optima lie between \(ib_0\) and \(i(b_0+2)\). Taking the row with the fewest selected
rectangles loses a factor of at most three.

For the three graph problems, retain all row rectangles and markers. Add a small square around
each point as in Section~\ref{sec:separated} and one rectangle containing everything. The
resulting intersection graph has diameter two. We describe the markers in the closed neighborhood
of each vertex. A square sees the strip of its row and the strip of its column. A rectangle of a
row sees the strip of its row and at least two, but not all, vertical strips. Two rectangles of
the same row see different sets of vertical strips, because the two strips at the left side of the
rectangle whose left side is further to the left meet this rectangle and not the other. A
horizontal strip sees itself and all vertical strips, a vertical strip sees itself and all
horizontal strips, and the large rectangle sees all markers. Since there are at least three strips
of each kind, all these sets are distinct, except for the squares of twins. The squares of twins
\(p,p'\) are distinguished by the rectangles of their row that contain \(p\), and by no vertex
other than these and the two squares themselves. Every other vertex is adjacent to both or to
none, and all distances are at most two.

Therefore the markers together with a cover of every row are an identifying code, a
locating-dominating set and a resolving set. Conversely, from a solution of any of the three
problems we obtain a cover of every row by keeping its rectangles of the row and replacing every
square of a point \(p\) or of its twin by a rectangle that contains \(p\). As before the optimum
is between \(ib_0\) and \(i(b_0+2)\). The construction has polynomial size.
\end{proof}

Unit weights and unit demands transfer the covering lower bounds to weighted and multicover
variants. Since \(\opt\le n\), a lower bound of the form \(f(n)\) for a nondecreasing function
\(f\) also excludes the ratio \(f(\opt)\).

The sign rank of the matrix of closed neighborhoods of an intersection graph of rectangles is at
most five. Indeed, two rectangles \([i_1,i_2]\times[j_1,j_2]\) and
\([i_1',i_2']\times[j_1',j_2']\) intersect exactly when
\((i_1,-i_2,j_1,-j_2)\le(i_2',-i_1',j_2',-j_1')\), and~\eqref{eq:orthant} applies. Thus
Corollaries~\ref{cor:domobjects} and~\ref{cor:maxdom} show that the threshold of
Theorem~\ref{thm:signrank} between sign rank four and five persists for symmetric matrices of this
kind.

\section{Variants of rectangle set cover}\label{app:variants}

We first modify the tests of Section~\ref{sec:setcover} to control the number of selected
rectangles through a point. We then use the order on separated rectangles from
Section~\ref{sec:separated} to encode a prescribed family by red points and to represent the
rectangles through a point by a shortest path.

\subsection{Minimum membership and minimum ply}\label{sec:membership}

The \emph{membership} of a cover \(F\subseteq\cR\) of \(P\) is the maximum number of rectangles of
\(F\) containing a common point of \(P\). Its \emph{ply} is the same maximum over all points of
the plane. Minimizing either quantity is NP-hard to approximate within any factor below two, even
for unit squares~\cite{ELsoda,BBL}. Bandyapadhyay et al.~\cite{BLSX} gave constant-factor
approximations for unit squares.

For arbitrary rectangles both objectives admit an \(O(\log n)\)-approximation.
Assume \(P\ne\emptyset\), since otherwise the empty family is optimal. Minimize \(\zeta\)
subject to \(0\le z_R\le1\) for each rectangle, \(\sum_{R\ni p}z_R\ge1\) for \(p\in P\), and
\(\sum_{R\ni p}z_R\le\zeta\) for \(p\in P_{\mathrm{test}}\). For membership take
\(P_{\mathrm{test}}=P\). For ply take one point from the relative interior of each vertex, edge
and face of the arrangement, giving \(O(|\cR|^2)\) test points. The LP optimum lies between one
and the optimum cover cost.

Select each rectangle independently with probability \(\min\{1,c\,z_R\lceil\log(n+2)\rceil\}\) for
a sufficiently large constant \(c\). A point of \(P\) remains uncovered with probability at most
\((n+2)^{-c}\). By a Chernoff bound, the number of selected rectangles through a test point
exceeds \(6c\,\zeta\lceil\log(n+2)\rceil\) with probability at most \((n+2)^{-6c}\). The expected
number of violations is less than one. Since each violation depends on a sum of independent
indicators, we can compute its conditional probability by convolution and derandomize by
conditional expectations.

\begin{theorem}\label{thm:membership}
There is an absolute constant \(c>0\) such that minimum membership set cover and minimum ply cover
are NP-hard to approximate within \(c\log n/\log\log n\), even for dyadic rectangles of equal
area.
\end{theorem}

\begin{proof}
In the cover of Lemma~\ref{lem:sccomplete} many tests in a block can reject the same label. To
limit the ply of this cover, we count only the first rejection of a label in each round
(Figure~\ref{fig:counts}). We show that for unsatisfiable formulas every cover remains large and
contains many rectangles through some point of the instance.

Keep the game \(\cG_\varphi\), tests, layouts, paths and rectangles \(\cR\) of
Section~\ref{sec:setcover}. By Lemma~\ref{lem:pcp} every constraint accepts at least one tuple. In a block
encoding \((v,S)\), a test position \(j\) \emph{counts} for label \(\ell\) if it is the first test
position in its round whose test rejects \(\ell\). The layout and the preceding vertical fine bits
of the round determine this event independently of which positions are active. A label is
\emph{eliminated} if some active position counts for it. Every eliminated label lies outside the
survivor set of the block.

Include a path's point in \(P'\) if its seven blocks encode pairs \((v_i,S_i)\) for the variables
of a constraint \(e\) and every tuple accepted by \(e\) has some label eliminated in its
corresponding block. Thus \(P'\subseteq P\), and every point of \(P'\) lies in a rectangle of
\(\cR\). The same enumeration as in Section~\ref{sec:scinstance} computes \((P',\cR)\) in
polynomial time.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=.74cm,y=.74cm,font=\small]
\foreach \i/\rej/\act in {1/0/1,2/0/0,3/1/1,4/0/1,5/0/0,6/1/1,7/0/0,8/0/1}{
  \ifnum\rej=1 \fill[warm!30] (\i-1,0) rectangle (\i-.14,.86);\fi
  \draw[black!55] (\i-1,0) rectangle (\i-.14,.86);
  \ifnum\act=1 \fill[ink] (\i-.57,1.22) circle (.1);\else \draw[ink,fill=white] (\i-.57,1.22) circle (.1);\fi
}
\draw[accent,very thick] (2,0) rectangle (2.86,.86);
\node at (3.93,-.45) {a round in which \(\ell\) is eliminated};
\begin{scope}[shift={(10,0)}]
\foreach \i/\rej/\act in {1/0/1,2/1/0,3/0/0,4/0/0,5/1/1,6/0/1,7/1/1,8/0/0}{
  \ifnum\rej=1 \fill[warm!30] (\i-1,0) rectangle (\i-.14,.86);\fi
  \draw[black!55] (\i-1,0) rectangle (\i-.14,.86);
  \ifnum\act=1 \fill[ink] (\i-.57,1.22) circle (.1);\else \draw[ink,fill=white] (\i-.57,1.22) circle (.1);\fi
}
\draw[accent,very thick] (1,0) rectangle (1.86,.86);
\node at (3.93,-.45) {a round in which \(\ell\) is not eliminated};
\end{scope}
\end{tikzpicture}
\caption{Two rounds with \(\ntest=8\). Shading indicates tests rejecting \(\ell\), and filled dots
mark active positions. Only the first rejection in each round counts (thick frame). In the second
round this position is idle, so \(\ell\) escapes elimination despite two later active
rejections.}\label{fig:counts}
\end{figure}

Suppose \(\lambda\) satisfies all constraints. A rectangle of \(\cR\) reads the pair \((v,S)\) of
its block and the vertical fine bits up to its active test position \(j\). Select it for \(F\) if
\(j\) counts for \(\lambda(v)\). At any point of \(P'\), the tuple of labels given by \(\lambda\)
satisfies the corresponding constraint. Hence one of its labels is eliminated, and the fine step
at the position that counts for it covers the point.

For any path, the rectangles containing its cell are the fine steps at the active test positions
of its encoding blocks (Section~\ref{sec:scinstance}). At most one such step per round belongs to
\(F\), so the cell lies in at most \(7\nround\) selected rectangles. Since the cells partition
\([0,1)^2\) and every rectangle is a union of cells, this bounds both ply and membership. For
closed rectangles, a point can belong to the closures of at most four cells, giving ply at most
\(28\nround\).

For unsatisfiable formulas we first extend Lemma~\ref{lem:scsound} to \((P',\cR)\). In
Sections~\ref{sec:scrouting}--\ref{sec:scindependent} replace each survivor set by the labels that
escape elimination in the block. Lemma~\ref{lem:scavoid} still holds since the routed path avoids
the cover, so its point lies outside \(P'\). The only new estimate concerns
Lemma~\ref{lem:scsurv}.

Let \(L_j\) be the labels that escape elimination in the first \(j\) rounds. Consider a
nondeficient round \(j\) with \(n_0=|L_{j-1}|>2^{16}h\). As before, there are at least \(\ntest
n_0/(4h)\) pairs of a label \(\ell\in L_{j-1}\) and an active test position rejecting \(\ell\). If
that position does not count for \(\ell\), pair it with the earlier position that does. Together
with \(\ell\) this gives a triple in (D3), distinct for each such pair. Since (D3) fails, at most
\(\ntest n_0/(8h)\) pairs are lost. The remaining pairs eliminate distinct labels since only one
position counts per label. This proves~\eqref{eq:shrink}. The rest of that proof uses only the
tests and idle positions. The survivor rule and Sections~\ref{sec:scmessages}
and~\ref{sec:scindependent} require only that the two block symbols determine the set. Thus every
cover of \(P'\) has more than \(|\cR|/1024\) rectangles.

Fix such a cover \(F\). Draw a random constraint \(e\) with variables \(v_1,\dots,v_7\).
Independently in each block \(i\), choose a uniform layout \(S_i\), a uniform pair \((x_i,y_i)\)
of tag \(c_i(v_i,S_i)\), and two independent uniform fine words. Let \(Z\) count the rectangles of
\(F\) containing the point of this path, so \(0\le Z\le7\nall\).

Fix a block \(i\) and \(t\in[\nall]\). The \(t\)-th test position \(j\) of \(S_i\) is active with
probability \(1/2\). Conditional on activity, the data determining its fine step
(Section~\ref{sec:scinstance}) are uniform over their possible values. Indeed, \(v_i\) is uniform
by (G1), and the layout, coarse pair of the prescribed tag and fine bits
\(\bx_i[j..s],\by_i[1..j]\) are uniform subject to activity. The exterior is uniform independently
of the variables and layouts, since the distributions \(\mu_c\) have uniform marginals
(Lemma~\ref{lem:scpairs}). Hence the step is uniform among the \(|\cR|/(7\nall)\) rectangles of
block \(i\) and index \(t\). Summing and using \(|F|>|\cR|/1024\), we obtain
\[
   \E Z=\frac12\cdot7\nall\cdot\frac{|F|}{|\cR|}\ >\ \frac{7\nall}{2048}.
\]

The point belongs to \(P'\) whenever all labels are eliminated in block~\(1\). Fix a label
\(\ell\) and a round of block \(1\). The tests of the round are those of a stationary walk. By the
computation in the proof of Lemma~\ref{lem:scsurv}, the expected number of tests of the round that
reject \(\ell\) is \(\ntest/h=2^{-20}\), and the expected number of pairs of such tests is at most
\(2^{-19}\ntest/h\). If \(Y\) counts these rejections, the inequality
\(\ind[Y\ge1]\ge Y-\binom Y2\) gives \(\Pr[Y\ge1]\ge2^{-21}\). The position that counts for \(\ell\) is then active with probability \(1/2\),
because the bits at a test position are independent of the bits that determine the tests. So
\(\ell\) is eliminated in the round with probability at least \(2^{-22}\), independently for the
\(\nround\ge2^{26}\log(4|L|)\) rounds, and the probability that \(\ell\) is not eliminated in
block \(1\) is at most
\[
   \bigl(1-2^{-22}\bigr)^{\nround}\ \le\ \exp\bigl(-16\log(4|L|)\bigr)\ \le\ (4|L|)^{-16}.
\]
By a union bound the event \(A\) that all labels are eliminated in block~\(1\) has probability at
least \(1-2^{-13}\). Since \(Z\le7\nall\), we have
\(\E[Z\ind_A]>7\nall(1/2048-1/8192)>7\nall/4096\). Thus some point of \(P'\) witnesses membership
greater than \(7\nall/4096\), and the ply is at least as large.

The ratio of the two bounds exceeds \(\nall/(4\cdot4096\,\nround)=\ntest/2^{14}=h/2^{34}\). The
instance is no larger than that of Theorem~\ref{thm:setcover}, so \(\log n/\log\log n\le c_5h\) as
in Section~\ref{sec:scproof}. An approximation within \(\log n/(2^{34}c_5\log\log n)\) for either
problem would decide satisfiability.

For the size estimate one may also fix the first test of block~\(1\) to
be the zero test and make it active. It is the first rejection of every label.
Keeping a constraint and all encodings fixed, the \(2^s\) possible horizontal
fine words of a second block therefore give distinct points of \(P'\).

\end{proof}

Membership depends only on the incidences. Theorem~\ref{thm:membership} therefore holds for
minimum membership set cover with each of the families of Theorem~\ref{thm:families}.

The same bound holds for partitioning a cover into as few classes of pairwise disjoint rectangles
as possible. Discard rectangles containing no point and take the separated instance of
\((P',\cR)\) (Section~\ref{sec:separated}). By Lemma~\ref{lem:separated}, intersecting rectangles
are precisely comparable pairs. Thus the minimum number of classes equals the maximum chain
length, by grouping rectangles according to the longest chain ending at each. A chain has nested
prefixes on both axes, so its original rectangles share a cell. Hence \(7\nround\) classes suffice
for the cover from a satisfying labeling. For an unsatisfiable formula the rectangles through the
point found above form a chain of length greater than \(7\nall/4096\).

\subsection{Boxes Class Cover}\label{sec:classcover}

Given red and blue points in the plane, \emph{Boxes Class Cover} asks for the fewest axis-parallel
rectangles covering all blue points and no red point. Every \emph{red-free} rectangle, that is,
one containing no red point, is admissible. Since only the bounding boxes of sets of blue points
matter, the algorithm of~\cite{BG} gives an \(O(\log\opt)\)-approximation. Bereg et
al.~\cite{Bereg} proved NP-hardness, Hajiaghaei Shanjani~\cite{Shanjani} APX-hardness, and
Cardinal, Dallant and Iacono~\cite[Corollary~10]{CDI} the explicit lower bound \(1+1/260\).
Whether a constant-factor approximation exists is asked in~\cite{CDI} and in~\cite{HP}.

\begin{corollary}\label{cor:classcover}
For Boxes Class Cover, approximation within \(c\log n/\log\log n\) is NP-hard for
some absolute constant \(c>0\), even when no two points share either coordinate.
The coverage promise of Theorem~\ref{thm:maxcov} is NP-hard for the problem of
covering as many blue points as possible with \(b\) red-free rectangles.
\end{corollary}

\begin{proof}
Discard empty rectangles from an instance of Theorem~\ref{thm:setcover} or~\ref{thm:maxcov} and
take its separated instance \((P',\cR')\) (Section~\ref{sec:separated}). Color \(P'\) blue. We
place red points so that a set of blue points fits in a red-free rectangle exactly when it fits in
some member of \(\cR'\).

A pair of blue points is \emph{forbidden} if no member of \(\cR'\) contains both. For each
forbidden pair take the longest common prefixes \(w_{\hor},w_{\ver}\) of its horizontal and
vertical addresses, respectively. On the horizontal axis the two points lie in \(I'(w_{\hor}0)\)
and \(I'(w_{\hor}1)\), on opposite sides of the gap of \(w_{\hor}\). The same holds vertically.
Place a red point in the product of these gaps, inside the bounding box of the pair
(Figure~\ref{fig:redpoint}). All point addresses have the same length, strictly greater than either
common prefix. Thus the gaps used here contain no blue coordinate. We can
place all red coordinates at distinct rational positions on each axis, for
example by dividing each gap into one more equal part than the number of
pairs using it.

The gap of a word \(w\) meets \(I'(w')\) only if \(w'\) is a prefix of \(w\). A member of \(\cR'\)
containing this red point would therefore contain both points of the forbidden pair. Hence every
member of \(\cR'\) is red-free.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=.62cm,y=.62cm,font=\small]
\fill[black!6] (0,0) rectangle (9,9);
\fill[warm!18] (3.75,0) rectangle (5.25,9);
\fill[warm!18] (0,3.75) rectangle (9,5.25);
\foreach \x in {.75,5.25}{\foreach \y in {.75,5.25}{\draw[black!50,fill=white] (\x,\y) rectangle (\x+3,\y+3);}}
\draw[black!60] (0,0) rectangle (9,9);
\draw[dashed,ink,thick] (2.1,2.6) rectangle (7.3,7.0);
\fill[ink] (2.1,7.0) circle (.13) node[above left=1pt] {\(p\)};
\fill[ink] (7.3,2.6) circle (.13) node[below right=1pt] {\(p'\)};
\node[draw=red!75!black,fill=red!75!black,inner sep=2.2pt] at (4.5,4.5) {};
\draw[decorate,decoration={brace,amplitude=4pt,mirror}] (.75,-.25) -- (3.75,-.25) node[midway,below=5pt] {\(I'(w_{\hor}0)\)};
\draw[decorate,decoration={brace,amplitude=4pt,mirror}] (5.25,-.25) -- (8.25,-.25) node[midway,below=5pt] {\(I'(w_{\hor}1)\)};
\node at (4.5,-.75) {gap};
\draw[decorate,decoration={brace,amplitude=4pt}] (-.25,.75) -- (-.25,3.75) node[midway,left=5pt] {\(I'(w_{\ver}0)\)};
\draw[decorate,decoration={brace,amplitude=4pt}] (-.25,5.25) -- (-.25,8.25) node[midway,left=5pt] {\(I'(w_{\ver}1)\)};
\node[anchor=east] at (-.3,4.5) {gap};
\node[anchor=west] at (9.6,6.6) {Outer box \(I'(w_{\hor})\times I'(w_{\ver})\)};
\node[anchor=west] at (9.6,5.4) {Red point in the product of the gaps};
\node[anchor=west] at (9.6,4.2) {Bounding box of \(p,p'\) (dashed)};
\end{tikzpicture}
\caption{The red point of a forbidden pair \(p,p'\). Their bounding box contains the intersection
of the two shaded bands. Any rectangle of \(\cR'\) meeting that intersection contains the outer
box and hence both points.}\label{fig:redpoint}
\end{figure}

Conversely, let \(S\) be the nonempty set of blue points in a red-free rectangle \(R\). A
singleton lies in some member of \(\cR'\), so suppose \(|S|\ge2\). Let \(w_{\hor},w_{\ver}\) now
denote the longest common prefixes for all of \(S\). The next bit on each axis partitions \(S\)
into two nonempty parts. Some pair \(p,p'\) differs in both bits. Indeed, start with two points
differing in the horizontal bit. If they agree in the vertical bit, a point with the other
vertical bit differs from one of them in both bits.

Thus \(w_{\hor},w_{\ver}\) are also the longest common prefixes of \(p,p'\). The pair cannot be
forbidden since its bounding box lies in \(R\). A member of \(\cR'\) containing \(p,p'\) has
prefixes of \(w_{\hor},w_{\ver}\), so it contains all of \(S\).

Replacing each red-free rectangle by such a member of \(\cR'\) can only increase coverage. Since
the members themselves are red-free, the maximum number covered at each budget is unchanged. The
reduction uses at most one red point per pair of blue points and polynomially many bits per
coordinate.
\end{proof}

Join two blue points by an edge if their bounding box contains a red point. An independent set in
this graph is exactly a set contained in a member of \(\cR'\). Thus the chromatic number inherits
the bound of Theorem~\ref{thm:setcover}. Maximizing the size of an induced subgraph colorable with
\(b\) colors inherits the bound of Theorem~\ref{thm:maxcov}. The replacement above never delays
service, so Theorem~\ref{thm:ordering} applies to orderings of red-free rectangles and to minimum
sum coloring of these graphs.

In \emph{red-blue set cover}~\cite{CDKM,Shanjani} one covers all blue points with a subfamily of
given rectangles while minimizing the number of red points covered. Starting from a separated
instance \((P',\cR')\), add for every rectangle with prefixes \((w_{\hor},w_{\ver})\) one red
point in the product of the gaps of \(w_{\hor}\) and \(w_{\ver}\). A rectangle of \(\cR'\) that
contains this point has prefixes that are prefixes of \(w_{\hor}\) and \(w_{\ver}\), and since the
prefix lengths of all rectangles have the same sum, it is the rectangle itself. Thus every
rectangle contains exactly one red point, different rectangles contain different red points, and
the number of covered red points is the number of selected rectangles. Red-blue set cover with
rectangles therefore inherits the bound of Theorem~\ref{thm:setcover}.

\subsection{Shortest path covers}\label{sec:spc}

Let \(G\) be a graph with positive edge lengths, and let \(r>0\). In their work on highway
dimension, Abraham, Fiat, Goldberg and Werneck~\cite{AFGW} consider sets of vertices, called
\emph{hubs}, that meet every shortest path of \(G\) whose length lies in the interval \((r,2r]\).
The \emph{cost} of such a set is the largest number of hubs in a ball of radius \(2r\). Following
Blum et al.~\cite{BDFGZ}, we call \(r\)-SPC the problem of finding a set of hubs of minimum cost
for a given \(r\). In the problem \(r\)-HD every ball of radius \(2r\) has its own set of hubs,
which only has to meet the shortest paths of length in \((r,2r]\) that intersect the ball, and one
minimizes the largest size of these sets. An \(O(\log n)\)-approximation for \(r\)-SPC is given
in~\cite{BDFGZ}.

\begin{corollary}\label{cor:spc}
For some absolute \(c>0\), it is NP-hard to approximate \(r\)-SPC or \(r\)-HD
within \(c\log n/\log\log n\), even on graphs of diameter less than \(2r\)
with unique shortest paths.
\end{corollary}

\begin{proof}
Discard empty rectangles from an instance of Theorem~\ref{thm:setcover}. Take its separated
instance \((P',\cR')\) and the partial order \(\preceq\) of Section~\ref{sec:separated}. We
represent each point by a directed path and choose lengths so that these paths are precisely the
shortest paths of length in \((r,2r]\).

Orient the cover graph \(G_0\) of \(\preceq\) upwards, with an arc \(R\to R''\) if \(R\prec R''\)
and no rectangle lies strictly between them. By Lemma~\ref{lem:separated}(ii) the interval between
any two comparable rectangles is a chain, giving a unique directed path between them. For \(p\in
P'\), the rectangles containing \(p\) form a chain by Lemma~\ref{lem:separated}(i). If
\(R_{\min}\) and \(R_{\max}\) are its endpoints, the entire interval between them contains \(p\)
by part~(ii). Add vertices \(s_p,t_p\) and arcs \(s_p\to R_{\min}\), \(R_{\max}\to t_p\). In the
resulting graph \(G_1\), the unique directed path from \(s_p\) to \(t_p\), called the \emph{path
of \(p\)}, has as internal vertices precisely the rectangles containing \(p\).

Let \(D\) be the common sum of the prefix lengths of the rectangles. The \emph{height} of a
rectangle is one plus the length of its vertical prefix, an integer between \(1\) and \(D+1\).
Every \(s_p\) has height \(0\) and every \(t_p\) has height \(D+2\). Heights increase along every
arc of \(G_1\), since \(R\prec R''\) implies strict containment of the vertical projection of
\(R''\) in that of \(R\). Let \(G\) be the undirected graph that is obtained from \(G_1\) as
follows (Figure~\ref{fig:spc}). The arcs become edges whose length is the difference of the
heights of their ends, and every two vertices that are not yet adjacent, except \(s_p\) and
\(t_p\) for the same point \(p\), are joined by a \emph{long edge} of length \(D+3/2\). Let
\(r=D+7/4\).

Consider two vertices \(s_p\) and \(t_p\). A path between them that uses no long edge has length
at least \(D+2\), with equality exactly when the heights increase along it, that is, for the path
of \(p\). A path between them that uses a long edge has a further edge and thus length at least
\(D+5/2\). So the path of \(p\) is the unique shortest path between \(s_p\) and \(t_p\), and its
length \(D+2\) lies in \((r,2r]\). Any two other vertices are adjacent, by an edge of length at
most \(D+3/2<r\). Hence the shortest paths with length in \((r,2r]\) are exactly the paths of the
points, and the diameter of \(G\) is \(D+2<2r\).

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1cm,y=.95cm,font=\small,
  rc/.style={draw=ink,rounded corners=2pt,fill=ink!5,inner sep=3pt,minimum width=7mm},
  tm/.style={draw=black!60,circle,inner sep=1.5pt,minimum size=6mm}]
\foreach \y in {0,1,2,3,4}{\draw[black!15] (-.8,\y) -- (7.3,\y); \node[black!60,anchor=east] at (-1,\y) {\y};}
\node[black!60,anchor=east] at (-1,4.6) {height};
\node[tm] (sp) at (.6,0) {\(s_p\)};
\node[tm] (so) at (3.1,0) {\(s_{o}\)};
\node[tm] (sq) at (5.9,0) {\(s_{q}\)};
\node[tm] (tp) at (.6,4) {\(t_p\)};
\node[tm] (to) at (3.1,4) {\(t_{o}\)};
\node[tm] (tq) at (5.9,4) {\(t_{q}\)};
\node[rc] (r1) at (1.5,1) {\(R_1\)};
\node[rc] (r2) at (2.4,2) {\(R_2\)};
\node[rc] (r3) at (3.9,3) {\(R_3\)};
\node[rc] (r4) at (5.2,2) {\(R_4\)};
\draw[accent,very thick] (sp) -- (r1) -- (r2) -- (r3);
\draw[accent,very thick] (r3) to[bend right=12] (tp);
\draw[ink] (so) -- (r2);
\draw[ink] (r2) to[bend left=10] (to);
\draw[ink] (sq) -- (r4) -- (r3) -- (tq);
\draw[black!45,dashed] (sp) to[bend right=14] (so);
\draw[black!45,dashed] (r1) to[bend right=10] (r4);
\node[anchor=west,align=left] at (7.6,3.2) {Path of \(p\) (thick)\\ \(p\in R_1\cap R_2\cap R_3\)};
\node[anchor=west,align=left] at (7.6,1.9) {Two long edges (dashed)\\ of length \(D+\frac32\)};
\node[anchor=west,align=left] at (7.6,.7) {here \(D=2\)};
\end{tikzpicture}
\caption{The graph for \(R_1\prec R_2\prec R_3\) and \(R_4\prec R_3\). Point \(p\) belongs to
\(R_1,R_2,R_3\), point \(o\) only to \(R_2\), and \(q\) to \(R_4,R_3\). Each edge inherited from
\(G_1\) has length equal to the height difference, so each point's path has length
\(D+2=4\).}\label{fig:spc}
\end{figure}

To break ties, number the edges starting at one and add \(2^{-i-4}\) to the length of edge \(i\).
Every simple path gains less than \(1/8\), preserving the strict comparisons above since lengths
were multiples of \(1/2\) and the distance to the cutoff \(r\) was at least \(1/4\). Distinct
simple paths with the same endpoints have different edge sets, hence distinct perturbations. All
shortest paths are now unique.

Every ball of radius \(2r\) contains all vertices, so both optima equal the minimum number of
vertices meeting the path of every point. Either terminal \(s_p,t_p\) can be replaced by its
neighbor on the path of \(p\), the only point path using that terminal. A set of rectangle
vertices hits all these paths exactly when it covers \(P'\). The graph has \(|\cR'|+2|P'|\)
vertices and polynomial bit complexity.
\end{proof}

The construction applies at a single scale \(r\). At other scales the optimum can be much larger.
Maximizing the number of shortest paths of length in \((r,2r]\) met by \(b\) hubs on these graphs
inherits the bound of Theorem~\ref{thm:maxcov}.

The directed graph \(G_1\) is acyclic and has at most one directed path between any two vertices.
Deleting nonterminal vertices to separate every pair \(s_p,t_p\) is exactly rectangle set cover.
For arc deletion, split each rectangle vertex into an entry and an exit joined by an arc. Every
other arc is incident to such a pair, and any terminal path using it traverses the corresponding
internal arc. Replacing a deleted arc by this internal arc therefore preserves feasibility.
Directed multicut on acyclic graphs with disjoint terminal pairs thus inherits the bound of
Theorem~\ref{thm:setcover}.

The same bound holds for length-bounded undirected multicut. Assign heights \(2a\) and \(2a+1\) to
the entry and exit of each rectangle of height \(a\), and heights \(0\) and \(2(D+2)\) to the
sources and sinks. Forget orientations and subdivide each edge into as many unit edges as the
height difference of its endpoints. A path from \(s_p\) to \(t_p\) has length at most \(2(D+2)\)
exactly when it is increasing in height, leaving just the subdivided path of \(p\).
Deleting any edge of a subdivided arc has the same effect on these paths as
deleting the arc. The preceding replacement by internal arcs therefore applies
without increasing the cut size.

\section{Packing and unique coverage}\label{app:packing}

For a point set \(P\) and a family \(\cR\) of rectangles, Chan and Grant~\cite[Theorem~1.5]{CG}
studied two packing problems. In \emph{PackRegions} we select as many rectangles as possible
subject to each point of \(P\) lying in at most one selected rectangle. Selected rectangles may
intersect outside \(P\). In \emph{PackPoints} we select as many points of \(P\) as possible
subject to each rectangle containing at most one selected point. In either case a feasible
selection is a \emph{packing}, and a factor \(g\ge1\) means that its size is at least the optimum
divided by \(g\).

Both problems are APX-hard~\cite{CG}. Ene, Har-Peled and Raichel~\cite{EHR} give a logarithmic
approximation for packing rectangles. For packing points see Chan~\cite{ChanDIS} and the recent
subpolynomial bound of Keller~\cite{Keller}. Bhore, Chan and Manurangsi~\cite{BCM} relate LP
rounding for these problems to improvements over greedy for maximum coverage.

\begin{theorem}[Packing]\label{thm:packing}
\begin{enumerate}
\item[(i)] For every constant \(g\ge1\) it is NP-hard to approximate PackRegions within the factor
\(g\), and likewise PackPoints.
\item[(ii)] For every fixed \(0<\eps<1\), a deterministic polynomial-time algorithm that
approximates PackRegions within the factor \((\log n)^{1-\eps}\) would imply \(\NP\subseteq\QP\).
\item[(iii)] There is an absolute constant \(c>0\) such that a deterministic polynomial-time
algorithm that approximates PackPoints within the factor \((\log n)^{c}\) would imply
\(\NP\subseteq\QP\).
\end{enumerate}
All statements hold for dyadic rectangles of equal area, where for PackRegions every point lies in
exactly two rectangles and for PackPoints every rectangle contains exactly two points of \(P\).
\end{theorem}

All three reductions start from independent set. Write \(\alpha(G)\) for the independence number
of a graph \(G\).

\subsection{Constant factors}\label{sec:packconst}

When each point lies in exactly two rectangles, a family of rectangles is a packing precisely when
its complement covers \(P\). Likewise, when each rectangle contains exactly two points, the
complement of a packing of points is a hitting set, and conversely.

For a graph \(G=(V,E)\) with at least one edge and maximum degree at most \(\Delta\), apply
Proposition~\ref{prop:transfer} with \(k=2\) and a rational \(\delta>0\). In either orientation
there are \(m|V|\) objects to choose from, so the packing optimum is \(m|V|-\opt\). Since
\(\tau(G)=|V|-\alpha(G)\), the proposition yields
\begin{equation}\label{eq:packtransfer}
   m\,\alpha(G)\ \le\ \text{largest size of a packing}\ \le\ m\,\bigl(\alpha(G)+\delta|V|\bigr).
\end{equation}

We use the following consequence of Trevisan's bounded-degree independent
set reduction~\cite[Section~6]{Trev}. We state the thresholds as fractions of
the vertices, since the additive loss in~\eqref{eq:packtransfer} is measured
on this scale.

\begin{lemma}[Trevisan]\label{lem:trevisan}
For every \(0<\sigma<1\) there are arbitrarily large integers \(\Delta\) for which there are
rationals \(0<\gamma_{\mathrm{no}}<\gamma_{\mathrm{yes}}\le1\) with
\(\gamma_{\mathrm{yes}}/\gamma_{\mathrm{no}}\ge(\Delta+1)^{1-\sigma}\) and a polynomial-time
algorithm that maps every \SAT{} formula to a graph \(G\) with at least one edge and maximum
degree at most \(\Delta\) such that \(\alpha(G)\ge\gamma_{\mathrm{yes}}|V(G)|\) if the formula is
satisfiable and \(\alpha(G)\le\gamma_{\mathrm{no}}|V(G)|\) otherwise.
\end{lemma}

\begin{proof}
For parameter \(j\) and \(a\) random bits, the graph in~\cite[Section~6]{Trev}
has \(2^{a+2j}\) vertices and maximum degree at most
\(\Delta=2^{j^2+2j}j^{O(1)}\). The independent set thresholds are
\(2^{a-1}\) and \(3\cdot2^{a-j^2}\). Thus we may take
\[
   \gamma_{\mathrm{yes}}=2^{-2j-1},
   \qquad \gamma_{\mathrm{no}}=3\cdot2^{-j^2-2j}.
\]
Their ratio \(2^{j^2}/6\) exceeds \((\Delta+1)^{1-\sigma}\) for all sufficiently
large \(j\). For fixed \(j\) the construction is polynomial. An edgeless output
can occur only in the yes case, where we may substitute a single edge.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:packing}\textup{(i)}]
Apply Lemma~\ref{lem:trevisan} with \(\sigma=1/2\) and \(\Delta\) large enough that
\((\Delta+1)^{1/2}>2g\). Taking \(\delta=\gamma_{\mathrm{no}}\) in~\eqref{eq:packtransfer} gives a
packing of size at least \(m\gamma_{\mathrm{yes}}|V|\) in the satisfiable case. Otherwise every
packing has size at most \(2m\gamma_{\mathrm{no}}|V|<m\gamma_{\mathrm{yes}}|V|/g\).
Proposition~\ref{prop:transfer} supplies the stated incidence restrictions.
\end{proof}

The proof is independent of the Unique Games result, since Proposition~\ref{prop:transfer} holds
without Lemma~\ref{lem:ugsource}.

\subsection{Packing rectangles}\label{sec:packregions}

For a growing gap we need graphs of growing degree. Applying Proposition~\ref{prop:transfer}
directly would be too expensive because an accuracy of \(\rho\) in the comparison lemma requires
correlation at most \(\rho\,4^{-\lceil1/\rho^2\rceil}\). For packing rectangles we can decode
directly with a loss of only \(\xi/2\) per vertex at correlation \(\xi\).

Let \(G=(V,E)\) be a graph, let \(\pos\colon V\to[d]\) be a proper coloring of \(G\), and let
\(0<\xi\le1/4\) be rational. Consider the rectangle instance of Definition~\ref{def:rectinstance}
for the \(2\)-uniform hypergraph \(G\), with this map \(\pos\) in item~1 and with a tagged
permutation family of correlation at most \(\xi\) in item~2. As in Section~\ref{sec:mcinstance},
every vertex has \(m=q^dr\) copies, every edge \(\{u,v\}\) has \((qr)^d\) points, and each of
these points lies in exactly two rectangles, a copy of \(u\) and a copy of \(v\)
(Lemma~\ref{lem:mcincidence}).

\begin{lemma}\label{lem:packregions}
In this instance the copies of the vertices of an independent set of \(G\) form a packing, and
every packing has at most \(m\,\bigl(\alpha(G)+\xi|V|/2\bigr)\) rectangles.
\end{lemma}
\begin{proof}
Each point lies in copies of the two endpoints of its edge and in no other rectangles. This proves
the first claim.

Given a packing \(F\), draw a path \((x,y)\) with independent pairs \((x_j,y_j)\) of distribution
\(\mu_{\blank}\). For each vertex \(v\) with \(\pos(v)=j\), fix the outer symbols \(z\) of the
view at block \(j\). Let \(A_v\) consist of the pairs of tag \(v\) that, together with \(z\),
specify a copy of \(v\) in \(F\). Write \(X_v,Y_v\) for the two coordinate projections of \(A_v\).
Include \(v\) in a random set \(S\) precisely when \((x_j,y_j)\in X_v\times Y_v\).

To see that \(S\) is independent, suppose it contains adjacent vertices \(u,v\) with
\(i=\pos(u)<j=\pos(v)\). Since \(y_i\in Y_u\) and \(x_j\in X_v\), choose \(x',y'\) with
\((x',y_i)\in A_u\) and \((x_j,y')\in A_v\). Replace \(x_i\) by \(x'\) and \(y_j\) by \(y'\)
(Figure~\ref{fig:packswap}). The resulting path has tags \(u,v\) at \(i,j\) and tag \(\blank\)
elsewhere, so it represents a point of the edge \(\{u,v\}\). Neither modified symbol is an outer
symbol of either view (Observation~\ref{obs:reading}). Thus the steps at \(i,j\) are exactly the
two copies in \(F\) specified by the chosen pairs. Their common point contradicts the packing
property.

For each \(v\) with \(\pos(v)=j\), the outer symbols \(z\) are uniform and independent of
\((x_j,y_j)\). Conditioning on them and applying Lemma~\ref{lem:mixing} twice gives
\[
   \Pr[v\in S\mid z]=\mu_{\blank}(X_v\times Y_v)\ \ge\ \nu(X_v\times Y_v)-\frac{\xi}4\ \ge\ \mu_v(X_v\times Y_v)-\frac{\xi}2\ \ge\ \mu_v(A_v)-\frac{\xi}2 .
\]
The average of \(\mu_v(A_v)\) over \(z\) is the fraction of the copies of \(v\) that belong to
\(F\). Summing over the vertices, \(\alpha(G)\ge\E|S|\ge|F|/m-\xi|V|/2\).
\end{proof}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=.9cm,y=.9cm,font=\small]
\foreach \k/\title/\xs/\ys in {0/{view at block \(i=2\)}/{2,3,4,5}/{1,2},
                               1/{view at block \(j=4\)}/{4,5}/{1,2,3,4}}{
 \begin{scope}[shift={({7.4*\k},0)}]
  \foreach \c in \xs {\fill[accent!22] (\c-1,1) rectangle (\c,2);}
  \foreach \c in \ys {\fill[accent!22] (\c-1,0) rectangle (\c,1);}
  \draw[black!55,step=1] (0,0) grid (5,2);
  \foreach \c in {1,3,4,5}{\node at (\c-.5,1.5) {\(x_\c\)};}
  \foreach \c in {1,2,3,5}{\node at (\c-.5,.5) {\(y_\c\)};}
  \node[warm] at (1.5,1.5) {\(\bm{x'}\)};
  \node[warm] at (3.5,.5) {\(\bm{y'}\)};
  \node at (2.5,2.45) {\title};
  \node[black!65] at (.5,-.35) {\(\blank\)};
  \node[black!65] at (1.5,-.35) {\(u\)};
  \node[black!65] at (2.5,-.35) {\(\blank\)};
  \node[black!65] at (3.5,-.35) {\(v\)};
  \node[black!65] at (4.5,-.35) {\(\blank\)};
 \end{scope}}
\node[black!65,anchor=east] at (-.15,-.35) {tag:};
\end{tikzpicture}
\caption{The modified path for \(d=5\), \(i=2\) and \(j=4\). The two views are shaded. The first
reads \(x'\) only in its own pair and misses \(y'\). The second reads \(y'\) only in its pair and
misses \(x'\). Thus both retain their original outer symbols.}\label{fig:packswap}
\end{figure}

To amplify the gap, let \(G^j\) be the graph on \(j\)-tuples of vertices of \(G\), with two tuples
adjacent if their entries are adjacent in some coordinate. Then \(\alpha(G^j)=\alpha(G)^j\).
Indeed, a product of independent sets is independent, and every independent set of \(G^j\) lies in
the product of its coordinate projections, each independent in \(G\). If \(G\) has maximum degree
at most \(\Delta\), coloring each coordinate separately gives a proper coloring of \(G^j\) with
\((\Delta+1)^j\) colors.

\begin{proof}[Proof of Theorem~\ref{thm:packing}\textup{(ii)}]
Let \(0<\eps<1\), and let \(\Delta\), \(\gamma_{\mathrm{yes}}\) and \(\gamma_{\mathrm{no}}\) be as
in Lemma~\ref{lem:trevisan} for \(\sigma=\eps/4\). We may assume \(\gamma_{\mathrm{no}}\le1/2\).
We can restrict to rational \(\eps\), since a smaller positive rational gives
a stronger hardness bound. For a formula of sufficiently large bit length \(N\),
take \(G=(V,E)\) to be the disjoint union of \(N\) copies of the graph in the
lemma. This preserves the two independence ratios and ensures \(|V|\ge N\).
Set
\[
   j=\bigl\lceil(5/\eps)\log_{\Delta+1}\lceil\log N\rceil\bigr\rceil,\qquad d=(\Delta+1)^{j},\qquad\xi=\gamma_{\mathrm{no}}^{\,j}.
\]
The reduction outputs the instance of Lemma~\ref{lem:packregions} for the graph \(G^{j}\), its
coloring with \(d\) colors and this \(\xi\). By that lemma, the largest packing has at least
\(m(\gamma_{\mathrm{yes}}|V|)^{j}\) rectangles if the formula is satisfiable and at most
\(\frac32m(\gamma_{\mathrm{no}}|V|)^{j}\) otherwise. The two bounds differ by a factor of at least
\[
   \tfrac23\,(\Delta+1)^{(1-\sigma)j}=\tfrac23\,d^{\,1-\eps/4}.
\]

It remains to compare this with the size of the instance. By Lemma~\ref{lem:tagged} we have
\(r\le(4/\xi)^{161}\) and \(q\le8(|V|^{j}+1)r^2+8\), hence \(\log r=O(j)\) and \(\log q=O(j\log
N)\). There are \(|V|^{j}q^dr\) rectangles and at most \(|V|^{2j}(qr)^d\) points, with coordinates
of \(O(d\log q)\) bits. So the bit length \(n\) of the instance satisfies \(\log n=O(d\,j\log
N)\), where the constant depends on \(\eps\), and the instance is computed in time polynomial in
\(n\). For large \(N\) this gives \(\log n\le d\,(\log N)^{3/2}\), and \(\log N\le d^{\,\eps/5}\)
by the choice of \(j\). Therefore
\[
   \log n\ \le\ d^{\,1+3\eps/10}\qquad\text{and}\qquad(\log n)^{1-\eps}\ \le\ d^{\,1-7\eps/10}\ <\ \tfrac23\,d^{\,1-\eps/4}.
\]
An algorithm as in (ii) would thus decide the satisfiability of formulas of length \(N\) in time
\(n^{O(1)}=2^{(\log N)^{O(1/\eps)}}\).
\end{proof}

The dyadic prefixes have \(O(d\log q)=O(\log n)\) bits. Thus the representations of
Appendix~\ref{app:realizations} have polynomial size. Starting with \(\eps/2\) in place of
\(\eps\) absorbs this change in size. Theorem~\ref{thm:packing}(ii) therefore extends to packing
ranges via the direct representations and to packing points via the transposed ones for every
family of Theorem~\ref{thm:families}, including the unit balls and halfspaces considered
in~\cite{CG}. The direct representation by cubes in \(\R^3\) also gives the bound for packing
cubes.

\subsection{Packing points}\label{sec:packpoints}

For packing points we apply the maximum hitting construction of Section~\ref{sec:maxhit} to the
complement of a packing. We will choose its parameters so that the search for a table can use the
shorter satisfiability circuits of Section~\ref{sec:hsproof}.

Let \(H=(V,E)\) have at least one edge and maximum degree at most \(\Delta\). For an integer
\(\nrep\ge1\) and a rational \(0<\rho<1\), use Section~\ref{sec:mhinstance} with \(k=2\),
\(d_0=2\Delta-1\) and \(\nrole=\Delta+1\). Greedy coloring gives \(\pos_0\) and \(\role\), since
each edge intersects at most \(2\Delta-2\) others and each vertex has at most \(\Delta\)
neighbors. Let \((P,\cR)\) be the resulting instance for a \(\rho\)-balanced table
(Definition~\ref{def:balanced}), with \(m\) copies per vertex. Each rectangle contains one copy of
each endpoint of its edge. The proofs of Lemmas~\ref{lem:mhcount}, \ref{lem:mhaverage}
and~\ref{lem:mhsize} are independent of the degree bound and apply unchanged.

\begin{lemma}\label{lem:packpoints}
In this instance the copies of the vertices of an independent set of \(H\) form a packing, and
every packing has at most
\[
   m\,\bigl(\alpha(H)+\rho\,|V|+(2\eta+5e^2\rho)\,|E|\bigr)
\]
points, where \(\eta=2\sqrt{5/\nrep+4\rho}+5\rho\) as in Section~\ref{sec:mhexterior}.
\end{lemma}
\begin{proof}
The incidence rule gives the first claim. For any packing \(F\), its complement \(F'=P\setminus
F\) meets every rectangle. Decode \(F'\) into \(S\) as in Definition~\ref{def:mhdecoded}.
Lemma~\ref{lem:mhsize} gives
\[
   \E|S|\ \le\ |F'|/m+\rho|V|=|V|-|F|/m+\rho|V| .
\]
Fix an edge \(e\in E\). As in the proof of Lemma~\ref{lem:mhcoverage}, the probability that \(S\)
contains no end of \(e\) is at most \(M_e+2\eta\), where \(M_e\) is the mean of \(\prod_{v\in
e}(1-\sigma_v(z,j,w))\) over the repetitions \(i\), the views \(z\) of \((e,i)\), the positions
\(j\) of its block and the windows \(w\), and the fractions \(\sigma_v\) refer to \(F'\). By
Lemma~\ref{lem:mhcount}, for every view \(z\) the fraction of the fine steps with this view that
are rectangles containing no point of \(F'\) is at least \(p_0\,\E_{j,w}\prod_{v\in
e}(1-\sigma_v(z,j,w))-5\rho\). There are no such rectangles, so \(M_e\le5\rho/p_0\le5e^2\rho\).

Remove from \(V\setminus S\) one end of every edge that has no end in \(S\). The remaining set is
independent. Taking expectations, we obtain
\[
   \alpha(H)\ \ge\ |V|-\E|S|-(2\eta+5e^2\rho)\,|E|\ \ge\ |F|/m-\rho|V|-(2\eta+5e^2\rho)\,|E| .\qedhere
\]
\end{proof}

Let \(\varphi\) have bit length \(N\) and let \(h\) be a power of two. Take
\(N\) disjoint copies of the game from Lemma~\ref{lem:hssource}, with the same
alphabet \(L\) and with constraints indexed separately. The value and the
degree bound are unchanged. Write \(n_{\mathrm{con}}\) for the total number of
constraints. We take \(|L|\ge2\), duplicating labels if necessary. Each vertex \((e,\ell)\) of the \emph{conflict graph} \(H\) specifies a constraint
\(e=(u,v)\) and a label \(\ell\in L\), assigning \(\ell\) to \(u\) and \(\pi_e(\ell)\) to \(v\).
Two vertices are adjacent if their assignments disagree on a variable. In particular the vertices
of a single constraint form a clique. Every independent set extends to a labeling satisfying the
corresponding constraints. Conversely, a labeling yields an independent set with one vertex per
satisfied constraint. Thus (P4) gives
\[
   \alpha(H)=n_{\mathrm{con}}\ \text{ if }\varphi\text{ is satisfiable},\qquad\alpha(H)\le h^{-3}\,n_{\mathrm{con}}\ \text{ otherwise}.
\]
By (P3) every variable lies in at most \(h^{c_6}\) constraints, so a constraint shares a variable
with fewer than \(2h^{c_6}\) constraints, and \(H\) has maximum degree less than
\(\Delta=2h^{2c_6}\). It has \(|V|=n_{\mathrm{con}}|L|\) vertices and at most \(\Delta|V|/2\)
edges.

Choose the parameters so that the additive loss in Lemma~\ref{lem:packpoints} is small relative to
the upper bound in the unsatisfiable case. Set
\[
   \zeta=\frac1{1000\,|L|\,h^3\,(\Delta+1)},\qquad\rho=\zeta^2,\qquad\nrep=\zeta^{-2},\qquad s=\lceil100/\rho^2\rceil ,
\]
and let \((P,\cR)\) be the instance of Lemma~\ref{lem:packpoints} for the conflict graph \(H\),
these parameters and a \(\rho\)-balanced table with \(s\) fine positions per block. Then
\(\eta=6\zeta+5\zeta^2\le7\zeta\), and the error term of Lemma~\ref{lem:packpoints} is at most
\[
   \bigl(\zeta^2+(14\zeta+37\zeta^2)\,\Delta/2\bigr)\,|V|\ \le\ 9\,\zeta\,(\Delta+1)\,|V|\ <\ \frac{n_{\mathrm{con}}}{100\,h^3}.
\]
Consequently the largest packing has at least \(m\,n_{\mathrm{con}}\) points if \(\varphi\) is
satisfiable and at most \(1.01\,m\,n_{\mathrm{con}}\,h^{-3}\) points otherwise.

\begin{lemma}\label{lem:packtable}
There is an absolute integer \(c_{10}\ge1\) such that the following holds for every sufficiently
large power of two \(h\) and the parameters above.
\begin{enumerate}
\item[(i)] A table of independent uniformly random entries is \(\rho\)-balanced with probability
at least \(1/2\). A table is described by at most \(2^{h^{c_{10}}}\) bits, and a table that is not
\(\rho\)-balanced has a certificate of this fact that can be verified in time polynomial in the
length of the table.
\item[(ii)] Given a \(\rho\)-balanced table and a formula of length \(N\), the instance
\((P,\cR)\) has bit length \(n\) with \(\log n\le h^{c_{10}}\log N\) and can be computed in time
polynomial in \(n\).
\end{enumerate}
\end{lemma}
\begin{proof}
We use the upper bound \(\Delta=2h^{2c_6}\) throughout, even if the graph has
smaller degree. Hence the table parameters depend only on \(h\), independently
of the formula. The numbers \(d=(2\Delta-1)\nrep\), \(\nrole\), \(s\) and \(\log n_0\) are bounded by fixed powers
of \(h\), and \(r\) is an absolute constant. Hence \(\log|B|=\log n_0+(d-1)\log r\) and
\(\log\nwin=ds\log|B|\) are bounded by fixed powers of \(h\), and so is the logarithm of the
number of bits of the table, which consists of \(\nrole\,r^d\) lists of \(n_0\nwin\) entries.

In the proof of Lemma~\ref{lem:balanced}, property (T1) fails for a random table with probability
at most \(2\nrole r^ds^d\exp(-\nwin)\), and the concentration property fails with probability at
most
\[
   2\,d\,r\binom{\nrole}{2}\exp\Bigl(|B|\,\nwin\bigl(2\ln2-\rho^2s/4\bigr)\Bigr)\ \le\ 2\,d\,r\,\nrole^2\exp\bigl(-20\,|B|\,\nwin\bigr),
\]
since \(k=2\) and \(\rho^2s\ge100\). Both bounds tend to zero as \(h\to\infty\), because
\(\nwin\ge2^{ds}\), and the two properties imply (T3). A violation of (T1) is certified by a list,
positions and sets of windows, and it is verified by counting the entries of the list and the
\(\nwin^2\) pairs of fine words for which the event occurs. A violation of (T3) is certified by a
block, an index, two roles and a set of marked entries, and it is verified by counting slots. This
proves (i).

For (ii), the game has \(N^{O(\log h)}\) constraints, so \(H\) has \(N^{O(\log h)}\) vertices and
edges, and \(\log q=O(\log N\log h)\) by Lemma~\ref{lem:tagged}. Hence \(\log m=d\log q+d\log
r+\log n_0+\log\nwin\) is at most a fixed power of \(h\) times \(\log N\). There are \(|V|m\)
points. To find the rectangles we test~\eqref{eq:unirule} for each edge, view
and slot. There are \(\nrep q^drs\nwin|B|\) such tests per original edge,
polynomial in \(m\). Each constraint gives a clique of size \(|L|\ge2\), so
\(|E|\ge N\). Disjointness of the permutation graphs implies
\(q\ge |E|\nrep\), whence \(n\ge m\ge q^d\ge N^d\). Since \(d\ge\log h\),
the \(N^{O(\log h)}\) time for constructing the game is polynomial in \(n\)
as well.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:packing}\textup{(iii)}]
Let \(c=1/(11c_{10})\), and suppose that a deterministic polynomial-time algorithm \(\mathcal A\)
approximates PackPoints within the factor \((\log n)^{c}\). For a formula of length \(N\) let
\(h=h(N)\) be the largest power of two with \(h^{c_{10}}\le(\log N)^{1/20}\). By
Lemma~\ref{lem:packtable}, a table has at most \(2^{(\log N)^{1/20}}\) bits and \(\log n\le(\log
N)^{21/20}\). For large \(N\) we have \(h\ge\frac12(\log N)^{1/(20c_{10})}\) and therefore
\[
   (\log n)^{c}\ \le\ (\log N)^{21/(220c_{10})}\ <\ \tfrac14(\log N)^{22/(220c_{10})}\ \le\ h^2 .
\]
Given a \(\rho\)-balanced table, construct the instance, run \(\mathcal A\), and accept if its
packing has more than \(1.01\,m\,n_{\mathrm{con}}h^{-3}\) points. For satisfiable formulas the
algorithm returns at least \(m\,n_{\mathrm{con}}/h^2\) points. For unsatisfiable formulas no
packing exceeds the threshold. This takes time \(2^{O((\log N)^{21/20})}\), with a constant
depending on \(\mathcal A\).

Find the table by the induction of Section~\ref{sec:hsproof}, using circuits \(\mathcal C_N\) of
size at most \(F(N)=2^{c_{\mathcal A}(\log(N+4))^2}\) for a suitable constant \(c_{\mathcal A}\).
Lemma~\ref{lem:packtable}(i) guarantees existence and gives certificates of failure. Thus failure
of \(\rho\)-balance is expressed by a formula of length \(N_1\le2^{(\log N)^{1/10}}\). In the
notation of Section~\ref{sec:hsproof}, testing a given table and testing the existence of one with
a prescribed prefix require circuits for lengths \(N_2,N_3\), respectively, where \(\log
N_2=O((\log N)^{1/10})\) and \(\log N_3=O(\log F(N_2))=O((\log N)^{1/5})\). Both lengths are
smaller than \(N\) for large \(N\). As in Section~\ref{sec:hsproof}, find the
tables for a finite initial range by exhaustive search and pad the shorter queries
to at least the first length in this range. The table used in \(\mathcal C_N\)
is hardwired, so the search circuits do not contribute to its size.
Constructing all circuits through length \(N\) and evaluating
the last one decides satisfiability in quasi-polynomial time \(N\cdot F(N)^{O(1)}\).
\end{proof}

\subsection{Unique coverage}\label{sec:unique}

In the terminology of Appendix~\ref{app:ordering}, a set of choices serves a demand
\emph{uniquely} if exactly one choice serves it. The objective in \emph{unique coverage} is to
maximize the number of uniquely served demands with no budget constraint. Theorem~\ref{thm:maxcov}
does not apply because a second choice serving a demand removes its contribution.

For a hypergraph \(H=(V,E)\) and a set \(S\subseteq V\) let \(\uni_H(S)\) be the fraction of the
edges \(e\) with \(|e\cap S|=1\), and let \(\uni(H)\) be the maximum of \(\uni_H(S)\) over all
\(S\). For an instance \((P,\cR)\) of set cover or of hitting set, \(\uni(P,\cR)\) denotes this
number for the incidence hypergraph of the instance. Distinct demands with the same
set of incident choices contribute separate edges. For numbers \(f_1,\dots,f_t\in[0,1]\) let
\[
   \one(f_1,\dots,f_t)=\sum_{i=1}^tf_i\prod_{i'\ne i}(1-f_{i'})
\]
be the probability that exactly one of \(t\) independent events with the probabilities \(f_i\)
occurs. If a random set \(S\) contains every vertex \(v\) independently with probability \(f_v\),
then \(\E\,\uni_H(S)\) is the mean of \(\one((f_v)_{v\in e})\) over the edges. Coupling the events
shows that
\begin{equation}\label{eq:onelip}
   \bigl|\one(f_1,\dots,f_t)-\one(f'_1,\dots,f'_t)\bigr|\ \le\ \sum_{i=1}^t|f_i-f'_i| .
\end{equation}

Consider hypergraphs with nonempty edges of size at most \(k\), where \(k\ge2\). For an edge of
size in \((2^{i-1},2^i]\), selecting vertices independently with probability \(2^{-i}\) serves it
uniquely with probability at least \(1/(2e)\). Trying all \(i=0,\dots,\lceil\log k\rceil\) and
applying conditional expectations gives \(\uni_H(S)\ge1/(2e(\lceil\log k\rceil+1))\).

Guruswami and Lee~\cite[Theorem~1.1 and Section~3.1 of the full version]{GL}
proved optimality up to constants. For some absolute \(c_{\mathrm{GL}}>0\)
and every sufficiently large fixed \(k\), it is NP-hard to distinguish
\(\uni(H)\ge\tau\) from \(\uni(H)\le(c_{\mathrm{GL}}/\log k)\tau\),
where we can take \(\tau=1/2\). To pass from the distribution on edges
in their proof to our multiset convention, enumerate the outcomes of the
sampling procedure with multiplicity. The first choice is a uniform variable
of the projection game. For fixed \(k\), the remaining choices are uniform
over sets of bounded size, the same for every first choice. Thus the
multiset has polynomial size and exactly reproduces the edge probabilities.

\begin{corollary}[Unique coverage]\label{cor:unique}
There is an absolute constant \(c>0\) such that for every sufficiently large fixed integer \(k\)
it is NP-hard to find, in an instance of unique coverage, a set of choices that serves uniquely at
least \(c/\log k\) times the optimal number of demands. This holds when the choices are rectangles
and every point lies in at most \(k\) rectangles, and when the choices are points and every
rectangle contains at most \(k\) points, in both cases for dyadic rectangles of equal area.
\end{corollary}

We give a degree reduction that applies to any source hypergraph, so we
need no regularity assumption on the source. We then transfer the value
\(\uni\) to rectangles in each of the two orientations.

\begin{lemma}[Bounded degree]\label{lem:unidegree}
Let \(k\ge2\) be an integer and \(0<\xi\le1/4\) rational. There are an integer \(\Delta\) and a
polynomial-time algorithm that maps every hypergraph \(H\) with edges of at most \(k\) vertices to
a hypergraph \(H'\) with edges of at most \(k\) vertices and maximum degree at most \(\Delta\)
such that \(\uni(H)\le\uni(H')\le\uni(H)+k\xi\).
\end{lemma}
\begin{proof}
We distribute the edges incident to each vertex among its clones by an expander. Use the
permutations \(\sigma_1,\dots,\sigma_{r_0}\) on \(\Z_{2^j}\times\Z_{2^j}\) from Stage~1 of
Lemma~\ref{lem:tagged}, available for every \(j\ge1\) with \(r_0\) depending only on \(\xi\).
Write \(W\psi(x)=\E_i\,\psi(\sigma_i(x))\). Applying~\eqref{eq:basewalk} to \(W\psi\) and \(\psi\)
gives \(\|W\psi\|\le(\xi/2)\|\psi\|\) for mean-zero \(\psi\).

Omit isolated vertices. For each remaining \(v\), take the smallest power of four
\(n_v\ge\max\{4,\deg(v)\}\), so \(n_v\le4\deg(v)\). Create \emph{clones} \((v,x)\) indexed by
\(x\in Q_v=\Z_{\sqrt{n_v}}\times\Z_{\sqrt{n_v}}\) and assign distinct indices \(x_{v,e}\) to the
edges \(e\ni v\). For every \(e=\{v_1,\dots,v_t\}\) and tuple \((i_1,\dots,i_k)\in[r_0]^k\),
include in \(H'\) the edge of clones \((v_l,\sigma_{i_l}(x_{v_l,e}))\), \(l\in[t]\). Thus each
edge contributes \(r_0^k\) edges of the same size, counting multiplicities. For fixed \(i\) at
most one \(e\ni v\) has \(\sigma_i(x_{v,e})=x\). Summing the \(r_0^{k-1}\) possible tuples per
index over \(i\) bounds the degree of \((v,x)\) by \(\Delta=r_0^k\).

Selecting all clones of a vertex set preserves its fraction of uniquely served edges, so
\(\uni(H')\ge\uni(H)\). Conversely, for a set \(S'\) of clones, put \(\psi_v(x)=\ind[(v,x)\in
S']\) and let \(f_v\) be its mean. Write \(f_{v,e}=(W\psi_v)(x_{v,e})\) for the fraction of
indices sending \(x_{v,e}\) to a selected clone. Independence of the tuple coordinates implies
that a fraction \(\one((f_{v,e})_{v\in e})\) of the edges arising from \(e\) are uniquely served.
By Cauchy--Schwarz,
\[
   \sum_{e\ni v}|f_{v,e}-f_v|\ \le\ n_v\,\bigl\|W(\psi_v-f_v)\bigr\|\ \le\ n_v\cdot\frac\xi2\cdot\frac12\ \le\ \xi\deg(v).
\]
Let \(S\) contain every vertex \(v\) of \(H\) independently with probability \(f_v\). By~\eqref{eq:onelip},
\[
   \uni_{H'}(S')-\E\,\uni_H(S)\ \le\ \frac1{|E|}\sum_{e}\sum_{v\in e}|f_{v,e}-f_v|\ \le\ \frac{\xi}{|E|}\sum_v\deg(v)\ \le\ k\,\xi ,
\]
where \(E\) is the multiset of edges of \(H\). Hence \(\uni(H')\le\uni(H)+k\xi\).
\end{proof}

\begin{lemma}[Selecting rectangles]\label{lem:unirect}
Let \(H\) be a hypergraph with edges of at most \(k\) vertices and maximum degree at most
\(\Delta\), let \(0<\rho<1\) be rational and \(d=1+(k-1)\Delta\), and let \((P,\cR)\) be the
rectangle instance of \(H\) with accuracy \(\rho\) (Definition~\ref{def:rectinstance}). Then
\(\uni(H)\le\uni(P,\cR)\le\uni(H)+4kd\rho\).
\end{lemma}
\begin{proof}
By Lemma~\ref{lem:mcincidence}, a point of an edge \(e\) lies in one copy of each vertex of \(e\)
and in no other rectangle. Hence the copies of the vertices of a set \(S\) serve a point of \(e\)
uniquely exactly when \(|e\cap S|=1\), which gives the first inequality.

Let \(F\subseteq\cR\), and let \(S_F\) be its decoded set (Definition~\ref{def:decoded}). Fix an
edge \(e\). With the functions \(f_{v,z}\) and \(g_{v,z}\) of Section~\ref{sec:mcdecode}, a path
of \(e\) has its point in exactly one rectangle of \(F\) if and only if \(\one((f_v)_{v\in
e})=1\), where \(f_v\in\{0,1\}\) is the value of \(f_{v,z}\) at the view of the path at block
\(\pos(v)\). Given a uniformly random path, \(S_F\) contains exactly one vertex of \(e\) with
probability \(\one((g_v)_{v\in e})\), where \(g_v\) is the corresponding value of \(g_{v,z}\). For
every \(v\in e\) we have
\[
   f_v\prod_{w\in e\setminus\{v\}}(1-f_w)=\prod_{w\in e\setminus\{v\}}(1-f_w)-\prod_{w\in e}(1-f_w),
\]
and similarly for the \(g_w\). As in Lemma~\ref{lem:mccoverage}, apply Lemma~\ref{lem:replacement}
to each product on the right. Its expectation over paths of \(e\) differs by at most \(2d\rho\)
from that of the corresponding product of the \(g_w\) over uniform paths. Summing over \(v\in e\)
gives error at most \(4kd\rho\). Since all edges contribute equally many points, the fraction
served uniquely by \(F\) is at most \(\E\,\uni_H(S_F)+4kd\rho\).
\end{proof}

\begin{lemma}[Selecting points]\label{lem:unipoints}
Let \(k\ge2\) and \(\Delta\ge1\) be integers and \(\delta>0\) rational. There is a polynomial-time
algorithm that maps every hypergraph \(H\) with edges of at most \(k\) vertices and maximum degree
at most \(\Delta\) to an instance \((P,\cR)\) of discrete rectangle hitting set, with dyadic
rectangles of equal area each of which contains at most \(k\) points, such that
\(|\uni(P,\cR)-\uni(H)|\le\delta\).
\end{lemma}
\begin{proof}
We adapt Section~\ref{sec:maxhit} to count rectangles containing exactly one selected point. Since
edge sizes may vary, we must also compensate for differing numbers of rectangles per edge.

Apply Section~\ref{sec:mhinstance} to \(H\) with \(d_0=1+k(\Delta-1)\), \(\nrole=1+(k-1)\Delta\),
and parameters \(\nrep,\rho\) to be chosen below. The incidence rule of
Sections~\ref{sec:uniinstance} and~\ref{sec:mhinstance} applies to edges of any size. A fine step
in the block of \((e,i)\) is a rectangle if it contains exactly one copy of each vertex of \(e\),
in which case it contains \(|e|\) points.

We use a table with property (T1) and the following variant of (T3). Let \(i\), \(t^*\), the
marked entries and the fractions \(\sigma_u(j,w)\) be as in (T3), but let \(U\) be any nonempty
set of at most \(k\) roles. Call a slot of block \(i\) exact if for every \(u\in U\) exactly one
entry of \(T_{u,i,t^*}\) fits it. Then the fraction of the slots of block \(i\) that are exact
differs from \(p_1(|B|)^{|U|}\) by at most \((2k+1)\rho\), and the fraction of the slots that are
exact and fitted by exactly one marked entry differs by at most \((2k+1)\rho\) from
\[
   p_1(|B|)^{|U|}\cdot\E_{j,w}\bigl[\one\bigl((\sigma_u(j,w))_{u\in U}\bigr)\bigr].
\]
For large \(s\) such a table exists, by the proof of Lemma~\ref{lem:balanced}. We spell out the
change to the conditional expectation. Given the windows before a position \(j\), a slot \((j,w,\beta)\)
is exact and fitted by exactly one marked entry with probability \(\prod_{u\in
U}p_1(n_u(j,w))\cdot\one((\sigma_u(j,w))_{u\in U})\), because, conditional on exactness, the fitting entries in
the different lists are independent and each is uniform among entries with
window \(w\). If one of these sets of entries is empty then both the
probability and the formula are zero. The union bound now extends over the sets \(U\) of at most \(k\) roles. We fix such a table
by exhaustive search.

To adjust the multiplicities, let \(\delta_0=(2k+1)\rho\) and \(p_{0,t}=p_1(|B|)^t\ge e^{-t}\).
Let \(F\subseteq P\), and let \(z\) be a view of an edge \((e,i)\) with \(t=|e|\). As in
Lemma~\ref{lem:mhcount}, among the \(s\,|B|\,\nwin\) fine steps with this view, the fraction that
are rectangles differs from \(p_{0,t}\) by at most \(\delta_0\), and the fraction that are
rectangles containing exactly one point of \(F\) differs by at most \(\delta_0\) from
\(p_{0,t}\,\E_{j,w}[\one((\sigma_v(z,j,w))_{v\in e})]\). The factor \(p_{0,t}\) depends on the
size of the edge. To remove it, we replace every rectangle of an edge with \(t\) vertices by
\[
   (|B|-1)^{(k-t)(|B|-1)}\,|B|^{\,t(|B|-1)}
\]
rectangles that contain the same points, as described in Section~\ref{sec:ordering}. This number
is \(n_1/p_{0,t}\) for the integer \(n_1=(|B|-1)^{k(|B|-1)}\). Let \((P,\cR)\) be the resulting
instance.

We count rectangles in units of \(n_1\,s\,|B|\,\nwin\), and put
\(\delta_1=\delta_0e^k\ge\delta_0/p_{0,t}\). Assume \(\delta_1\le1/2\). Every view of every edge
then has between \(1-\delta_1\) and \(1+\delta_1\) units of rectangles, and the rectangles with
this view that contain exactly one point of \(F\) amount to
\(\E_{j,w}[\one((\sigma_v(z,j,w))_{v\in e})]\) units, up to an error of \(\delta_1\). All edges
\((e,i)\) have the same number of views. Let \(M\) be the mean of \(\one((\sigma_v(z,j,w))_{v\in
e})\) over all edges \((e,i)\), views, positions and windows. Then the fraction of the rectangles
of \(\cR\) that contain exactly one point of \(F\) is at most
\[
   \frac{M+\delta_1}{1-\delta_1}\ \le\ M+4\delta_1 .
\]
Let \(S_F\) be the decoded set of \(F\) (Definition~\ref{def:mhdecoded}). As in the proof of
Lemma~\ref{lem:mhcoverage}, but with~\eqref{eq:onelip} in place of the inequality for products,
Lemma~\ref{lem:mhaverage} gives \(M\le\E\,\uni_H(S_F)+k\eta\). Hence
\(\uni(P,\cR)\le\uni(H)+k\eta+4\delta_1\).

Conversely, let \(S\) be a set of vertices and \(F\) the set of all copies of its vertices. A
rectangle of an edge \(e\) contains exactly one point of \(F\) if and only if \(|e\cap S|=1\), and
every edge has between \(1-\delta_1\) and \(1+\delta_1\) units of rectangles per view. So the
fraction of the rectangles that contain exactly one point of \(F\) is at least
\(\uni_H(S)(1-\delta_1)/(1+\delta_1)\ge\uni_H(S)-2\delta_1\).

Finally we choose \(\nrep\) and \(\rho\) such that \(k\eta+4(2k+1)e^k\rho\le\min\{\delta,1\}\).
Then \(\delta_1\le1/2\). All parameters other than \(q\) are then constants, and the instance is
computed in polynomial time as in Section~\ref{sec:maxhit}.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:unique}]
Fix sufficiently large \(k\) and apply the hardness result of~\cite{GL}. Choose a rational
\(\delta\) with \(0<\delta\le1/(8e\log k)\). Since every eligible hypergraph has
\(\uni(H)\ge1/(2e(\lceil\log k\rceil+1))\ge\delta\), we may assume \((c_{\mathrm{GL}}/\log
k)\tau\ge\delta\). Apply Lemma~\ref{lem:unidegree} with \(k\xi\le\delta/6\), followed by
Lemma~\ref{lem:unirect} with \(4kd\rho\le\delta/6\) or Lemma~\ref{lem:unipoints} with error
\(\delta/6\).

If \(\uni(H)\ge\tau\), the resulting instance has \(\uni(P,\cR)\ge\tau-\delta/6\). If
\(\uni(H)\le(c_{\mathrm{GL}}/\log k)\tau\), then \(\uni(P,\cR)\le(c_{\mathrm{GL}}/\log
k)\tau+\delta/3\le\frac43(c_{\mathrm{GL}}/\log k)\tau\). Since \(\tau\ge\delta\), a guarantee of
\(2c_{\mathrm{GL}}/\log k\) times optimum distinguishes the cases. The first construction places
each point in at most \(k\) rectangles, and the second puts at most \(k\) points in each
rectangle.
\end{proof}

\section{Growing gaps for hitting set under \texorpdfstring{\(\PP\ne\NP\)}{P not equal to NP}}\label{app:pnp}

Even the \(k-1-\eps\) bound of Remark~\ref{rem:multilayer} rules out every constant
approximation factor if \(\PP\ne\NP\). Can we specify a single unbounded function of the
input length for which approximation remains hard? We give two such functions. The first uses
the complexity of \SAT{} on short inputs. The second also prescribes how many points each
rectangle must contain. Neither argument gives an explicit asymptotic growth rate.

\subsection{A bound in terms of the complexity of satisfiability}\label{sec:pnpprofile}

Fix a standard binary encoding of deterministic Turing machines, allowing a binary data
string as part of a program. Use a universal interpreter with polynomial simulation overhead.
For \(t\ge0\), let \(\cx(t)\) be the least positive integer \(i\) for which some program of
at most \(i\) bits correctly decides \SAT{} within \((N+2)^i\) steps on every formula of length
\(N\le t\). The function is nondecreasing, and exhaustive search gives \(\cx(t)=O(t+1)\).
It is bounded if and only if \(\PP=\NP\). Indeed, a uniform bound \(i\) leaves only finitely
many eligible programs. One must work for arbitrarily large \(t\) and hence for all formulas.

\begin{proposition}\label{prop:pnpprofile}
There are absolute constants \(c_{11}\ge1\) and \(c_{12}>0\) with the following property. If
\(\PP\ne\NP\), then no deterministic polynomial-time algorithm approximates discrete rectangle
hitting set within the factor
\[
   c_{12}\,\min\Bigl\{\log\log n,\ \cx\bigl(\lfloor\sqrt{\log n}\rfloor\bigr)^{1/(2c_{11})}\Bigr\}
\]
on all instances of sufficiently large bit length \(n\) with dyadic rectangles of equal area.
\end{proposition}

If \(\PP\ne\NP\), the factor is nondecreasing and unbounded. Its dependence on satisfiability
is computable at little cost. For \(t=\lfloor\sqrt{\log n}\rfloor\), enumerate programs of
length \(O(t+1)\), simulate them on all inputs of length at most \(t\) with the prescribed
time limits, and check their answers by exhaustive search. This computes \(\cx(t)\) in
time \(2^{O((t+1)\log(t+2))}=n^{o(1)}\).

\begin{proof}
Take \(c_{11}=c_9\) from Lemma~\ref{lem:hssizes} and \(c_{12}=c\) from Theorem~\ref{thm:hitting}.
We cap the parameter \(h(N)\) of Section~\ref{sec:hsproof} to control the running time of the
reduction.

For a power of two \(H\), put \(h_H(N)=\min\{H,h(N)\}\). Given a formula of sufficiently
large length \(N\) and a forcing table for \(h=h_H(N)\), use \(N\) disjoint copies of the
game as in Section~\ref{sec:hsproof}. By Lemma~\ref{lem:hssizes}(ii) the construction takes
time at most \(N^{2h^{c_9}}\), since \(2^{c_9h}\le\log N\). Its output length \(n\) satisfies
\[
    N\le n\le N^{2h^{c_9}},\qquad
    \log\log n\le2\log\log N,\qquad
    \lfloor\sqrt{\log n}\rfloor\le N
\]
for all \(N\) above an absolute constant.

Suppose a deterministic algorithm \(\mathcal A\) running in time \(n^{c_{\mathcal A}}\) achieves
the stated factor for all sufficiently large \(n\). Fix a large integer \(t\) and take \(H\) to be
the smallest power of two at least \(\cx(t)^{1/(2c_9)}\). For \(N_*\le N\le t\), with
\(N_*\) a sufficiently large constant independent of \(t\), monotonicity gives
\(\cx(\lfloor\sqrt{\log n}\rfloor)\le\cx(t)\). Since \(h(N)>\log\log N/(40c_9)\), the
approximation factor is at most
\[
   c\,\min\{2\log\log N,\,H\}\ \le\ c\,\min\{80c_9\,h(N),\,H\}\ \le\ 80\,c_9\,c\;h_H(N)=10^{-12}\,h_H(N).
\]
Under \(\PP\ne\NP\), \(H\) tends to infinity with \(t\). For sufficiently large \(N_*\) and \(t\),
Lemmas~\ref{lem:forcing} and~\ref{lem:hssound} therefore apply to \(h_H(N)\). Given a forcing
table, we decide satisfiability as in Section~\ref{sec:hsproof} by comparing the size of the
hitting set returned by \(\mathcal A\) with \(10^{-12}|P|\). This takes time at most
\((N+4)^{c'_{\mathcal A}h_H(N)^{c_9}}\) for a constant \(c'_{\mathcal A}\).

It remains to bound the time for finding the tables, since an upper bound on circuit size
alone would not suffice here. The upper bounds in Section~\ref{sec:hsproof} on the table
length and the two query lengths remain valid when \(h\) is capped. We can thus use the
same thresholds \(N_*,N_0\) for all large \(t\). On the finite initial interval the cap is
eventually inactive. At each later length \(M\le N\), there are \(M^{o(1)}\) queries to
circuits of size \(M^{o(1)}\), so the search using the previously constructed circuits takes
polynomial time in \(M\). The circuit for length \(M\) itself can be constructed in time
\((M+2)^{O_{\mathcal A}(H^{c_9})}\) by simulating the algorithm with its table hardwired.
Evaluating the last circuit, or using exhaustive search below \(N_*\), therefore gives a
program valid for every \(N\le t\) in time at most \((N+2)^{c''_{\mathcal A}H^{c_9}}\).
The program needs no access to \(t\). Its description consists of a fixed part depending
on \(\mathcal A\) and \(O(\log H)\) bits encoding \(H\). Hence
\[
   \cx(t)\ \le\ c''_{\mathcal A}\,H^{c_9}\ <\ c''_{\mathcal A}\,2^{c_9}\,\cx(t)^{1/2}
\]
for all large \(t\), after increasing \(c''_{\mathcal A}\) if necessary. This contradicts the
unboundedness of \(\cx\).
\end{proof}

\subsection{A growing number of points per rectangle}\label{sec:pnpdiagonal}

The next argument lets the number of points in each rectangle grow slowly enough that
every polynomial-time algorithm still fails on infinitely many input lengths.

\begin{corollary}\label{cor:pnpdiagonal}
Assume \(\PP\ne\NP\) and the Unique Games hardness used in Theorem~\ref{thm:uniform}.
There is a nondecreasing unbounded integer-valued function \(k(n)\ge2\), computable in
time polynomial in \(\log n\), such that no
deterministic polynomial-time algorithm approximates discrete rectangle hitting set within the
factor \(k(n)-1/k(n)\) on all sufficiently long instances with dyadic rectangles of equal area in
which every rectangle contains exactly \(k(n)\) points. Here \(n\) is the bit length of the
instance.
\end{corollary}

Repeatedly taking all points of an unhit rectangle gives a \(k(n)\)-approximation, since the
rectangles chosen in this way have pairwise disjoint point sets.

\begin{proof}
Fix an enumeration \(M_1,M_2,\dots\) of deterministic Turing machines with polynomial clocks in
which every polynomial-time algorithm occurs. For an integer \(j\ge2\), a \emph{\(j\)-failure} of
a machine is an instance of discrete rectangle hitting set, with dyadic rectangles of equal area
each of which contains exactly \(j\) points, on which the machine does not output a hitting set of
size at most \((j-1/j)\,\opt\). Whether an instance is a \(j\)-failure of \(M_i\) can be decided
by exhaustive search.

Every \(M_i\) has \(j\)-failures of arbitrarily large length for each \(j\ge2\). Otherwise,
exhaustive search on the finitely many shorter inputs would yield a polynomial-time
\((j-1/j)\)-approximation, contradicting Theorem~\ref{thm:uniform} with \(k=j\) and \(\eps=1/j\).

Run the following computation with a step counter. Set \(t_1=0\). In stage \(j\ge2\),
for each \(i=1,\dots,j\) in turn, enumerate instances in order of length starting at length
\(2^{t_{j-1}+1}\) until a \(j\)-failure of \(M_i\) is found. Write out each witness bit by
bit before proceeding. Each stage terminates. Let \(t_j\) be the cumulative number of
simulated steps through stage \(j\), with the counter maintained by the simulator. For
\(n\ge1\) define
\[
   k(n)=2+\bigl|\{j\ge2:\ t_j\le\log n\}\bigr| .
\]
This function is nondecreasing and unbounded. Simulating \(\lfloor\log n\rfloor\) steps and
counting completed stages computes \(k(n)\) in time polynomial in \(\log n\).

For any failure of length \(n\) found in stage \(j\), we have \(t_{j-1}+1\le\log n<n\le t_j\),
where the last inequality accounts for writing down the instance. Hence precisely stages
\(2,\dots,j-1\) have ended by step \(\lfloor\log n\rfloor\), so \(k(n)=j\). For each \(M_i\),
every stage \(j\ge\max\{i,2\}\) therefore supplies a failure with exactly \(k(n)\) points per
rectangle and factor \(k(n)-1/k(n)\). The lengths of these failures tend to infinity.
\end{proof}

Under \(\PP\ne\NP\) alone, start at \(j=3\), replace the initial value \(2\) by \(3\)
in the definition of \(k(n)\), and use Remark~\ref{rem:multilayer} with \(\eps=1/j\).
The same proof, with \(t_2=0\), yields the factor \(k(n)-1-1/k(n)\). In both versions the
search for failures determines the function \(k\). The argument gives no bound for a
prescribed growth rate.

\clearpage
\phantomsection
\addcontentsline{toc}{section}{References}
\small
\let\originalbibliography\thebibliography
\renewcommand{\thebibliography}[1]{\originalbibliography{#1}\setlength{\itemsep}{3pt}}
\bibliographystyle{alpha}
\bibliography{Rectangle_Coverage_arXiv}
\end{document}